\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\DeclareFontFamily{U}{msb}{}
\DeclareFontShape{U}{msb}{m}{n}{<-> msbm10}{}
\DeclareFontFamily{U}{msa}{}
\DeclareFontShape{U}{msa}{m}{n}{<-> msam10}{}
\DeclareMathSizes{10.95}{10.95}{8}{6}
\DeclareMathSizes{10}{10}{8}{6}
\DeclareMathSizes{9}{9}{8}{6}
\DeclareMathSizes{8}{8}{6}{6}
\calclayout
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Strong asymptotics for the whole Pade table of functions with geometrically receding poles}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}

\newtheorem{hypothesis}[lemma]{Hypothesis}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}

\title[The Pad\'e table for geometrically receding poles]{Strong asymptotics for the whole Pad\'e table\\ of functions with geometrically receding poles}

\author{Sean Litsey}
\email{sean.litsey.math@gmail.com}

\date{December 21, 2026}

\begin{document}
\begin{abstract}
Let $F(z)=\sum_i w_i/(1-x_iz)$ with distinct nonzero nodes and nonzero weights, $x_{i+1}/x_i\to q$ and $w_{i+1}/w_i\to b$, where $0<|q|,|b|<1$, and put $\mathcal D(z)=\prod_i(1-x_iz)$.
Assume $F(0)\ne0$ and, in one critical case, a condition on an inverse-moment sum.
We prove that the normalized Pad\'e pairs of type $[m/r]$ converge to $(F\mathcal D,\mathcal D)$ locally uniformly in the plane as $\min(m,r)\to\infty$ along any path, with full degrees, exact contact and first error coefficient of size $|q|^{mr+o(mr)}$.
The key step is a reciprocal partial fraction theorem: after a finite moment shift and Taylor deflation, $1/F$ is again in the class, and $F\mathcal D$ is $F(0)$ times the canonical product over the zeros of $F$.
On the rows $[n+r-1/r]$ the reciprocal pole near each simple slot $j$ satisfies $1-y_j/x_j=D_{rj}(K_d+O(e_r))$ uniformly in $n\ge0$, where $D_{rj}$ is an explicit product, $K_d$ comes from the Hahn--Exton $q$-Bessel function, and the error is relative to the true displacement.
Far from the line $r=m+\ell+1$ set by the moment shift, every pole above the line and every zero below it is labeled by an explicit profile with relative error $o(1/n)$.
Examples show that the rate and the inverse-moment condition are sharp, and an entire summand that keeps every principal part can spoil the diagonal, although a diagonal subsequence still converges when the summand has finite order.
The row results sharpen the displacement law and the $q$-Bessel limit of the original combined Pad\'e paper (Hexagon 2612.05210v1); their current forms are Theorem 1 and Section 4.
For P\'olya frequency series the convergence is due to Arms and Edrei, and for positive data we claim no novelty for the convergence itself.
Applications include the Lambert-series $q$-logarithm, Wynn's quotient $(\alpha z;q)_\infty/(z;q)_\infty$ and the resolvent of the Feigenbaum linearization.
\end{abstract}
\maketitle

\section{Introduction}\label{se:intro}

\subsection{The question and the results}\label{su:results-intro}

Let
\[
F(z)=\sum_{i\ge1}\frac{w_i}{1-x_iz},\qquad\frac{x_{i+1}}{x_i}\to q,\qquad\frac{w_{i+1}}{w_i}\to b,\qquad0<|q|,|b|<1,
\]
with distinct nonzero nodes and nonzero weights.
The poles $1/x_i$ recede geometrically to infinity, and $F$ is the sum of its principal parts.
This paper describes the whole Pad\'e table $[m/r]_F$ of such functions.

For a fixed denominator degree the theorem of de Montessus de Ballore gives convergence on the disk containing $r$ poles~\cite{Montessus}, and applied to $1/F$ it treats a fixed numerator degree when $F$ has a gap between its zeros.
Neither statement says anything when both degrees grow.
Then the $r$ poles and $m$ zeros of the approximant sit at scales where $F$ has infinitely many poles and zeros, and the question is whether, and how accurately, the approximant follows $F$ there.

\medskip
\noindent\textbf{The whole table.}
Put $\mathcal D(z)=\prod_i(1-x_iz)$ and $\mathcal B=F\mathcal D$, an entire function whose zeros are the zeros of $F$. When we apply the row results, products over $i$ count slots with multiplicity.
Theorem~\ref{th:table} shows that, as $\min(m,r)\to\infty$ along any path, the normalized pair $(P,Q)$ of $[m/r]_F$ eventually has $\deg P=m$, $\deg Q=r$ and exact contact $m+r+1$, and
\begin{equation}\label{eq:intro-table}
(P,Q)\to(\mathcal B,\mathcal D),\qquad\frac{\mathcal BQ-P\mathcal D}{h_{m,r}z^{m+r+1}}\to1,\qquad\log|h_{m,r}|=mr\log|q|+o(mr),
\end{equation}
locally uniformly in the plane, where $h_{m,r}$ is the first error coefficient.
Consequently $P/Q\to F$ locally uniformly in the chordal metric on $\C$, with the correct multiplicities of zeros and poles, and $F-P/Q\sim h_{m,r}z^{m+r+1}\mathcal D^{-2}$ off the poles, with the normalized quotient continued at $0$.
We assume $F(0)\ne0$ and, when the shifted weight ratio has modulus $|q|$, condition~\eqref{eq:C} on an inverse-moment sum. This critical case can occur only when $|b|=|q|^k$ for an integer $k\ge1$.

The proof joins the rows of $F$ to the rows of $1/F$.
Theorem~\ref{th:recip} shows that after removing finitely many vanishing inverse moments, by passing to $F_\ell=z^\ell F$, and subtracting $\ell+2$ Taylor terms of $1/F$, the deflated reciprocal $\hat F$ is again a function of the class.
Its tail nodes are the reciprocals of the large zeros of $F$, which are simple and recede with ratio $q$, and its weight ratio is $q^2/b_\ell$ or $b_\ell$, where $b_\ell=b/q^\ell$.
Moreover $\mathcal B=F(0)\hat{\mathcal D}$, where $\hat{\mathcal D}$ is the canonical product over the zeros of $F$.
The classical duality and polynomial-shift properties of the Pad\'e table identify the entries on and above the line $r=m+\ell+1$ with rows of $\hat F$.

\medskip
\noindent\textbf{The rows.}
The rows $[n+r-1/r]_F$ with $n\ge0$ are the entries with $r\le m+1$, and the diagonal is $n=1$.
Here finitely many poles of higher order are allowed (Subsection~\ref{su:setting}).
The displacement law, the limit $E_c$, the strong error and the fixed-shift resolution threshold appeared in the original combined Pad\'e paper (Hexagon 2612.05210v1). Theorems~\ref{th:main}, \ref{th:error} and~\ref{th:resol} give their current forms, with complete proofs.
Write the reciprocal poles, the zeros of the reversed denominator, as $y$, and let $j\le r$ be a slot with a simple pole and $d=r-j$.
Theorem~\ref{th:main} shows that for all sufficiently large degrees $r$ there is exactly one reciprocal pole $y_j$ with $|y_j/x_j-1|<\eta$ as soon as $d+n$ exceeds a fixed integer, and
\begin{equation}\label{eq:intro-main}
1-\frac{y_j}{x_j}=D_{rj}\bigl(K_d(bq^n)+O(e_r)\bigr),
\end{equation}
uniformly in $n$, $r$ and $j$.
Here $D_{rj}$ is an explicit product of ratios of nodes and weights (Lemma~\ref{le:Dfactor}).
The profile $K_d(c)$ is defined through the zero $u_d$ near $q^{-d}$ of the Hahn--Exton $q$-Bessel function
\[
E_c(u)=\sum_{k\ge0}\frac{(-u)^kq^{k(k-1)/2}}{(q;q)_k(c;q)_k},
\]
and $K_d(c)=1+O(|q|^{d+n})$.
We set $e_r=s^r+\delta_r$, where $\delta_r$ measures the ratio drift for $i\ge\lfloor r/2\rfloor$ in the tail. On an exact geometric grid the error in~\eqref{eq:intro-main} is $O(|q|^r)$.
The error $O(e_r)$ in~\eqref{eq:intro-main} is additive in units of the actual displacement $D_{rj}$, which may be smaller than $e_r$ by a factor $\exp(-cd^2)$.
At the end of the row the scaled reciprocal poles $y/x_r$ converge to the zeros of $E_c$, and multiple poles of the head attract clusters of radius $C\exp(-\kappa_0r^2/m_\xi)$.
The end of the row is not a perturbation of the last poles of $F$ (Proposition~\ref{pr:positive}).
Proposition~8.11 of the original combined Pad\'e paper (Hexagon 2612.05210v1) excluded $y/x_r\to1$. The limit $u_0(c)$ in Proposition~\ref{pr:positive} strengthens that conclusion.
For real $q\in[-2/5,0)$ and real $b$ with $0<|b|\le|q|$, Theorem~\ref{th:signed} shows that the zeros of $E_c$ are simple, real and separated by half steps, so~\eqref{eq:intro-main} holds at every simple slot with a profile bounded away from zero.
Theorems~\ref{th:count} and~\ref{th:extrap} count the poles on circles through the gaps between nodes, and show that the extrapolated geometric radius can give the wrong count when the ratios converge slowly.
Theorem~\ref{th:error} gives the strong asymptotics of the error, $F-[n+r-1/r]_F\sim z^{n+2r}h^0\mathcal D^{-2}$.
Hence every row converges off the poles, uniformly in $n\ge0$, and Corollary~\ref{co:rows} adds the convergence of the pairs on the whole plane.
At fixed shift, Theorem~\ref{th:resol} gives about $\sqrt{\sigma\log r/\log(1/|q|)}$ unresolved slots for a power deformation $x_j=Aq^j(1+\alpha j^{-\sigma}+\cdots)$ and gives the crossover formula.

\medskip
\noindent\textbf{Moving poles and zeros in the whole table.}
Theorem~\ref{th:tablepoles} describes, by the row theorems, the poles of $[m/r]_F$ individually for $r\le m+\ell+1$ and its zeros individually for $r\ge m+\ell+1$, and both on the line $r=m+\ell+1$.
Far above the line, when $m$ and $n=r-m-\ell-1$ both tend to infinity, Theorem~\ref{th:tablepoles}(e) labels every pole of $[m/r]_F$.
There are $m+\ell+1$ inner poles near the poles $1/x_i$, with a displacement law that keeps the unsampled tail of the reciprocal grid, and $n$ outer poles that follow the zeros of an explicit scalar profile with relative error $o(1/n)$.
Far below the line, when $r$ and $n=m+\ell+1-r$ both tend to infinity, Theorem~\ref{th:tablepoles}(f) labels every zero in the same way.
The inner zeros lie near the zeros of $F$, with a displacement law and the correct multiplicities, and the outer zeros follow the zeros of a second explicit profile.

\medskip
\noindent\textbf{Sharpness and entire summands.}
The hypotheses and rates are sharp in several directions.
The profile $E_c$ can have double zeros for real data and zeros at the lattice points $q^{-d}$ for positive data, the half-step separation fails for $q=c=-4/5$, the rate $O(e_r)$ is attained, condition~\eqref{eq:C} cannot be dropped from Theorem~\ref{th:table}, and the ratio limit determines no law at the end of the row when the node ratio tends to one.
The hypothesis that $F$ is the sum of its principal parts cannot be replaced by a prescription of the poles and principal parts.
For $x_i=w_i=2^{1-i}$ there is an entire $E$ such that infinitely many diagonal entries of $F+E$ have a pole at the regular point $-1$ (Theorem~\ref{th:sharp}(a)).
Still, a diagonal subsequence of $F+E$ converges locally uniformly off the poles for every entire $E$ of finite order and for some of infinite order (Theorem~\ref{th:sharp}(b) and Corollary~\ref{co:entire-finite-order}).
Whether every entire summand gives a convergent subsequence remains open.

\medskip
\noindent\textbf{Applications.}
The Lambert-series $q$-logarithm $\sum_kz^k/(1-q^{k+1})$ lies in the critical regime for every complex $0<|q|<1$, and Theorem~\ref{th:lambert} gives its whole table.
For Wynn's series $(\alpha z;q)_\infty/(z;q)_\infty$ with $|q|<|\alpha|<1$ both grids are exactly geometric (Proposition~\ref{pr:product}).
The motivating example is the resolvent $\mathcal R(z)=[(I-z\mathbf T)^{-1}1](1)$ of the derivative $\mathbf T$ of the period-doubling renormalization operator at the Feigenbaum fixed point, with the scale held fixed, together with the companion $\mathcal C(z)=(1-d_1z-1/\mathcal R(z))/z^2$.
By \cite[Theorem~1]{Resolvent} and Proposition~\ref{pr:feigmoments}, both functions have asymptotically geometric reciprocal poles and weights with successive ratios tending to $q=g(1)=-0.3995\ldots$, so they fall under the signed theorem.
Theorem~\ref{th:feig} gives an individual displacement at every simple slot of every row of both functions, with relative errors $O(r^{-1})$ and $O(r^{-1/2})$.
Theorem~\ref{th:feig} records the displacement, the limit $E_{q^{n+1}}$, the strong error, the pole count and the fixed-shift resolution count for $\mathcal C$.
Since $-\mathcal C$ is the deflated reciprocal of $\mathcal R$, Theorem~\ref{th:feigtable} gives the whole table of $\mathcal R$, and on the entries $[m/m+1]_{\mathcal R}$ both the moving poles and the moving zeros are labeled.

\subsection{Literature}\label{su:lit}

Pad\'e approximants and their convergence are treated in the monograph of Baker and Graves-Morris~\cite{BakerGM}.
The theorem of de Montessus de Ballore also recovers the poles on the disk of $r$-fold meromorphy~\cite{Montessus}.
Gonchar studied uniform convergence of diagonal approximants~\cite{Gonchar82}.
For the diagonal, Nuttall proved convergence in measure for functions meromorphic in the plane~\cite{Nuttall}, Pommerenke proved convergence in capacity~\cite{Pommerenke}, and Stahl proved convergence in capacity for functions with branch points~\cite{Stahl97}.
Edrei proved uniform convergence of the Pad\'e quotients off sets of arbitrarily small area on bounded disks for quasi-meromorphic functions regular and nonzero at the origin, under the enumeration and balance conditions (10)--(12) of~\cite[Theorem~1]{Edrei75PJM}.
Members of the present class with $F(0)\ne0$ meet his order hypothesis, and the balance conditions are $m=o(r\log r)$ and $r=o(m\log m)$.
Wallin related the convergence of Pad\'e approximants to the size of the power series coefficients, and he constructed entire functions whose diagonal diverges at every point except the origin~\cite{Wallin}.
Baker, Gammel and Wills conjectured that the diagonal of every function meromorphic in the unit disk has a subsequence converging uniformly on compact sets off the poles~\cite{BGW}.
Lubinsky disproved this with the Rogers--Ramanujan continued fraction~\cite{Lubinsky03}.
In his survey Lubinsky asked whether the conjecture holds for entire functions and for functions meromorphic in the plane~\cite[Conjecture~3.11]{Lubinsky18}.
Let $E_{nn}(\rho)$ be the error of best uniform approximation of $f$ by rational functions of type $(n,n)$ on a small disk $|z|\le\rho$.
Lubinsky proved that if $f$ is analytic at $0$ and meromorphic in the plane and $\limsup E_{nn}(\rho)^{1/n^2}<1$, then a subsequence of the diagonal converges uniformly on compact subsets of the plane omitting its poles~\cite{Lubinsky96}, as recounted in~\cite[pp.~8--9]{Lubinsky14}.
Every function of the class of Subsection~\ref{su:setting} satisfies this hypothesis.
Indeed, take $Q$ the product of the factors $1-x_iz$ over the first $n$ slots and $P$ the Taylor polynomial of degree $n$ of $QF$. Cauchy's estimate on the circle $|z|=1/(2|x_{n+1}|)$, with $x_{n+1}$ the first uncancelled tail node, gives $E_{nn}(\rho)\le|q|^{n^2/2+o(n^2)}$ for small $\rho$.
So the subsequence form of Lubinsky's conjecture was known for this class.
Theorem~\ref{th:error} gives locally uniform convergence of the whole diagonal off the poles and of every row uniformly in the shift.
Lubinsky proved that the Baker--Gammel--Wills conjecture holds for most entire functions in the sense of category, as recounted in~\cite[Section~3]{Lubinsky18}.
For entire functions of finite order he proved Baker's patchwork form of the conjecture: there is a set $S$ of indices along which $\min\{|f-[n/n]_f|,|f-[n-1/n-1]_f|\}^{1/n}\to0$ locally uniformly~\cite{LubinskyPatchwork}.
Whether a single diagonal subsequence converges for every entire function of finite order is open.
In Theorem~\ref{th:sharp}(b) the poles of $F$ supply the zero counts that drive the comparison (Lemma~\ref{le:entire-truepoles}), so it does not address entire functions alone.
With the principal parts of the half grid prescribed, Theorem~\ref{th:sharp}(b) gives a convergent subsequence for every entire summand of restricted growth, and Proposition~\ref{pr:category} gives the corresponding category statement.

Classical results cover three special classes with infinitely many poles.
For positive nodes and weights, $F$ is a Stieltjes function of a positive measure on $[0,x_1]$.
Markov's theorem then gives the convergence of each row $[n+r-1/r]_F$ with $n\ge0$ fixed, on compact subsets of $\C\setminus[1/x_1,\infty)$~\cite[Chapter~5]{BakerGM}.
Arms and Edrei proved the uniform convergence of the Pad\'e approximants of the P\'olya frequency series $a_0e^{\gamma z}\prod_j(1+\alpha_jz)/\prod_j(1-\beta_jz)$, with $a_0>0$, $\gamma\ge0$, $\alpha_j,\beta_j\ge0$ and $\sum_j(\alpha_j+\beta_j)<\infty$~\cite{ArmsEdrei}.
Lubinsky's surveys report their theorem for the diagonal~\cite[p.~3]{Lubinsky14},~\cite[Section~3]{Lubinsky18}, and Baker and Graves-Morris give an account~\cite[Section~5.7]{BakerGM}.
With $\gamma=0$ this class contains functions with infinitely many geometrically receding poles, among them $(\alpha z;q)_\infty/(z;q)_\infty$ for $0<q<1$ and $-1<\alpha<0$.
Arms and Edrei's ray theorem, as stated by Saff~\cite[Theorem~3.3]{SaffConvergence}, gives locally uniform convergence of the normalized numerator and denominator on each ray. Here the exponential factor is absent, so the pair limit is independent of the ray, and the same convergence holds along every path with $\min(m,r)\to\infty$. This applies to $(\alpha z;q)_\infty/(z;q)_\infty$ for $0<q<1$ and $-1<\alpha<-q$. Edrei also treated small-order functions with negative zeros and positive poles~\cite{Edrei74}. Edrei~\cite{Edrei75RMJ} studied the complete Pad\'e tables of series of simple fractions. For positive nodes and weights we claim no novelty for the convergence itself; the new content there is the exact contact, the normalized error law and the individual labels.
Lubinsky proved local uniform convergence in the plane for an entire function with eventually nonzero coefficients satisfying $a_{j-1}a_{j+1}/a_j^2\to q$, $|q|<1$, along any sequence with numerator degree tending to infinity~\cite{Lubinsky88}.
By Pad\'e duality, for its reciprocal when $f(0)\ne0$, this gives locally uniform chordal convergence with denominator degree tending to infinity, and ordinary convergence off the poles.
For example, $1/(z;q)_\infty$ has geometrically receding poles and supergeometrically decaying weights, so its limiting weight ratio is zero.

Relative to these works the new content of Theorems~\ref{th:table} and~\ref{th:tablepoles} is the following.
Theorem~\ref{th:table} extends the row laws for exact contact and normalized error to all paths with $\min(m,r)\to\infty$ and gives eventual full degrees. Theorem~\ref{th:tablepoles} gives individual pole and zero labels in the respective sectors.
For complex or signed data we found no earlier statement of locally uniform convergence of the entries with $r>m+1$.

Pad\'e approximants of $q$-series have a literature of their own.
Lubinsky and Saff treated partial theta functions through the Rogers--Szeg\H{o} polynomials~\cite{LubinskySaff}.
Wynn introduced three classes of $q$-hypergeometric series with explicit continued fractions~\cite{Wynn67}, and Driver and Lubinsky studied the Pad\'e approximants of his series (III) for $|q|=1$~\cite{DriverLubinsky}.
The quotient $(\alpha z;q)_\infty/(z;q)_\infty$ of Proposition~\ref{pr:product} is a case of that series with $|q|<1$.
Borwein constructed explicit Pad\'e approximants for $q$-analogues of the exponential and the logarithm from their functional equations~\cite{Borwein88}, and Van Assche used little $q$-Legendre polynomials to approximate Lambert series~\cite{VanAssche01}.
Koelink and Van Assche described Euler's entire $q$-logarithm and compared it with the other $q$-logarithms in use~\cite{KoelinkVanAssche}.
The Lambert-series example belongs to this class, and Theorem~\ref{th:lambert} gives its whole table for every $0<|q|<1$.

On the exact grid $x_i=q^{i-1}$, $w_i=b^{i-1}$ the reversed denominators are little $q$-Jacobi polynomials; the usual orthogonality for the little $q$-Jacobi specialization holds for positive real parameters, and the coefficient formula extends to the complex parameters here.
Their limit at the smallest zeros is the Hahn--Exton $q$-Bessel function, and Koornwinder and Swarttouw proved this limit for fixed positive real parameters, together with a symmetry of ${}_1\phi_1$ that we use in Section~\ref{se:limit}~\cite{KoornwinderSwarttouw}.
For positive parameters the zeros of the Hahn--Exton function are real, simple and positive by Koelink and Swarttouw~\cite{KoelinkSwarttouw}, and \v{S}tampach and \v{S}\v{t}ov\'{\i}\v{c}ek obtained them as the spectrum of a Jacobi matrix for the corresponding self-adjoint realization~\cite{StampachStovicek}.
Annaby and Mansour derived asymptotics of the zeros of the second and third Jackson $q$-Bessel functions by comparison with the zeros of a theta function~\cite{AnnabyMansour}, and Cardoso related the zeros to the shifted zeros~\cite{Cardoso}.
The function $E_c$ satisfies a linear $q$-difference equation with polynomial coefficients, and Bergweiler and Hayman, and later Bergweiler, showed that the zeros of entire solutions of such equations are asymptotic to geometric progressions under conditions on the Newton--Puiseux diagram~\cite{BergweilerHayman,Bergweiler20}.
For the little $q$-Jacobi polynomials themselves, Mart\'inez-Finkelshtein, Morales and Perales proved interlacing and monotonicity of the zeros~\cite{MMP}.
Van Assche and Van Baelen found the scaled zero distribution of orthogonal polynomials on a $q$-lattice~\cite{VanAsscheVanBaelen}.
Joshi and Lasic Latimer used a $q$-Riemann--Hilbert problem to obtain asymptotics near the smallest zeros for weights on the two-sided lattice $\{\pm q^k\}$ and even degrees~\cite{JoshiLatimer}, and Lasic Latimer extended the method to multiple $q$-orthogonal polynomials~\cite{LasicLatimer}.
For discrete orthogonal polynomials with general weights, Baik, Kriecherbauer, McLaughlin and Miller proved that the zeros in saturated regions are exponentially close to the nodes~\cite{BKMM}.
The bilateral limit in Lemma~\ref{le:bilateral} is a special case of Ramanujan's ${}_1\psi_1$ summation~\cite[(17.8.2)]{DLMF}.
The earlier displacement result discussed below allows perturbed nodes and weights, complex ratios, a confluent head and unrestricted shifts.

The resolvent $\mathcal R$ and its poles were determined in the preprint~\cite{Resolvent}.
The unit-circle companion \cite[Theorems~13 and~14]{Circle} gives two kinds of counterexample in the disk. The Rogers--Ramanujan continued fraction has no diagonal subsequence converging uniformly on compact subsets off its poles at any irrational angle. A separate power series holomorphic past the closed disk has no diagonal subsequence converging in capacity on one fixed compact subset of the disk.
The displacement and end-of-row limit, the fixed-shift resolution threshold, the strong error and the fixed-shift counts for large fixed $J$ appeared in Theorems~25--28, 32 and~33 of the original combined Pad\'e paper (Hexagon 2612.05210v1). Their current forms are Theorems~\ref{th:main}, \ref{th:count}, \ref{th:error}, \ref{th:resol} and~\ref{th:feig}.
Theorem~\ref{th:error} already implies the locally uniform convergence of the whole diagonal off the poles.
New here on the rows are the relative error $O(e_r)$ in units of $D_{rj}$ with the profile $K_d$, uniformly in $n$, $r$ and $j$, and Theorems~\ref{th:signed} and~\ref{th:extrap}. For Theorem~\ref{th:count} version~1 gives the fixed-shift counts and the qualitative form of (e), and the additions are (a), (c) and (d), the uniformity in $n$ of (b), and the quantitative bound in (e).
Corollary~\ref{co:rows} makes explicit the entire pair limit, chordal convergence, and zero counts via the row estimates. Subsection~\ref{su:tablethm} extends the conclusions to arbitrary interior paths, with the classical convergence attributions above.
We give complete proofs of the row results carried over from version~1.

\subsection{What is needed, and the new ideas}\label{su:ideas}

Three features of the question are outside the existing methods.
First, every node and weight may be perturbed and the ratios may be complex, so the denominators are not orthogonal polynomials of any classical family.
The displacement at the slot $j$ can be smaller than the perturbation $e_r$ of the data by a factor $\exp(-cd^2)$, so a comparison in a fixed scaled plane says nothing about it.
One needs a comparison made after division by the displacement itself.
Second, the poles at the end of the row follow the zeros of $E_c$, which may be multiple for complex parameters and which no positive orthogonality measure separates for signed data.
Third, the entries far above the diagonal are not rows of $F$.
To reach them one needs the zeros of $F$ and the partial fraction structure of $1/F$, which the data do not give, and a reason why two different expansions have the same limit.
Far from the line the approximant also has more poles, or more zeros, than the relevant row sees.
The main new ideas are the following.

\begin{enumerate}
\item \emph{Reciprocal partial fractions from a scaling limit.}
Between the gap circles $\Gamma_j$ and $\Gamma_{j+1}$ the function $F_\ell$, rescaled by $t=x_jz$ and normalized, has a limit (Lemmas~\ref{le:bilateral} and~\ref{le:moment}).
If $|b_\ell|>a$ the limit is the bilateral sum $\sum_hb_\ell^{\,h}/(1-tq^h)$, a theta quotient.
If $|b_\ell|\le a$ the scaled regular part tends to $-1/t$, and the zero approaches the scaled pole $t=1$.
In both cases Rouch\'e's theorem gives exactly one simple zero per late gap annulus, and a vanishing circle bound on $\hat F$ excludes an entire remainder (Theorem~\ref{th:recip}).
\item \emph{One limit pair for both sectors.}
Since $F\mathcal D$ has order zero, Hadamard's theorem gives $F\mathcal D=F(0)\hat{\mathcal D}$ (Theorem~\ref{th:recip}(c)).
With this closure identity the rows of $F_\ell$ and of $\hat F$ produce the same limit pair $(\mathcal B,\mathcal D)$.
The passage between them is the classical duality and polynomial-shift property of the Pad\'e table~\cite[Section~1.5]{BakerGM}, written for normalized pairs (Proposition~\ref{pr:glue}).
\item \emph{An entire normalized cross product.}
In the row sector the strong error on a circle and the maximum principle give $(\mathcal BQ-P\mathcal D)/(h_{m,r}z^{m+r+1})\to1$ on the whole plane, including at the zeros and poles of $F$ (Lemma~\ref{le:direct}).
The gluing transfers this to the other sector, and it gives the displacement at fixed poles and the sharp error.
\item \emph{Comparison with a moving hole.}
The displacement at the slot $j$ is a quotient of two Hankel determinants, one of which omits the slot $j$.
We compare it with the same quotient on the exact grid, with the same slot omitted.
This costs $O(e_r)$ uniformly in the shift and in the position of the slot, and it never divides by a small quantity (Lemma~\ref{le:holecomp}).
\item \emph{Normalization by the actual displacement.}
The local function whose zero is $y_j/x_j$ is compared with its exact-grid counterpart on a fixed circle and, after division by $D_{rj}$, at the center.
The zero is recovered from the normalized center value and a chord average of the derivative (Proposition~\ref{pr:isolated}).
\item \emph{Inner and outer profiles far from the line.}
The error determinant of the reciprocal row splits the denominator of $[m/r]_F$ into $F(0)d/F$, with $d$ the reciprocal denominator, and a remainder.
Inside the circle through the first unsampled reciprocal node this gives the inner poles.
Outside it the normalized denominator is compared with a scalar profile, through infinity in the moment regimes (Lemma~\ref{le:laurent}).
The zeros are matched in the logarithmic metric at scale $1/n$, including collisions (Lemma~\ref{le:matching}), and the same lemmas give the zeros far below the line.
\end{enumerate}
The remaining tools are introduced where they are used: a finite connection formula on the exact grid (Lemma~\ref{le:finiteconn}), a half-step comparison with $(u;q)_\infty$ for the signed range (Lemma~\ref{le:signed}), suppressed head rows for the clusters (Proposition~\ref{pr:heads}), subset expansions for the rate (Subsection~\ref{su:rate}), and, since the bound of Lubinsky's criterion~\cite{Lubinsky96} is unavailable for an entire summand, a multiscale comparison of diagonal errors (Proposition~\ref{pr:entire-multiscale}).

\subsection{Organization and notation}\label{su:org}

Section~\ref{se:prelim} recalls Pad\'e approximants, Hankel determinants and $q$-series, states the setting, and factors the scale $D_{rj}$.
Section~\ref{se:results} states the results, first for the rows and then for the whole table.
Sections~\ref{se:limit}--\ref{se:resol} prove the theorems on the rows: the limit function $E_c$, the exact geometric grid, the comparison of determinants, the pole theorems, the counts, the error and the resolution theorem.
Section~\ref{se:limit} ends with the double zero, the lattice zeros and the signed counterexample.
Section~\ref{se:model} ends with the first-order term of the finite model and the single-grid example for ratios tending to one.
Section~\ref{se:proofmain} ends with the splitting of multiple and lattice zeros and the sharpness statements for the rate.
Section~\ref{se:recip} proves the reciprocal partial fraction theorem and bounds the drift of the reciprocal grid.
Section~\ref{se:table} proves the theorems on the whole table, including the poles far above the line and the zeros far below it, and shows that condition~\eqref{eq:C} cannot be dropped.
Section~\ref{se:examples} treats the Lambert-series $q$-logarithm and the quotients of $q$-products.
Section~\ref{se:sharp} constructs the entire summand of Theorem~\ref{th:sharp}(a).
Section~\ref{se:feig} applies the results to the Feigenbaum resolvent and its companion, and Section~\ref{se:open} states the open question.
Three appendices contain material that is not needed for the main line.
Appendix~\ref{se:apprate} gives the calculations behind the sharpness of the rate.
Appendix~\ref{se:appentire} proves the growth theorem of Theorem~\ref{th:sharp}(b) and the other results on entire summands with prescribed principal parts.
Appendix~\ref{se:appqone} treats grids whose node ratio tends to one.
Every theorem is proved in full.

We use the notation of the literature on Pad\'e approximants, Hankel determinants and $q$-orthogonal polynomials.
For the whole table $m$ is the numerator degree and $r$ the denominator degree.
For the rows $n$ is the shift and $r$ the degree.
The letter $q$ is the limit ratio of consecutive nodes, $a=|q|$, and $(z;q)_k$ is the $q$-shifted factorial.
A circle over a symbol refers to the exact geometric grid, and a hat refers to the deflated reciprocal $\hat F$.
Notation used in one section only is introduced there.

The numerical value of $u_0$ quoted after Proposition~\ref{pr:positive} is an illustration and is not used.
All numerical inequalities in the proofs, such as those of Lemma~\ref{le:signed} and Proposition~\ref{pr:signedfail}, are elementary and are checked in the text.
Section~\ref{se:feig} uses results of the preprint~\cite{Resolvent}, some of which are computer assisted there.
\section{Preliminaries}\label{se:prelim}

This section fixes the notation, recalls the facts on Pad\'e approximants and Hankel determinants that we use, and states the hypotheses on the function.
It ends with an exact factorization of the displacement scale $D_{rj}$, which appears in every later section.

\subsection{Notation and $q$-series}\label{su:notation}

Throughout, $q$ is a complex number with $0<|q|<1$, and we write $a=|q|$.
For $z\in\C$ and $0\le k\le\infty$ put $(z;q)_k=\prod_{s=0}^{k-1}(1-zq^s)$.
Since $|1-q^s|\ge1-a^s$, we have
\begin{equation}\label{eq:qqlower}
|(q;q)_k|\ge(a;a)_\infty>0\qquad(0\le k\le\infty).
\end{equation}
The Gaussian binomial coefficient is $\genfrac{[}{]}{0pt}{}{r}{l}_q=(q;q)_r/((q;q)_l(q;q)_{r-l})$ for $0\le l\le r$.
The $q$-binomial theorem of Cauchy states that
\begin{equation}\label{eq:qbinom}
(x;q)_r=\sum_{l=0}^r\genfrac{[}{]}{0pt}{}{r}{l}_q(-x)^lq^{l(l-1)/2}\qquad(r\ge0).
\end{equation}
It follows by induction on $r$ from $(x;q)_r=(x;q)_{r-1}(1-xq^{r-1})$ and the Pascal rule $\genfrac{[}{]}{0pt}{}{r}{l}_q=\genfrac{[}{]}{0pt}{}{r-1}{l}_q+q^{r-l}\genfrac{[}{]}{0pt}{}{r-1}{l-1}_q$.
Letting $r\to\infty$ gives Euler's identity
\begin{equation}\label{eq:euler}
(x;q)_\infty=\sum_{l\ge0}\frac{(-x)^lq^{l(l-1)/2}}{(q;q)_l},
\end{equation}
which also follows by comparing coefficients in $\Phi(x)=(1-x)\Phi(qx)$, $\Phi(0)=1$.
We often use the elementary inequality
\begin{equation}\label{eq:prodineq}
\Bigl|\prod_{i}(1+z_i)-1\Bigr|\le\exp\Bigl(\sum_i|z_i|\Bigr)-1\le\Bigl(\sum_i|z_i|\Bigr)\exp\Bigl(\sum_i|z_i|\Bigr),
\end{equation}
valid for every finite or absolutely convergent product.
If $a_t,b_t$ are complex numbers with $|a_t|,|b_t|\le A_0$ for $1\le t\le h$, then telescoping gives
\begin{equation}\label{eq:telescope}
\Bigl|\prod_{t=1}^ha_t-\prod_{t=1}^hb_t\Bigr|\le A_0^{h-1}\sum_{t=1}^h|a_t-b_t|.
\end{equation}

For a finite matrix $U$ let $\|U\|_\Sigma$ be the sum of the moduli of its entries.

\begin{lemma}\label{le:det}
For square matrices $U,U'$ of the same size,
\begin{equation}\label{eq:detdiff}
|\det(I+U)|\le\exp\|U\|_\Sigma,\qquad
|\det(I+U)-\det(I+U')|\le\|U-U'\|_\Sigma\exp\bigl(\|U\|_\Sigma+\|U'\|_\Sigma\bigr).
\end{equation}
\end{lemma}

\begin{proof}
By Hadamard's inequality $|\det(I+U)|$ is at most the product of the Euclidean norms of the columns of $I+U$.
The $k$-th column has norm at most $1+\|U_k\|_1$, where $U_k$ is the $k$-th column of $U$, and $\prod_k(1+\|U_k\|_1)\le\exp\|U\|_\Sigma$.
For the difference, replace the columns of $I+U'$ by those of $I+U$ one at a time.
By multilinearity the $k$-th step changes the determinant by a determinant whose $k$-th column is $U_k-U'_k$ and whose other columns are columns of $I+U$ or $I+U'$.
Hadamard's inequality bounds it by $\|U_k-U'_k\|_1\exp(\|U\|_\Sigma+\|U'\|_\Sigma)$, and we sum over $k$.
\end{proof}

\subsection{Pad\'e approximants and Hankel determinants}\label{su:padeprelim}

Let $F(z)=\sum_{k\ge0}u_kz^k$ be a power series.
For integers $m,r\ge0$ a Pad\'e pair of type $[m/r]$ is a pair of polynomials $(P,Q)$ with $\deg P\le m$, $\deg Q\le r$, $Q\ne0$ and $QF-P=O(z^{m+r+1})$.
Such pairs exist, and all of them define the same rational function $[m/r]_F=P/Q$, the Pad\'e approximant~\cite{BakerGM}.
A pair is \emph{normalized} if $Q(0)=1$.
The poles of $[m/r]_F$ are counted after common factors of $P$ and $Q$ are cancelled.

We study the rows $[n+r-1/r]_F$ with $n\ge0$ and $r\ge1$.
The integer $n$ is the \emph{shift} and $r$ the \emph{degree}, and the diagonal $[r/r]_F$ is the case $n=1$.
For a fixed shift let $\Lambda$ be the linear functional on polynomials with $\Lambda(X^k)=u_{n+k}$.
For a function $g$ for which the entries make sense put
\[
\Delta_s[g]=\det\bigl(\Lambda(X^{i+k}g)\bigr)_{0\le i,k<s},\qquad\Delta_s=\Delta_s[1].
\]
We write $\Delta_s^{(n)}$ when the shift matters.
Thus $\Delta_s[X]=\Delta_s^{(n+1)}$.
For $Q(z)=z^rp(1/z)$ with $p(t)=\sum_kp_kt^k$, the coefficient of $z^{n+r+i}$ in $QF$ is $\sum_kp_ku_{n+i+k}=\Lambda(X^ip)$.

\begin{lemma}\label{le:hankel}
Let $r\ge1$.
\begin{enumerate}
\item[(a)] If $\Delta_r\ne0$, there is a unique monic polynomial $p$ of degree $r$ with $\Lambda(X^ip)=0$ for $0\le i<r$, and
\begin{equation}\label{eq:pdet}
p(t)=\frac{\Delta_r[t-X]}{\Delta_r},\qquad Q(z)=z^rp(1/z)=\frac{\Delta_r[1-zX]}{\Delta_r}.
\end{equation}
The normalized pair of type $[n+r-1/r]$ exists and is unique.
Its denominator is $Q$, its numerator is the truncation of $QF$ at degree $n+r-1$, and $QF-P=\sum_{i\ge r}\Lambda(X^ip)z^{n+r+i}$ with $\Lambda(X^rp)=\Delta_{r+1}/\Delta_r$.
\item[(b)] If moreover $\Delta_r[X]\ne0$, then $p(0)=(-1)^r\Delta_r[X]/\Delta_r\ne0$, $\deg Q=r$, and $P,Q$ are coprime.
\item[(c)] If moreover $\Delta_{r+1}\ne0$, then $QF-P$ vanishes at $0$ to order exactly $n+2r$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The conditions on $p=\sum_kp_kt^k$ with $p_r=1$ form a linear system with matrix $H=(\Lambda(X^{i+k}))_{i,k<r}$.
Let $H_1=(\Lambda(X^{i+k+1}))_{i,k<r}$.
In the monomial basis $H^{-1}H_1$ is the matrix of the map sending $\phi$, of degree less than $r$, to the unique $\tilde\phi$ of degree less than $r$ with $\Lambda(f\tilde\phi)=\Lambda(fX\phi)$ for all $f$ of degree less than $r$.
This map sends $X^k$ to $X^{k+1}$ for $k<r-1$ and $X^{r-1}$ to $X^r-p$.
So it is a companion matrix with characteristic polynomial $p$, and $\Delta_r[t-X]=\det(tH-H_1)=\Delta_rp(t)$.
The formula for $Q$ follows in the same way.
By the remark before the lemma, a polynomial $Q$ of degree at most $r$ with $Q(0)=1$ is the denominator of a normalized pair exactly when $t^rQ(1/t)$ satisfies the conditions, so the normalized pair is unique.
Replacing the last column of $(\Lambda(X^{i+k}))_{i,k\le r}$ by $\sum_kp_k$ times column $k$ gives $\Delta_{r+1}=\Delta_r\Lambda(X^rp)$.
(b) $p(0)=(-1)^r\det(H^{-1}H_1)$, so $\deg Q=r$.
A common factor $\varsigma$ of $P$ and $Q$ has $\varsigma(0)\ne0$, and dividing by it gives a normalized pair whose denominator has degree less than $r$, contrary to uniqueness.
(c) follows from (a).
\end{proof}

The exact geometric grid leads to the functional $\Lambda^\circ(X^k)=1/(1-cq^k)$ with $|c|<1$.
Its Hankel determinants are Cauchy determinants: for $s\ge1$,
\begin{equation}\label{eq:cauchy}
\det\Bigl(\frac1{1-cq^{i+k}}\Bigr)_{0\le i,k<s}
=\frac{c^{s(s-1)/2}\prod_{0\le i<k<s}(q^k-q^i)^2}{\prod_{0\le i,k<s}(1-cq^{i+k})}.
\end{equation}
This is Cauchy's evaluation of $\det(1/(1-\alpha_i\beta_k))$ with $\alpha_i=q^i$ and $\beta_k=cq^k$.

\subsection{The setting}\label{su:setting}

Let $F(z)=\sum_{k\ge0}u_kz^k$ with
\begin{equation}\label{eq:moments}
u_k=\sum_\xi P_\xi(k)\xi^k+\sum_{i>\kappa}w_ix_i^k,\qquad
\frac{x_{i+1}}{x_i}\to q,\qquad \frac{w_{i+1}}{w_i}\to b,\qquad 0<|q|,|b|<1.
\end{equation}
The finite \emph{head} consists of distinct nonzero nodes $\xi$ and nonzero polynomials $P_\xi$.
Each head node $\xi$ is listed in the first $\kappa$ slots with multiplicity $m_\xi=1+\deg P_\xi$.
For a simple head slot $j$, that is one with $m_{x_j}=1$, we write $w_j$ for the constant $P_{x_j}$.
The \emph{tail} nodes $x_i$, $i>\kappa$, are distinct and different from the head nodes, and all nodes and weights are nonzero.
We call $i$ a \emph{slot} and $x_i$ its node.
A slot is \emph{simple} if it is a tail slot or a simple head slot.
The head may be empty, and then every statement about it is void.
With an empty head, $F(z)=\sum_iw_i/(1-x_iz)$.

Absorbing finitely many tail terms into the head changes neither $F$ nor any quantity below.
So we may and do assume that there are $0<\lambda\le\rho<1$ and $0<\gamma<1$ with
\begin{equation}\label{eq:norm}
t_0:=|x_{\kappa+1}|<\xi_0:=\min_\xi|\xi|,\qquad
\lambda\le\Bigl|\frac{x_{i+1}}{x_i}\Bigr|\le\rho,\qquad \Bigl|\frac{w_{i+1}}{w_i}\Bigr|\le\gamma\qquad(i>\kappa).
\end{equation}
Then $\lambda\le a\le\rho$ and $|b|\le\gamma$.
Put $\xi_1=\max_\xi|\xi|$ and $\theta=t_0/\xi_0<1$.
For $f$ analytic near a point write $f^{[e]}=f^{(e)}/e!$.

\begin{lemma}\label{le:mero}
The function $F$ is meromorphic in $\C$ with poles at the points $1/x_i$, of order $m_\xi$ at $1/\xi$ and simple otherwise.
There are numbers $c_{\xi,e}$, $0\le e<m_\xi$, with $c_{\xi,m_\xi-1}\ne0$, such that the functional
\[
L(f)=\sum_\xi\sum_{e<m_\xi}c_{\xi,e}f^{[e]}(\xi)+\sum_{i>\kappa}w_if(x_i)
\]
satisfies $L(X^k)=u_k$ for $k\ge0$, and $F(z)=L\bigl((1-zX)^{-1}\bigr)$ off the poles.
\end{lemma}

\begin{proof}
Write $P_\xi(k)=\sum_{e<m_\xi}\beta_{\xi,e}\binom ke$ and put $c_{\xi,e}=\beta_{\xi,e}\xi^e$.
Since $(X^k)^{[e]}(\xi)=\binom ke\xi^{k-e}$, we get $L(X^k)=u_k$.
Summing $\sum_k\binom ke w^k=w^e/(1-w)^{e+1}$ gives $F(z)=\sum_\xi\sum_e\beta_{\xi,e}(\xi z)^e(1-\xi z)^{-e-1}+\sum_{i>\kappa}w_i/(1-zx_i)$ near $0$.
The tail sum converges normally on compact sets off its poles, since $|w_i|\le|w_{\kappa+1}|\gamma^{i-\kappa-1}$ and $|zx_i|\le1/2$ for large $i$.
\end{proof}

\begin{lemma}\label{le:nodes}
There are $C_0\ge1$ and $c_1\in(0,1)$ with the following properties.
\begin{enumerate}
\item[(a)] $|x_k/x_i|\le C_0\rho^{k-i}$ for $i\le k$, and $|x_k/x_i|\ge\lambda^{k-i}$ for $\kappa<i\le k$.
\item[(b)] $|x_i-x_k|\ge c_1\max(|x_i|,|x_k|)$ whenever $x_i\ne x_k$.
\item[(c)] $|x_i|\le t_0\rho^{i-\kappa-1}$ and $|w_i|\le|w_{\kappa+1}|\gamma^{i-\kappa-1}$ for $i>\kappa$.
\item[(d)] $\log|x_i|=i\log a+o(i)$ and $\log|w_i|=i\log|b|+o(i)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Multiply the ratios in~\eqref{eq:norm}. The constant $C_0=\rho^{-\kappa}\max(1,\xi_1/\xi_0)$ covers head slots.
For (b), the head nodes are finitely many, $|\xi-x_i|\ge(1-\theta)|\xi|$ for tail slots, and $|x_i-x_k|\ge(1-\rho)|x_i|$ for tail slots $i<k$.
Part (d) follows from the ratio limits.
\end{proof}

\begin{lemma}\label{le:prod}
Let $|a_h^{(\nu)}|\le C'\rho^h$ with $a_h^{(\nu)}\to a_h$ for each $h\ge1$, and let $H_\nu\to\infty$ in $\mathbb N\cup\{\infty\}$.
Then $\prod_{h=1}^{H_\nu}(1+a_h^{(\nu)})\to\prod_{h\ge1}(1+a_h)$.
\end{lemma}

\begin{proof}
By~\eqref{eq:prodineq} the products over $h>K$ differ from one by at most $\exp(C'\rho^{K+1}/(1-\rho))-1$, uniformly in $\nu$, and the finite products over $h\le K$ converge.
\end{proof}

For $n\ge0$ and $r\ge1$ let $P/Q=[n+r-1/r]_F$ be given by the normalized pair, when it exists, and put
\[
p(t)=t^rQ(1/t),\qquad \pi_r(t)=\prod_{i=1}^r(t-x_i),\qquad t_*=x_{r+1},\qquad h^0=w_{r+1}t_*^{\,n}\pi_r(t_*)^2\quad(r>\kappa),
\]
with products over slots counted with multiplicity.
When $P/Q$ is reduced, the zeros $y$ of $p$ are the reciprocals of the poles of $P/Q$, with multiplicity, and we call them \emph{reciprocal poles}.
We also write $\mathcal D_s(z)=\prod_{i=1}^s(1-zx_i)$ and $\mathcal D(z)=\prod_{i\ge1}(1-zx_i)$.

The following quantities describe the answer.
Put $c=bq^n$, so that $|c|\le|b|<1$, and for a slot $j\le r$ put $d=r-j$.
Define
\begin{equation}\label{eq:Ec}
E_c(u)=\sum_{k\ge0}\frac{(-u)^kq^{k(k-1)/2}}{(q;q)_k(c;q)_k},\qquad
L_d(c)=\frac{c^{d+1}q^{d(d+1)}(1-q^{d+1})}{(q;q)_{d+1}^2},
\end{equation}
and, for a simple slot $j\le r$,
\begin{equation}\label{eq:Drj}
D_{rj}=\frac{h^0}{x_j\,w_jx_j^n\,(x_j-t_*)\,\pi_r'(x_j)^2}.
\end{equation}
The function $E_c$ is entire in $u$ (Lemma~\ref{le:Ec}).
In the notation of basic hypergeometric series $E_c(u)={}_1\phi_1(0;c;q,u)$, the Hahn--Exton $q$-Bessel function up to normalization~\cite{KoornwinderSwarttouw,KoelinkSwarttouw}.
For a zero $u$ of $E_c$ we put
\begin{equation}\label{eq:Kd}
K_d(c;u)=\frac{1-q^du}{L_d(c)},
\end{equation}
and write $K_d(c)$ when $u=u_d$ is the zero singled out in the statement at hand.
Finally fix a number $s$ with $\rho^{1/8}<s<1$ and put
\begin{equation}\label{eq:er}
\delta_r=\sup_{i\ge\lfloor r/2\rfloor,\ i>\kappa}\Bigl(\Bigl|\frac{x_{i+1}}{x_i}-q\Bigr|+\Bigl|\frac{w_{i+1}}{w_i}-b\Bigr|\Bigr),\qquad e_r=s^r+\delta_r .
\end{equation}
Then $e_r\to0$, and $a^r\le s^r\le e_r$ because $a\le\rho<s^8$.

The \emph{exact geometric grid} is $x_i=q^{i-1}$, $w_i=b^{i-1}$ with empty head.
It satisfies~\eqref{eq:norm} with $\kappa=0$, $\lambda=\rho=a$ and $\gamma=|b|$, and its moments at shift $n$ are $u_{n+k}=1/(1-cq^k)$.
A circle over a symbol, as in $x_i^\circ$, $p^\circ$ or $D_{rj}^\circ$, denotes the corresponding object for the exact grid with the same $q$, $b$, $n$, $r$ and slot.

\subsection{The displacement scale}\label{su:scale}

The scale $D_{rj}$ looks like a ratio of products of $r$ factors.
The next lemma shows that it is an explicit product of bounded factors and a Gaussian power.

\begin{lemma}\label{le:Dfactor}
Let $r>\kappa$ and let $j\le r$ be a simple slot, $d=r-j$.
\begin{enumerate}
\item[(a)] With products over slots counted with multiplicity,
\begin{equation}\label{eq:Dfactor}
D_{rj}=\frac{w_{r+1}}{w_j}\Bigl(\frac{t_*}{x_j}\Bigr)^n\Bigl(1-\frac{t_*}{x_j}\Bigr)U_-^2U_+^2,\qquad
U_-=\prod_{i<j}\frac{1-t_*/x_i}{1-x_j/x_i},
\end{equation}
\[
U_+=(-1)^d\prod_{h=1}^d\frac{x_{j+h}}{x_j}\cdot\frac{\prod_{h=1}^d(1-t_*/x_{j+h})}{\prod_{h=1}^d(1-x_{j+h}/x_j)} .
\]
\item[(b)] On the exact grid, $D^\circ_{rj}=B_{r,j}\,L_d(c)$ with $B_{r,j}=\bigl((q;q)_r/(q;q)_{j-1}\bigr)^2$.
\item[(c)] There is $C$, depending only on the setting, with $|D_{rj}|\le C\gamma^{d+1}\rho^{(d+1)(d+n)}$ for every tail slot $j$ and every $n\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For a simple slot, $\pi_r'(x_j)=\prod_{i\ne j}(x_j-x_i)$ and $\pi_r(t_*)=(t_*-x_j)\prod_{i\ne j}(t_*-x_i)$, the products over $i\le r$.
Hence
\[
D_{rj}=\frac{w_{r+1}}{w_j}\Bigl(\frac{t_*}{x_j}\Bigr)^n\frac{(t_*-x_j)^2}{x_j(x_j-t_*)}\prod_{i\le r,\,i\ne j}\Bigl(\frac{t_*-x_i}{x_j-x_i}\Bigr)^2,
\]
and $(t_*-x_j)^2/(x_j(x_j-t_*))=1-t_*/x_j$.
For $i<j$ the factor is $(1-t_*/x_i)/(1-x_j/x_i)$.
For $i=j+h$ with $1\le h\le d$ it is $-(x_{j+h}/x_j)(1-t_*/x_{j+h})/(1-x_{j+h}/x_j)$.
This gives~\eqref{eq:Dfactor}.

(b) On the exact grid $t_*/x_j=q^{d+1}$ and $w_{r+1}/w_j=b^{d+1}$.
With $h=j-i$ we have $t_*/x_i=q^{d+1+h}$ and $x_j/x_i=q^h$, so $U_-=(q^{d+2};q)_{j-1}/(q;q)_{j-1}=(q;q)_r/((q;q)_{d+1}(q;q)_{j-1})$.
In $U_+$ the numbers $t_*/x_{j+h}=q^{d+1-h}$ and $x_{j+h}/x_j=q^h$ run over the same set $\{q,\dots,q^d\}$, so $U_+=(-1)^dq^{d(d+1)/2}$.
Hence $D_{rj}^\circ=b^{d+1}q^{(d+1)n}(1-q^{d+1})q^{d(d+1)}(q;q)_r^2/((q;q)_{d+1}^2(q;q)_{j-1}^2)$, which is $B_{r,j}L_d(c)$ since $c^{d+1}=b^{d+1}q^{(d+1)n}$.

(c) By~\eqref{eq:norm}, $|w_{r+1}/w_j|\le\gamma^{d+1}$, $|t_*/x_j|^n\le\rho^{(d+1)n}$ and $|1-t_*/x_j|\le2$.
By Lemma~\ref{le:nodes}(a), $|t_*/x_i|\le C_0\rho^{r+1-i}$, so the numerator of $U_-$ is at most $\prod_{h\ge1}(1+C_0\rho^h)$.
Its denominator has the factors $|1-x_j/x_i|\ge1-\rho^{j-i}$ for tail slots $i<j$ and $|1-x_j/\xi|\ge1-\theta$ for the $\kappa$ head slots.
So $|U_-|\le C$.
In $U_+$, $\prod_{h\le d}|x_{j+h}/x_j|\le\rho^{d(d+1)/2}$, the numerator is at most $\prod_h(1+\rho^h)$ and the denominator at least $\prod_h(1-\rho^h)$.
Multiplying gives $|D_{rj}|\le C\gamma^{d+1}\rho^{(d+1)n+d(d+1)}$.
\end{proof}

Lemma~\ref{le:Dfactor}(b) shows that $D_{rj}^\circ$ differs from $L_d(c)$ by the factor $B_{r,j}$, which tends to one as $j\to\infty$, while its limit for fixed $j$ need not equal one.
Theorem~\ref{th:main} measures every displacement in units of the actual scale $D_{rj}$, and the factor $B_{r,j}$ is what makes this possible at both ends of the row (Proposition~\ref{pr:modeldisp}).
\section{Statement of the results}\label{se:results}

We keep the setting of Subsection~\ref{su:setting}.
We first state the theorems on the rows $[n+r-1/r]_F$, which drive everything else, and then the theorems on the whole table in Subsection~\ref{su:tablethm}.
All constants depend only on the data $(\xi,P_\xi)$, $(x_i,w_i)$, on $q$, $b$, on the numbers in~\eqref{eq:norm} and on $s$, unless further dependence is indicated.
They do not depend on the shift $n\ge0$, the degree $r$ or the slot.

\subsection{The last node is not tracked}\label{su:halfgrid}

We begin with the example that shows what has to be described.

\begin{proposition}[The positive half grid]\label{pr:positive}
Let $q=b=1/2$, $x_i=2^{1-i}$ and $w_i=2^{1-i}$, and fix $n\ge0$, so that $c=2^{-n-1}$.
Then $E_c(1)<0$, and $E_c$ has a smallest positive zero $u_0(c)\in(0,1)$.
As $r\to\infty$ the reciprocal pole $y$ of $[n+r-1/r]_F$ of least modulus satisfies $y/x_r\to u_0(c)$.
In particular no reciprocal pole satisfies $y/x_r\to1$.
\end{proposition}

Proposition~8.11 of the original combined Pad\'e paper (Hexagon 2612.05210v1) excluded $y/x_r\to1$. The limit $u_0(c)$ in Proposition~\ref{pr:positive} strengthens that conclusion.

For $n=0$ a numerical evaluation of the series gives $u_0(1/2)=0.34387045\ldots$, so the pole of largest modulus of the approximant lies near $2.9/x_r$ and not near the last true pole $1/x_r$.
The function $F(z)=\sum_{i\ge1}2^{1-i}/(1-2^{1-i}z)$ is as simple as a function with infinitely many poles can be.
The reversed denominators $p$ of its approximants are little $q$-Jacobi polynomials, with simple zeros in $(0,1)$ that interlace and move monotonically~\cite{MMP}.
They are orthogonal with respect to the positive measure $\sum_iw_ix_i^n\delta_{x_i}$, so by the classical argument they have at most one zero between two consecutive nodes.
If $p$ had two zeros $y,y'$ between $x_{k+1}$ and $x_k$, then $p(t)/((t-y)(t-y'))$ would be a polynomial of degree $r-2$ orthogonal to $p$, whereas its pairing with $p$ is a sum of nonnegative terms, not all zero.
Even so the poles at the end of the row are not near the poles of $F$, and the size of the error at a given pole is not obvious.
The theorems below describe every pole of every row $[n+r-1/r]_F$, including the poles at the end of the row, with an explicit error.

\subsection{Every pole of the row}\label{su:mainthm}

\begin{theorem}[Every pole of the row]\label{th:main}
There are $\eta>0$, integers $1\le M\le J_*$, and numbers $r_0$, $\kappa_0>0$ and $C$ such that for all $r\ge r_0$ and all $n\ge0$ the following hold, with $c=bq^n$.
\begin{enumerate}
\item[(a)] The normalized pair of type $[n+r-1/r]$ exists and is unique, $P$ and $Q$ are coprime, $\deg Q=r$, and $QF-P$ vanishes to order exactly $n+2r$.
The reciprocal poles are the $r$ zeros of $p$, with multiplicity.
\item[(b)] For every $U>0$ there are $C_U$ and $r_U$ such that for $r\ge r_U$ and $|u|\le U$
\[
\Bigl|\frac{p(x_ru)}{p(0)}-E_c(u)\Bigr|\le C_Ue_r .
\]
\item[(c)] Let $j\le r$ be a simple slot with $d+n\ge M$, where $d=r-j$.
Then $E_c$ has exactly one zero $u_d$ in the disk $|q^du-1|<\eta$, it is simple, and $|K_d(c)-1|\le Ca^{d+n}$.
The polynomial $p$ has exactly one zero $y_j$ in the disk $|t/x_j-1|<\eta$, it is simple, and
\begin{equation}\label{eq:main}
\Bigl|\frac{1-y_j/x_j}{D_{rj}}-K_d(c)\Bigr|\le Ce_r .
\end{equation}
\item[(d)] For each head node $\xi$ with $m_\xi\ge2$, exactly $m_\xi$ zeros of $p$, counted with multiplicity, satisfy $|t-\xi|\le C\exp(-\kappa_0r^2/m_\xi)$.
\item[(e)] If $n\ge M$, the zeros of $p$ described in (c) and (d) are all its zeros.
\item[(f)] Let $n<M$.
Then $p$ has exactly $J_*$ zeros, counted with multiplicity, in the disk $|t|<|x_r|a^{1/2-J_*}$, and its other zeros are those described in (c) for the slots $j\le r-J_*$ and in (d).
The function $E_c$ has exactly $J_*$ zeros in $|u|<a^{1/2-J_*}$, counted with multiplicity.
If $u$ is one of them, of multiplicity $h$, then exactly $h$ zeros $t$ of $p$ satisfy $|t/x_r-u|\le Ce_r^{1/h}$.
\item[(g)] Let $n<M$.
For $r-J_*<j\le r$ with $d+n\ge M$ the zero $y_j$ of (c) is the zero of $p$ near $x_ru_d$ given by (f).
Match the remaining zeros of $E_c$ in $|u|<a^{1/2-J_*}$, as a multiset, with the remaining slots $r-J_*<j\le r$ in any way.
If a simple zero $u$ is matched with $j=r-d$ and $y$ is the zero of $p$ with $|y/x_r-u|\le Ce_r$, then
\[
\Bigl|\frac{1-y/x_j}{D_{rj}}-K_d(c;u)\Bigr|\le Ce_r .
\]
\end{enumerate}
On the exact geometric grid, and on every grid $x_i=Aq^{i-1}$, $w_i=Wb^{i-1}$ with $AW\ne0$, all statements hold with $e_r$ replaced by $a^r$.
\end{theorem}

The scale $D_{rj}$ is the product of explicit factors in Lemma~\ref{le:Dfactor}, and $|D_{rj}|\le C\gamma^{d+1}\rho^{(d+1)(d+n)}$ at tail slots.
So~\eqref{eq:main} determines displacements that are far smaller than $e_r$, with a relative error $O(e_r)$ whenever $K_d(c)\ne0$.
The factor $K_d(c)$ is a universal profile.
It depends only on $q$, $c$ and the distance $d$ to the end of the row, and it tends to one as $d+n\to\infty$.
In particular $1-y_j/x_j\sim D_{rj}$ along every sequence with $d+n\to\infty$.
For a fixed shift $n$, the local uniform limit in (b) gives convergence of the zero counts with multiplicity on bounded domains whose boundaries avoid the zeros of $E_{bq^n}$, by the argument principle.
If $n\to\infty$ with $r\to\infty$, the locally uniform limit is $E_0(u)=(u;q)_\infty$ by Lemma~\ref{le:Ec}(a),(b).
For $j$ with $d\ge r/8$ the error $e_r$ is much larger than $a^{d+n}$, and~\eqref{eq:main} reads $1-y_j/x_j=D_{rj}(1+O(e_r))$.
At the end of the row, $d$ bounded, the profile $K_d(c)$ is the correction.
A zero of $E_c$ may be multiple, already for real data (Proposition~\ref{pr:doublezero}), and part~(f) then gives a cluster of poles of radius $O(e_r^{1/h})$ in scaled coordinates.
On the exact grid such a cluster splits at the exact rate $a^{r/h}$, with a first coefficient that never vanishes, and on general grids the cluster is determined by finite jets of the denominator (Proposition~\ref{pr:splitting}).
At a lattice zero $u=q^{-d}$ the profile $K_d(c;u)$ vanishes.
Such zeros occur for positive data (Proposition~\ref{pr:latticeexample}), and Proposition~\ref{pr:latticedisp} gives the displacement there in the units $D_{rj}$.
The error $O(e_r)$ in~\eqref{eq:main} cannot be replaced by $O(\delta_r+a^r)$, and it is attained when the weight ratios converge like $1/r$ (Propositions~\ref{pr:ratefail} and~\ref{pr:rateattained}).
The main theorems assume that $q$ is fixed.
When the node ratio tends to one there is no universal law at the end of the row on the scale $x_r$ (Proposition~\ref{pr:noendlaw}), while on the exact grid the smallest reciprocal poles follow the Dirichlet Airy spectrum for $c$ in a compact subset of $(0,1)$, or a ${}_0F_1$ hard edge when $c=q^\nu$ (Propositions~\ref{pr:airy} and~\ref{pr:hardedge} in Appendix~\ref{se:appqone}).
For signed real data the next theorem excludes multiple zeros and zeros at the lattice points.

\begin{theorem}[Signed grids]\label{th:signed}
Let $q=-a$ with $0<a\le2/5$, and let $b$ be real with $0<|b|\le a$.
Let $n\ge0$ and $c=bq^n$.
Put $\Omega_0=\{|u|<a^{-1/2}\}$ and $\Omega_d=\{a^{1/2-d}<|u|<a^{-1/2-d}\}$ for $d\ge1$.
\begin{enumerate}
\item[(a)] For each $d\ge0$ the function $E_c$ has exactly one zero $u_d$ in $\Omega_d$.
It is simple and real, its sign is $(-1)^d$, and $u_d\ne q^{-d}$.
$E_c$ has no other zeros.
\item[(b)] $\inf_{n\ge0,\,d\ge0}|K_d(c;u_d)|>0$.
For $d+n\ge M$ the zero $u_d$ is the zero of Theorem~\ref{th:main}(c).
\item[(c)] For all large $r$, every $n\ge0$ and every simple slot $j\le r$ there is a reciprocal pole $y_j$ with
\[
1-\frac{y_j}{x_j}=D_{rj}\,K_d(c;u_d)\,\bigl(1+\epsilon_{r,j}\bigr),\qquad|\epsilon_{r,j}|\le Ce_r .
\]
For $d+n\ge M$ it is the zero $y_j$ of Theorem~\ref{th:main}(c), and otherwise it is the unique zero of $p$ with $|y/x_r-u_d|\le Ce_r$.
The $y_j$ for distinct simple slots are distinct.
\end{enumerate}
\end{theorem}

The signs alternate as for the zeros $q^{-d}$ of $E_0(u)=(u;q)_\infty$, but no positivity of the orthogonality measure is available, since the node ratio is negative.
The proof compares $E_c$ with $(u;q)_\infty$ on circles through every half step of the lattice.
The constants $2/5$ and $a$ are chosen so that this comparison closes by explicit inequalities (Lemma~\ref{le:signed}).
The range of $a$ cannot be extended to $(0,1)$: for $q=c=-4/5$ the disk $\Omega_0$ contains two real zeros of $E_c$ (Proposition~\ref{pr:signedfail}).
The Feigenbaum functions of Section~\ref{se:feig} have $q=b=g(1)=-0.3995\ldots$.

For positive data the zeros of $E_c$ are positive and simple by the zero theory of the Hahn--Exton function, and $u_d$ is the $(d+1)$-st smallest zero for $d+n$ large (Proposition~\ref{pr:poslabels}).

\subsection{Counting poles on circles}\label{su:countthm}

The poles at the end of the row are counted by circles.
The natural circles are those through the gaps between consecutive nodes.
For $0\le k<r$ put
\[
\varrho_k=\sqrt{|x_kx_{k+1}|}\ (k\ge\kappa+1),\qquad\varrho_\kappa=\sqrt{\xi_0|x_{\kappa+1}|}\ (k=\kappa\ge1),\qquad\varrho_0=|x_1|/\sqrt\rho\ (k=\kappa=0).
\]

\begin{theorem}[Counts]\label{th:count}
Let $J_*$ be the integer of Theorem~\ref{th:main}. Then the following hold.
\begin{enumerate}
\item[(a)] For all large $r$, every $n\ge0$ and every integer $J$ with $J_*\le J\le r-\kappa$, put $k=r-J$.
Then no reciprocal pole lies on $|t|=\varrho_k$, and exactly $J$ reciprocal poles, counted with multiplicity, lie inside it.
\item[(b)] For every fixed $J\ge J_*$ there is $r_J$ such that for $r\ge r_J$ and every $n\ge0$ exactly $J$ reciprocal poles lie in $|t|<|x_r|a^{1/2-J}$ and none on its boundary.
\item[(c)] Suppose that $|x_i|/a^i$ tends to a positive limit.
Then there is $k_0$ such that for all large $r$, every $n\ge0$ and every $J\ge J_*$ with $r-J\ge k_0$ the conclusion of (b) holds.
On the grids $x_i=Aq^{i-1}$, $w_i=Wb^{i-1}$ one has $\varrho_k=|x_r|a^{1/2-J}$, taking $\rho=a$, and the conclusion of (b) holds for all large $r$ and every $J_*\le J\le r$.
\item[(d)] Under the hypotheses of Theorem~\ref{th:signed}, parts (a)--(c) hold with $J_*$ replaced by $1$.
\item[(e)] For all large $r$, every $n\ge0$ and every $J$ with $J_*\le J\le r-\kappa-1$, the zeros $y_j$ of Theorem~\ref{th:main}(c) at the tail slots $j\le r-J$ satisfy $|y_j/x_j-1|\le C\gamma^{J+1}\rho^{J(J+1)}$.
\end{enumerate}
\end{theorem}

Theorem~32 of the original combined Pad\'e paper (Hexagon 2612.05210v1) gives the extrapolated-circle count at fixed shift for large fixed $J$, fixed-disk matching and a qualitative iterated-limit result for the early-tail displacement. Parts (b) and (e) give the uniform count and quantitative bound here.
Part (c) shows that the extrapolated radius $|x_r|a^{1/2-J}$ also works for $J$ growing with $r$ when $x_i\sim Aq^i$.
The hypothesis cannot be dropped.

\begin{theorem}[The extrapolated radius]\label{th:extrap}
Put $H_i=|x_i|/a^i$.
\begin{enumerate}
\item[(a)] Let $J=J(r)\to\infty$ with $k=r-J\ge\kappa+1$, fix $\varepsilon>0$, and let $N(r)$ be the number of reciprocal poles in $|t|<|x_r|a^{1/2-J}$.
For all large $r$ and every $n\ge0$ the following hold.
If $(1+\varepsilon)|x_{k+1}/x_k|\le\sqrt aH_r/H_k\le1-\varepsilon$, then $N(r)=J$.
If $\sqrt aH_r/H_k\ge1+\varepsilon$, then $N(r)\ge J+1$.
If $\sqrt aH_r/H_k\le(1-\varepsilon)|x_{k+1}/x_k|$, then $N(r)\le J-1$.
\item[(b)] Let $q=b=1/2$, $x_i=(i+1)2^{1-i}$ and $w_i=2^{1-i}$.
For all large even $r$ and every $n\ge0$ the disk $|t|<|x_r|a^{1/2-r/2}$ contains exactly $r/2+1$ reciprocal poles.
\item[(c)] Let $J(r)$ be unbounded positive integers with $J(r)=o(r)$.
There are nodes $x_i$ with $x_{i+1}/x_i\to1/2$ and $1/2\le x_{i+1}/x_i\le2^{-3/4}$, such that for $w_i=2^{1-i}$, along an infinite set of degrees $r$ and for every $n\ge0$, the disk $|t|<|x_r|a^{1/2-J(r)}$ contains exactly $J(r)+1$ reciprocal poles.
\end{enumerate}
\end{theorem}

In (b) and (c) the actual gap circle $|t|=\varrho_{r-J}$ contains exactly $J$ reciprocal poles by Theorem~\ref{th:count}(a).
So only the extrapolated radius fails, and the failure is caused by a slow drift of $H_i$.

\subsection{The error and the resolution of a deformation}\label{su:errthm}

\begin{theorem}[Strong error]\label{th:error}
As $r\to\infty$, uniformly in $n\ge0$,
\begin{equation}\label{eq:error}
Q(z)\to\mathcal D(z),\qquad\frac{F(z)-P(z)/Q(z)}{z^{n+2r}h^0}\to\frac1{\mathcal D(z)^2}.
\end{equation}
The first limit is locally uniform in the plane.
The second is locally uniform off the poles of $F$, with the quotient continued at $0$.
On every compact set $K\subset\{|z|\le M'\}$ free of poles of $F$, eventually $P/Q$ has no poles on $K$ and $\sup_K|F-P/Q|\le C_K|h^0|M'^{\,n+2r}\to0$.
Near each fixed pole of $F$ the number of poles of $P/Q$ is eventually its multiplicity.
At every fixed nonzero regular point,
\[
\log|F(z)-P(z)/Q(z)|=(\log a)(r^2+nr)+o(r^2+nr).
\]
Moreover, for every $\delta>0$ and every sequence $\varepsilon_r\downarrow0$, on the set where
$|zx_r|\le\varepsilon_r$ and $\inf_i|1-zx_i|\ge\delta$ one has uniformly $Q/\mathcal D\to1$ and
$\mathcal D^2(F-P/Q)/(z^{n+2r}h^0)\to1$.
\end{theorem}

Section~\ref{se:error} proves Theorem~\ref{th:error}.

For a fixed row the theorem of de Montessus de Ballore gives convergence and recovery of the poles~\cite{Montessus}.
Theorems~\ref{th:main}--\ref{th:error} concern the opposite regime $r\to\infty$, with the row index $n$ arbitrary.

Theorem~\ref{th:main} measures each displacement against $D_{rj}$.
If the nodes carry a slowly decaying deformation, one may ask instead at which slots the approximant sees the deformation.
This gives a second, tolerance dependent scale.

\begin{theorem}[Resolution of a power deformation]\label{th:resol}
Suppose in addition that
\[
x_j=Aq^j\bigl(1+\alpha j^{-\sigma}+o(j^{-\sigma})\bigr),\qquad w_j\sim Wb^jj^{-\tau},\qquad A\alpha W\ne0,\quad\sigma>0,\quad\tau\in\R .
\]
Fix $n$ and let $j,d=r-j\to\infty$, and let $y_j$ be the zero of Theorem~\ref{th:main}(c).
Put $L_0=\log(1/a)$, $s_*=\sqrt{\sigma/L_0}$ and $Z_{j,r}=j^\sigma\bigl(y_j/(Aq^j)-1\bigr)$.
In the window $d=O(\sqrt{\log j})$ one has
\begin{equation}\label{eq:resol}
\frac{y_j-x_j}{x_j}\sim-T_d,\qquad T_d=\frac{b^{d+1}q^{(d+1)(d+n)}}{(q;q)_\infty^2},\qquad
Z_{j,r}=\alpha+o(1)-j^\sigma T_d(1+o(1)).
\end{equation}
Moreover
\begin{align*}
\liminf d/\sqrt{\log j}>s_*&\ \Longrightarrow\ Z_{j,r}\to\alpha,\\
\limsup d/\sqrt{\log j}<s_*&\ \Longrightarrow\ |Z_{j,r}|\to\infty,
\end{align*}
and the first implication holds also beyond the window.
The transition occurs at $\log j\sim\log r$.
The equation $j^\sigma|T_d|=\mathrm{const}>0$ has the solution
\[
d=s_*\sqrt{\log j}-\tfrac12\Bigl(1+n+\frac{\log(1/|b|)}{L_0}\Bigr)+O\Bigl(\frac1{\sqrt{\log j}}\Bigr).
\]
Fix $\epsilon>0$ and call a slot $j\le r$ \emph{resolved} if some reciprocal pole $y$ satisfies $|j^\sigma(y/(Aq^j)-1)-\alpha|<\epsilon$.
The number of unresolved slots among the first $r$ is $(s_*+o(1))\sqrt{\log r}$.
\end{theorem}

The fixed-shift count appeared in Theorem~27 of the original combined Pad\'e paper (Hexagon 2612.05210v1). We add the crossover formula and derive it from Theorem~\ref{th:main}.

The implications refer to arbitrary sequences of pairs $(j,r)$ with the stated properties, at fixed $n$ and $\epsilon$.
Consecutive values satisfy $T_{d+1}/T_d=bq^{2d+2+n}$, so the real crossover point does not determine the integer slot at which it occurs.

\subsection{The whole table}\label{su:tablethm}

The rows $[n+r-1/r]_F$ with $n\ge0$ are the entries $[m/r]_F$ with $r\le m+1$.
We now state the results for every entry of the table.
The first one needs no further hypothesis.

\begin{corollary}[The rows and the diagonal]\label{co:rows}
Assume the setting of Subsection~\ref{su:setting}, and put $\mathcal B=F\mathcal D$.
Then $\mathcal B$ is entire, its zeros are the zeros of $F$ with multiplicity, and $\mathcal B$ and $\mathcal D$ have no common zero.
Let $P/Q=[n+r-1/r]_F$ be given by the normalized pair, and let $e$ be the coefficient of $z^{n+2r}$ in $QF-P$.
As $r\to\infty$, uniformly in $n\ge0$,
\begin{equation}\label{eq:rowpair}
(P,Q)\to(\mathcal B,\mathcal D),\qquad\frac{\mathcal BQ-P\mathcal D}{e\,z^{n+2r}}\to1,\qquad\frac e{h^0}\to1,
\end{equation}
locally uniformly in $\C$.
Consequently $P/Q\to F$ locally uniformly in $\C$ in the chordal metric, and locally uniformly off the poles of $F$ in the ordinary metric.
Near each zero and each pole of $F$ the approximant eventually has as many zeros, respectively poles, as its multiplicity, and on compact sets free of zeros, respectively poles, of $F$ it eventually has none.
In particular the whole diagonal $[r/r]_F$ converges to $F$ in this sense.
\end{corollary}

The Baker--Gammel--Wills conjecture asks for a subsequence of the diagonal that converges uniformly on compact subsets of the unit disk off the poles~\cite{BGW}.
It is false in general~\cite{Lubinsky03}, and Lubinsky asked whether its form for functions meromorphic in the plane holds~\cite[Conjecture~3.11]{Lubinsky18}.
For the class of Subsection~\ref{su:setting} a convergent subsequence of the diagonal follows from Lubinsky's theorem on fast rational approximation~\cite{Lubinsky96}, as explained in Subsection~\ref{su:lit}.
Theorem~\ref{th:error} gives locally uniform convergence of the whole diagonal off the poles and of every row uniformly in the shift.
Corollary~\ref{co:rows} records the entire pair and normalized cross-product limits, the resulting chordal convergence, and the zero counts.
The class includes functions with finitely many poles of higher order, and $F(0)$ may vanish.
For positive nodes and weights, Markov's theorem gives the convergence of each fixed row off the ray $[1/x_1,\infty)$~\cite[Chapter~5]{BakerGM}.
Theorem~\ref{th:sharp} below shows that the hypothesis on $F$ cannot be weakened to a prescription of the poles and principal parts.

To reach the entries on and above $r=m+\ell+1$ we need information on the zeros of $F$.
We use the following hypothesis.

\begin{hypothesis}\label{hy:H}
$F(z)=\sum_{i\ge1}w_i/(1-x_iz)$ with distinct nonzero nodes $x_i$ and nonzero weights $w_i$, where $x_{i+1}/x_i\to q$ and $w_{i+1}/w_i\to b$ with $0<|q|,|b|<1$, and $F(0)=\sum_iw_i\ne0$.
\end{hypothesis}

This is the setting of Subsection~\ref{su:setting} with empty head, together with $F(0)\ne0$.
Define an integer $\ell\ge0$ as follows.
Start with $\ell=0$.
While $|b/q^\ell|<a$ and $\sum_iw_i/x_i^{\ell+1}=0$, replace $\ell$ by $\ell+1$.
Each series tested converges absolutely by the ratio test, and the rule stops after finitely many steps (Lemma~\ref{le:shift}).
Put
\[
v_i=\frac{w_i}{x_i^{\ell}},\qquad b_\ell=\frac b{q^\ell},\qquad S_j=\sum_{i<j}\frac{v_i}{x_i},\qquad S_\infty=\sum_{i\ge1}\frac{v_i}{x_i}\ \ (|b_\ell|<a).
\]
Then $0<|b_\ell|<1$.
Only when $|b_\ell|=a$ do we assume
\begin{equation*}\tag{C}\label{eq:C}
\frac{|S_j|}{|v_j/x_j|}\to\infty .
\end{equation*}
In particular no condition beyond Hypothesis~\ref{hy:H} is needed unless $|b|=a^h$ for some integer $h\ge1$.
We call the cases $|b_\ell|>a$, $|b_\ell|<a$ and $|b_\ell|=a$ the bilateral, the strict moment and the critical regime.
In the two moment regimes put $\mathcal M_j=S_\infty$ and $\mathcal M_j=S_j$, respectively.

Let $\mathcal K$ be the Taylor polynomial of degree $\ell+1$ of $1/F$ at $0$, and put
\begin{equation}\label{eq:Fhat}
F_\ell(z)=z^\ell F(z),\qquad\hat F(z)=\frac{1/F(z)-\mathcal K(z)}{z^{\ell+2}} .
\end{equation}
The function $\hat F$ is holomorphic at $0$, and its poles are the zeros of $F$.

\begin{theorem}[Reciprocal partial fractions]\label{th:recip}
Assume Hypothesis~\ref{hy:H}, and~\eqref{eq:C} if $|b_\ell|=a$.
Put $\iota=0$ in the bilateral regime and $\iota=1$ in the moment regimes, and put $\hat b=q^2/b_\ell$ in the bilateral regime and $\hat b=b_\ell$ otherwise.
List the zeros of $F$, with multiplicity and by nondecreasing modulus, as $1/\hat x_1,1/\hat x_2,\dots$, ties in any order.
In the bilateral regime let $\Upsilon(t)=\sum_{h\in\mathbb Z}b_\ell^{\,h}/(1-tq^h)$, whose zero $1/b_\ell$ is simple (Lemma~\ref{le:bilateral}).
\begin{enumerate}
\item[(a)] There is $j_1$ such that for $j\ge j_1$ the zero $1/\hat x_j$ is simple, $|\hat x_{j+1}|<|\hat x_j|$, and with $k=j+\ell+\iota$
\[
\frac{x_k}{\hat x_j}\to\frac1{b_\ell}\quad(|b_\ell|>a),\qquad 1-\frac{x_k}{\hat x_j}\sim\frac{v_k}{x_k\mathcal M_k}\quad(|b_\ell|\le a).
\]
\item[(b)] The function $\hat F$ satisfies the hypotheses of Subsection~\ref{su:setting}, with the head formed by the zeros $1/\hat x_j$, $j<j_1$, and the tail $\sum_{j\ge j_1}\hat w_j/(1-\hat x_jz)$, where $\hat w_j=\lim_{z\to1/\hat x_j}(1-\hat x_jz)\hat F(z)$.
The node ratio is $q$ and the weight ratio is $\hat b$, with $0<|\hat b|<1$.
With $k=j+\ell+\iota$,
\[
\hat w_j\sim-\frac{x_k^2\,b_\ell^{\,3}}{v_k\,\Upsilon'(1/b_\ell)}\quad(|b_\ell|>a),\qquad\hat w_j\sim-\frac{v_k}{\mathcal M_k^2}\quad(|b_\ell|\le a).
\]
\item[(c)] With $\hat{\mathcal D}(z)=\prod_{j\ge1}(1-\hat x_jz)$ we have $\mathcal B=F(0)\hat{\mathcal D}$.
\end{enumerate}
\end{theorem}

The function $F_\ell$ also belongs to the setting of Subsection~\ref{su:setting}, with nodes $x_i$, weights $v_i$ and weight ratio $b_\ell$ (Lemma~\ref{le:shift}).
So the theorems on the rows apply to $F_\ell$ and to $\hat F$.
The next theorem glues the two descriptions along the line $r=m+\ell+1$.
For a pair $(P,Q)$ of type $[m/r]$ we call $m+r+1$ the contact of the type.

\begin{theorem}[The whole table]\label{th:table}
Assume Hypothesis~\ref{hy:H}, and~\eqref{eq:C} if $|b_\ell|=a$.
Let $P/Q=[m/r]_F$, and let $h_{m,r}$ be the coefficient of $z^{m+r+1}$ in $QF-P$.
As $\min(m,r)\to\infty$, with no restriction on the ratio $m/r$, the following hold.
\begin{enumerate}
\item[(a)] Eventually the normalized pair exists and is unique, $P$ and $Q$ are coprime, $\deg P=m$, $\deg Q=r$, and $h_{m,r}\ne0$.
\item[(b)] Locally uniformly in $\C$,
\[
(P,Q)\to(\mathcal B,\mathcal D),\qquad\frac{\mathcal BQ-P\mathcal D}{h_{m,r}\,z^{m+r+1}}\to1 .
\]
\item[(c)] $P/Q\to F$ locally uniformly in $\C$ in the chordal metric, and locally uniformly off the poles in the ordinary metric.
Near each zero and each pole of $F$ the approximant eventually has as many zeros, respectively poles, as its multiplicity, and on compact sets free of zeros, respectively poles, of $F$ it eventually has none.
Locally uniformly off the poles of $F$, including at the zeros of $F$ and with the quotient continued at $0$,
\[
\frac{F-P/Q}{h_{m,r}\,z^{m+r+1}}\to\frac1{\mathcal D^2} .
\]
\item[(d)] $\log|h_{m,r}|=mr\log a+o(mr)$, and at every fixed regular point $z\ne0$ of $F$,
\[
\log\bigl|F(z)-P(z)/Q(z)\bigr|=mr\log a+o(mr).
\]
\end{enumerate}
\end{theorem}

For P\'olya frequency series in Hypothesis~\ref{hy:H}, the normalized pair limit in (b) is due to Arms and Edrei~\cite{ArmsEdrei}, as stated by Saff~\cite[Theorem~3.3]{SaffConvergence}. The pair limit gives the quotient convergence and zero and pole counts in (c). For positive nodes and weights, Edrei~\cite{Edrei75RMJ} studied the complete Pad\'e tables of series of simple fractions, and we claim no novelty for the convergence itself in that case. The exact contact, the normalized error law and the individual labels are whole-table extensions.
Theorems~\ref{th:main} and~\ref{th:error} give the row-sector laws that Theorem~\ref{th:table} extends across the whole table. For complex or signed data, we found no earlier statement of locally uniform convergence for the entries with $r>m+1$ in the present class.

The poles of the approximants below the line $r=m+\ell+1$ and their zeros above it are described individually by the theorems on the rows.
For the function $\hat F$ we use its slots $\hat x_j$, with the head of Theorem~\ref{th:recip}(b).

\begin{theorem}[Moving poles and zeros]\label{th:tablepoles}
Assume Hypothesis~\ref{hy:H}, and~\eqref{eq:C} if $|b_\ell|=a$.
Let $P/Q=[m/r]_F$ with $\min(m,r)$ large.
\begin{enumerate}
\item[(a)] Let $r-m\le\ell+1$ and $n=m+\ell+1-r$.
Then $t^rQ(1/t)$ is the reversed denominator $p$ of the row entry $[n+r-1/r]_{F_\ell}$.
Hence the conclusions of Theorems~\ref{th:main} and~\ref{th:count} hold for $p:=t^rQ(1/t)$, with the data $(x_i,v_i)$ of $F_\ell$, weight ratio $b_\ell$ and $c=b_\ell q^n$, and the zeros of $p$ are the reciprocals of the poles of $[m/r]_F$.
Theorem~\ref{th:signed} applies when its signed hypotheses hold for the corresponding node and weight ratios.
In particular, for every slot $j\le r$ with $r-j+n\ge M$ there is exactly one pole $1/y_j$ with $|y_j/x_j-1|<\eta$, and $(1-y_j/x_j)/D_{rj}=K_{r-j}(c)+O(e_r)$, where $D_{rj}$ and $e_r$ are computed from $(x_i,v_i)$.
\item[(b)] Let $r-m\ge\ell+1$ and $n=r-m-\ell-1$.
Then $t^mP(1/t)/F(0)$ is the reversed denominator $p$ of the row entry $[n+m-1/m]_{\hat F}$.
Hence the conclusions of Theorems~\ref{th:main} and~\ref{th:count} hold for $p:=t^mP(1/t)/F(0)$, with the slots $(\hat x_j,\hat w_j)$ of Theorem~\ref{th:recip}(b), weight ratio $\hat b$ and $c=\hat bq^n$, and the zeros of $p$ are the reciprocals of the zeros of $[m/r]_F$.
Theorem~\ref{th:signed} applies when its signed hypotheses hold for the corresponding node and weight ratios.
In particular, for every simple slot $j\le m$ with $m-j+n\ge M$ there is exactly one zero $1/y_j$ with $|y_j/\hat x_j-1|<\eta$, and $(1-y_j/\hat x_j)/D_{mj}=K_{m-j}(c)+O(e_m)$, where $D_{mj}$ and $e_m$ are computed from the slots of $\hat F$.
\item[(c)] If $r-m=\ell+1$, then (a) and (b) both hold for the same approximant, with $n=0$.
\item[(d)] If $r\le m+1$, then $[m/r]_F$ is the row entry $[n+r-1/r]_F$ with $n=m+1-r$, and the conclusions of Theorems~\ref{th:main} and~\ref{th:count} also hold for $p:=t^rQ(1/t)$ with the data $(x_i,w_i)$ of $F$, weight ratio $b$ and $c=bq^n$.
Theorem~\ref{th:signed} applies when its signed hypotheses hold for the corresponding node and weight ratios.
\item[(e)] Let $r-m>\ell+1$, put $n=r-m-\ell-1$, and suppose that $m\to\infty$ and $n\to\infty$, with no restriction on $m/n$.
Put $f=F(0)$, $\beta=b_\ell$, $\bar m=m+\ell+1$, $k=\bar m+\iota$, $N=m+r+1$, $h_{m,r}=[z^N](QF-P)$, $R=\hat x_{m+1}$ and $t=Rz$, let $\zeta_i=1/x_i$, and let $\hat D_s(z)=\prod_{i\le s}(1-\hat x_iz)$, the product over slots of $\hat F$.
Fix $\vartheta_0$ with $\max(a,|\beta|)<\vartheta_0<1$.
Eventually $Q$ has no zero on $|t|=\vartheta_0$ and exactly $\bar m$ zeros in $|t|<\vartheta_0$, counted with multiplicity.
For every sufficiently small $\epsilon>0$, eventually each disk $|z/\zeta_i-1|<\epsilon$ with $i\le\bar m$ contains exactly one of them, $z_i'$, and it is simple.
Uniformly in $i\le\bar m$,
\begin{equation}\label{eq:innerdisp}
z_i'-\zeta_i=-\frac{h_{m,r}\,\zeta_i^N}{\mathcal B(\zeta_i)\,\mathcal D'(\zeta_i)}\cdot\frac{\hat{\mathcal D}(\zeta_i)^2}{\hat D_m(\zeta_i)\,\hat D_{m+1}(\zeta_i)}\,\bigl(1+o(1)\bigr).
\end{equation}
The other $n$ zeros of $Q$ are described by explicit profiles.
Put $\mathcal H(t)=(q;q)_\infty^2/(q/t;q)_\infty^2$.
In the bilateral regime fix $\vartheta_1$ with $1<\vartheta_1<\min(1/a,|\beta|/a)$, and put
\[
\Theta(t)=\frac{1-t}{(t/\beta)\,\Upsilon(t/\beta)}-\mathcal Z_\infty\,t^{n+1}\mathcal H(t),\qquad\mathcal Z_\infty=-\frac{\beta^2}{\Upsilon'(1/\beta)} .
\]
Eventually $\Theta$ has exactly $n+1$ zeros in $\vartheta_0<|t|<\vartheta_1$, counted with multiplicity, among them $t=1$, and all of them satisfy $\log|t|=O(1/n)$.
In the moment regimes put $p_m=R/x_k$ and
\[
\Theta^*(t)=t-p_m-(1-p_m)\,t^{n+1}\mathcal H(t).
\]
Eventually $1-p_m\ne0$, and $\Theta^*$ has exactly $n+1$ zeros in $|t|>\vartheta_0$, counted with multiplicity, among them $t=1$.
In either case remove one occurrence of $1$ from the list of these zeros.
The remaining $n$ labels $t_\nu$ can be matched bijectively, with multiplicity, to the zeros $z'$ of $Q$ in $|t|>\vartheta_0$ so that, uniformly,
\[
z'=R^{-1}\,t_\nu\,\bigl(1+o(1/n)\bigr).
\]
\item[(f)] Let $r-m<\ell+1$, put $n=m+\ell+1-r$, and suppose that $r\to\infty$ and $n\to\infty$, with no restriction on $r/n$.
Put $\bar r=r-\ell-\iota$ and $\check R=x_{r+1}$, keep $f$, $\beta$, $N$, $h_{m,r}$, $\zeta_i$ and $\hat D_s$ as in (e), and let $\hat\zeta_j=1/\hat x_j$ be the zeros of $F$, listed as in Theorem~\ref{th:recip}.
In the bilateral regime fix $\vartheta_0$ and $\vartheta_1$ with $a/|\beta|<\vartheta_0<1<\vartheta_1<1/|\beta|$.
In the moment regimes fix them with $a<\vartheta_0<1<\vartheta_1<1/a$.
Eventually $P$ has no zero on $|\check Rz|=\vartheta_0$ and exactly $\bar r$ zeros in $|\check Rz|<\vartheta_0$, counted with multiplicity.
These zeros lie near the zeros $\hat\zeta_j$, $j\le\bar r$, of $F$.
For every sufficiently small $\epsilon>0$, eventually each disk $|z/\hat\zeta-1|<\epsilon$ about a distinct zero $\hat\zeta$ of $F$ with $|\check R\hat\zeta|<\vartheta_0$ contains exactly as many of them as the multiplicity of $\hat\zeta$.
If $\hat\zeta_j$ is simple, let $z_j'$ be the zero of $P$ in its disk.
Uniformly in the indices $j\le\bar r$ of simple zeros,
\begin{equation}\label{eq:belowdisp}
z_j'-\hat\zeta_j=\frac{h_{m,r}\,\hat\zeta_j^{\,N}}{\mathcal D_{r+1}(\hat\zeta_j)\,(F\mathcal D_r)'(\hat\zeta_j)}\,\bigl(1+o(1)\bigr).
\end{equation}
The other $m-\bar r$ zeros of $P$ are described by explicit profiles.
In the bilateral regime put
\[
\check\Theta(t)=(1-t)\,t\,\Upsilon(t)-t^{n+1}\mathcal H(t).
\]
Eventually $\check\Theta$ has exactly $n$ zeros in $\vartheta_0<|t|<\vartheta_1$, counted with multiplicity, among them $t=1$, and all of them satisfy $\log|t|=O(1/n)$.
In the moment regimes put $\check p=\check R\hat\zeta_{\bar r+1}$ and
\[
\check\Theta^*(t)=t-\check p-(1-\check p)\,t^{n+1}\mathcal H(t).
\]
Eventually $1-\check p\ne0$, and $\check\Theta^*$ has exactly $n+1$ zeros in $|t|>\vartheta_0$, counted with multiplicity, among them $t=1$.
In either case remove one occurrence of $1$ from the list of these zeros.
The remaining $m-\bar r$ labels $t_\nu$ can be matched bijectively, with multiplicity, to the zeros $z'$ of $P$ in $|\check Rz|>\vartheta_0$ so that, uniformly,
\[
z'=\check R^{-1}\,t_\nu\,\bigl(1+o(1/n)\bigr).
\]
\end{enumerate}
\end{theorem}

In (a) and (b) the integers $M$, $J_*$, the number $\eta$ and the constants are those of Theorem~\ref{th:main} for $F_\ell$ and for $\hat F$, respectively.
The error $e_m$ in (b) is computed from the reciprocal grid, and Proposition~\ref{pr:recipdrift} bounds it in terms of the data of $F$.
Part (e) labels all poles of the entries above the line when $m$ and $r-m-\ell-1$ both tend to infinity: $\bar m$ inner poles near the poles of $F$, with the displacement~\eqref{eq:innerdisp}, and $n$ outer poles near the zeros of an explicit profile.
The profiles use only the data of $F$ and the first unsampled reciprocal node $R$, and the extra factor in~\eqref{eq:innerdisp} keeps the unsampled reciprocal tail at moving indices.
At a fixed index $i$ this factor tends to one, in agreement with Proposition~\ref{pr:fixedpole}.
In the moment regimes $1-p_m$ is asymptotic to $\mathcal Z_m=\mathcal M_k\hat w_{m+1}/R$ and may be exponentially small in $m$, and the outer poles need not stay in a bounded $t$-disk.
Part (f) is the mirror statement for the zeros of the entries below the line, when $r$ and $m+\ell+1-r$ both tend to infinity.
There are $\bar r$ inner zeros near the zeros of $F$, with the displacement~\eqref{eq:belowdisp}, and $m-\bar r$ outer zeros near the zeros of an explicit profile.
The outer count is $n-1$ in the bilateral regime and $n$ in the moment regimes.
In the moment regimes the zero $\hat\zeta_{\bar r+1}$ of $F$ is close to the pole $1/x_{r+1}$, and $1-\check p\sim v_{r+1}/(x_{r+1}\mathcal M_{r+1})$ may be exponentially small in $r$, so again the outer zeros need not stay in a bounded $t$-disk.
At a fixed index $j$ the factors $\mathcal D_{r+1}(\hat\zeta_j)$ and $(F\mathcal D_r)'(\hat\zeta_j)$ tend to $\mathcal D(\hat\zeta_j)$ and $\mathcal B'(\hat\zeta_j)$, and~\eqref{eq:belowdisp} agrees with the displacement $h_{m,r}\hat\zeta_j^{\,N}/(\mathcal D(\hat\zeta_j)\mathcal B'(\hat\zeta_j))$ given by the normalized cross product of Theorem~\ref{th:table}(b) at a simple zero.

The sum of the residues of the nearby approximant poles converges to the residue at a fixed pole.
For a simple pole the error coefficient gives the displacement.

\begin{proposition}[Fixed poles]\label{pr:fixedpole}
Let $F$ be as in Corollary~\ref{co:rows} or as in Theorem~\ref{th:table}.
Along the rows of Corollary~\ref{co:rows}, put $N=n+2r$ and $h=e$, and along the entries of Theorem~\ref{th:table}, put $N=m+r+1$ and $h=h_{m,r}$.
Let $\zeta$ be a pole of $F$ of order $\mu$, and let $B$ be a closed disk about $\zeta$ containing no other pole.
\begin{enumerate}
\item[(a)] Eventually $P/Q$ has exactly $\mu$ poles in $B$, counted with multiplicity, and the sum of its residues at them tends to $\operatorname{Res}_{z=\zeta}F$.
\item[(b)] If $\mu=1$, the pole $y$ of $P/Q$ in $B$ satisfies
\[
y-\zeta\sim-\frac{h\,\zeta^N}{\mathcal B(\zeta)\,\mathcal D'(\zeta)} .
\]
\end{enumerate}
\end{proposition}

Finally the hypothesis that $F$ is a sum of its principal parts cannot be replaced by a prescription of the poles and principal parts.

In the next theorem $[n/n]_{F+E}$ is the rational function defined by any Pad\'e pair of type $[n/n]$, with common factors cancelled, as in Subsection~\ref{su:padeprelim}.
Its denominator may vanish at $0$, and we call these functions the reduced diagonal approximants.

\begin{theorem}[Entire summands]\label{th:sharp}
Let $F(z)=\sum_{i\ge1}2^{1-i}/(1-2^{1-i}z)$, put $\Omega=\C\setminus\{2^j:j\ge0\}$, and for an entire function $E$ write $M(r,E)=\max_{|z|=r}|E(z)|$.
\begin{enumerate}
\item[(a)] There is an entire function $E$ with the following property.
For infinitely many $N$ the approximant $[N/N]_{F+E}$ is given by a coprime normalized pair with both degrees equal to $N$ and with contact of exact order $2N+1$, and it has a pole at $-1$.
In particular the diagonal of $F+E$ does not converge at $-1$ in the chordal metric, although $F+E$ is holomorphic there and has the same poles and principal parts as $F$.
\item[(b)] There is an absolute constant $c>0$ with the following property.
Let $E$ be entire.
If the reduced diagonal approximants $[n/n]_{F+E}$ have no subsequence converging to $F+E$ uniformly on every compact subset of $\Omega$, then $E$ is nonconstant and
\[
\log\log M(r,E)\ge c\log r\,\log\log r
\]
for all sufficiently large $r$.
In particular a convergent subsequence exists for every constant summand and for every nonconstant entire summand satisfying
\[
\liminf_{r\to\infty}\frac{\log\log M(r,E)}{\log r\,\log\log r}=0 .
\]
\end{enumerate}
\end{theorem}

\begin{corollary}\label{co:entire-finite-order}
For every entire $E$ of finite order, the reduced diagonal approximants to $F+E$ have a subsequence converging to $F+E$ uniformly on compact subsets of $\Omega$.
This conclusion also holds for the infinite-order entire function
\[
E(z)=\sum_{n=1}^{\infty}\exp\Bigl(-\frac{n\log(n+16)}{\sqrt{\log\log(n+16)}}\Bigr)z^n,
\]
for which $\log\log M(r,E)\asymp\log r\sqrt{\log\log r}$ as $r\to\infty$.
\end{corollary}

The function $F$ of Theorem~\ref{th:sharp} is the function of Proposition~\ref{pr:positive}.
By Corollary~\ref{co:rows} its own diagonal converges locally uniformly in the chordal metric on $\C$.
Part (a) concerns the whole diagonal of $F+E$.
Part (b) concerns subsequences.
This is the question of~\cite[Conjecture~3.11]{Lubinsky18} for functions meromorphic in the plane, here with the poles and principal parts of $F$ prescribed.
Lubinsky's theorem~\cite{Lubinsky96} gives a convergent subsequence whenever the best rational errors of $F+E$ on a small disk satisfy $\limsup E_{nn}(\rho)^{1/n^2}<1$.
This holds when $E$ itself satisfies the same condition, since $F$ does (Subsection~\ref{su:lit}).
Part (b) uses no information on rational approximation.
For $E$ alone, without the poles of $F$, only the patchwork form is known for finite order~\cite{LubinskyPatchwork}.
It compares the errors of the diagonal pairs across many radii, and it is proved in Subsection~\ref{su:entire-proof}.
For nonconstant polynomial summands the whole diagonal converges (Proposition~\ref{pr:polyadd}), and Proposition~\ref{pr:entire-support-gaps} gives a convergent subsequence for entire summands with lacunary Taylor support, with no growth restriction.
Whether a convergent subsequence exists for every entire $E$ remains open (Section~\ref{se:open}).

The applications are stated in Section~\ref{se:examples} for the Lambert-series $q$-logarithm and for quotients of infinite $q$-products, and in Section~\ref{se:feig} for the Feigenbaum resolvent.
\section{The limit function}\label{se:limit}

This section collects what we need about $E_c$.
The main tool is a classical connection formula that writes $E_c$ as a sum of shifted copies of $E_0(u)=(u;q)_\infty$.
Dividing by $E_0$ compares $E_c$ with $E_0$ on circles through the half steps of the lattice $\{q^{-h}\}$, where $E_0$ is large.
This gives the number of zeros of $E_c$ on every such disk, uniformly in $c$, for sufficiently large half-step indices, or for sufficiently small $|c|$, and, for $q=-a$ with $0<a\le2/5$ and real $c$ with $|c|\le a$ (Lemma~\ref{le:signed}), a zero in every annulus.

For $l\ge0$ put
\[
\chi_l(c)=\frac{(-c)^lq^{l(l-1)/2}}{(q;q)_l}.
\]
By~\eqref{eq:qqlower}, $|\chi_l(c)|\le|c|\,|b|^{l-1}a^{l(l-1)/2}/(a;a)_\infty$ for $l\ge1$ and $|c|\le|b|$, and $\sum_l|\chi_l(c)|a^{-l}$ is bounded uniformly in $|c|\le|b|$.

\begin{lemma}\label{le:Ec}
\begin{enumerate}
\item[(a)] The series~\eqref{eq:Ec} converges absolutely and locally uniformly in $(u,c)\in\C\times\{|c|<1\}$.
So $E_c(u)$ is entire in $u$, analytic in $c$, and $E_c(0)=1$.
\item[(b)] $E_0(u)=(u;q)_\infty$.
\item[(c)] For $|c|<1$ and $u\in\C$,
\begin{equation}\label{eq:connection}
(c;q)_\infty E_c(u)=\sum_{l\ge0}\chi_l(c)\,E_0(uq^l),
\end{equation}
with absolute convergence, locally uniformly in $(u,c)$.
\item[(d)] For an integer $d\ge0$, $(c;q)_\infty E_c(q^{-d})=\sum_{l\ge d+1}\chi_l(c)E_0(q^{l-d})$, and
\begin{equation}\label{eq:latticeval}
(c;q)_\infty E_c(q^{-d})=\frac{(-c)^{d+1}q^{d(d+1)/2}(q;q)_\infty}{(q;q)_{d+1}}\,E_{q^{d+2}}(cq^{d+1}).
\end{equation}
\item[(e)] $\partial_cE_c(1)|_{c=0}=-(q;q)_\infty/(1-q)\ne0$.
Hence there is $c_0>0$ with $E_c(1)\ne0$ for $0<|c|<c_0$.
\item[(f)] The coefficients $e_k=[u^k]E_c$ satisfy $(1-q^k)(1-cq^{k-1})e_k=-q^{k-1}e_{k-1}$ for $k\ge1$, and for $u\in\C$
\begin{equation}\label{eq:qshift}
qE_c(u/q)=(q+c-u)E_c(u)-cE_c(qu).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $|c|\le c'<1$ we have $|(c;q)_k|\ge(c';a)_\infty$, so the $k$-th term is at most $|u|^ka^{k(k-1)/2}/((a;a)_\infty(c';a)_\infty)$.
(b) is~\eqref{eq:euler}.
(c) Since $(c;q)_\infty/(c;q)_k=(cq^k;q)_\infty$, Euler's identity~\eqref{eq:euler} gives
\[
(c;q)_\infty E_c(u)=\sum_{k\ge0}\frac{(-u)^kq^{k(k-1)/2}}{(q;q)_k}\sum_{l\ge0}\frac{(-cq^k)^lq^{l(l-1)/2}}{(q;q)_l}.
\]
For $|u|\le U$ and $|c|\le c'$ the double series is dominated by
\[
(a;a)_\infty^{-2}\sum_{k,l\ge0}U^kc'^{\,l}a^{k(k-1)/2+l(l-1)/2}<\infty .
\]
Summing over $k$ first and using~\eqref{eq:euler} again gives $\sum_l\chi_l(c)(uq^l;q)_\infty$.
(d) $E_0(q^{l-d})=0$ for $l\le d$.
For $l=d+1+k$ with $k\ge0$ we have $E_0(q^{l-d})=(q^{k+1};q)_\infty=(q;q)_\infty/(q;q)_k$.
Moreover $(l-1)l/2=d(d+1)/2+k(d+1)+k(k-1)/2$ and $(q;q)_l=(q;q)_{d+1}(q^{d+2};q)_k$.
Hence
\[
\chi_l(c)E_0(q^{l-d})=\frac{(-c)^{d+1}q^{d(d+1)/2}(q;q)_\infty}{(q;q)_{d+1}}\cdot\frac{(-cq^{d+1})^kq^{k(k-1)/2}}{(q;q)_k\,(q^{d+2};q)_k},
\]
and the sum over $k\ge0$ of the last factor is $E_{q^{d+2}}(cq^{d+1})$ by~\eqref{eq:Ec}, since $|q^{d+2}|<1$.
This gives~\eqref{eq:latticeval}.
(e) Termwise, $\partial_c(c;q)_k^{-1}|_{c=0}=\sum_{s<k}q^s=(1-q^k)/(1-q)$.
So the derivative is $(E_0(1)-E_0(q))/(1-q)$, with $E_0(1)=0$ and $E_0(q)=(q;q)_\infty$.
Since $E_0(1)=0$, analyticity in $c$ gives the last assertion.
(f) The recurrence is the quotient of consecutive coefficients in~\eqref{eq:Ec}, since $(q;q)_k=(q;q)_{k-1}(1-q^k)$ and $(c;q)_k=(c;q)_{k-1}(1-cq^{k-1})$.
Put $e_{-1}=0$.
The coefficient of $u^k$ on the left of~\eqref{eq:qshift} is $q^{1-k}e_k$, and on the right it is $(q+c-cq^k)e_k-e_{k-1}$.
For $k=0$ both equal $q$.
For $k\ge1$ the recurrence gives $e_{k-1}=-q^{1-k}(1-q^k)(1-cq^{k-1})e_k=-(q^{1-k}-q-c+cq^k)e_k$, so the two coefficients agree.
\end{proof}

Formula~\eqref{eq:connection} is the symmetry $(w;q)_\infty\,{}_1\phi_1(0;w;q,z)=(z;q)_\infty\,{}_1\phi_1(0;z;q,w)$ of~\cite[Proposition~2.1]{KoornwinderSwarttouw}, stated there for $0<q<1$, and (d) is~\cite[Remark~2.3]{KoornwinderSwarttouw}.
The proof above uses only $|q|<1$.
Dividing~\eqref{eq:connection} by $E_0(u)$ and using $E_0(uq^l)/E_0(u)=1/(u;q)_l$ gives
\begin{equation}\label{eq:quotient}
\frac{(c;q)_\infty E_c(u)}{E_0(u)}=1+\sum_{l\ge1}\frac{\chi_l(c)}{(u;q)_l}\qquad(E_0(u)\ne0).
\end{equation}

For an integer $J\ge1$ put $R_J=a^{1/2-J}$ and consider the closed annulus
\[
\mathcal A_J=\{a^{3/4-J}\le|u|\le a^{1/4-J}\},
\]
which contains the circle $|u|=R_J$ and no point of modulus $a^{-h}$, $h\in\mathbb Z$.
Put
\[
C_A=\frac{1}{(a^{1/4};a)_\infty^{2}(a;a)_\infty}\sum_{l\ge1}|b|^{l-1}a^{l(l-1)/2}.
\]

\begin{lemma}[Zeros of $E_c$ on lattice disks]\label{le:core}
Let $J\ge1$, $|c|\le|b|$ and $u\in\mathcal A_J$.
Then
\begin{equation}\label{eq:corebound}
\Bigl|\frac{(c;q)_\infty E_c(u)}{E_0(u)}-1\Bigr|\le C_A|c|\,a^{J-3/4}.
\end{equation}
Let $J_0\ge1$ be such that $C_A|b|a^{J_0-3/4}\le1/2$, and let $c_A=1/(2C_A)$.
If $J\ge J_0$, or if $J\ge1$ and $|c|\le c_A$, then $E_c$ has no zero in $\mathcal A_J$ and exactly $J$ zeros, counted with multiplicity, in $|u|<R_J$.
Moreover there is $\mu_J>0$ with $|E_c(u)|\ge\mu_J$ for $u\in\mathcal A_J$ and all such $c$.
\end{lemma}

\begin{proof}
Let $l\ge1$ and $u\in\mathcal A_J$.
For $0\le h<J$ we have $|uq^h|\ge a^{h-J+3/4}\ge a^{-1/4}>1$ and
$|1-uq^h|\ge|uq^h|(1-a^{J-h-3/4})\ge|uq^h|(1-a^{(J-h-1)+1/4})$.
For $h\ge J$ we have $|uq^h|\le a^{(h-J)+1/4}$ and $|1-uq^h|\ge1-a^{(h-J)+1/4}$.
The factor with $h=0$ contributes $|u|$, the other factors $|uq^h|$ with $h<J$ are at least one, and the products of the remaining factors are at least $(a^{1/4};a)_\infty$ each.
Hence $|(u;q)_l|\ge|u|(a^{1/4};a)_\infty^2\ge a^{3/4-J}(a^{1/4};a)_\infty^2$.
With the bound on $|\chi_l(c)|$, \eqref{eq:quotient} gives~\eqref{eq:corebound}.

Under either hypothesis the right side of~\eqref{eq:corebound} is at most $1/2$, since $a^{J-3/4}\le a^{1/4}<1$.
Then $|(c;q)_\infty E_c-E_0|\le|E_0|/2$ on $\mathcal A_J$.
$E_0$ has no zero on $\mathcal A_J$, so $E_c$ has none, and $|E_c|\ge|E_0|/(2|(c;q)_\infty|)\ge\mu_J$ with $\mu_J=\min_{\mathcal A_J}|E_0|/(2(-1;a)_\infty)>0$, since $|(c;q)_\infty|\le(-1;a)_\infty$.
By Rouch\'e's theorem on $|u|=R_J$, $E_c$ has as many zeros in $|u|<R_J$ as $E_0$.
These are the simple zeros $q^{-h}$ with $a^{-h}<a^{1/2-J}$, that is $0\le h\le J-1$.
\end{proof}

For signed real data the comparison closes on every annulus.

\begin{lemma}[Signed separation]\label{le:signed}
Let $q=-a$ with $0<a\le2/5$, and let $c$ be real with $|c|\le a$.
\begin{enumerate}
\item[(a)] For every $J\ge1$ and every $u$ with $a^{51/100-J}\le|u|\le a^{49/100-J}$,
\[
\sum_{l\ge1}\Bigl|\frac{\chi_l(c)}{(u;q)_l}\Bigr|<0.84 .
\]
Hence $E_c$ has no zero in this closed annulus and exactly $J$ zeros, counted with multiplicity, in $|u|<R_J$.
\item[(b)] Let $\Omega_d$ be as in Theorem~\ref{th:signed}.
For each $d\ge0$ the function $E_c$ has exactly one zero $u_d$ in $\Omega_d$.
It is simple and real, and $E_c$ has no other zeros.
For $c\ne0$ the sign of $u_d$ is $(-1)^d$.
\item[(c)] If $c\ne0$, then $E_c(q^{-d})\ne0$ for every $d\ge0$.
\item[(d)] For every $J_1\ge1$ there is $\mu'_{J_1}>0$ with $|E_c(u)|\ge\mu'_{J_1}$ for all $c\in[-a,a]$ and all $u$ in the annuli of (a) with $1\le J\le J_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $c=0$, then $E_c=E_0=(u;q)_\infty$ and the sum vanishes, so let $c\ne0$ before forming the ratios below.
Write $\vartheta=a^{49/100}$.
The term $l=1$ is $|c|/(|1-q|\,|1-u|)$, with $|1-q|=1+a$ and $|1-u|\ge|u|-1\ge\vartheta^{-1}-1$, since $J\ge1$.
The ratio of the terms $l+1$ and $l$ is $|c|a^l/(|1-q^{l+1}|\,|1-uq^l|)$.
Here $|1-q^{l+1}|\ge1-a^{l+1}$.
If $l<J$ then $|uq^l|\ge a^{l-J+51/100}\ge\vartheta^{-1}$, so $|1-uq^l|\ge\vartheta^{-1}-1\ge1-\vartheta$.
If $l\ge J$ then $|uq^l|\le\vartheta$ and $|1-uq^l|\ge1-\vartheta$.
With $|c|\le a$ the first term is at most $a/((1+a)(a^{-49/100}-1))$ and the ratios are at most $a^{l+1}/((1-a^{l+1})(1-a^{49/100}))$.
These bounds increase with $a$, and at $a=2/5$ they are less than $0.505$ for the first term, $0.527$ for the ratio at $l=1$ and $0.19$ for the ratios at $l\ge2$.
So the sum is less than $0.505\,(1+0.527/(1-0.19))<0.84$.
By~\eqref{eq:quotient}, $|(c;q)_\infty E_c-E_0|<0.84\,|E_0|$ on the annulus, and the count follows as in Lemma~\ref{le:core}.

(b) By (a), for each $J\ge1$ there are exactly $J$ zeros in $|u|<R_J$ and none on $|u|=R_J$.
Taking differences, $\Omega_0$ and each $\Omega_d$, $d\ge1$, contain exactly one zero, counted with multiplicity, and every zero lies in some $\Omega_d$.
The coefficients of $E_c$ are real, so the conjugate of a zero is a zero in the same region.
Hence the zero in $\Omega_d$ is real, and it is simple.
For $c'$ on the segment from $0$ to $c$ the same holds, and the zero $u_d(c')$ of $E_{c'}$ in $\Omega_d$ depends continuously on $c'$, by Hurwitz's theorem and Lemma~\ref{le:Ec}(a).
It is real and never zero, since $E_{c'}(0)=1$.
So its sign is that of $u_d(0)=q^{-d}=(-1)^da^{-d}$.

(c) By Lemma~\ref{le:Ec}(d) the series for $(c;q)_\infty E_c(q^{-d})$ starts at $l=d+1$, with first term $\chi_{d+1}(c)E_0(q)\ne0$.
Since $E_0(x)=(1-x)E_0(qx)$, the ratio of the terms $l+1$ and $l$ has modulus $|c|a^l/(|1-q^{l+1}|\,|1-q^{l-d}|)$.
For $q=-a$, $|1-q^e|=1+a^e$ for odd $e$ and $|1-q^e|=1-a^e\ge1-a^2$ for even $e\ge2$.
As $l\ge1$ and $|c|\le a$, the ratio is at most $a^2/(1-a^2)^2<0.227$ at $a\le2/5$.
So the sum has modulus at least $|\chi_{d+1}(c)E_0(q)|\,(1-0.227/(1-0.227))>0$.

(d) By (a) and~\eqref{eq:quotient}, $|E_c(u)|\ge0.16\,|E_0(u)|/(-a;a)_\infty$ on these annuli, and $|E_0|$ has a positive minimum on the finitely many annuli with $J\le J_1$.
\end{proof}

The function $E_c$ also satisfies the $q$-difference equation
\begin{equation}\label{eq:qdiff}
E_c(u)+(u-1-c/q)\,E_c(qu)+(c/q)\,E_c(q^2u)=0,
\end{equation}
as a comparison of coefficients shows.
Replacing $u$ by $u/q$ in~\eqref{eq:qdiff} and multiplying by $q$ gives~\eqref{eq:qshift}, which we derived directly from the coefficient recurrence in Lemma~\ref{le:Ec}(f).
It places $E_c$ among the entire solutions of linear $q$-difference equations with polynomial coefficients, whose zeros are studied in~\cite{BergweilerHayman,Bergweiler20}.

\subsection{Multiple zeros, lattice zeros and the signed range}\label{su:limitexamples}

Theorem~\ref{th:main}(f),(g) describes the poles at the end of the row through the zeros of $E_c$.
Three features of these zeros decide how precise that description is: whether they are simple, whether one of them sits at a lattice point $q^{-d}$, where the profile $K_d$ vanishes, and whether the one-zero-per-annulus structure of Lemma~\ref{le:signed} persists beyond its parameter range.
This subsection shows by explicit examples that each feature can fail.
A double zero occurs for real data, a lattice zero occurs for positive data, and the half-step separation fails for $q=c=-4/5$.
The consequences for the poles are given in Subsection~\ref{su:multlattice}.

\begin{proposition}[A double zero for real data]\label{pr:doublezero}
Let $q=3/4$.
There are unique numbers $t_*\in(0,1/12)$ and $u_*\in(1,4/3)$ with the following property: $u_*$ is a zero of multiplicity exactly two of $E_{-t_*}$, and it is the minimizer on $[1,4/3)$ of the function $H_{t_*}$ defined below.
In particular, for the data $x_i=q^{i-1}$, $w_i=b^{i-1}$ with $b=-t_*$, the profile $E_c$ at the shift $n=0$ has a double zero.
\end{proposition}

\begin{proof}
For $0<t<1$ and $1\le u<1/q=4/3$ put
\[
H_t(u)=1-u+\frac t{1-q}+\sum_{l\ge2}\frac{t^lq^{l(l-1)/2}}{(q;q)_l\,(uq;q)_{l-1}} .
\]
We first identify $H_t$.
By~\eqref{eq:connection} with $c=-t$ we have $(-t;q)_\infty E_{-t}(u)=\sum_{l\ge0}\chi_l(-t)E_0(uq^l)$ with $\chi_l(-t)=t^lq^{l(l-1)/2}/(q;q)_l$.
For $1<u<4/3$ the product $(uq;q)_\infty$ is positive.
Dividing by it, the term $l=0$ becomes $(u;q)_\infty/(uq;q)_\infty=1-u$ and the term $l\ge1$ becomes $\chi_l(-t)/(uq;q)_{l-1}$.
Hence
\begin{equation}\label{eq:Ht}
H_t(u)=\frac{(-t;q)_\infty\,E_{-t}(u)}{(uq;q)_\infty}\qquad(1\le u<4/3).
\end{equation}
Both $(-t;q)_\infty$ and $(uq;q)_\infty$ are positive and analytic in $u$ there, so the zeros of $E_{-t}$ in $[1,4/3)$ are the zeros of $H_t$, with the same multiplicities.

Each factor $1-uq^s$ with $s\ge1$ lies in $(0,1)$ for $1\le u<4/3$, and $1/(1-uq^s)=\sum_{k\ge0}(uq^s)^k$ has positive derivatives of every order in $u$.
So does a product of such functions.
Hence every term with $l\ge2$ is positive and has positive derivatives of every order.
On $[1,u_1]$ with $u_1<4/3$ these terms are at most $t^la^{l(l-1)/2}/((a;a)_\infty(u_1q;q)_\infty)$, and they extend holomorphically to a complex neighborhood with the same type of bound.
So the series may be differentiated termwise.
The term $l=2$ equals $t^2q/((q;q)_2(1-uq))$.
It is strictly convex and tends to $+\infty$ as $u\uparrow4/3$.
Consequently $H_t''>0$ on $[1,4/3)$, $H_t(u)\to+\infty$ as $u\uparrow4/3$, and $H_t(1)=t/(1-q)+\sum_{l\ge2}(\cdots)>0$.
So $H_t$ attains its minimum $m(t)$ on $[1,4/3)$ at a unique point $u(t)$.

We show that $m$ is continuous and strictly increasing on $(0,1)$.
For $t<t'$ and every $u$ we have $H_{t'}(u)-H_t(u)\ge(t'-t)/(1-q)$, because the coefficient of $t$ is $1/(1-q)$ and the higher terms increase with $t$.
So $m(t')\ge m(t)+(t'-t)/(1-q)$.
On a compact interval $[t_1,t_2]\subset(0,1)$ the term $l=2$ is at least $t_1^2q/((q;q)_2(1-uq))$, so $H_t(u)\to+\infty$ as $u\uparrow4/3$ uniformly in $t$.
Hence the minimizers $u(t)$, $t\in[t_1,t_2]$, lie in a fixed interval $[1,u_2]$ with $u_2<4/3$.
There $H_t(u)$ is jointly continuous, and the minimum of a jointly continuous function over a fixed compact set depends continuously on the parameter.

As $t\downarrow0$ we have $H_t(7/6)\to1-7/6=-1/6$, since the other terms tend to zero.
So $m(t)<0$ for small $t>0$.
At $t=1/12$ the first three terms give $1-u+(1/12)/(1/4)=4/3-u>0$ on $[1,4/3)$, and the remaining terms are positive.
So $H_{1/12}>0$ on $[1,4/3)$, and its minimum $m(1/12)$ is positive.
Hence there is a unique $t_*\in(0,1/12)$ with $m(t_*)=0$.
It can be located by bisection of $[0,1/12]$ at the sign change of $m$.

Put $u_*=u(t_*)$.
Since $H_{t_*}(1)>0=m(t_*)$, the minimizer is interior, $1<u_*<4/3$.
Thus $H_{t_*}(u_*)=0$, $H_{t_*}'(u_*)=0$ and $H_{t_*}''(u_*)>0$, so $u_*$ is a zero of multiplicity exactly two.
By~\eqref{eq:Ht} it is a zero of multiplicity exactly two of $E_{-t_*}$.
The data $x_i=q^{i-1}$, $w_i=b^{i-1}$ with $b=-t_*$ form an exact geometric grid with $0<|b|<1$, and at $n=0$ we have $c=b=-t_*$.
\end{proof}

The next result turns Lemma~\ref{le:Ec}(d) into a criterion for lattice zeros and shows that they occur already for positive data.

\begin{proposition}[Lattice zeros]\label{pr:latticeexample}
\begin{enumerate}
\item[(a)] Let $|c|<1$, $c\ne0$ and $d\ge0$.
Then $E_c(q^{-d})=0$ if and only if $E_{q^{d+2}}(cq^{d+1})=0$.
\item[(b)] Let $q=3/4$, let $\lambda_1$ be the smallest zero of $E_{q^2}$, and put $c=\lambda_1/q$.
Then $0<c<1$, and $u=1$ is a simple zero of $E_c$.
For the data $x_i=q^{i-1}$, $w_i=b^{i-1}$ with $b=c$, the profile $E_c$ at the shift $n=0$ has the lattice zero $q^{-d}$ with $d=0$.
\item[(c)] In the situation of (b), the function $c'\mapsto E_{c'}(1)$ has a simple zero at $c'=c$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Since $|c|<1$, no factor of $(c;q)_\infty$ vanishes.
The prefactor on the right of~\eqref{eq:latticeval} is nonzero for $c\ne0$.

(b) Put $v=q^2=9/16$.
By Proposition~\ref{pr:poslabels}(a), whose proof uses only $0<q<1$ and $0<v<1$, the zeros of $E_v$ are positive and simple, and there are infinitely many.
List them as $0<\lambda_1<\lambda_2<\cdots$.
The coefficients of $E_v$ are at most $Ca^{k(k-1)/2}$ in modulus, so $\log\max_{|u|\le R}|E_v(u)|=O(\log^2(2+R))$, and $E_v$ has order zero.
By Hadamard's factorization theorem and $E_v(0)=1$,
\[
E_v(u)=\prod_{i\ge1}\Bigl(1-\frac u{\lambda_i}\Bigr).
\]
Comparing the coefficients of $u$ and $u^2$ with~\eqref{eq:Ec} gives
\[
\sum_i\frac1{\lambda_i}=\frac1{(1-q)(1-v)},\qquad\sum_{i<k}\frac1{\lambda_i\lambda_k}=\frac q{(1-q)(1-q^2)(1-v)(1-vq)} .
\]
Hence, by $\sum_i\lambda_i^{-2}=(\sum_i\lambda_i^{-1})^2-2\sum_{i<k}(\lambda_i\lambda_k)^{-1}$ and a short computation,
\[
\frac{\sum_i\lambda_i^{-2}}{\sum_i\lambda_i^{-1}}=\frac{1+vq}{(1+q)(1-v)(1-vq)} .
\]
The left side is an average of the numbers $\lambda_i^{-1}$ with positive weights $\lambda_i^{-1}$, so it is at most $\lambda_1^{-1}$.
At $q=3/4$ and $v=9/16$ the right side equals $(91/64)/(1813/4096)=832/259$, which exceeds $4/3=1/q$.
So $\lambda_1<q$, and $0<c=\lambda_1/q<1$.
Now $cq=\lambda_1$, so $E_{q^2}(cq)=0$, and (a) with $d=0$ gives $E_c(1)=0$.
Since $0<c<1$ and $0<q<1$, the zeros of $E_c$ are simple by Proposition~\ref{pr:poslabels}(a).
For the stated data, $c=bq^0=b$, and the lattice point $q^{-0}=1$ is a zero.

(c) By~\eqref{eq:latticeval} with $d=0$, $(c';q)_\infty E_{c'}(1)=-c'(q;q)_\infty E_{q^2}(c'q)/(1-q)$ for $|c'|<1$.
At $c'=c$ the right side has derivative $-cq(q;q)_\infty E_{q^2}'(\lambda_1)/(1-q)\ne0$, since $\lambda_1$ is a simple zero and $c\ne0$.
The left side has derivative $(c;q)_\infty\,\partial_{c'}E_{c'}(1)|_{c'=c}$, because $E_c(1)=0$.
As $(c;q)_\infty\ne0$, the derivative of $E_{c'}(1)$ at $c'=c$ is nonzero.
\end{proof}

Finally we show that the separation of Lemma~\ref{le:signed} fails for larger $a$.
In Theorem~\ref{th:signed} the range $0<a\le2/5$ therefore cannot be extended to all $0<a<1$ with $0<|b|\le a$, already at the boundary value $|b|=a$.

\begin{proposition}[Failure of the half-step separation]\label{pr:signedfail}
Let $q=c=-4/5$, and let $\Omega_0=\{|u|<(4/5)^{-1/2}\}$ as in Theorem~\ref{th:signed}.
Then $E_c(1)<0$ and $E_c(-1)<0$, so $E_c$ has at least two real zeros in $\Omega_0$, one in $(-1,0)$ and one in $(0,1)$.
Hence conclusion (a) of Theorem~\ref{th:signed} fails for $a=4/5$ and $b=-4/5$ at the shift $n=0$.
\end{proposition}

\begin{proof}
Write $a=4/5$.
Since $c=q$, we have $(c;q)_k=(q;q)_k$, and every factor $1-q^s=1-(-a)^s$ is positive.
So the $k$-th term of $E_c(u)$ at $u=\pm1$ is $\epsilon_k(\pm1)T_k$ with
\[
T_k=\frac{a^{k(k-1)/2}}{(q;q)_k^2}>0,\qquad\frac{T_k}{T_{k-1}}=\frac{a^{k-1}}{(1-(-a)^k)^2}=\frac{4^{k-1}5^{k+1}}{(5^k-(-4)^k)^2}\quad(k\ge1),
\]
and with signs $\epsilon_k(\pm1)$ equal to the sign of $(\mp1)^k(-1)^{k(k-1)/2}$.
The sign of $(-1)^{k(k-1)/2}$ has period four in $k$, with values $+,+,-,-$ starting at $k=0$.
Hence the signs at $u=1$ repeat $+,-,-,+$, and those at $u=-1$ repeat $+,+,-,-$, both starting at $k=0$.

For $k\ge6$ we have $T_k/T_{k-1}\le a^{k-1}/(1-a^k)^2\le a^5/(1-a^6)^2<1$, since $(1-(-a)^k)^2\ge(1-a^k)^2$ and the middle expression decreases in $k$.
At $u=1$ the terms with $k\ge9$ come in consecutive blocks of four with signs $-,-,+,+$.
In each block the two positive terms are at most the two negative ones, since $T_{k+2}\le T_k$.
So the sum of each block is nonpositive, and $E_c(1)$ is at most the partial sum through $k=8$.
At $u=-1$ the terms with $k\ge10$ come in blocks with signs $-,-,+,+$, and $E_c(-1)$ is at most the partial sum through $k=9$.
These partial sums are rational, with common denominator $\prod_{k=1}^9(5^k-(-4)^k)^2$, and substituting the values of $T_k$ gives
\[
1-T_1-T_2+T_3+T_4-T_5-T_6+T_7+T_8=-0.1631\ldots<-\tfrac1{10},
\]
\[
1+T_1-T_2-T_3+T_4+T_5-T_6-T_7+T_8+T_9=-0.2869\ldots<-\tfrac15 .
\]
For instance $T_1=25/81$, $T_2=1.9052\ldots$, $T_3=0.5334\ldots$ and $T_4=0.7834\ldots$.
Since $E_c(0)=1>0$ and $E_c$ is real on the real axis, the intermediate value theorem gives a zero in $(-1,0)$ and one in $(0,1)$.
Both lie in $\Omega_0$, because $(4/5)^{-1/2}>1$.
Theorem~\ref{th:signed}(a) with $d=0$ asserts exactly one zero in $\Omega_0$.
\end{proof}
\section{The exact geometric grid}\label{se:model}

On the exact grid $x_i=q^{i-1}$, $w_i=b^{i-1}$ everything can be computed.
This section proves Theorem~\ref{th:main} for this grid in a form that is then transferred to general data.
The key identity is a finite version of~\eqref{eq:connection}, which writes the scaled denominator near the slot $j$ as a sum whose $l$-th term carries the explicit factor $N_l$.
At the center the first surviving finite term is $-B_{r,j}L_d$.
The difference between the finite and infinite center series after their respective normalizations is $O(a^r)$.

\subsection{The finite model and its limit}\label{su:finitemodel}

Recall that the moments of the exact grid at shift $n$ are $1/(1-cq^k)$ with $c=bq^n$.
The notation $\mathcal P_r(u)=p(x_ru)/p(0)$ is used for general data, and $\mathcal P_r^\circ(u)=p^\circ(q^{r-1}u)/p^\circ(0)$ for the exact grid.

\begin{lemma}[The finite model]\label{le:model}
For every $r\ge1$ and $n\ge0$ the Hankel determinants of the exact grid are nonzero, $p^\circ$ exists, $p^\circ(0)\ne0$, and
\begin{equation}\label{eq:model}
\mathcal P_r^\circ(u)=\sum_{k=0}^rA_{r,k}(c)\,u^k,\qquad
A_{r,k}(c)=\frac{(-1)^kq^{k(k-1)/2}}{(q;q)_k(c;q)_k}\,(q^{r-k+1};q)_k\,(cq^r;q)_k.
\end{equation}
\end{lemma}

\begin{proof}
The determinants are nonzero by~\eqref{eq:cauchy}, so $p^\circ$ exists by Lemma~\ref{le:hankel}, and $p^\circ(0)\ne0$ by Lemma~\ref{le:hankel}(b) at shift $n+1$.
Write $p^\circ(t)/p^\circ(0)=\sum_kA_kt^k$ and $\mathcal S(v)=\sum_kA_k/(1-vq^k)=\mathcal N(v)/\prod_{k\le r}(1-vq^k)$ with a polynomial $\mathcal N$ of degree at most $r$.
Since $\mathcal S(cq^i)=\Lambda^\circ(X^ip^\circ)/p^\circ(0)=0$ for $i<r$, we get $\mathcal N(v)=K\prod_{i<r}(v-cq^i)$ for a constant $K$.
Taking the residue at $v=q^{-k}$ gives $A_k=K\,q^{-kr}(cq^k;q)_r(-1)^kq^{k(k+1)/2}/((q;q)_k(q;q)_{r-k})$, and $A_0=1$ fixes $K$.
With $(cq^k;q)_r/(c;q)_r=(cq^r;q)_k/(c;q)_k$ and $(q;q)_r/(q;q)_{r-k}=(q^{r-k+1};q)_k$, the coefficient $A_kq^{(r-1)k}$ is $A_{r,k}(c)$.
\end{proof}

In the notation of basic hypergeometric series $\mathcal P_r^\circ(u)={}_2\phi_1(q^{-r},cq^r;c;q,q^ru)$.
So $p^\circ$ is a little $q$-Jacobi polynomial; the usual orthogonality for the little $q$-Jacobi specialization holds for positive real parameters, and the coefficient formula extends to the complex parameters here.
The limit $\mathcal P_r^\circ\to E_c$ for fixed positive real parameters is~\cite[Proposition~A.1]{KoornwinderSwarttouw}, with their parameters $c/q$ and $1$.
We need the limit with a rate, uniformly in $c$.

\begin{lemma}\label{le:modelEc}
For every $U>0$ there is $C_U$ with $|\mathcal P_r^\circ(u)-E_c(u)|\le C_Ua^r$ for $|u|\le U$, $|c|\le|b|$ and $r\ge1$.
\end{lemma}

\begin{proof}
For $k\le r$ the coefficient $A_{r,k}(c)$ is the coefficient of $E_c$ times $(q^{r-k+1};q)_k(cq^r;q)_k$.
By~\eqref{eq:prodineq} this factor differs from one by at most $C(a^{r-k+1}+a^r)$.
For $k>r$ the coefficient of $E_c$ is missing, and we bound the missing multiplier $1$ by $a^{r-k}$.
The coefficients of $E_c$ are at most $Ca^{k(k-1)/2}$, so
$|\mathcal P_r^\circ(u)-E_c(u)|\le Ca^r\sum_{k\ge0}(U/a)^ka^{k(k-1)/2}$.
\end{proof}

\begin{lemma}[A finite connection formula]\label{le:finiteconn}
For $r\ge1$, $n\ge0$ and $u\in\C$,
\begin{equation}\label{eq:finiteconn}
(c;q)_r\,\mathcal P_r^\circ(u)=\sum_{l=0}^r\chi_l(c)\,\frac{(q;q)_r}{(q;q)_{r-l}}\,(uq^l;q)_r .
\end{equation}
Moreover, with $t=q^{r-1}u$,
\begin{equation}\label{eq:Ptopi}
\frac{\mathcal P_r^\circ(u)}{(u;q)_r}=\frac{(cq^r;q)_r}{(c;q)_r}\cdot\frac{p^\circ(t)}{\pi_r^\circ(t)} .
\end{equation}
\end{lemma}

\begin{proof}
By~\eqref{eq:model} the coefficient of $(-u)^kq^{k(k-1)/2}$ in $(c;q)_r\mathcal P_r^\circ(u)$ is
\[
\frac{(c;q)_r(cq^r;q)_k}{(c;q)_k}\cdot\frac{(q^{r-k+1};q)_k}{(q;q)_k}=\genfrac{[}{]}{0pt}{}{r}{k}_q(cq^k;q)_r ,
\]
since $(c;q)_r(cq^r;q)_k=(c;q)_{r+k}=(c;q)_k(cq^k;q)_r$.
Expand $(cq^k;q)_r$ by~\eqref{eq:qbinom} and sum over $k$ first, using~\eqref{eq:qbinom} again with $x=uq^l$:
\[
\begin{split}
(c;q)_r\mathcal P_r^\circ(u)&=\sum_{l=0}^r\genfrac{[}{]}{0pt}{}{r}{l}_q(-c)^lq^{l(l-1)/2}\sum_{k=0}^r\genfrac{[}{]}{0pt}{}{r}{k}_q(-uq^l)^kq^{k(k-1)/2}\\
&=\sum_{l=0}^r\genfrac{[}{]}{0pt}{}{r}{l}_q(-c)^lq^{l(l-1)/2}(uq^l;q)_r ,
\end{split}
\]
which is~\eqref{eq:finiteconn}.
For~\eqref{eq:Ptopi}, note that $1-t/x_i^\circ=1-uq^{r-i}$, so $(u;q)_r=\pi_r^\circ(t)/\prod_{i\le r}(-x_i^\circ)$ and $\prod_{i\le r}(-x_i^\circ)=(-1)^rq^{r(r-1)/2}$.
The leading coefficient of $\mathcal P_r^\circ$ is $q^{r(r-1)}/p^\circ(0)$, since $p^\circ$ is monic, and by~\eqref{eq:model} it equals $A_{r,r}(c)=(-1)^rq^{r(r-1)/2}(cq^r;q)_r/(c;q)_r$.
Hence $\prod_{i\le r}(-x_i^\circ)/p^\circ(0)=(cq^r;q)_r/(c;q)_r$, which gives~\eqref{eq:Ptopi}.
\end{proof}

\subsection{The displacement on the exact grid}\label{su:modeldisp}

Fix a slot $1\le j\le r$ and put $d=r-j$ and $v=q^du$, so that $t=q^{r-1}u=x_j^\circ v$.
Dividing~\eqref{eq:finiteconn} by $(u;q)_r$ and using $(uq^l;q)_r/(u;q)_r=(uq^r;q)_l/(u;q)_l$, $uq^r=vq^j$ and $u=vq^{-d}$, we obtain
\begin{equation}\label{eq:Sr}
\mathcal S_r(v):=\frac{(1-v)(c;q)_r\mathcal P_r^\circ(q^{-d}v)}{(q^{-d}v;q)_r}=(1-v)\sum_{l=0}^r\frac{\chi_l(c)N_l(v)}{(vq^{-d};q)_l},\qquad
N_l(v)=\frac{(q;q)_r}{(q;q)_{r-l}}(vq^j;q)_l .
\end{equation}
In the same way~\eqref{eq:quotient} gives
\begin{equation}\label{eq:S}
\mathcal S(v):=\frac{(1-v)(c;q)_\infty E_c(q^{-d}v)}{E_0(q^{-d}v)}=(1-v)\sum_{l\ge0}\frac{\chi_l(c)}{(vq^{-d};q)_l}.
\end{equation}
The factor $1-v$ removes the zero of the denominators at the lattice point $v=1$.

Fix $\eta$ with $0<\eta\le1/4$, $(1+\eta)a<1$ and $a<1-\eta$, and let $\overline B=\{|v-1|\le\eta\}$.
Constants in this subsection depend on $q$, $b$ and $\eta$ only.

\begin{lemma}\label{le:regular}
For $l\ge1$ and $d\ge0$ the function $(1-v)/(vq^{-d};q)_l$ is holomorphic on a neighborhood of $\overline B$ and bounded there by $C_\eta a^d$.
For $1\le l\le r$, $|N_l(v)|\le C$ and $|N_l(v)-1|\le C(a^{r-l+1}+a^j)$ on $\overline B$.
The functions $(q^{-d}v;q)_r/(1-v)$, for $d<r$, and $E_0(q^{-d}v)/(1-v)$ have no zero on $\overline B$.
\end{lemma}

\begin{proof}
The factors of $(vq^{-d};q)_l$ are $1-vq^e$ with $e=h-d$, $0\le h<l$.
For $e=-m<0$ and $v\in\overline B$ we have $|vq^{-m}|\ge(1-\eta)a^{-m}>1$ and $|1-vq^{-m}|\ge|vq^{-m}|\bigl(1-a^m/(1-\eta)\bigr)$.
The factor with $h=0$ is present when $d\ge1$ and contributes $|vq^{-d}|\ge(1-\eta)a^{-d}$, and the other factors $|vq^{-m}|$ are at least one.
For $e>0$ we have $|1-vq^e|\ge1-(1+\eta)a^e$.
The factor with $e=0$ is $1-v$, present when $l>d$, and it cancels the numerator.
Hence on $\overline B$
\[
\Bigl|\frac{1-v}{(vq^{-d};q)_l}\Bigr|\le\frac{\max(1,\eta)\,a^d}{(1-\eta)\bigl(a/(1-\eta);a\bigr)_\infty\bigl((1+\eta)a;a\bigr)_\infty}=C_\eta a^d .
\]
The same factor bounds show the last assertion.
For $N_l$, \eqref{eq:prodineq} gives $|(q;q)_r/(q;q)_{r-l}-1|\le Ca^{r-l+1}$ and $|(vq^j;q)_l-1|\le Ca^j$, and both factors are bounded.
\end{proof}

We use the following elementary device twice.

\begin{lemma}[Zeros on a chord]\label{le:chord}
Let $f,g$ be holomorphic on a neighborhood of $\overline B_{1/2}=\{|v-1|\le\eta/2\}$ with $|f'-\sigma|\le1/4$ and $|g'-\sigma|\le1/4$ there for some $\sigma\in\{1,-1\}$, and with $|f''|\le C''$ there.
Let $f(z_f)=0=g(z_g)$ with $|z_f-1|,|z_g-1|\le\eta/4$, and put $I(f,z)=\int_0^1f'(z+\tau(1-z))\,d\tau$.
Then $|I(f,z_f)|\ge3/4$, $1-z_f=f(1)/I(f,z_f)$,
\[
|z_f-z_g|\le\tfrac43\sup_{\overline B_{1/2}}|f-g|,\qquad
|I(f,z_f)-I(g,z_g)|\le\sup_{\overline B_{1/2}}|f'-g'|+C''|z_f-z_g| .
\]
The same holds with the roles of $f$ and $g$ exchanged if $|g''|\le C''$.
\end{lemma}

\begin{proof}
All chords between points of $\{|v-1|\le\eta/4\}$ lie in that disk.
The average of $f'$ over a chord lies within $1/4$ of $\sigma$, so it has modulus at least $3/4$.
Integrating $f'$ along the chord from $z_f$ to $1$ gives $f(1)=(1-z_f)I(f,z_f)$.
Integrating along the chord from $z_f$ to $z_g$ gives $|f(z_g)|\ge\frac34|z_g-z_f|$, and $|f(z_g)|=|f(z_g)-g(z_g)|$.
Finally $|I(f,z_f)-I(f,z_g)|\le C''|z_f-z_g|$ and $|I(f,z_g)-I(g,z_g)|\le\sup|f'-g'|$.
\end{proof}

\begin{proposition}[The exact grid]\label{pr:modeldisp}
There are $M_0$ and $C$ such that for all $r\ge1$, $n\ge0$ and $1\le j\le r$ with $d+n\ge M_0$ the following hold.
\begin{enumerate}
\item[(a)] On $\overline B$, $|\mathcal S-(1-v)|+|\mathcal S_r-(1-v)|\le Ca^{d+n}$ and $|\mathcal S_r-\mathcal S|\le Ca^r$.
On $\overline B_{1/2}$ the same bounds hold for the first derivatives, $|\mathcal S'+1|\le1/4$, $|\mathcal S_r'+1|\le1/4$, and $|\mathcal S''|,|\mathcal S_r''|\le C$.
\item[(b)] $\mathcal S$ and $\mathcal S_r$ have exactly one zero each in $|v-1|<\eta$, say $z$ and $z_r$.
Both are simple and satisfy $|z-1|,|z_r-1|\le\eta/8$.
\item[(c)] $u_d=q^{-d}z$ is the only zero of $E_c$ in $|q^du-1|<\eta$, it is simple, and $|K_d(c)-1|\le Ca^{d+n}$.
\item[(d)] $x_j^\circ z_r$ is the only zero of $p^\circ$ in $|t/x_j^\circ-1|<\eta$, it is simple, $|z_r-q^du_d|\le Ca^r$, and
\[
\Bigl|\frac{1-z_r}{D_{rj}^\circ}-K_d(c)\Bigr|\le Ca^r .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By~\eqref{eq:S} and Lemma~\ref{le:regular}, on $\overline B$
\[
|\mathcal S(v)-(1-v)|\le C_\eta a^d\sum_{l\ge1}|\chi_l(c)|\le Ca^{d+n},
\]
because $|\chi_l(c)|\le|c|\,|b|^{l-1}a^{l(l-1)/2}/(a;a)_\infty$ and $|c|=|b|a^n$.
The same argument applies to $\mathcal S_r$, since $|N_l|\le C$.
For the difference, the terms $l=0$ agree, and
\[
|\mathcal S_r-\mathcal S|\le C_\eta a^d\Bigl[\sum_{l=1}^r|\chi_l(c)|\,C(a^{r-l+1}+a^j)+\sum_{l>r}|\chi_l(c)|\Bigr]
\le Ca^d(a^r+a^j)\le 2Ca^r,
\]
using $\sum_l|\chi_l(c)|a^{-l}\le C$, $a^{r-l+1}\le a^{r+1}a^{-l}$, $|\chi_l(c)|\le a^ra^{-l}|\chi_l(c)|$ for $l>r$, and $d+j=r$.
Cauchy's estimates on circles of radius $\eta/2$ about the points of $\overline B_{1/2}$ give the derivative bounds with an extra factor $2/\eta$ for first and $8/\eta^2$ for second derivatives.
Choosing $M_0$ with $(2/\eta+1)Ca^{M_0}\le\min(1/4,\eta/8)$ gives the bounds $1/4$.

(b) On $|v-1|=\eta$ we have $|\mathcal S-(1-v)|\le\eta/8<|1-v|$, so by Rouch\'e's theorem $\mathcal S$ has exactly one zero $z$ in the disk, and it is simple.
At the zero, $|1-z|=|\mathcal S(z)-(1-z)|\le\eta/8$.
The same holds for $\mathcal S_r$.

(c) By~\eqref{eq:S} and Lemma~\ref{le:regular}, the zeros of $\mathcal S$ in $\overline B$ are the points $v$ with $E_c(q^{-d}v)=0$, with the same multiplicities, since $(c;q)_\infty\ne0$.
So $u_d=q^{-d}z$ is the only zero of $E_c$ in $|q^du-1|<\eta$, and it is simple.

We evaluate $\mathcal S(1)$.
For $l\le d$ the $l$-th term of~\eqref{eq:S} vanishes at $v=1$.
For $l=d+1+t$ with $t\ge0$ the factors of $(vq^{-d};q)_l$ other than $1-v$ are $1-q^{-m}$, $1\le m\le d$, and $1-q^m$, $1\le m\le t$.
So
\[
\mathcal S(1)=\sum_{t\ge0}\frac{\chi_{d+1+t}(c)}{\prod_{m=1}^d(1-q^{-m})\,(q;q)_t}.
\]
Since $\prod_{m=1}^d(1-q^{-m})=(-1)^dq^{-d(d+1)/2}(q;q)_d$ and $(q;q)_{d+1}=(q;q)_d(1-q^{d+1})$, the term $t=0$ equals
\[
\frac{(-c)^{d+1}q^{d(d+1)/2}}{(q;q)_{d+1}}\cdot\frac{(-1)^dq^{d(d+1)/2}}{(q;q)_d}=-L_d(c).
\]
Relative to it, the term $t$ equals $(-c)^tq^{(d+1)t+t(t-1)/2}(q;q)_{d+1}/((q;q)_{d+1+t}(q;q)_t)$, whose modulus is at most $C|c|^ta^{(d+1)t+t(t-1)/2}$ by~\eqref{eq:qqlower} and $|(q;q)_{d+1}|\le(-a;a)_\infty$.
Hence
\begin{equation}\label{eq:Scenter}
\frac{\mathcal S(1)}{L_d(c)}=-1+O\bigl(|c|a^{d+1}\bigr)=-1+O\bigl(a^{d+n+1}\bigr).
\end{equation}
By Lemma~\ref{le:chord} with $f=\mathcal S$, $\sigma=-1$, we have $1-z=\mathcal S(1)/I(\mathcal S,z)$ and $|I(\mathcal S,z)+1|\le\sup_{\overline B_{1/2}}|\mathcal S'+1|\le Ca^{d+n}$.
Dividing,
$K_d(c)=(1-z)/L_d(c)=\bigl(\mathcal S(1)/L_d\bigr)/I(\mathcal S,z)=1+O(a^{d+n})$.

(d) By~\eqref{eq:Sr} and Lemma~\ref{le:regular}, the zeros of $\mathcal S_r$ in $\overline B$ are the points $v$ with $\mathcal P_r^\circ(q^{-d}v)=0$, that is $p^\circ(x_j^\circ v)=0$, with multiplicities.
This gives the first assertion.

At $v=1$ only the terms $l=d+1+t$ with $0\le t\le j-1$ survive, and $N_{d+1+t}(1)=\bigl((q;q)_r/(q;q)_{j-1-t}\bigr)\bigl((q;q)_{r+t}/(q;q)_{j-1}\bigr)$.
At $t=0$ this is $B_{r,j}$.
Relative to $B_{r,j}$ the factor is $\bigl((q;q)_{j-1}/(q;q)_{j-1-t}\bigr)\bigl((q;q)_{r+t}/(q;q)_r\bigr)=(q^{j-t};q)_t\,(q^{r+1};q)_t$, which differs from one by at most $C(a^{j-t}+a^{r+1})$ by~\eqref{eq:prodineq}.
The terms with $t\ge j$ are absent from $\mathcal S_r(1)$, and for them we bound the missing relative factor $1$ by $a^{j-t}$.
So
\[
\Bigl|\frac{\mathcal S_r(1)}{B_{r,j}L_d(c)}-\frac{\mathcal S(1)}{L_d(c)}\Bigr|\le C\sum_{t\ge1}|c|^ta^{(d+1)t+t(t-1)/2}\bigl(a^{j-t}+a^{r+1}\bigr)\le Ca^r,
\]
since $(d+1)t+j-t=dt+j\ge r$ for $t\ge1$.
By Lemma~\ref{le:chord}, applied to $f=\mathcal S_r$ and $g=\mathcal S$ and with (a),
$|z_r-z|\le Ca^r$ and $|I(\mathcal S_r,z_r)-I(\mathcal S,z)|\le Ca^r$, and both averages have modulus at least $3/4$.
The numerators $\mathcal S_r(1)/(B_{r,j}L_d)$ and $\mathcal S(1)/L_d$ are bounded by~\eqref{eq:Scenter}.
Dividing,
\[
\frac{1-z_r}{B_{r,j}L_d(c)}=\frac{\mathcal S_r(1)/(B_{r,j}L_d)}{I(\mathcal S_r,z_r)}=\frac{\mathcal S(1)/L_d}{I(\mathcal S,z)}+O(a^r)=K_d(c)+O(a^r).
\]
Lemma~\ref{le:Dfactor}(b) gives $B_{r,j}L_d(c)=D^\circ_{rj}$.
\end{proof}

The proof shows why the boundary factor matters.
If $j$ is fixed and $r\to\infty$, then $B_{r,j}\to(q;q)_\infty^2/(q;q)_{j-1}^2$, which need not equal one, and replacing $D^\circ_{rj}$ by $L_d(c)$ would change the answer at the first slots by a fixed factor.

\subsection{The first-order term of the finite model}\label{su:firstorder}

Lemma~\ref{le:modelEc} gives $\mathcal P_r^\circ=E_c+O(a^r)$.
At a multiple zero or a lattice zero of $E_c$ the leading term vanishes, and the position of the poles is decided by the term of order $q^r$.
The next lemma computes it explicitly, with a remainder $O(a^{2r})$.
Put
\begin{equation}\label{eq:calE}
\mathcal E_c(u)=qE_c(u/q)+(c-q)E_c(u)-cE_c(qu)=(2c-u)E_c(u)-2cE_c(qu),
\end{equation}
where the second form follows from~\eqref{eq:qshift}.
By Lemma~\ref{le:Ec}(a) the function $\mathcal E_c(u)$ is entire in $u$ and analytic in $c$ for $|c|<1$.
At a zero $u_0$ of $E_c$ we have $\mathcal E_c(u_0)=-2cE_c(qu_0)$.

\begin{lemma}[The first-order term]\label{le:firstorder}
For every $U>0$ there is $C_U$ such that
\[
\Bigl|\mathcal P_r^\circ(u)-E_c(u)+\frac{q^r}{1-q}\,\mathcal E_c(u)\Bigr|\le C_Ua^{2r}\qquad(|u|\le U,\ |c|\le|b|,\ r\ge1).
\]
\end{lemma}

\begin{proof}
Write $\epsilon_k=(-1)^kq^{k(k-1)/2}/((q;q)_k(c;q)_k)$ for the coefficients of $E_c$.
Since $|(c;q)_k|\ge(|b|;a)_\infty$ for $|c|\le|b|$, we have $|\epsilon_k|\le C a^{k(k-1)/2}$.
For a finite product we use the second-order form of~\eqref{eq:prodineq},
\[
\Bigl|\prod_i(1+z_i)-1-\sum_iz_i\Bigr|\le\exp\Bigl(\sum_i|z_i|\Bigr)-1-\sum_i|z_i|\le\Bigl(\sum_i|z_i|\Bigr)^2\exp\Bigl(\sum_i|z_i|\Bigr),
\]
which holds because the expansion of the product in elementary symmetric functions is dominated termwise by that of $\prod_i(1+|z_i|)$.

Let $k\le r$.
By~\eqref{eq:model}, $A_{r,k}(c)=\epsilon_k\,\alpha_k\beta_k$ with $\alpha_k=(q^{r-k+1};q)_k$ and $\beta_k=(cq^r;q)_k$.
The linear terms are
\[
\lambda_k=\sum_{s=r-k+1}^rq^s=\frac{q^{r+1}(q^{-k}-1)}{1-q},\qquad\mu_k=cq^r\sum_{s=0}^{k-1}q^s=\frac{cq^r(1-q^k)}{1-q},
\]
with $|\lambda_k|\le a^{r-k+1}/(1-a)$ and $|\mu_k|\le a^r/(1-a)$.
The inequality above gives $\alpha_k=1-\lambda_k+O(a^{2(r-k)})$ and $\beta_k=1-\mu_k+O(a^{2r})$, and both are bounded.
Since $|\lambda_k\mu_k|\le Ca^{2r-k}\le Ca^{2(r-k)}$, we obtain
\[
\bigl|A_{r,k}(c)-\epsilon_k(1-\lambda_k-\mu_k)\bigr|\le C|\epsilon_k|\,a^{2(r-k)} .
\]
Let $k>r$.
Then $A_{r,k}=0$, and $|\epsilon_k(1-\lambda_k-\mu_k)|\le C|\epsilon_k|a^{r-k}\le C|\epsilon_k|a^{2(r-k)}$, since $a^{r-k}\ge1$.
So the same bound holds for every $k\ge0$.

Summing over $k$ with $|u|\le U$,
\[
\Bigl|\mathcal P_r^\circ(u)-\sum_{k\ge0}\epsilon_k(1-\lambda_k-\mu_k)u^k\Bigr|\le Ca^{2r}\sum_{k\ge0}a^{k(k-1)/2}(U/a^2)^k=C_Ua^{2r}.
\]
Finally
\[
\sum_{k\ge0}\epsilon_k(\lambda_k+\mu_k)u^k=\frac{q^r}{1-q}\sum_{k\ge0}\epsilon_k\bigl(q^{1-k}-q+c-cq^k\bigr)u^k,
\]
and the last sum is $qE_c(u/q)-qE_c(u)+cE_c(u)-cE_c(qu)=\mathcal E_c(u)$.
\end{proof}

\subsection{Ratios tending to one}\label{su:qone}

The main theorems concern a fixed node ratio $q$ with $|q|<1$.
When the ratio $x_{i+1}/x_i$ tends to one, the profile $E_c$ degenerates, and one may ask which law replaces it at the end of the row.
The next proposition shows that the ratio limit alone determines no such law on the scale $x_r$, already for positive data and a single grid.

\begin{proposition}[No end law from the ratio limit]\label{pr:noendlaw}
Let $w_i=2^{1-i}$ and $n=0$, and put $F(z)=\sum_iw_i/(1-x_iz)$.
There is a strictly decreasing sequence $x_i>0$ with $x_i\to0$ and $x_{i+1}/x_i\to1$ such that the least reciprocal pole $y_{\min}(r)$ of $[r-1/r]_F$ satisfies
\[
\liminf_{r\to\infty}\frac{y_{\min}(r)}{x_r}=0,\qquad\limsup_{r\to\infty}\frac{y_{\min}(r)}{x_r}=1 .
\]
\end{proposition}

So on the scale $x_r$ the end of the row has no limit law determined by the ratio limit.
This grid differs from the regular power and logarithmic grids of \cite[Theorems~3.1 and~4.1]{SlowGrids}, where further regularity is imposed.
The proof is given in Appendix~\ref{se:appqone}.
On the exact grid with $q\uparrow1$ there are local laws, which change the parameter regime and are proved there as well.
For $c$ in a compact subset of $(0,1)$ the smallest reciprocal poles follow the Dirichlet Airy spectrum (Proposition~\ref{pr:airy}).
When $c=q^\nu$ with fixed $\nu>0$ they follow the zeros of a Bessel-type function ${}_0F_1$ under a hard-edge scaling (Proposition~\ref{pr:hardedge}).
\section{Hankel determinants and the comparison with a moving hole}\label{se:hole}

Every quantity in Theorem~\ref{th:main} is a quotient of Hankel determinants of the functional $\Lambda(f)=L(X^nf)$, possibly with a multiplier.
This section compares such quotients with the same quotients for the exact grid.
The comparison is made with \emph{the same deleted slot} on both sides.
It costs $O(e_r)$ uniformly in the shift and in the position of the deleted slot, and it never divides by a small quantity.

\subsection{Truncated determinants}\label{su:trunc}

A \emph{slot set} is a finite set $I$ of slots that contains, with each head slot, all slots of its group.
Let $\Lambda^I(f)=L^I(X^nf)$, where $L^I$ keeps only the terms of $L$ at the slots of $I$, and put
\[
G_I(g)=\bigl(\Lambda^I(X^{i+k}g)\bigr)_{0\le i,k<|I|},\qquad T_I(g)=\det G_I(g).
\]
Let $v(t)=(1,t,\dots,t^{|I|-1})^{\mathsf T}$, and let $V_I$ be the matrix whose columns are $v^{[e]}(\xi)$, $e<m_\xi$, for the head groups in $I$, followed by $v(x_i)$ for the tail slots in $I$.
By the confluent Vandermonde formula, $\det V_I=\pm\prod(x_k-x_i)$ over the pairs $i<k$ of slots of $I$ with $x_i\ne x_k$.

\begin{lemma}[Truncation]\label{le:trunc}
Let $I$ be a slot set and $g$ analytic and nonzero near each node of $I$.
\begin{enumerate}
\item[(a)] $G_I(g)=V_IW_I(g)V_I^{\mathsf T}$, where $W_I(g)$ is block diagonal, with a block $w_ix_i^ng(x_i)$ for each tail slot and a symmetric block $N_\xi(g)$ for each head group.
\item[(b)] $T_I(g)=T_I(1)\prod_{i\in I}g(x_i)\ne0$, the product over slots.
\item[(c)] $\|N_\xi(g)^{-1}\|_\Sigma\le C(1+n)^{H}|\xi|^{-n}\max_{e<m_\xi}|(1/g)^{[e]}(\xi)|$, with $C$ and $H$ depending only on the head.
\item[(d)] If $j\in I$ is simple, then $T_I(1)=T_{I\setminus\{j\}}(1)\,w_jx_j^n\prod_{i\in I\setminus\{j\}}(x_j-x_i)^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
For polynomials $f,h$ of degree less than $|I|$, $\Lambda^I(fhg)$ depends only on the values of $f,h$ at the tail nodes and on their jets of order less than $m_\xi$ at the head nodes, and these are $V_I^{\mathsf T}$ applied to the coefficient vectors.
With $\ell_\xi(f)=\sum_ec_{\xi,e}f^{[e]}(\xi)$ and $\varphi=X^ng$, the head block is $N_\xi(g)_{e,h}=\ell_\xi(\varphi(X-\xi)^{e+h})$.
This proves (a).
Expanding $\varphi=\sum_k\varphi_k(X-\xi)^k$ gives $N_\xi(g)=H_\xi T_\varphi$.
Here $H_\xi=(\ell_\xi((X-\xi)^{e+k}))_{e,k}$ vanishes below the antidiagonal and has the entry $c_{\xi,m_\xi-1}\ne0$ on it, and $T_\varphi=(\varphi_{k-h})_{k,h}$ is lower triangular Toeplitz with diagonal $\xi^ng(\xi)$.
So $\det N_\xi(g)=\det H_\xi\,(\xi^ng(\xi))^{m_\xi}$, and with $\det G_I=\det V_I^2\det W_I$ this gives (b).
For (c), $N_\xi(g)^{-1}=T_{1/\varphi}H_\xi^{-1}$, and the Leibniz rule with $|(X^{-n})^{[e]}(\xi)|\le(1+n)^e|\xi|^{-n-e}$ bounds the Taylor coefficients of $1/\varphi=X^{-n}/g$.
For (d), the Vandermonde factors of $I$ and $I\setminus\{j\}$ differ by the pairs containing $j$, and the block of $j$ is $w_jx_j^n$.
\end{proof}

\subsection{Cardinal polynomials}\label{su:card}

Let $c_I(t)=V_I^{-1}v(t)$, the vector of Hermite cardinal polynomials of $I$.
For a tail slot $i\in I$, $c_i(t)=\prod_{k\in I,k\ne i}(t-x_k)/(x_i-x_k)$, the product over slots.
For a head group, $c_{\xi,h}=J_\xi\tau_{\xi,h}$ with $J_\xi(t)=\prod_{k\in I,x_k\ne\xi}(t-x_k)$ and $\tau_{\xi,h}$ the Taylor polynomial of order $m_\xi-1$ of $(t-\xi)^h/J_\xi$ at $\xi$.

A \emph{retained list} is a slot set $I=\{1,\dots,N\}$ or $I=\{1,\dots,N\}\setminus\{j\}$, where $N>\kappa+1$ and $j<N$ is a simple slot, the \emph{deleted} slot.
For a tail slot $i\in I$ put $p_i=N-i$, the physical distance to the end, and let $a(i)$ be the number of slots of $I$ after $i$.
Then $a(i)\in\{p_i,p_i-1\}$, and the numbers $a(i)$ are distinct.
Put $G_p=\rho^{p(p-1)/2}$ and $B_\rho=\prod_{h\ge1}(1+C_0\rho^h)/(1-\rho^h)$.

\begin{lemma}[Cardinal polynomials]\label{le:card}
There are $C_2,C_3,C_4,c_0>0$ such that for every retained list and every $|t|\le|x_{N+1}|$ the following hold.
\begin{enumerate}
\item[(a)] $|c_i(t)|\le C_2\rho^{a(i)(a(i)+1)/2}\le C_2G_{p_i}$ for tail slots $i$.
\item[(b)] $\|c_{\xi,\cdot}(t)\|_1\le C_3e^{-c_0N^2}$ for head groups.
\item[(c)] $\|c_I(t)\|_1\le C_4$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For a later slot $k$, $|t-x_k|/|x_i-x_k|\le|x_k/x_i|(1+\rho^{N+1-k})/(1-\rho^{k-i})$.
The distances $k-i$ are $a(i)$ distinct positive integers, so these factors give at most $B_\rho\rho^{a(a+1)/2}$.
Earlier tail slots give at most $B_\rho$, and the $\kappa$ head slots at most $((\xi_1+t_0)/(\xi_0-t_0))^\kappa$.
(b) The head factors of $J_\xi(t)$ are at most $2\xi_1$ and the tail factors at most $|x_k|(1+\rho^{N+1-k})$.
So $|J_\xi(t)|\le(2\xi_1)^\kappa B_\rho\prod_{i\in I,i>\kappa}|x_i|\le C^N\rho^{N^2/2}$ by Lemma~\ref{le:nodes}(c), after dividing by $|x_j|\ge\lambda^Nt_0$ for a deleted tail slot.
On the circle $|t'-\xi|=c_*$ with $c_*=\min(1,\frac12\min_{\xi'\ne\xi}|\xi-\xi'|,\frac12(\xi_0-t_0))$ every factor of $J_\xi$ is at least $c_*$, so Cauchy's estimate gives $|\tau_{\xi,h}(t)|\le Cc_*^{-N}$.
Take $c_0=\frac14\log(1/\rho)$.
(c) follows from (a) and (b).
\end{proof}

Write $z_l=x_{N+l}$ for $l\ge1$, and $z_l^\circ=q^{N+l-1}$ on the exact grid.
For the comparison we need the cardinal polynomials of the two grids at these points.
The next estimate rests on the telescoping bound
\begin{equation}\label{eq:gap}
\Bigl|\frac{x_{m+h}}{x_m}-q^h\Bigr|\le h\rho^{h-1}\delta_r,\qquad
\Bigl|\frac{w_{m+h}}{w_m}-b^h\Bigr|\le h\gamma^{h-1}\delta_r\qquad(m\ge\lfloor r/2\rfloor,\ m>\kappa,\ h\ge1),
\end{equation}
which follows from~\eqref{eq:telescope}, since all consecutive ratios involved have modulus at most $\rho$, respectively $\gamma$, and differ from $q$, respectively $b$, by at most $\delta_r$.

\begin{lemma}[Comparison of cardinal values]\label{le:cardiff}
Let $N\in\{r,r+1\}$ and let $I$ be a retained list with the same index set on both grids.
For every tail slot $i\in I$ with $p=p_i\le r/8$ and every $l\ge1$,
\[
|c_i(z_l)-c_i^\circ(z_l^\circ)|\le Ce_r(1+p)^2G_p ,
\]
for all large $r$, with $C$ independent of $N$, $n$, $l$ and the deleted slot.
\end{lemma}

\begin{proof}
For large $r$ we have $i\ge N-r/8\ge7r/8$, so $i-k>r/8$ for every head slot $k$.
Split $c_i(z_l)=\mathcal E\cdot(-1)^{a(i)}\mathcal X\cdot\mathcal R$ according to the slots $k\in I$ before and after $i$:
\[
\mathcal E=\prod_{k<i}\frac{1-z_l/x_k}{1-x_i/x_k},\qquad
\mathcal X=\prod_{k>i}\frac{x_k}{x_i},\qquad
\mathcal R=\prod_{k>i}\frac{1-z_l/x_k}{1-x_k/x_i},
\]
with the same splitting on the exact grid.

\emph{Earlier factors with $i-k>r/8$.}
By Lemma~\ref{le:nodes}(a) each such factor is $1+\epsilon_k$ with $|\epsilon_k|\le4C_0\rho^{i-k}$ for large $r$, and the same holds on the exact grid.
By~\eqref{eq:prodineq} the products of these factors differ from one by $O(\rho^{r/8})=O(s^r)$ on both grids.

\emph{Earlier factors with $1\le h=i-k\le r/8$.}
Then $k\ge3r/4-1\ge\lfloor r/2\rfloor$ for large $r$.
By~\eqref{eq:gap}, $|x_i/x_k-q^h|\le h\rho^{h-1}\delta_r$ and $|z_l/x_k-q^{h+p+l}|\le(h+p+l)\rho^{h+p+l-1}\delta_r$.
The denominators have modulus at least $1-\rho$ on both grids and the numerators at most $2$.
So the two factors differ by at most $C\delta_r\bigl(h\rho^{h-1}+(h+p+l)\rho^{h+p+l-1}\bigr)$.
The integers $h$ are distinct, and so are the integers $h+p+l$, so the sum of these differences is at most $C\delta_r$.
All partial products of earlier factors are bounded by $B_\rho$ times a constant for the head, on both grids.
By telescoping, $|\mathcal E-\mathcal E^\circ|\le C(s^r+\delta_r)\le Ce_r$, and $|\mathcal E|,|\mathcal E^\circ|\le C$.

\emph{Residual later factors.}
For $k>i$ the gaps $k-i\le p$ and $N+l-k\ge l$ are positive, and both index sets are sets of distinct integers.
The denominators have modulus at least $1-\rho$.
As before $|\mathcal R-\mathcal R^\circ|\le C\delta_r$ and $|\mathcal R|,|\mathcal R^\circ|\le C$.

\emph{The extracted product.}
Let $S_i=\sum_{k>i,\,k\in I}(k-i)$.
Then $\mathcal X$ is a product of $S_i$ consecutive ratios $x_{m+1}/x_m$ with $m\ge i$, each of modulus at most $\rho$, and $\mathcal X^\circ=q^{S_i}$.
By~\eqref{eq:telescope}, $|\mathcal X-\mathcal X^\circ|\le S_i\rho^{S_i-1}\delta_r$, and $|\mathcal X|,|\mathcal X^\circ|\le\rho^{S_i}$.
At most one of the slots $i+1,\dots,N$ is missing from $I$, so $p(p-1)/2\le S_i\le p(p+1)/2$.
Hence $|\mathcal X|,|\mathcal X^\circ|\le G_p$ and $|\mathcal X-\mathcal X^\circ|\le\rho^{-1}(1+p)^2G_p\delta_r$.
If no slot follows $i$, then $\mathcal X=\mathcal X^\circ=1$.

Combining the three estimates by telescoping gives the claim.
\end{proof}

\subsection{The correction matrix}\label{su:corr}

Fix a retained list $I$ and a multiplier $g$, holomorphic and nonzero at the nodes of $I$ and finite at the points $z_l$.
Let $\mathcal T_I(g)=T_I(g)$, and let $\mathcal A_I(g)$ be the determinant of size $|I|$ built from the slots of $I$ together with all slots $N+l$, $l\ge1$, that is, the determinant of
\[
G_I(g)+\sum_{l\ge1}w_{N+l}z_l^{\,n}g(z_l)\,v(z_l)v(z_l)^{\mathsf T}.
\]
If $I=\{1,\dots,N\}$ and $N=|I|$, then $\mathcal A_I(g)=\Delta_N[g]$.
If $g$ vanishes at the deleted slot, again $\mathcal A_I(g)=\Delta_{|I|}[g]$, since the deleted term of $\Lambda$ is multiplied by $g(x_j)=0$.
Put $Z_I(g)=\mathcal A_I(g)/\mathcal T_I(g)$.

\begin{lemma}[The correction matrix]\label{le:factor}
With $W=W_I(g)$,
\[
Z_I(g)=\det(I+\mathcal X),\qquad\mathcal X=\sum_{l\ge1}\omega_l\,W^{-1}c_I(z_l)c_I(z_l)^{\mathsf T},\qquad\omega_l=w_{N+l}z_l^{\,n}g(z_l).
\]
In particular the entry of $\mathcal X$ in the row of a tail slot $i$ and the column of a slot $k$ is
\begin{equation}\label{eq:entry}
\mathcal X_{ik}=\sum_{l\ge1}\frac{w_{N+l}}{w_i}\Bigl(\frac{z_l}{x_i}\Bigr)^n\frac{g(z_l)}{g(x_i)}\,c_i(z_l)\,c_k(z_l),
\end{equation}
with $c_k$ replaced by the head coordinates in head columns.
Fix $C',T\ge1$, and suppose that for every tail slot $i\in I$, every $l\ge1$ and every head group in $I$,
\begin{equation}\label{eq:g5}
\Bigl|\frac{g(z_l)}{g(x_i)}\Bigr|\le C'T^{a(i)},\qquad
|g(z_l)|\max_{0\le e<m_\xi}\bigl|(1/g)^{[e]}(\xi)\bigr|\le C'T^N .
\end{equation}
Then there are $C_*$ and $N_*$, depending only on the setting, $C'$ and $T$, with $\|\mathcal X\|_\Sigma\le C_*\rho^n$ and $|Z_I(g)-1|\le C_*\rho^ne^{C_*}$ for $N\ge N_*$.
The total of the moduli of the entries in the head rows and head columns is at most $C_*e^{-c_0N^2/2}$.
\end{lemma}

\begin{proof}
With $v(t)=V_Ic_I(t)$ and Lemma~\ref{le:trunc}(a), the matrix of $\mathcal A_I(g)$ is $V_IW(I+\mathcal X)V_I^{\mathsf T}$, and Lemma~\ref{le:trunc}(b) identifies $\det(V_IWV_I^{\mathsf T})$ with $\mathcal T_I(g)$.
For a tail row, $W^{-1}$ is the scalar $1/(w_ix_i^ng(x_i))$, which gives~\eqref{eq:entry}.

For a tail slot $i$ with $a=a(i)$, Lemma~\ref{le:nodes}(c), \eqref{eq:g5} and Lemma~\ref{le:card}(a) give
\[
\frac{|\omega_l|\,|c_i(z_l)|}{|w_ix_i^ng(x_i)|}\le C'C_2\gamma^{a+l}\rho^{n(a+l)}T^a\rho^{a(a+1)/2}.
\]
Summing over the distinct $a$ and over $l$, and using Lemma~\ref{le:card}(c) for the columns, bounds the tail rows by $C\rho^n$.
For a head group, Lemma~\ref{le:trunc}(c), \eqref{eq:g5} and Lemma~\ref{le:card}(b) give
\[
|\omega_l|\,\|N_\xi(g)^{-1}c_{\xi,\cdot}(z_l)\|_1\le C\gamma^l\rho^{nl}\theta^n(1+n)^HT^Ne^{-c_0N^2},
\]
since $|z_l|^n|\xi|^{-n}\le\theta^n\rho^{n(N+l-\kappa-1)}$.
This is at most $C\rho^ne^{-c_0N^2/2}$ for $N\ge N_*$.
Head columns in tail rows carry the factor $\|c_{\xi,\cdot}(z_l)\|_1\le C_3e^{-c_0N^2}$ in place of $|c_k(z_l)|$.
So $\|\mathcal X\|_\Sigma\le C_*\rho^n$, and Lemma~\ref{le:det} with $U'=0$ gives the bound for $Z_I(g)-1$.
\end{proof}

\subsection{Comparison with the same deleted slot}\label{su:holecomp}

The model for a quotient $Z_I(g)$ is the quotient $Z_I^\circ(g^\circ)$ on the exact grid, with the same $N$, the same deleted slot, the same shift, and a multiplier $g^\circ$ in which every node of the data is replaced by its value on the exact grid.

\begin{lemma}[Comparison with a moving hole]\label{le:holecomp}
Let $N\in\{r,r+1\}$, let $I$ be a retained list, and let $g,g^\circ$ be multipliers for the data and for the exact grid.
Fix $C'\ge1$ and assume the following, for all large $r$.
\begin{enumerate}
\item[(H1)] Condition~\eqref{eq:g5} holds with $T=1$ for $g$, and for $g^\circ$ on the exact grid.
\item[(H2)] For every tail slot $i\in I$ with $p_i\le r/8$ and every $l\ge1$,
$\bigl|g(z_l)/g(x_i)-g^\circ(z_l^\circ)/g^\circ(x_i^\circ)\bigr|\le C'e_r$.
\end{enumerate}
Then $|Z_I(g)-Z_I^\circ(g^\circ)|\le Ce_r$ for all large $r$, where $C$ depends only on the setting and $C'$.
In particular $C$ does not depend on $n$, on $N$ or on the deleted slot.
\end{lemma}

\begin{proof}
The exact grid satisfies~\eqref{eq:norm} with the same constants $\lambda,\rho,\gamma$, so Lemmas~\ref{le:card}--\ref{le:factor} apply to it with the same constants.
Index both correction matrices by the slots of $I$.
For a head group of the data, assign its $m_\xi$ head coordinates to the $m_\xi$ slots of the group in any order.
This permutes rows and columns simultaneously and does not change determinants.

\emph{Step 1: bounds.}
By~\eqref{eq:entry}, Lemma~\ref{le:card}(a) and (H1), an entry in a tail row $i$ and tail column $k$ satisfies
\begin{equation}\label{eq:entrybound}
|\mathcal X_{ik}|\le\sum_{l\ge1}\gamma^{p_i+l}\cdot1\cdot C'\cdot C_2G_{p_i}\cdot C_2G_{p_k}\le C\gamma^{p_i}G_{p_i}G_{p_k},
\end{equation}
since $|w_{N+l}/w_i|\le\gamma^{p_i+l}$ and $|z_l/x_i|\le1$.
The same holds on the exact grid.
By Lemma~\ref{le:factor}, $\|\mathcal X\|_\Sigma$ and $\|\mathcal X^\circ\|_\Sigma$ are bounded by a constant $C_5$, and the head rows and columns of $\mathcal X$ have total $O(e^{-c_0N^2/2})$.

\emph{Step 2: truncation.}
Let $\mathcal X'$ and $\mathcal X'^\circ$ be obtained by replacing by zero all rows and columns of slots $i$ with $p_i>r/8$, which include all head slots for large $r$.
By~\eqref{eq:entrybound} and the head bound, $\|\mathcal X-\mathcal X'\|_\Sigma\le C\sum_{p>r/8}G_p\sum_{p'\ge0}G_{p'}+Ce^{-c_0N^2/2}\le Ce^{-c_2r^2}$ for some $c_2>0$, and the same for the exact grid.

\emph{Step 3: the remaining entries.}
Let $i,k$ be tail slots with $p_i,p_k\le r/8$, and write the $l$-th term of~\eqref{eq:entry} as a product of five factors:
the weight ratio $w_{N+l}/w_i$, the power $(z_l/x_i)^n$, the multiplier ratio, $c_i(z_l)$ and $c_k(z_l)$.
Their moduli are at most $\gamma^{p_i+l}$, $1$, $C'$, $C_2G_{p_i}$ and $C_2G_{p_k}$ on both grids.
Their differences between the two grids are bounded as follows.
By~\eqref{eq:gap} the weight ratios differ by at most $(p_i+l)\gamma^{p_i+l-1}\delta_r$.
For the powers, with $h=p_i+l\ge1$ and $|z_l/x_i|,|q^h|\le\rho^h$,
\[
\bigl|(z_l/x_i)^n-q^{hn}\bigr|\le n\rho^{h(n-1)}h\rho^{h-1}\delta_r\le(1-\rho)^{-2}h\rho^{h-1}\delta_r\le C\delta_r,
\]
using $n\rho^{n-1}\le(1-\rho)^{-2}$, and the difference is zero for $n=0$.
The multiplier ratios differ by at most $C'e_r$ by (H2), and the cardinal values by at most $Ce_r(1+p)^2G_p$ by Lemma~\ref{le:cardiff}.
Telescoping the five factors bounds the difference of the $l$-th terms by
\[
Ce_r(1+p_i+p_k+l)^3\gamma^{l-1}G_{p_i}G_{p_k}.
\]
This is summable over $l\ge1$ and over the distinct values of $p_i$ and of $p_k$, independently of $N$, $n$ and the deleted slot.
So $\|\mathcal X'-\mathcal X'^\circ\|_\Sigma\le Ce_r$.

\emph{Step 4.}
Collecting, $\|\mathcal X-\mathcal X^\circ\|_\Sigma\le Ce_r+Ce^{-c_2r^2}\le Ce_r$.
Lemma~\ref{le:det} and Step~1 give $|Z_I(g)-Z_I^\circ(g^\circ)|\le Ce_re^{2C_5}$.
\end{proof}

The next lemma lists the four multipliers we use.
From now on fix $\eta$ with
\begin{equation}\label{eq:eta}
0<\eta\le\min\Bigl(\frac14,\ \frac{c_1}4,\ \frac{1-\rho}2,\ \frac{1-\sqrt\theta}2\Bigr),
\end{equation}
where the last entry is omitted if the head is empty.
Then $\eta$ satisfies the conditions of Subsection~\ref{su:modeldisp}, and $(1+\eta)\rho<1-\eta$.
Moreover $\sqrt\rho<1-\eta$ and $1+\eta<1/\sqrt\rho$, because $1-\sqrt\rho=(1-\rho)/(1+\sqrt\rho)>(1-\rho)/2$, and likewise $\sqrt\theta<1-\eta$ and $(1+\eta)\sqrt\theta<1$.
Since $a\le\rho$, also $\sqrt a<1-\eta$ and $1+\eta<1/\sqrt a$.

\begin{lemma}[Four multipliers]\label{le:multipliers}
In the following cases (H1) and (H2) hold for all large $r$, uniformly in $n\ge0$, in the slot $j$ and in $v$, with $C'$ depending on $U$ in case (iv).
\begin{enumerate}
\item[(i)] $N=r$, no deletion, $g=g^\circ=1$, at shift $n$ or $n+1$.
\item[(ii)] $N=r+1$, deleted simple slot $j\le r$, $g(X)=x_j-X$ and $g^\circ(X)=x_j^\circ-X$.
\item[(iii)] $N=r$, no deletion, $g(X)=x_jv-X$ and $g^\circ(X)=x_j^\circ v-X$ with $|v-1|=\eta$ and $j\le r$ simple.
\item[(iv)] $N=r$, no deletion, $g(X)=X-x_ru$ and $g^\circ(X)=X-x_r^\circ u$, with $|u|=U$ and $U\ne a^{-h}$ for all integers $h\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Case (i) is trivial.
In all cases $|z_l|\le|x_{N+1}|\le|x_i|$ for tail slots $i\in I$.

(H1) in case (ii).
For a retained tail slot $i$, $|x_j-x_i|\ge c_1\max(|x_i|,|x_j|)$ by Lemma~\ref{le:nodes}(b), and $|x_j-z_l|\le|x_j|+|x_i|$, so the ratio is at most $2/c_1$.
At a retained head node $\xi\ne x_j$, $|(1/g)^{[e]}(\xi)|=|x_j-\xi|^{-e-1}\le(c_1\xi_0)^{-e-1}$, and $|g(z_l)|\le2\xi_1$.
In case (iii), for $i\ne j$ we have $|x_jv-x_i|\ge(c_1-\eta)\max(|x_i|,|x_j|)\ge\frac{c_1}2\max(|x_i|,|x_j|)$, and for $i=j$ we have $|x_jv-x_j|=\eta|x_j|$.
The numerator is at most $(1+\eta)|x_j|+|x_i|$.
At a head node the zero $x_jv$ of $g$ has distance at least $\min(\eta,c_1/2)\xi_0$ from $\xi$.
In case (iv), choose $h_U$ with $C_0U\rho^{h_U}\le1/2$.
For $r-i\ge h_U$ we have $|1-ux_r/x_i|\ge1/2$.
For $0\le r-i<h_U$, $x_r/x_i\to q^{r-i}$, so $|1-ux_r/x_i|\ge\mu_U=\frac12\min(1,\min_{h<h_U}|1-Ua^h|)>0$ for large $r$.
So $|x_i-x_ru|\ge\mu_U|x_i|$, while $|z_l-x_ru|\le(1+UC_0)|x_i|$.
At head nodes the zero $x_ru$ tends to zero.
The same arguments apply on the exact grid.

(H2).
Let $i$ be a retained tail slot with $p_i\le r/8$, so $i\ge7r/8$ for large $r$.
In case (ii), if $j<i$ write $g(z_l)/g(x_i)=(1-z_l/x_j)/(1-x_i/x_j)$.
If $j<\lfloor r/2\rfloor$, both small ratios are at most $C_0\rho^{r/4}$ on both grids, so the two multiplier ratios differ by $O(\rho^{r/4})=O(s^r)$.
If $\lfloor r/2\rfloor\le j<i$, \eqref{eq:gap} bounds the differences of $x_i/x_j$ and $z_l/x_j$ from their model values by $C\delta_r$, and the denominators are at least $1-\rho$.
If $j>i$ write $g(z_l)/g(x_i)=(x_j/x_i-z_l/x_i)/(x_j/x_i-1)$.
Here $j-i\le p_i\le r/8$ and $i\ge\lfloor r/2\rfloor$, so~\eqref{eq:gap} applies, and the denominators are at least $1-\rho$.
Case (iii) is the same with $v$ inserted: for $j\le i$ use $(v-z_l/x_j)/(v-x_i/x_j)$, whose denominator is $v-1$ of modulus $\eta$ if $i=j$ and has modulus at least $1-\eta-\rho\ge(1-\rho)/2$ if $j<i$.
For $j>i$ use $(vx_j/x_i-z_l/x_i)/(vx_j/x_i-1)$, whose denominator has modulus at least $1-(1+\eta)\rho$.
In case (iv) use $(z_l/x_i-ux_r/x_i)/(1-ux_r/x_i)$ with $r-i\le r/8$, whose denominators are at least $\mu_U$ on both grids.
In every case the difference is at most $C'(s^r+\delta_r)\le C'e_r$.
\end{proof}

\subsection{The base and the Pad\'e pair}\label{su:base}

Write $\Delta_s^{0}=T_{\{1,\dots,s\}}(1)$, the Hankel determinant truncated to the first $s$ slots, and $\Delta_s^{0,(n)}$ when the shift matters.
By Lemma~\ref{le:trunc}(b), $\Delta_s^0\ne0$ for $s>\kappa$ whenever the first $s$ slots form a slot set, in particular for $s>\kappa$.
Put $Z^{(n)}_s=\Delta_s^{(n)}/\Delta_s^{0,(n)}=Z_{\{1,\dots,s\}}(1)$.

\begin{lemma}[The base]\label{le:base}
There are $s_0$ and $0<\varphi_1\le\varphi_2$ with $\varphi_1\le|Z_s^{(n)}|\le\varphi_2$ and $|Z_s^{(n)}-Z_s^{\circ(n)}|\le Ce_s$ for all $s\ge s_0$ and $n\ge0$.
On the exact grid $Z_s^{\circ(n)}=\prod_{0\le i,k<s}(1-cq^{i+k})^{-1}$.
\end{lemma}

\begin{proof}
The tail blocks of the exact grid are $w_i^\circ(x_i^\circ)^n=c^{i-1}$, so by Lemma~\ref{le:trunc}(a) its truncated determinant is
\[
\Delta_s^{\circ,0}=c^{s(s-1)/2}\prod_{0\le i<k<s}(q^k-q^i)^2 .
\]
With~\eqref{eq:cauchy} we get the product formula for $Z_s^{\circ(n)}$.
Since $|cq^{i+k}|\le|b|a^{i+k}$ and $|\log(1-z)|\le|z|/(1-|b|)$ for $|z|\le|b|$, its logarithm is at most $|b|/((1-|b|)(1-a)^2)$ in modulus.
So $|Z_s^{\circ(n)}|$ is bounded above and below by positive constants.
Lemmas~\ref{le:holecomp} and~\ref{le:multipliers}(i) give $|Z_s^{(n)}-Z_s^{\circ(n)}|\le Ce_s$, and $e_s\to0$.
\end{proof}

\begin{proposition}[The Pad\'e pair]\label{pr:pair}
There is $r_1$ such that for $r\ge r_1$ and every $n\ge0$ the following hold.
\begin{enumerate}
\item[(a)] $\Delta_r$, $\Delta_{r+1}$ and $\Delta_r[X]=\Delta_r^{(n+1)}$ are nonzero.
\item[(b)] The normalized pair of type $[n+r-1/r]$ exists and is unique, $\deg Q=r$, $P$ and $Q$ are coprime, and $QF-P$ vanishes to order exactly $n+2r$.
\item[(c)] $p(t)=\Delta_r[t-X]/\Delta_r$, $Q(z)=\Delta_r[1-zX]/\Delta_r$, $p(0)=(-1)^r\Delta_r[X]/\Delta_r\ne0$, and the reciprocal poles are the zeros of $p$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part (a) is Lemma~\ref{le:base} with $r_1=s_0$, and (b), (c) follow from Lemma~\ref{le:hankel} and Lemma~\ref{le:mero}.
\end{proof}

\subsection{Comparison at a fixed shift}\label{su:qualcomp}

The proof of Theorem~\ref{th:error} uses multipliers $1-zX$ and $1/(1-zX)$ whose ratios grow along the row, and~\eqref{eq:g5} then holds only with $T>1$.
For these we use a qualitative comparison at a fixed shift, in which the deleted slot, if any, recedes from the end.

\begin{lemma}[Comparison at a fixed shift]\label{le:qualcomp}
Fix the moment data and the shift $n$.
Let $Z_I(g)$ be formed along a sequence of data with $N\to\infty$, where either no slot is deleted or the deleted slot $j$ has $N-j\to\infty$.
Assume~\eqref{eq:g5} with fixed $C',T$.
Let $g^\circ$ be multipliers satisfying~\eqref{eq:g5} with the same $C',T$ on the exact grid with $|I|$ slots, no deletion and the same shift.
Assume that for all fixed $a'\ge0$ and $l\ge1$
\begin{equation}\label{eq:g6}
\frac{g(x_{N+l})}{g(x_{N-a'})}-\frac{g^\circ(q^{|I|+l-1})}{g^\circ(q^{|I|-a'-1})}\to0.
\end{equation}
Then $Z_I(g)-Z^\circ_{\{1,\dots,|I|\}}(g^\circ)\to0$.
The conclusion is uniform over auxiliary parameters if the bounds in~\eqref{eq:g5} are uniform, the fixed-offset convergence in~\eqref{eq:g6} is uniform, and $N-j\to\infty$ holds uniformly on the part of the family with deletions.
\end{lemma}

\begin{proof}
Order the tail rows and columns of $\mathcal X$ by $a(i)=0,1,\dots$ and those of the model matrix $\mathcal X^\circ$ of size $|I|$ likewise.
The tail entry of $\mathcal X$ is $\sum_l\tau_N(a,a',l)$, where $\tau_N(a,a',l)$ is the $l$-th term of~\eqref{eq:entry} with $a(i)=a$ and $a(k)=a'$.
The proof of Lemma~\ref{le:factor} bounds $|\tau_N|$ and $|\tau_N^\circ|$ by the summable majorant $C\gamma^{a+l}T^a\rho^{a(a+1)/2+a'(a'+1)/2}$.
For fixed $(a,a',l)$ eventually $i=N-a$ and $k=N-a'$.
Then $\omega_l/(w_ix_i^ng(x_i))$ is a product of $a+l$ consecutive weight ratios, $a+l$ consecutive node ratios to the power $n$, and $g(x_{N+l})/g(x_{N-a})$, so it differs from its model value by $o(1)$ by~\eqref{eq:g6}.
In $c_i(x_{N+l})$ the factors of the $a$ later slots tend to the model factors $(q^{a+l}-q^e)/(1-q^e)$.
The factors of earlier slots at distance $h$ deviate from one by at most $C\rho^h$ and tend to the model factors $(1-q^{a+l+h})/(1-q^h)$.
A deleted slot is at a distance tending to infinity, and Lemma~\ref{le:prod} applies with the factor one at its place.
So $\tau_N-\tau_N^\circ\to0$ for fixed indices, and dominated convergence gives convergence of the tail parts in $\|\cdot\|_\Sigma$.
The head entries of $\mathcal X$ tend to zero by Lemma~\ref{le:factor}, and the entries of $\mathcal X^\circ$ with $a$ or $a'$ at least the number of tail slots of $I$ have total tending to zero.
Hence $\|\mathcal X-\mathcal X^\circ\|_\Sigma\to0$, and Lemma~\ref{le:det} concludes.
\end{proof}
\section{Proof of the pole theorems}\label{se:proofmain}

We prove Theorems~\ref{th:main} and~\ref{th:signed} and Proposition~\ref{pr:positive}.
Throughout, $\eta$ is fixed by~\eqref{eq:eta}, $r\ge r_1$ as in Proposition~\ref{pr:pair}, and $r$ is so large that Lemmas~\ref{le:cardiff}--\ref{le:multipliers} apply.
We write $Z_n=Z_r^{(n)}$ for the base of Lemma~\ref{le:base}.
By Proposition~\ref{pr:pair}(c) and Lemma~\ref{le:trunc}(b), for $t$ off the nodes,
\begin{equation}\label{eq:pquot}
\frac{p(t)}{\pi_r(t)}=\frac{\Delta_r[t-X]}{\Delta_r^0\,\pi_r(t)}\cdot\frac{\Delta_r^0}{\Delta_r}=\frac{Z_{\{1,\dots,r\}}(t-X)}{Z_n}.
\end{equation}

\subsection{The scale at the end of the row}\label{su:scaleend}

\begin{lemma}\label{le:Dend}
Fix $d_1,n_1\ge0$.
For all large $r$, all $n\le n_1$ and all slots $j=r-d$ with $d\le d_1$,
\[
|D_{rj}-D^\circ_{rj}|\le Ce_r,\qquad\Bigl|\frac{D_{rj}}{L_d(c)}-1\Bigr|\le Ce_r,\qquad\Bigl|\frac{x_r}{x_j}-q^d\Bigr|\le Ce_r,
\]
and $|L_d(c)|$ is bounded below by a positive constant.
On the grids $x_i=Aq^{i-1}$, $w_i=Wb^{i-1}$ the first and third differences vanish, and $D_{rj}/L_d(c)=1+O(a^r)$.
\end{lemma}

\begin{proof}
We compare the factors in~\eqref{eq:Dfactor} with their values on the exact grid.
Since $j\ge r-d_1\ge\lfloor r/2\rfloor$, \eqref{eq:gap} gives $|w_{r+1}/w_j-b^{d+1}|\le C\delta_r$, $|t_*/x_j-q^{d+1}|\le C\delta_r$ and $|x_r/x_j-q^d|\le C\delta_r$.
As $n\le n_1$, also $|(t_*/x_j)^n-q^{(d+1)n}|\le C\delta_r$.
The factor $U_+$ is a product of at most $3d_1$ factors whose arguments are ratios of nodes with gaps at most $d_1+1$, with denominators of modulus at least $1-\rho$, so $|U_+-U_+^\circ|\le C\delta_r$.
The factor $U_-$ is the product of the earlier factors $(1-t_*/x_i)/(1-x_j/x_i)$, $i<j$.
The argument for $\mathcal E$ in the proof of Lemma~\ref{le:cardiff}, with $z_l$ replaced by $t_*$ and $i$ replaced by $j$, gives $|U_--U_-^\circ|\le Ce_r$.
All factors are bounded on both grids, so $|D_{rj}-D^\circ_{rj}|\le Ce_r$.
For $d\le d_1$ and $n\le n_1$,
\[
|L_d(c)|\ge\frac{|b|^{d_1+1}a^{(d_1+1)(n_1+d_1)}(1-a)}{(-a;a)_\infty^2}>0 ,
\]
and $D^\circ_{rj}=B_{r,j}L_d(c)$ with $|B_{r,j}-1|\le Ca^{j}\le Ca^{r-d_1}$ by Lemma~\ref{le:Dfactor}(b) and~\eqref{eq:prodineq}.
This gives the second estimate.
On the grids $x_i=Aq^{i-1}$, $w_i=Wb^{i-1}$ every factor of~\eqref{eq:Dfactor} has its value on the exact grid, since only ratios of nodes and of weights occur.
\end{proof}

\subsection{Isolated slots}\label{su:isolated}

Let $j\le r$ be a simple slot, $d=r-j$, and put
\[
G(v)=\frac{p(x_jv)}{x_j\prod_{i\le r,\,i\ne j}(x_jv-x_i)} .
\]
By Lemma~\ref{le:nodes}(b) and~\eqref{eq:eta}, $|x_jv-x_i|\ge\frac{c_1}2\max(|x_i|,|x_j|)$ for $|v-1|\le\eta$ and $i\ne j$.
So $G$ is holomorphic on a neighborhood of $\overline B=\{|v-1|\le\eta\}$, and its zeros there are the points $y/x_j$ for the zeros $y$ of $p$, with multiplicities.
Let $G^\circ$ be the same function for the exact grid.

\begin{lemma}\label{le:Gident}
For $|v-1|=\eta$,
\[
G(v)=(v-1)\frac{Z_{\{1,\dots,r\}}(x_jv-X)}{Z_n},\qquad
\frac{G(1)}{D_{rj}}=\frac{Z_{\{1,\dots,r+1\}\setminus\{j\}}(x_j-X)}{Z_n},
\]
and the same identities hold on the exact grid.
Moreover $G^\circ=-\mathcal S_r/(cq^r;q)_r$, with $\mathcal S_r$ as in~\eqref{eq:Sr}.
\end{lemma}

\begin{proof}
The first identity is~\eqref{eq:pquot} with $t=x_jv$, since $\pi_r(x_jv)=(x_jv-x_j)\prod_{i\ne j}(x_jv-x_i)$.
For the second, let $I=\{1,\dots,r+1\}\setminus\{j\}$ and $g=x_j-X$.
Since $g(x_j)=0$, $\mathcal A_I(g)=\Delta_r[x_j-X]=\Delta_rp(x_j)$.
By Lemma~\ref{le:trunc}(b) and (d),
\[
\mathcal T_I(g)=T_I(1)\prod_{i\in I}(x_j-x_i)=\frac{T_{\{1,\dots,r+1\}}(1)}{w_jx_j^n\prod_{i\in I}(x_j-x_i)}=\frac{\Delta^0_{r+1}}{w_jx_j^n(x_j-t_*)\pi_r'(x_j)} ,
\]
and Lemma~\ref{le:trunc}(d) for the slot $r+1$ gives $\Delta^0_{r+1}=\Delta^0_rh^0$.
Hence
\[
p(x_j)=\frac{Z_I(g)\,\mathcal T_I(g)}{\Delta_r}=\frac{Z_I(g)}{Z_n}\cdot\frac{h^0}{w_jx_j^n(x_j-t_*)\pi_r'(x_j)},
\]
and $G(1)=p(x_j)/(x_j\pi_r'(x_j))=D_{rj}Z_I(g)/Z_n$.
On the exact grid all determinants are nonzero for every $r$, so the same computation applies.
Finally~\eqref{eq:Ptopi} with $u=q^{-d}v$ and $t=x_j^\circ v$ gives $\mathcal S_r(v)=(1-v)(cq^r;q)_r\,p^\circ(t)/\pi_r^\circ(t)$, while $G^\circ(v)=(v-1)p^\circ(t)/\pi_r^\circ(t)$.
\end{proof}

\begin{proposition}\label{pr:isolated}
There are $M\ge M_0$, $r_2$ and $C$ such that for $r\ge r_2$, $n\ge0$ and every simple slot $j\le r$ with $d+n\ge M$ the following hold.
The polynomial $p$ has exactly one zero $y_j$ in $|t/x_j-1|<\eta$, it is simple, $|y_j/x_j-1|\le\eta/8$, and
\[
\Bigl|\frac{1-y_j/x_j}{D_{rj}}-\frac{1-z_r}{D^\circ_{rj}}\Bigr|\le Ce_r ,
\]
where $x_j^\circ z_r$ is the zero of $p^\circ$ in Proposition~\ref{pr:modeldisp}(d).
\end{proposition}

\begin{proof}
By Lemma~\ref{le:base}, $|Z_n|,|Z_n^\circ|\ge\varphi_1$.
By Lemma~\ref{le:factor} with $T=1$ the numerators in Lemma~\ref{le:Gident} are bounded by $e^{C_5}$ on both grids.
Lemmas~\ref{le:holecomp} and~\ref{le:multipliers}, cases (i) and (iii), give $|G-G^\circ|\le Ce_r$ on $|v-1|=\eta$, and cases (i) and (ii) give
\begin{equation}\label{eq:centercomp}
\Bigl|\frac{G(1)}{D_{rj}}-\frac{G^\circ(1)}{D^\circ_{rj}}\Bigr|\le Ce_r .
\end{equation}
Both $G$ and $G^\circ$ are holomorphic on a neighborhood of $\overline B$, so the maximum principle gives $|G-G^\circ|\le Ce_r$ on $\overline B$.
By Lemma~\ref{le:Gident} and Proposition~\ref{pr:modeldisp}(a), and since $|(cq^r;q)_r^{-1}-1|\le Ca^r$, we have $|G^\circ-(v-1)|\le C(a^{d+n}+a^r)$ on $\overline B$.
Hence $|G-(v-1)|\le C(a^{d+n}+e_r)$ on $\overline B$.
Choose $M\ge M_0$ and $r_2$ so that this bound and $2/\eta$ times it are at most $\min(1/4,\eta/8)$ when $d+n\ge M$ and $r\ge r_2$.
Then Rouch\'e's theorem on $|v-1|=\eta$ gives exactly one zero $v_*=y_j/x_j$ of $G$ in $|v-1|<\eta$, it is simple, and $|v_*-1|=|G(v_*)-(v_*-1)|\le\eta/8$.
By Cauchy's estimates $|G'-1|\le1/4$, $|G^{\circ\prime}-1|\le1/4$, $|G''|\le C$ and $|G'-G^{\circ\prime}|\le Ce_r$ on $\overline B_{1/2}$.

Apply Lemma~\ref{le:chord} with $\sigma=1$, $f=G$ and $g=G^\circ$, whose zeros in $\overline B$ are $v_*$ and $z_r$.
Then $|v_*-z_r|\le Ce_r$, $|I(G,v_*)-I(G^\circ,z_r)|\le Ce_r$, both averages have modulus at least $3/4$, and
\[
\frac{1-v_*}{D_{rj}}=\frac{G(1)/D_{rj}}{I(G,v_*)},\qquad\frac{1-z_r}{D^\circ_{rj}}=\frac{G^\circ(1)/D^\circ_{rj}}{I(G^\circ,z_r)}.
\]
The numerators differ by at most $Ce_r$ by~\eqref{eq:centercomp}, and they are bounded by $e^{C_5}/\varphi_1$.
This gives the claim.
\end{proof}

The point of Proposition~\ref{pr:isolated} is that the center value $G(1)$ is compared only after division by $D_{rj}$, which may be far smaller than $e_r$.
A comparison of $G(1)$ itself, or of the zeros alone, would give an absolute error $O(e_r)$ and no information about $1-y_j/x_j$ when $|D_{rj}|\ll e_r$.

\subsection{The scaled plane}\label{su:compact}

\begin{proposition}\label{pr:compact}
For every $U>0$ there are $C_U$ and $r_U$ with $|\mathcal P_r(u)-E_c(u)|\le C_Ue_r$ for $|u|\le U$, $r\ge r_U$ and $n\ge0$.
\end{proposition}

\begin{proof}
Let $U'=a^{-h_0-1/2}$ with $h_0\ge0$ so large that $U'\ge U$.
Then $U'\ne a^{-h}$ for all integers $h$.
By Proposition~\ref{pr:pair}(c), $\mathcal P_r(u)=\Delta_r[X-x_ru]/\Delta_r[X]$.
With $I=\{1,\dots,r\}$ and $g=X-x_ru$, Lemma~\ref{le:trunc}(b) gives $\mathcal T_I(g)=\Delta_r^0\prod_{i\le r}(x_i-x_ru)$ and $\Delta_r^{0,(n+1)}=\Delta_r^0\prod_{i\le r}x_i$.
Hence
\begin{equation}\label{eq:edgeid}
\mathcal P_r(u)=\Pi_r(u)\,\frac{Z_I(X-x_ru)}{Z^{(n+1)}_r},\qquad\Pi_r(u)=\prod_{i\le r}\Bigl(1-u\frac{x_r}{x_i}\Bigr),
\end{equation}
where $Z_I$ is formed at shift $n$.
On the exact grid $\Pi_r^\circ(u)=(u;q)_r$.
For $|u|\le U'$ the factors of $\Pi_r$ and $(u;q)_r$ are at most $1+C_0U'\rho^{r-i}$, so all partial products are at most $\exp(C_0U'/(1-\rho))$.
For $i\ge\lfloor r/2\rfloor$, \eqref{eq:gap} gives $|x_r/x_i-q^{r-i}|\le(r-i)\rho^{r-i-1}\delta_r$.
For $i<\lfloor r/2\rfloor$ both $|x_r/x_i|$ and $a^{r-i}$ are at most $C_0\rho^{r/2}$.
By telescoping, $|\Pi_r(u)-(u;q)_r|\le C_U(\delta_r+r\rho^{r/2})\le C_Ue_r$.
On $|u|=U'$, Lemmas~\ref{le:holecomp} and~\ref{le:multipliers}, cases (iv) and (i) at shift $n+1$, give $|Z_I(X-x_ru)-Z_I^\circ(X-x_r^\circ u)|\le C_Ue_r$ and $|Z_r^{(n+1)}-Z_r^{\circ(n+1)}|\le Ce_r$.
The bases are at least $\varphi_1$ and the numerators are bounded.
So $|\mathcal P_r-\mathcal P_r^\circ|\le C_Ue_r$ on $|u|=U'$, hence on $|u|\le U'$ by the maximum principle.
Lemma~\ref{le:modelEc} and $a^r\le e_r$ conclude.
\end{proof}

\subsection{Head clusters}\label{su:heads}

\begin{proposition}\label{pr:heads}
Let $\xi$ be a head node with $m_\xi\ge2$.
There are $C$ and $r_3$ such that for $r\ge r_3$ and every $n\ge0$ exactly $m_\xi$ zeros of $p$ satisfy $|t-\xi|\le C\exp(-c_0r^2/(2m_\xi))$, and no other zero of $p$ lies in the disk $B_\xi=\{|t-\xi|\le\varrho_\xi\}$, where $\varrho_\xi=\frac12\min\bigl(\min_{\xi'\ne\xi}|\xi-\xi'|,\ \xi_0-(1+\eta)t_0,\ \eta\xi_0\bigr)$.
\end{proposition}

\begin{proof}
The closed disk $B_\xi$ contains no other node and not $0$, and it is disjoint from the disks $|t/x_i-1|\le\eta$ of all other slots.
Let $I=\{1,\dots,r\}$ and $g_t(X)=t-X$ for $t\in B_\xi$, and let $\mathcal X(t)$ be the correction matrix of $Z_I(g_t)$.
Let $\mathcal X'(t)$ be $\mathcal X(t)$ with its head rows replaced by zero, and put $V(t)=\det(I+\mathcal X'(t))/Z_n$.

\emph{$V$ is holomorphic on a neighborhood of $B_\xi$.}
By~\eqref{eq:entry}, every entry of a tail row of $\mathcal X(t)$ depends on $t$ only through the factors $(t-z_l)/(t-x_i)$ with $x_i$ a tail node, and the series over $l$ converge uniformly for $t$ near $B_\xi$, since $|t-x_i|$ is bounded below there.

\emph{Comparison on the boundary.}
For $t\in\partial B_\xi$ condition~\eqref{eq:g5} holds with $T=1$ and a constant independent of $t$, since $g_t$ has its zero at distance at least $\varrho_\xi$ from every head node.
By Lemma~\ref{le:factor} the head rows of $\mathcal X(t)$ have total at most $Ce^{-c_0r^2/2}$, and Lemma~\ref{le:det} together with~\eqref{eq:pquot} gives
\[
\Bigl|\frac{p(t)}{\pi_r(t)}-V(t)\Bigr|\le Ce^{-c_0r^2/2}\qquad(t\in\partial B_\xi).
\]

\emph{$V$ is close to one.}
Let $\mathcal X'_1$ be the correction matrix of $Z_I(1)=Z_n$ with its head rows replaced by zero.
In a tail row $i$ the $l$-th terms of $\mathcal X'(t)$ and $\mathcal X'_1$ differ by the factor $(t-z_l)/(t-x_i)-1=(x_i-z_l)/(t-x_i)$, of modulus at most $C|x_i|$.
For $p_i\le r/8$ this is at most $C\rho^{3r/4}$, and the rows with $p_i>r/8$ have total $O(e^{-c_2r^2})$ by~\eqref{eq:entrybound}.
So $\|\mathcal X'(t)-\mathcal X'_1\|_\Sigma\le C\rho^{3r/4}$, and $|\det(I+\mathcal X'_1)-Z_n|\le Ce^{-c_0r^2/2}$.
Hence $|V-1|\le\epsilon_r\to0$ on $\partial B_\xi$, and by the maximum principle on $B_\xi$.

\emph{Rouch\'e.}
The function $\Psi(t)=p(t)/\prod_{i\le r,\,x_i\ne\xi}(t-x_i)$ is holomorphic on a neighborhood of $B_\xi$, with the zeros of $p$ in $B_\xi$.
On $\partial B_\xi$ we have $\Psi(t)=(t-\xi)^{m_\xi}p(t)/\pi_r(t)$, so $|\Psi-(t-\xi)^{m_\xi}V|\le Ce^{-c_0r^2/2}$ there, and by the maximum principle on $B_\xi$.
Let $\varrho_r=C_6\exp(-c_0r^2/(2m_\xi))$ with $C_6^{m_\xi}>4C$.
On $|t-\xi|=\varrho_r$ and on $\partial B_\xi$ we have $|(t-\xi)^{m_\xi}V(t)|\ge|t-\xi|^{m_\xi}/2>Ce^{-c_0r^2/2}$ for large $r$.
Rouch\'e's theorem on both circles shows that $\Psi$ has exactly $m_\xi$ zeros in $|t-\xi|<\varrho_r$ and exactly $m_\xi$ zeros in $B_\xi$.
\end{proof}

\subsection{Proof of Theorem~\ref{th:main}}\label{su:proofmain}

Let $J_0$ be as in Lemma~\ref{le:core} and fix $J_*=\max(M,J_0)$, with $M$ from Proposition~\ref{pr:isolated}.
Put $\kappa_0=c_0/2$.

Part (a) is Proposition~\ref{pr:pair}, and part (b) is Proposition~\ref{pr:compact}.
Part (c) follows from Propositions~\ref{pr:isolated} and~\ref{pr:modeldisp}(c),(d), since $a^r\le e_r$.
Part (d) is Proposition~\ref{pr:heads}.

\emph{Disjointness.}
The disks $|t/x_i-1|<\eta$ about distinct simple slots are pairwise disjoint.
For two tail slots $i<k$ this follows from $(1+\eta)\rho<1-\eta$.
For two head nodes it follows from $|\xi-\xi'|\ge c_1\max(|\xi|,|\xi'|)$ and $\eta\le c_1/4$.
Tail disks lie in $|t|\le(1+\eta)t_0$ and head disks in $|t|\ge(1-\eta)\xi_0$, and $(1+\eta)t_0<(1-\eta)\xi_0$ by~\eqref{eq:eta}.
The disks $B_\xi$ of Proposition~\ref{pr:heads} are disjoint from all of them.

(e) If $n\ge M$, every simple slot $j\le r$ has $d+n\ge M$.
So (c) gives one zero in each of the disjoint disks of the simple slots, and (d) gives $m_\xi$ zeros in each $B_\xi$.
These are $r$ zeros, the degree of $p$.

(f) Let $n<M$.
By Lemma~\ref{le:core} with $J=J_*\ge J_0$, $E_c$ has exactly $J_*$ zeros in $|u|<R_{J_*}$ and $|E_c|\ge\mu_{J_*}$ on $|u|=R_{J_*}$.
By (b), $|\mathcal P_r-E_c|<\mu_{J_*}$ on $|u|=R_{J_*}$ for large $r$, so $p$ has exactly $J_*$ zeros in $|t|<|x_r|R_{J_*}$.
For $\kappa<j\le r-J_*$ the points of the disk $|t/x_j-1|<\eta$ have modulus at least $(1-\eta)|x_{r-J_*}|$.
Since $|x_{r-J_*}/x_r|\to a^{-J_*}$ and $1-\eta>\sqrt a$, this exceeds $|x_r|R_{J_*}$ for large $r$.
The head disks and the disks $B_\xi$ are fixed and also lie outside.
These exterior disks contain $r-J_*$ zeros by (c) and (d), so all zeros are accounted for.
For the finitely many values $c=bq^n$, $n<M$, and the finitely many zeros $u$ of $E_c$ in $|u|<R_{J_*}$, choose disjoint closed disks $|w-u|\le\varrho_*$ inside $|w|<R_{J_*}$ and write $E_c(w)=(w-u)^hV_u(w)$ with $|V_u|\ge c_*>0$ on them.
On $|w-u|=C_7e_r^{1/h}$ we have $|E_c(w)|\ge c_*C_7^he_r>C_{R_{J_*}}e_r\ge|\mathcal P_r(w)-E_c(w)|$ if $c_*C_7^h>C_{R_{J_*}}$, and Rouch\'e's theorem gives exactly $h$ zeros of $\mathcal P_r$ in $|w-u|<C_7e_r^{1/h}$.

(g) Let $n<M$ and $r-J_*<j\le r$ with $d+n\ge M$.
By Proposition~\ref{pr:isolated} and Proposition~\ref{pr:modeldisp}(d),
\[
1-\frac{y_j}{x_j}=D_{rj}\Bigl(\frac{1-z_r}{D^\circ_{rj}}+O(e_r)\Bigr)=1-z_r+O(e_r),
\]
since $D_{rj}=D_{rj}^\circ+O(e_r)$ is bounded by Lemma~\ref{le:Dend}.
Also $z_r=q^du_d+O(a^r)$ by Proposition~\ref{pr:modeldisp}, and $x_j/x_r=q^{-d}+O(e_r)$.
So $y_j/x_r=u_d+O(e_r)$, and $y_j$ is the zero of $p$ given by (f) near $x_ru_d$, the zero $u_d$ being simple.
Now let a simple zero $u$ be matched with the slot $j=r-d$, and let $y$ be the zero of $p$ with $|y/x_r-u|\le C_7e_r$.
By Lemma~\ref{le:Dend} with $d_1=J_*$ and $n_1=M$,
\[
1-\frac{y}{x_j}=1-\frac{y}{x_r}\cdot\frac{x_r}{x_j}=1-q^du+O(e_r)=L_d(c)K_d(c;u)+O(e_r),
\]
and $D_{rj}=L_d(c)(1+O(e_r))$ with $|L_d(c)|$ bounded below.
Since $|K_d(c;u)|$ is bounded for $|u|<R_{J_*}$, dividing gives (g).

\emph{The grids $x_i=Aq^{i-1}$, $w_i=Wb^{i-1}$.}
For these grids $F(z)=WF^\circ(Az)$, so $[n+r-1/r]_F(z)=W[n+r-1/r]_{F^\circ}(Az)$ by uniqueness of the normalized pair.
Hence $y=Ay^\circ$, $\mathcal P_r=\mathcal P_r^\circ$ and $y/x_j=y^\circ/x_j^\circ$.
Also $D_{rj}=D^\circ_{rj}$, since numerator and denominator of~\eqref{eq:Drj} are both homogeneous of degree one in $W$ and of degree $n+2r$ in $A$.
So it suffices to treat the exact grid.
There every comparison of Section~\ref{se:hole} is an identity, and the proof above runs with Proposition~\ref{pr:modeldisp}, Lemma~\ref{le:modelEc} and Lemma~\ref{le:Dend} as its only sources of error.
These errors are $O(a^r)$.
\qed

\subsection{Signed grids}\label{su:proofsigned}

\begin{proof}[Proof of Theorem~\ref{th:signed}]
Here $c=bq^n$ is real with $|c|\le|b|\le a$ and $c\ne0$.
Part (a) is Lemma~\ref{le:signed}(b),(c).

(b) Since $1-\eta>\sqrt a$ and $1+\eta<1/\sqrt a$, the disk $|q^du-1|<\eta$ lies in $\Omega_d$.
So for $d+n\ge M$ the zero of Theorem~\ref{th:main}(c) is the zero $u_d$ of $\Omega_d$.
Choose $M'\ge M$ with $Ca^{M'}\le1/2$ in Theorem~\ref{th:main}(c).
Then $|K_d(c;u_d)|\ge1/2$ for $d+n\ge M'$.
The remaining pairs $(d,n)$ are finitely many, and for each of them $K_d(c;u_d)\ne0$, because $u_d\ne q^{-d}$.
So the infimum is positive.

(c) Let $k_*=\inf|K_d(c;u_d)|>0$.
If $d+n\ge M$, Theorem~\ref{th:main}(c) gives $1-y_j/x_j=D_{rj}(K_d+O(e_r))=D_{rj}K_d(1+O(e_r/k_*))$.
If $d+n<M$, then $n<M$ and $d<M\le J_*$.
By Lemma~\ref{le:signed}(b) the zeros of $E_c$ in $|u|<R_{J_*}$ are $u_0,\dots,u_{J_*-1}$, all simple, one in each $\Omega_d$.
By Theorem~\ref{th:main}(g) the isolated zeros $y_j$ with $r-J_*<j\le r$ correspond to $u_d$ with $d=r-j$, so we may match $u_d$ with the slot $r-d$ for every $d<J_*$.
Theorem~\ref{th:main}(g) then gives the formula for the zero $y_j$ with $|y_j/x_r-u_d|\le Ce_r$.
These zeros lie in disjoint neighborhoods of the points $x_ru_d$, which are disjoint from the disks of the slots $j\le r-J_*$.
\end{proof}

\subsection{The positive half grid and positive data}\label{su:positive}

\begin{proof}[Proof of Proposition~\ref{pr:positive}]
Here $q=1/2$ and $c=2^{-n-1}\in(0,1/2]$.
By Lemma~\ref{le:Ec}(c) with $u=1$, and since $E_0(1)=0$,
\[
(c;q)_\infty E_c(1)=\sum_{l\ge1}t_l,\qquad t_l=\frac{(-c)^lq^{l(l-1)/2}(q^l;q)_\infty}{(q;q)_l}.
\]
The terms alternate in sign and $|t_{l+1}/t_l|=cq^l/((1-q^{l+1})(1-q^l))\le2/3$.
So the sum has the sign of $t_1=-c(q;q)_\infty/(1-q)<0$, and $(c;q)_\infty>0$.
Hence $E_c(1)<0<E_c(0)$.
By Proposition~\ref{pr:poslabels}(a) below all zeros of $E_c$ are positive and simple, so its zero $u_0$ of least modulus lies in $(0,1)$.
Choose $\varepsilon>0$ with no other zero of $E_c$ in $|u|\le u_0+\varepsilon$.
By Theorem~\ref{th:main}(b) and Hurwitz's theorem, for large $r$ the polynomial $\mathcal P_r$ has exactly one zero in $|u|\le u_0+\varepsilon$, and it tends to $u_0$.
This zero is $y/x_r$ for the reciprocal pole $y$ of least modulus.
If reciprocal poles $y_r$ had $y_r/x_r\to1$, then $E_c(1)=\lim\mathcal P_r(y_r/x_r)=0$ by Theorem~\ref{th:main}(b), a contradiction.
\end{proof}

For positive data the labels of Theorem~\ref{th:main} agree with the order of the zeros.

\begin{proposition}[Positive data]\label{pr:poslabels}
Let $0<q<1$ and $0<b<1$.
\begin{enumerate}
\item[(a)] For $0<c<1$ the zeros of $E_c$ are positive and simple, and there are infinitely many.
\item[(b)] There is $M_1\ge M$ such that for $d+n\ge M_1$ the zero $u_d$ of Theorem~\ref{th:main}(c) is the $(d+1)$-st smallest zero of $E_c$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Write $c=q^{\nu+1}$ with $\nu>-1$.
In the notation of~\cite{KoelinkSwarttouw}, with their base equal to $q^{1/2}$, the Hahn--Exton function satisfies $x^{-\nu}J_\nu(x;q)=\mathrm{const}\cdot E_c(qx^2)$, with a nonzero constant.
By~\cite[Corollary~3.2, Lemma~3.3 and Theorem~3.4]{KoelinkSwarttouw} its zeros are real, the nonzero ones are simple, and there are infinitely many positive ones.
Since $E_c(0)=1$, every zero of $E_c$ is $u=qx^2$ with $x$ a nonzero real zero, so $u>0$.
A simple zero $x\ne0$ of the even function $x\mapsto E_c(qx^2)$ gives a simple zero of $E_c$.

(b) Let $J_0$ and $c_A$ be as in Lemma~\ref{le:core}, and choose $n_0$ with $bq^{n_0}\le c_A$.
Put $M_1=\max(M,J_0+n_0)$.
If $d+n\ge M_1$, then $d\ge J_0$ or $n\ge n_0$.
In both cases Lemma~\ref{le:core} gives exactly $d$ zeros of $E_c$ in $|u|<R_d$ (no condition for $d=0$) and exactly $d+1$ zeros in $|u|<R_{d+1}$.
The disk $|q^du-1|<\eta$ lies between these circles, since $1-\eta>\sqrt q$ and $1+\eta<1/\sqrt q$.
By (a) the zeros are positive, so $u_d$ is the $(d+1)$-st smallest.
\end{proof}

\subsection{Multiple and lattice zeros of the profile}\label{su:multlattice}

At the end of the row Theorem~\ref{th:main}(f) gives a cluster of $h$ poles of radius $O(e_r^{1/h})$ about a zero of order $h$ of $E_c$, and Theorem~\ref{th:main}(g) gives an individual formula at a simple zero.
Both kinds of exceptional zeros occur: Proposition~\ref{pr:doublezero} gives a double zero for real data, and Proposition~\ref{pr:latticeexample} gives a simple zero at a lattice point, where the profile $K_d(c;q^{-d})$ vanishes and Theorem~\ref{th:main}(g) only gives $O(e_r)$.
This subsection describes the poles in both cases.
On the exact grid the first-order term of Lemma~\ref{le:firstorder} splits a cluster at the exact rate $a^{r/h}$, with a coefficient that never vanishes.
On general grids the cluster is described by computable finite jets of the scaled denominator, and the displacement at a lattice zero is given in the units $D_{rj}$ of Theorem~\ref{th:main}.

Throughout, $n\ge0$ is fixed, $c=bq^n$, and $c\ne0$ since $b\ne0$.
For a zero $u_0$ of $E_c$ of order $h\ge1$ we put $A=E_c^{[h]}(u_0)\ne0$ and fix $\varrho\in(0,1)$ such that $u_0$ is the only zero of $E_c$ in $|u-u_0|\le2\varrho$.

\begin{proposition}[Splitting of a cluster]\label{pr:splitting}
Let $u_0$ be a zero of $E_c$ of order $h\ge1$.
\begin{enumerate}
\item[(a)] $E_c(qu_0)\ne0$, so the number
\[
Z=-\frac{2cE_c(qu_0)}{(1-q)A}
\]
is nonzero.
\item[(b)] On the exact grid, let $\tau_r$ be any number with $\tau_r^h=q^r$, and let $\zeta_1,\dots,\zeta_h$ be the $h$ distinct roots of $\zeta^h=Z$.
For large $r$ the polynomial $\mathcal P_r^\circ$ has exactly $h$ zeros in $|u-u_0|<\varrho$, they are simple, and they can be numbered so that
\[
u_{r,i}=u_0+\tau_r\zeta_i+O(|\tau_r|^2)\qquad(1\le i\le h).
\]
\item[(c)] In the setting of Theorem~\ref{th:main}, let $|w_r-u_0|\le C'e_r$, and put $f_r=\mathcal P_r$, $a_{rk}=f_r^{[k]}(w_r)$ and $R=\max_{k<h}|a_{rk}/A|^{1/(h-k)}$.
Then $R\le Ce_r^{1/h}$, and for large $r$ the following hold.
If $R=0$, then $w_r$ is a zero of $f_r$ of order exactly $h$, and $f_r$ has no other zero in $|u-u_0|<\varrho$.
If $R>0$, let $z_1,\dots,z_h$ be the roots, with multiplicity, of
\[
m_r(z)=z^h+\sum_{k<h}\frac{a_{rk}R^{k-h}}A\,z^k .
\]
Then $|z_i|<2$ for all $i$, $\max_i|z_i|\ge\delta_h$ for a number $\delta_h>0$ depending only on $h$, and the $h$ zeros of $f_r$ in $|u-u_0|<\varrho$ can be numbered as
\[
w_r+Rz_i+O\bigl(R(e_r+R)^{1/h}\bigr)\qquad(1\le i\le h).
\]
In particular their largest distance from $w_r$ lies between $R/C$ and $CR$.
\end{enumerate}
\end{proposition}

The zeros of $\mathcal P_r$ are the points $y/x_r$ for the reciprocal poles $y$, by Theorem~\ref{th:main}(a).
So (b) shows that on the exact grid the cluster radius $O(a^{r/h})$ of Theorem~\ref{th:main}(f) is attained, and that the $h$ poles of a cluster are the vertices of a regular $h$-gon up to $O(a^{2r/h})$.
Part (c) needs no information on the rate of the data: the jets $a_{rk}$ are finite quantities of the row, and they determine the cluster with an error smaller than its radius, even when the first-order coefficient of (b) is cancelled by the drift of the data.
The case $h=1$ of (b) is used for lattice zeros below.

\begin{proof}
(a) Suppose $E_c(u_0)=E_c(qu_0)=0$.
Since $c\ne0$, \eqref{eq:qshift} at the point $qu_0$ gives $cE_c(q^2u_0)=(q+c-qu_0)E_c(qu_0)-qE_c(u_0)=0$, so $E_c(q^2u_0)=0$.
By induction $E_c(q^ku_0)=0$ for every $k\ge0$.
Letting $k\to\infty$ gives $E_c(0)=0$, contrary to $E_c(0)=1$.
Hence $E_c(qu_0)\ne0$.

(b) By Lemma~\ref{le:modelEc}, $\mathcal P_r^\circ\to E_c$ uniformly on $|u-u_0|\le\varrho$, so by Rouch\'e's theorem $\mathcal P_r^\circ$ has exactly $h$ zeros in $|u-u_0|<\varrho$ for large $r$.
Put $Z_0=2|Z|^{1/h}+1$ and $u=u_0+\tau_rz$ with $|z|\le Z_0$.
Taylor's formula gives $E_c(u)=A\tau_r^hz^h+O(|\tau_r|^{h+1})$, and~\eqref{eq:calE} gives $\mathcal E_c(u)=-2cE_c(qu_0)+O(|\tau_r|)$.
Since $|\tau_r|^h=a^r$, Lemma~\ref{le:firstorder} gives, uniformly for $|z|\le Z_0$,
\[
\frac{\mathcal P_r^\circ(u_0+\tau_rz)}{A\tau_r^h}=z^h+\frac{2cE_c(qu_0)}{(1-q)A}+O(|\tau_r|)+O\Bigl(\frac{a^{2r}}{a^r}\Bigr)=z^h-Z+O(|\tau_r|).
\]
The roots $\zeta_i$ are simple, and $|\zeta_i|=|Z|^{1/h}<Z_0/2$.
On $|z|=Z_0$ we have $|z^h-Z|\ge Z_0^h-|Z|\ge1$, so for large $r$ the left side has exactly $h$ zeros in $|z|<Z_0$.
These are all the zeros of $\mathcal P_r^\circ$ in $|u-u_0|<\varrho$, since the disk $|u-u_0|<|\tau_r|Z_0$ lies in $|u-u_0|<\varrho$ for large $r$.
Let $\varsigma>0$ be half the least distance between two roots $\zeta_i$, and let $K\ge1$.
On the circle $|z-\zeta_i|=K|\tau_r|$ we have $|z^h-Z|=\prod_k|z-\zeta_k|\ge K|\tau_r|\varsigma^{h-1}$ for large $r$.
If $K$ is so large that this exceeds the remainder $O(|\tau_r|)$, Rouch\'e's theorem gives exactly one zero in each disk $|z-\zeta_i|<K|\tau_r|$.
These $h$ zeros are simple and they are all.
In the variable $u$ they are $u_0+\tau_r\zeta_i+O(|\tau_r|^2)$.

(c) By Proposition~\ref{pr:compact}, $|f_r-E_c|\le Ce_r$ on $|u-u_0|\le2\varrho$.
For large $r$ the disk $|u-w_r|\le\varrho$ lies in $|u-u_0|\le2\varrho$, and $f_r$ has exactly $h$ zeros in $|u-u_0|<\varrho$ by Rouch\'e's theorem, since $E_c$ has a positive minimum modulus on $|u-u_0|=\varrho$.
Cauchy's estimates on $|u-w_r|=\varrho$ give $|a_{rk}-E_c^{[k]}(w_r)|\le Ce_r\varrho^{-k}$ and $|a_{rk}|\le C\varrho^{-k}$ for all $k$.
Since $E_c^{[k]}(u_0)=0$ for $k<h$ and $|w_r-u_0|\le C'e_r$, we get $|a_{rk}|\le Ce_r$ for $k<h$ and $a_{rh}=A+O(e_r)$.
Hence $|a_{rk}/A|^{1/(h-k)}\le(Ce_r)^{1/(h-k)}\le Ce_r^{1/h}$ for $k<h$, and $R\le Ce_r^{1/h}$.

If $R=0$, then $a_{rk}=0$ for $k<h$ and $a_{rh}\ne0$ for large $r$, so $w_r$ is a zero of order exactly $h$.
It accounts for all $h$ zeros in $|u-u_0|<\varrho$.

Let $R>0$ and put $g(z)=f_r(w_r+Rz)/(AR^h)=\sum_ka_{rk}R^{k-h}A^{-1}z^k$.
For $k<h$ the coefficients are those of $m_r$, they have modulus at most one, and at least one of them has modulus one, by the definition of $R$.
The coefficient of $z^h$ is $a_{rh}/A=1+O(e_r)$.
For $|z|\le4$ and $4R\le\varrho/2$ the terms with $k>h$ have sum at most
\[
\frac{C4^h}{|A|\varrho^h}\sum_{k>h}\Bigl(\frac{4R}\varrho\Bigr)^{k-h}\le CR .
\]
Hence $\varepsilon_r=\sup_{|z|\le4}|g-m_r|\le C(e_r+R)$.

If $|z|\ge2$, then $|\sum_{k<h}c_kz^k|\le\sum_{k<h}|z|^k<|z|^h$ for coefficients $|c_k|\le1$, so every root of $m_r$ has modulus less than $2$.
The coefficient of $z^k$ in $m_r$ is $\pm$ the elementary symmetric function of degree $h-k$ of the roots, which has modulus at most $\binom hk\max_i|z_i|^{h-k}$.
One of these coefficients with $k<h$ has modulus one, so $\max_i|z_i|\ge\delta_h=\min_{k<h}\binom hk^{-1/(h-k)}$.

If $\varepsilon_r=0$, the roots coincide and the claim follows directly.
Otherwise choose $s\in[s_0,2s_0]$ with $s_0=(2\varepsilon_r)^{1/h}$ such that no two of the circles $|z-z_i|=s$ are tangent.
This excludes finitely many values.
Let $\mathcal U$ be the union of the closed disks $|z-z_i|\le s$.
For large $r$ it lies in $|z|<3$.
At every point of $|z|\le4$ outside the interior of $\mathcal U$ we have $|m_r(z)|=\prod_i|z-z_i|\ge s^h\ge2\varepsilon_r>|g(z)-m_r(z)|$.
So $g$ has no zero in $|z|\le4$ outside $\mathcal U$.
Each connected component $\mathcal K$ of $\mathcal U$ is a union of at most $h$ of the disks, its boundary is a finite union of disjoint piecewise smooth closed curves, and $|g-m_r|<|m_r|$ there.
By the argument principle $g$ and $m_r$ have the same number of zeros in $\mathcal K$.
Since $\mathcal K$ is connected, its diameter is at most $2hs\le4h(2\varepsilon_r)^{1/h}$.
Matching the zeros of $g$ and of $m_r$ inside each component gives a bijection that moves no zero by more than $C(e_r+R)^{1/h}$.
The zeros of $g$ in $\mathcal U$ are $h$ in number, and $w_r+R\,\mathcal U$ lies in $|u-u_0|<\varrho$ for large $r$.
So they give all $h$ zeros of $f_r$ in that disk, in the form stated.
The last assertion follows from $\delta_h\le\max_i|z_i|<2$ and $(e_r+R)^{1/h}\to0$.
\end{proof}

At a lattice zero the profile vanishes, and the following proposition gives the displacement in the units of Theorem~\ref{th:main}.

\begin{proposition}[Lattice zeros]\label{pr:latticedisp}
Let $d\ge0$ be fixed with $E_c(q^{-d})=0$, and let $j=r-d$.
\begin{enumerate}
\item[(a)] Suppose the zero is simple.
On the exact grid the zero $y$ of $p^\circ$ with $|y/x_r^\circ-q^{-d}|<\varrho$ satisfies
\[
\frac{1-y/x_j^\circ}{D_{rj}^\circ}=q^r\,\frac{2q^dc\,E_c(q^{1-d})}{(1-q)\,L_d(c)\,E_c'(q^{-d})}+O(a^{2r}),
\]
and the coefficient of $q^r$ is nonzero.
\item[(b)] Suppose the zero is simple, and assume the setting of Theorem~\ref{th:main}.
Put $u_r=x_{r-d}/x_r$.
For large $r$ the polynomial $p$ has exactly one zero $y$ with $|y/x_r-q^{-d}|<\varrho$, and
\[
\frac{1-y/x_j}{D_{rj}}=\frac{\mathcal P_r(u_r)}{u_r\,D_{rj}\,E_c'(q^{-d})}\,\bigl(1+\theta_r\bigr),\qquad|\theta_r|\le Ce_r .
\]
In particular $y=x_j$ exactly when $\mathcal P_r(u_r)=0$.
\item[(c)] Suppose the zero has order $h\ge2$, and assume the setting of Theorem~\ref{th:main}.
Let $R$ and $z_1,\dots,z_h$ be as in Proposition~\ref{pr:splitting}(c) with $w_r=u_r$.
Then the $h$ zeros $y$ of $p$ with $|y/x_r-q^{-d}|<\varrho$ satisfy
\[
\frac{1-y/x_j}{D_{rj}}=-\frac{Rz_i+O\bigl(R(e_r+R)^{1/h}\bigr)}{u_r\,D_{rj}}\qquad(1\le i\le h),
\]
and $y=x_j$ for all of them when $R=0$.
\end{enumerate}
\end{proposition}

By Lemma~\ref{le:Dend}, $D_{rj}=L_d(c)(1+O(e_r))$ with $|L_d(c)|$ bounded below, and $u_r=q^{-d}+O(e_r)$.
So in (b) the normalized displacement is comparable to the finite center value $\mathcal P_r(u_r)=p(x_j)/p(0)$, with a relative error $O(e_r)$ even when this value is very small.
By Lemma~\ref{le:Gident}, $p(x_j)=x_j\pi_r'(x_j)D_{rj}Z_{\{1,\dots,r+1\}\setminus\{j\}}(x_j-X)/Z_n$, so the center value is the determinant with the slot $j$ deleted.
On the exact grid (a) shows that this value has the exact order $a^r$.
On grids with slowly converging ratios it can be much larger, see Remark~\ref{re:latticedrift}.

\begin{proof}
(a) By Proposition~\ref{pr:splitting}(b) with $h=1$, $\tau_r=q^r$ and $u_0=q^{-d}$, the zero $u_r^\circ=y/x_r^\circ$ satisfies
\[
u_r^\circ-q^{-d}=-q^r\,\frac{2cE_c(q^{1-d})}{(1-q)E_c'(q^{-d})}+O(a^{2r}).
\]
On the exact grid $x_r^\circ/x_j^\circ=q^d$, so $1-y/x_j^\circ=1-q^du_r^\circ=-q^d(u_r^\circ-q^{-d})$.
By Lemma~\ref{le:Dfactor}(b), $D_{rj}^\circ=B_{r,j}L_d(c)$ with $B_{r,j}=\bigl((q;q)_r/(q;q)_{r-d-1}\bigr)^2=(q^{r-d};q)_{d+1}^2=1+O(a^r)$ at fixed $d$.
Also $L_d(c)\ne0$ is fixed.
Dividing gives the formula.
The coefficient is nonzero, since $c\ne0$, $E_c'(q^{-d})\ne0$, and $E_c(q^{1-d})\ne0$ by Proposition~\ref{pr:splitting}(a) with $u_0=q^{-d}$.

(b) By Proposition~\ref{pr:splitting}(c) with $h=1$ and $w_r=q^{-d}$, or directly by Rouch\'e's theorem, $f_r=\mathcal P_r$ has exactly one zero $v_r$ in $|u-q^{-d}|<\varrho$ for large $r$, and $|v_r-q^{-d}|\le Ce_r$.
By Lemma~\ref{le:Dend}, $|u_r-q^{-d}|\le Ce_r$.
Integrating $f_r'$ along the chord from $v_r$ to $u_r$ gives
\[
f_r(u_r)=(u_r-v_r)\,I_r,\qquad I_r=\int_0^1f_r'\bigl(v_r+\tau(u_r-v_r)\bigr)\,d\tau .
\]
By Proposition~\ref{pr:compact} and Cauchy's estimates, $|f_r'-E_c'|\le Ce_r$ on $|u-q^{-d}|\le\varrho$.
On the chord $|E_c'(u)-E_c'(q^{-d})|\le Ce_r$.
Hence $I_r=E_c'(q^{-d})(1+O(e_r))$, and $u_r-v_r=f_r(u_r)(1+O(e_r))/E_c'(q^{-d})$.
Since $x_j=x_{r-d}=u_rx_r$, we have $1-y/x_j=1-v_r/u_r=(u_r-v_r)/u_r$.
Dividing by $D_{rj}$ gives the formula.
If $f_r(u_r)=0$, then $u_r=v_r$ because $I_r\ne0$.

(c) By Lemma~\ref{le:Dend}, $|u_r-q^{-d}|\le Ce_r$, so Proposition~\ref{pr:splitting}(c) applies with $w_r=u_r$.
The $h$ zeros are $v=u_r+Rz_i+O(R(e_r+R)^{1/h})$ in the variable $y/x_r$, and $1-y/x_j=(u_r-v)/u_r$ as in (b).
\end{proof}

\subsection{Sharpness of the rate}\label{su:rate}

The error in~\eqref{eq:main} is $O(e_r)$ with $e_r=s^r+\delta_r$, and on the exact grid it is $O(a^r)$.
Two questions remain.
Can the error be bounded by $\delta_r+a^r$, which sees only the drift of the ratios in the second half of the row?
And is the error of order $e_r$ attained when the ratios converge slowly?
We answer both at the last slot $j=r$ for positive data.
An early perturbation of a few nodes, invisible to $\delta_r$, moves the normalized displacement by an amount much larger than $\delta_r+a^r$ (Proposition~\ref{pr:ratefail}).
A slow drift of the weights produces an error of exact order $e_r$ (Proposition~\ref{pr:rateattained}).
Both proofs compare the actual data with an exact grid through an expansion of the reversed denominator over subsets of nodes, and both read the answer from a coefficient of the exact grid.
The calculations are given in Appendix~\ref{se:apprate}.

At the slot $j=r$ we have $d=0$, and Lemma~\ref{le:Dfactor}(b) gives $D^\circ_{rr}=(1-q^r)^2L_0(c)=c(1-q^r)^2/(1-q)$.
For $n\ge M$ let $y_r$ be the zero of Theorem~\ref{th:main}(c) at this slot and put
\[
\Psi_r=\frac{1-y_r/x_r}{D_{rr}},
\]
so that~\eqref{eq:main} reads $|\Psi_r-K_0(c)|\le Ce_r$.
On the exact grid we write $\Psi_r^\circ=(1-z_r)/D_{rr}^\circ$, where $z_r$ is the zero of $\mathcal P_r^\circ$ near $1$.

Lemma~\ref{le:exactcoef} expands $\Psi_r^\circ$ in powers of $q^r$.
For $c=bq^n$ with $n$ large it gives $\Psi_r^\circ=K_0(c)+\mathcal J(c)q^r+O(a^{2r})$, where $K_0$ and $\mathcal J$ are analytic near $c=0$ and
\[
K_0(c)=1-\frac{qc}{(1-q)(1-q^2)}+O(c^2),\qquad\mathcal J(c)=\frac{2c}{(1-q)(1-q^2)}+O(c^2).
\]
In particular $\mathcal J(c)\ne0$ and $K_0'(c)\ne0$ for all sufficiently small $c\ne0$.
The coefficient $\mathcal J(c)$ is the quantity that survives in the first comparison below, and $K_0'(c)$ in the second.

\subsubsection*{An early perturbation}

\begin{proposition}[The error is not $O(\delta_r+a^r)$]\label{pr:ratefail}
Let $q=b=1/2$ and $w_i=b^{i-1}$.
Let $m_1=10$, $m_{l+1}=10m_l$ and $\varepsilon_l=q^{m_l/2}$, and put
\[
x_i=\frac{q^{i-1}}{1+\varepsilon_l}\quad(i=m_l\text{ for some }l),\qquad x_i=q^{i-1}\quad\text{otherwise}.
\]
These data satisfy the setting of Subsection~\ref{su:setting}.
There is $n_0$ such that for every fixed $n\ge n_0$ the following holds with $c=bq^n$.
For $r=r_l=2m_l+4$ put $\omega_l=x_r\sum_{i\le m_l}(1/x_i-1/x_i^\circ)$.
Then $\omega_l=q^{r-m_l/2}(1+o(1))$, $\delta_r=O(q^{5m_l})$, and
\[
\Psi_r-\Psi_r^\circ=(q-1)\,\mathcal J(c)\,\omega_l+o(\omega_l)\qquad(l\to\infty),
\]
with $\mathcal J(c)\ne0$.
In particular $|\Psi_r-K_0(c)|/(a^r+\delta_r)\to\infty$ along $r=r_l$.
\end{proposition}

So the bound~\eqref{eq:main} cannot be replaced by $O(\delta_r+a^r)$, even at a slot with $K_d(c)\ne0$.
The early nodes enter $D_{rr}$ and the zero $y_r$ at the same first order, and the coefficient $(q-1)\mathcal J(c)$ is what remains after the division by $D_{rr}$.
The proof is given in Appendix~\ref{se:apprate}.

\subsubsection*{Slowly converging ratios}

\begin{proposition}[The rate $e_r$ is attained]\label{pr:rateattained}
Let $q=b=1/2$, $x_i=q^{i-1}$ and $w_i=ib^{i-1}$.
These data satisfy the setting of Subsection~\ref{su:setting} with the slot $1$ in the head, and $e_r=(2b/r)(1+o(1))$.
There is $n_1$ such that for every fixed $n\ge n_1$, with $c=bq^n$,
\[
\Psi_r-K_0(c)=\frac{cK_0'(c)}r+o\Bigl(\frac1r\Bigr)\qquad(r\to\infty),\qquad cK_0'(c)\ne0 .
\]
In particular $|\Psi_r-K_0(c)|\ge c'e_r$ for all large $r$, with $c'>0$.
\end{proposition}

The proof compares the data with the exact grid of weight ratio $b(1+1/r)$ and is given in Appendix~\ref{se:apprate}.
A slow drift of the weights also changes the displacement at a lattice zero.
Let $q=3/4$, $n=0$ and $b=c$ be as in Proposition~\ref{pr:latticeexample}(b), and take $x_i=q^{i-1}$, $w_i=ib^{i-1}$, with as many initial slots in the head as needed for~\eqref{eq:norm}.
Let $y$ be the zero of $p$ with $|y/x_r-1|\le Ce_r$ given by Theorem~\ref{th:main}(f).
Then Theorem~\ref{th:main}(g) gives $(1-y/x_r)/D_{rr}=O(e_r)$, since $K_0(c;1)=0$, and on the exact grid this quotient has order $a^r$ by Proposition~\ref{pr:latticedisp}.

\begin{remark}\label{re:latticedrift}
For these data, with $z_\infty(c')$ the zero of $E_{c'}$ near $1$,
\[
\frac{1-y/x_r}{D_{rr}}=-\frac{(1-q)\,z_\infty'(c)}r+o\Bigl(\frac1r\Bigr),\qquad z_\infty'(c)=-\frac{\partial_{c'}E_{c'}(1)|_{c'=c}}{E_c'(1)}\ne0 .
\]
So the normalized displacement at a lattice zero has order $1/r$, which is of the order of $e_r$, in contrast with the order $a^r$ on the exact grid.
The proof is given in Appendix~\ref{se:apprate}.
\end{remark}
\section{Counting poles on circles}\label{se:counts}

In this section we prove Theorems~\ref{th:count} and~\ref{th:extrap}.
Once Theorem~\ref{th:main} is known, a count on a circle reduces to the position of the circle relative to the disks $\Delta_i=\{|t/x_i-1|<\eta\}$ and to one fixed circle in the scaled plane.
Let $J_*$ be as in Subsection~\ref{su:proofmain}, and recall $R_J=a^{1/2-J}$ and the annulus $\mathcal A_J$ of Lemma~\ref{le:core}.

\begin{lemma}[The configuration]\label{le:config}
For all large $r$ and every $n\ge0$ the reciprocal poles are the following $r$ points.
\begin{enumerate}
\item[(i)] Exactly $J_*$ \emph{core} poles, counted with multiplicity, in $|t|<|x_r|a^{3/4-J_*}$.
\item[(ii)] For every simple slot $j\le r-J_*$, one pole $y_j\in\Delta_j$ with $|y_j/x_j-1|\le\eta/8$.
\item[(iii)] For every head node $\xi$ with $m_\xi\ge2$, exactly $m_\xi$ poles in $B_\xi$.
\end{enumerate}
No reciprocal pole lies in the closed annulus $|x_r|\mathcal A_{J_*}$.
The poles in (ii) at head slots and the poles in (iii) have modulus greater than $(1+\eta)t_0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{le:core} with $J=J_*\ge J_0$, $|E_c|\ge\mu_{J_*}$ on $\mathcal A_{J_*}$ for all $|c|\le|b|$, and $E_c$ has exactly $J_*$ zeros in $|u|<R_{J_*}$.
By Proposition~\ref{pr:compact} on $|u|\le a^{1/4-J_*}$, for large $r$ we have $|\mathcal P_r-E_c|<\mu_{J_*}$ there, uniformly in $n$.
So $\mathcal P_r$ has no zero in $\mathcal A_{J_*}$, and by Rouch\'e's theorem on $|u|=R_{J_*}$ exactly $J_*$ zeros in $|u|<R_{J_*}$, hence in $|u|<a^{3/4-J_*}$.
For $j\le r-J_*$ we have $d\ge J_*\ge M$, so Theorem~\ref{th:main}(c) gives (ii), and Theorem~\ref{th:main}(d) gives (iii).
As in the proof of Theorem~\ref{th:main}(f), the disks in (ii) and (iii) are disjoint and lie in $|t|>|x_r|R_{J_*}$.
Together with (i) these are $r$ poles.
The last assertion follows from the choice of $\varrho_\xi$ in Proposition~\ref{pr:heads} and from $(1+\eta)t_0<(1-\eta)\xi_0$.
\end{proof}

\begin{lemma}[Circles between two nodes]\label{le:positions}
For every $\varepsilon\in(0,1/2)$ there are $J_\varepsilon\ge J_*+1$ and $r_\varepsilon$ with the following property.
Let $r\ge r_\varepsilon$, $n\ge0$, let $k$ be an integer with $k\ge\kappa+1$ and $r-k\ge J_\varepsilon$, and let $(1+\varepsilon)|x_{k+1}|\le\varrho\le(1-\varepsilon)|x_k|$.
Then exactly $r-k$ reciprocal poles lie in $|t|<\varrho$, and none on $|t|=\varrho$.
\end{lemma}

\begin{proof}
Choose $J_\varepsilon\ge J_*+1$ with $C\gamma^{J_\varepsilon}\rho^{J_\varepsilon(J_\varepsilon-1)}\le\varepsilon/4$, where $C$ is the constant of Theorem~\ref{th:count}(e), proved below independently of this lemma.
Then $|y_i/x_i-1|\le\varepsilon/4$ for $i\in\{k,k+1\}$.
So $|y_{k+1}|<\varrho<|y_k|$.
For $k+2\le i\le r-J_*$ we have $|y_i|\le(1+\eta)|x_{k+2}|\le(1+\eta)\rho|x_{k+1}|<\varrho$.
For $\kappa<i\le k-1$ we have $|y_i|\ge(1-\eta)|x_{k-1}|\ge(1-\eta)\rho^{-1}|x_k|>\varrho$.
The core poles have modulus less than $|x_r|a^{3/4-J_*}<|x_{r-J_*}|\le|x_{k+1}|<\varrho$ for large $r$, since $|x_{r-J_*}/x_r|\to a^{-J_*}$.
The poles at the head have modulus greater than $(1+\eta)t_0>|x_k|>\varrho$.
So the poles in $|t|<\varrho$ are the $J_*$ core poles and $y_{k+1},\dots,y_{r-J_*}$, which are $r-k$ poles, and none lies on the circle.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:count}]
Part (e) does not depend on (a)--(d).
For a tail slot $j\le r-J$ we have $d\ge J\ge J_*\ge M$, so Theorem~\ref{th:main}(c) and Lemma~\ref{le:Dfactor}(c) give
\[
\Bigl|\frac{y_j}{x_j}-1\Bigr|\le|D_{rj}|\bigl(|K_d(c)|+Ce_r\bigr)\le C'\gamma^{d+1}\rho^{(d+1)(d+n)}\le C'\gamma^{J+1}\rho^{J(J+1)},
\]
where $C'$ absorbs the fixed upper bound $1+Ca^M+C\sup_{r\ge r_0}e_r$ on $|K_d(c)|+Ce_r$, and the previously chosen $M$ and $J_*$ are kept.

(a) Let $J_*\le J\le r-\kappa$ and $k=r-J$, and use Lemma~\ref{le:config}.
If $J=J_*$, then $\varrho_k/|x_r|=\sqrt{|x_{r-J_*}/x_r|\,|x_{r-J_*+1}/x_r|}\to a^{1/2-J_*}=R_{J_*}$, so for large $r$ the circle $|t|=\varrho_k$ lies in $|x_r|\mathcal A_{J_*}$, and it has exactly the $J_*$ core poles inside and none on it.
Let $J>J_*$ and $k\ge\kappa+1$.
Then $(1+\eta)|x_{k+1}|<\varrho_k<(1-\eta)|x_k|$, because $(1+\eta)^2|x_{k+1}/x_k|\le(1+\eta)^2\rho<1$ and $(1-\eta)^2>\rho\ge|x_{k+1}/x_k|$ by~\eqref{eq:eta}.
The disks $\Delta_i$ with $k<i\le r-J_*$ lie inside the circle and those with $\kappa<i\le k$ outside, since $|x_i|$ decreases along the tail.
The core poles lie inside, since $\varrho_k\ge\varrho_{r-J_*}$, and the poles at the head lie outside, since $\varrho_k\le|x_{\kappa+1}|=t_0$.
So exactly $J_*+(r-J_*-k)=J$ poles lie inside and none on the circle.
If $k=\kappa\ge1$, the disk $\Delta_{\kappa+1}$ lies in $|t|\le(1+\eta)t_0<\sqrt{\xi_0t_0}$, since $(1+\eta)\sqrt\theta<1$.
The poles at the head have modulus at least $(1-\eta)\xi_0>\sqrt{\xi_0t_0}$, or at least $\xi_0-\varrho_\xi\ge\frac12(\xi_0+(1+\eta)t_0)>\sqrt{\xi_0t_0}$ in the case of $B_\xi$.
So exactly $r-\kappa=J$ poles lie inside.
If $k=\kappa=0$, all disks $\Delta_i$ lie in $|t|\le(1+\eta)|x_1|<|x_1|/\sqrt\rho$, and all $r$ poles lie inside.

(b) Let $J\ge J_*$ be fixed.
By Lemma~\ref{le:core}, $|E_c|\ge\mu_J$ on $|u|=R_J$ for all $|c|\le|b|$, with $J$ zeros inside.
By Proposition~\ref{pr:compact} and Rouch\'e's theorem, for $r\ge r_J$ the polynomial $\mathcal P_r$ has exactly $J$ zeros in $|u|<R_J$ and none on the circle.

(c) Let $H_i=|x_i|/a^i\to H_\infty>0$.
Since $(1+\eta)\sqrt a<1$ and $\sqrt a<1-\eta$, there is $\varepsilon'>0$ with $(1+\eta)a(1+\varepsilon')^2<\sqrt a(1-\varepsilon')$ and $\sqrt a(1+\varepsilon')<1-\eta$.
Choose $k_0\ge\kappa+1$ with $|H_r/H_k-1|\le\varepsilon'$ and $|x_{k+1}/x_k|\le a(1+\varepsilon')$ for $r>k\ge k_0$.
Let $J>J_*$ with $k=r-J\ge k_0$ and put $\varrho=|x_r|R_J$.
Then $\varrho/|x_k|=\sqrt aH_r/H_k$, so $(1+\eta)|x_{k+1}|<\varrho<(1-\eta)|x_k|$, and the count is $J$ exactly as in (a).
For $J=J_*$ the circle $|t|=|x_r|R_{J_*}$ lies in $|x_r|\mathcal A_{J_*}$.
On the grids $x_i=Aq^{i-1}$, $w_i=Wb^{i-1}$, the normalization~\eqref{eq:norm} holds with $\rho=a$, and then $\varrho_k=|x_r|a^{1/2-J}$ for all $0\le k<r$ by direct computation.
So (a) gives the count for every $J_*\le J\le r$.

(d) Under the hypotheses of Theorem~\ref{th:signed}, Lemma~\ref{le:signed}(a),(d) shows that for $1\le J<J_*$ the function $E_c$ has exactly $J$ zeros in $|u|<R_J$, and $|E_c|\ge\mu'_{J_*}$ on the annuli $a^{51/100-J}\le|u|\le a^{49/100-J}$, for all $c\in[-a,a]$.
By Proposition~\ref{pr:compact}, for large $r$ the polynomial $\mathcal P_r$ has no zero in these annuli and exactly $J$ zeros inside each of them.
For fixed $J<J_*$, $\varrho_{r-J}/|x_r|\to R_J$, so for large $r$ both the gap circle and the circle $|t|=|x_r|R_J$ lie in the annulus with index $J$, and both contain exactly $J$ reciprocal poles.
For $J\ge J_*$ parts (a)--(c) apply as before.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:extrap}]
(a) Let $\varrho=|x_r|a^{1/2-J}$, so that $\varrho/|x_k|=\sqrt aH_r/H_k$.
In the first case Lemma~\ref{le:positions}, applied with $\min(\varepsilon,1/4)$, applies for large $r$, since $J\to\infty$, and gives $N(r)=r-k=J$.
In the second case $\varrho\ge(1+\varepsilon)|x_k|$.
Then $\varrho$ exceeds $\varrho_k$, so the disk contains the $J$ poles inside $|t|=\varrho_k$ given by Theorem~\ref{th:count}(a).
It also contains $y_k$, since $|y_k/x_k-1|\le\varepsilon/4$ by Theorem~\ref{th:count}(e).
So $N(r)\ge J+1$.
In the third case $\varrho\le(1-\varepsilon)|x_{k+1}|<\varrho_k$, so the disk contains at most the $J$ poles inside $|t|=\varrho_k$, and it misses $y_{k+1}$.
So $N(r)\le J-1$.

(b) The node ratios are $x_{i+1}/x_i=(i+2)/(2i+2)\in(1/2,3/4]$, and they tend to $1/2$.
So the setting holds with empty head, $\lambda=1/2$, $\rho=3/4$ and $\gamma=1/2$.
Here $H_i=2(i+1)$.
For $r=2k$ and $J=k$ we get $\varrho/|x_k|=\sqrt aH_r/H_k=(2k+1)/(\sqrt2(k+1))\to\sqrt2$, while $|x_{k-1}/x_k|=2k/(k+1)\to2$.
So $(1+\varepsilon)|x_k|\le\varrho\le(1-\varepsilon)|x_{k-1}|$ with $\varepsilon=1/10$ for large $k$.
Lemma~\ref{le:positions} with $k-1$ in place of $k$ gives exactly $r-(k-1)=J+1$ poles in the disk.

(c) Since $J$ is unbounded and $r-J(r)\to\infty$, we can choose degrees $r_1<r_2<\cdots$ with $J_l=J(r_l)\ge\max(4,l)$ and $k_l=r_l-J_l>r_{l-1}+1$, where $r_0=0$.
Define $H_1=1$, $H_i/H_{i-1}=2^{1/J_l}$ for $k_l<i\le r_l$, and $H_i/H_{i-1}=1$ for all other $i\ge2$.
Put $x_i=2^{-i}H_i$ and $w_i=2^{1-i}$.
Then $x_{i+1}/x_i\in\{1/2,2^{1/J_l-1}\}\subset[1/2,2^{-3/4}]$, and $x_{i+1}/x_i\to1/2$ because $J_l\to\infty$.
So the setting holds with empty head, $\lambda=1/2$, $\rho=2^{-3/4}$ and $\gamma=1/2$.
We have $H_{r_l}/H_{k_l}=2$.
Since $H$ is constant on $(r_{l-1},k_l]$ and $k_l-1>r_{l-1}$, also $x_{k_l-1}/x_{k_l}=2$.
So the radius $\varrho=|x_{r_l}|a^{1/2-J_l}$ satisfies $\varrho/|x_{k_l}|=\sqrt{1/2}\cdot2=\sqrt2$, which lies between $(1+\varepsilon)$ and $(1-\varepsilon)|x_{k_l-1}/x_{k_l}|=2(1-\varepsilon)$ for $\varepsilon=1/10$.
Lemma~\ref{le:positions} with $k_l-1$ in place of $k$ gives exactly $J_l+1$ poles in the disk, for all large $l$ and every $n\ge0$.
\end{proof}
\section{The error of the approximants}\label{se:error}

This section proves Theorem~\ref{th:error}.
The error has an exact determinant formula, and the qualitative comparison of Lemma~\ref{le:qualcomp} evaluates it.
All limits are along sequences of the parameters, and convergence along a sequence is proved along subsequences.
Every sequence of shifts has a subsequence that is constant (Case F) or tends to infinity (Case L).

\begin{lemma}[The error identity]\label{le:err}
For $r\ge r_1$ and $n\ge0$ the function $z\mapsto\Delta_{r+1}[1/g_z]$, with $g_z(X)=1-zX$, is meromorphic in $\C$ with poles only at the points $1/x_i$.
For $z$ off these points,
\begin{equation}\label{eq:err}
Q(z)F(z)-P(z)=z^{n+2r}\,\frac{\Delta_{r+1}[1/g_z]}{\Delta_r}.
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{le:hankel}(a), near $0$,
\[
QF-P=z^{n+2r}\sum_{i\ge0}z^i\Lambda(X^{r+i}p)=z^{n+2r}\Lambda(X^rp/g_z).
\]
In $\Delta_{r+1}[1/g_z]$ subtract $z$ times column $k+1$ from column $k$ for $k=0,\dots,r-1$.
This turns the first $r$ columns into those of the matrix $(\Lambda(X^{i+k}))$.
Then replace the last row by $\sum_ip_i$ times row $i$, where $p=\sum_ip_it^i$.
The matrix becomes block triangular with diagonal blocks $(\Lambda(X^{i+k}))_{i,k<r}$ and $\Lambda(X^rp/g_z)$.
Both sides of~\eqref{eq:err} are meromorphic in $\C$ by Lemma~\ref{le:mero}, so the identity extends from a neighborhood of $0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:error}]
Let $\delta>0$, let $\varepsilon_r\downarrow0$ with $\varepsilon_r\le1/2$, and let
$\Omega_r=\{z:|zx_r|\le\varepsilon_r,\ |1-zx_i|\ge\delta\text{ for all }i\}$.

\emph{Step 1. The denominator.}
Let $I=\{1,\dots,r\}$.
For $z\in\Omega_r$ we have $|g_z(z_l)/g_z(x_i)|\le2/\delta$ and $|(1/g_z)^{[e]}(\xi)|\le\delta^{-1}\bigl((1+\delta^{-1})/\xi_0\bigr)^e$, so~\eqref{eq:g5} holds with $T=1$.
The ratios in~\eqref{eq:g6}, with $g^\circ=1$, tend to one uniformly on $\Omega_r$, since $|zx_{r-a'}|\le\varepsilon_r\lambda^{-a'}\to0$ for fixed $a'$.
By Lemma~\ref{le:trunc}(b), $\mathcal T_I(g_z)=\Delta_r^0\mathcal D_r(z)$, so
\[
Q(z)=\frac{\Delta_r[1-zX]}{\Delta_r}=\mathcal D_r(z)\,\frac{Z_I(g_z)}{Z_n}.
\]
In Case L both $Z_I(g_z)$ and $Z_n$ are $1+O(\rho^n)$ by Lemma~\ref{le:factor}.
In Case F both tend to the same model value $Z^\circ_{\{1,\dots,r\}}(1)$ by Lemma~\ref{le:qualcomp}, and this value is bounded below by Lemma~\ref{le:base}.
So $Q(z)=\mathcal D_r(z)(1+o(1))$ uniformly on $\Omega_r$, and $Q\ne0$ there.

\emph{Step 2. The numerator.}
Let $I=\{1,\dots,r+1\}$ and use the multiplier $1/g_z$.
For $z\in\Omega_r$ and $l\ge1$ we have $|1/g_z(z_l)|\le2$.
For a tail slot $i\in I$ with $a$ slots after it, $|zx_i|\le\varepsilon_r\lambda^{-a}$, so $|g_z(x_i)|\le2\lambda^{-a}$.
The head jets of $g_z$ are $O(\lambda^{-N})$, since $|z|\le\varepsilon_r/|x_r|$.
So~\eqref{eq:g5} holds with $T=1/\lambda$, and~\eqref{eq:g6} holds with $g^\circ=1$.
Lemma~\ref{le:trunc}(b) gives $\mathcal T_I(1/g_z)=\Delta^0_{r+1}/\mathcal D_{r+1}(z)$, and $\Delta^0_{r+1}=\Delta^0_rh^0$ by Lemma~\ref{le:trunc}(d).
As in Step 1, using that the model values $Z^\circ_{\{1,\dots,s\}}(1)=\prod_{i,k<s}(1-cq^{i+k})^{-1}$ converge as $s\to\infty$, we get
\[
\frac{\Delta_{r+1}[1/g_z]}{\Delta_r}=\frac{h^0}{\mathcal D_{r+1}(z)}\cdot\frac{Z_I(1/g_z)}{Z_n}=\frac{h^0(1+o(1))}{\mathcal D_{r+1}(z)}
\]
uniformly on $\Omega_r$.
By~\eqref{eq:err} the function $\mathcal G_r=(F-P/Q)/z^{n+2r}=\Delta_{r+1}[1/g_z]/(\Delta_rQ)$, analytic at $0$, equals $h^0(1+o(1))/(\mathcal D_r\mathcal D_{r+1})$ on $\Omega_r$.
Since $\sum_{i>s}|zx_i|=O(\varepsilon_r)$ for $s\in\{r,r+1\}$, we have $\mathcal D/\mathcal D_s\to1$ on $\Omega_r$.
This gives the last assertion of the theorem, uniformly in $n$.

\emph{Step 3. Compact sets.}
A compact set $K\subset\{|z|\le M'\}$ free of poles of $F$ lies in $\Omega_r$ for large $r$, with $\varepsilon_r=M'|x_r|$ and a suitable $\delta$, and $|\mathcal D|$ is bounded below on $K$.
This gives the second limit in~\eqref{eq:error}, the absence of poles of $P/Q$ on $K$, and $\sup_K|F-P/Q|\le C_K|h^0|M'^{\,n+2r}$.
On a circle $|z|=M''$ free of poles we get $Q-\mathcal D\to0$, and the maximum principle gives the first limit in~\eqref{eq:error}.
Near a pole of multiplicity $\mu$ the function $\mathcal D$ has a zero of order $\mu$, and Rouch\'e's theorem with $Q\to\mathcal D$ gives the pole count, since $P$ and $Q$ are coprime.

\emph{Step 4. The size of $h^0$.}
By Lemmas~\ref{le:nodes} and~\ref{le:prod}, $\sum_{i\le r}\log|1-x_{r+1}/x_i|$ is bounded, $\log|w_{r+1}|=O(r)$, $n\log|x_{r+1}|=nr\log a+n\,o(r)+O(n)$ and $\sum_{i\le r}\log|x_i|=\frac12r^2\log a+o(r^2)$.
Since $h^0=w_{r+1}x_{r+1}^n\prod_{i\le r}x_i^2(1-x_{r+1}/x_i)^2$, we get $\log|h^0|=(r^2+nr)\log a+o(r^2+nr)$ uniformly in $n$.
As $(n+2r)\log^+M'=o(r^2+nr)$, also $|h^0|M'^{\,n+2r}\to0$.
At a regular point $z\ne0$, $F(z)-P(z)/Q(z)=z^{n+2r}h^0(\mathcal D(z)^{-2}+o(1))$ gives the logarithmic asymptotic.
\end{proof}
\section{Resolution of a power deformation}\label{se:resol}

We prove Theorem~\ref{th:resol}.
It is a consequence of Theorem~\ref{th:main}(c) and of the factorization of $D_{rj}$ in Lemma~\ref{le:Dfactor}.
Throughout, $n$ is fixed and $j,d=r-j\to\infty$, so that eventually $j$ is a tail slot and $d+n\ge M$.
Write $x_i=Aq^i(1+\epsilon_i)$, so that $\epsilon_i=\alpha i^{-\sigma}+o(i^{-\sigma})$ and $|\epsilon_i|\le Cj^{-\sigma}$ for $i\ge j$.
Put $L_b=\log(1/|b|)$ and $\delta_j=(y_j-x_j)/x_j$.

\begin{proof}[Proof of Theorem~\ref{th:resol}]
\emph{Step 1.}
Since $K_d(c)\to1$ and $e_r\to0$, Theorem~\ref{th:main}(c) gives $\delta_j=-D_{rj}(1+o(1))$.

\emph{Step 2. The window.}
Let $d=O(\sqrt{\log j})$, so that $dj^{-\sigma}\to0$ and $d/j\to0$.
We evaluate the factors in~\eqref{eq:Dfactor}.
The numerator of $U_-$ tends to one, since $\sum_{i<j}|t_*/x_i|\le C_0\sum_{i<j}\rho^{r+1-i}\le C_0\rho^{d+2}/(1-\rho)$.
Its denominator is $\prod_{h=1}^{j-1}(1-x_j/x_{j-h})$, and Lemma~\ref{le:prod} with $a_h=-x_j/x_{j-h}\to-q^h$ and $|a_h|\le C_0\rho^h$ shows that it tends to $(q;q)_\infty$.
In the same way $\prod_{h=1}^d(1-t_*/x_{j+h})=\prod_{h=1}^d(1-x_{r+1}/x_{r+1-h})\to(q;q)_\infty$ and $\prod_{h=1}^d(1-x_{j+h}/x_j)\to(q;q)_\infty$.
For $1\le h\le d+1$ we have $x_{j+h}/(q^hx_j)=(1+\epsilon_{j+h})/(1+\epsilon_j)=1+O(j^{-\sigma})$ uniformly.
So $\prod_{h=1}^dx_{j+h}/x_j=q^{d(d+1)/2}(1+O(dj^{-\sigma}))$ by~\eqref{eq:prodineq}, $(t_*/x_j)^n=q^{(d+1)n}(1+o(1))$ and $1-t_*/x_j\to1$.
Finally $w_{r+1}/w_j=b^{d+1}((r+1)/j)^{-\tau}(1+o(1))=b^{d+1}(1+o(1))$.
Multiplying, $D_{rj}=T_d(1+o(1))$, and Step~1 gives the first formula in~\eqref{eq:resol}.
Since $y_j/(Aq^j)=(1+\delta_j)(1+\epsilon_j)$,
\[
Z_{j,r}=j^\sigma\epsilon_j+j^\sigma\delta_j(1+\epsilon_j)=\alpha+o(1)-j^\sigma T_d(1+o(1)),
\]
which is the second formula.
Moreover
\begin{equation}\label{eq:logT}
\log\bigl(j^\sigma|T_d|\bigr)=\sigma\log j-L_0(d+1)(d+n)-(d+1)L_b-2\log|(q;q)_\infty| .
\end{equation}
If $\limsup d/\sqrt{\log j}<s_*$, the right side tends to $+\infty$, since $L_0s_*^2=\sigma$, and then $|Z_{j,r}|\to\infty$.
If $\liminf d/\sqrt{\log j}>s_*$ and $d=O(\sqrt{\log j})$, the right side tends to $-\infty$, and then $Z_{j,r}\to\alpha$.
Setting the right side of~\eqref{eq:logT} equal to a constant gives $L_0\bigl(d+\frac12(1+n+L_b/L_0)\bigr)^2=\sigma\log j+O(1)$, and taking square roots gives the formula for the crossover.
In the window $j=r-O(\sqrt{\log r})$, so $\log j\sim\log r$.

\emph{Step 3. Beyond the window.}
Let $\liminf d/\sqrt{\log j}>s_*$ without an upper bound on $d$.
Fix $C_8$ with $C_8^2\log(1/\rho)>\sigma$ and pass to subsequences.
Along a subsequence with $d\le C_8\sqrt{\log j}$, Step~2 applies.
Along a subsequence with $d>C_8\sqrt{\log j}$, Theorem~\ref{th:main}(c) and Lemma~\ref{le:Dfactor}(c) give $|\delta_j|\le2|D_{rj}|\le C\rho^{d^2}$, so $j^\sigma|\delta_j|\le C\exp\bigl((\sigma-C_8^2\log(1/\rho))\log j\bigr)\to0$, and $Z_{j,r}\to\alpha$.

\emph{Step 4. The count.}
Fix $\epsilon>0$.
If a reciprocal pole $y$ satisfies $|j^\sigma(y/(Aq^j)-1)-\alpha|<\epsilon$, then $|y/(Aq^j)-1|\le(|\alpha|+\epsilon)j^{-\sigma}$, and with $x_j=Aq^j(1+\epsilon_j)$ this gives $|y/x_j-1|\le Cj^{-\sigma}<\eta$ for large $j$.
So for large $j$ and $d+n\ge M$ the only candidate is $y_j$, and the slot is resolved if and only if $|Z_{j,r}-\alpha|<\epsilon$.
Fix $0<\beta<s_*$.

\emph{Unresolved slots.}
For large $r$ every slot with $(\log r)^{1/4}\le d\le(s_*-\beta)\sqrt{\log r}$ is unresolved.
Otherwise there are resolved slots $(j_\nu,r_\nu)$ with $r_\nu\to\infty$ in this range.
Along them $d\to\infty$, $\log j\sim\log r$, and $\limsup d/\sqrt{\log j}\le s_*-\beta$, so $|Z_{j,r}|\to\infty$ by Step~2, a contradiction.

\emph{Resolved slots.}
For large $r$ every slot with $j\ge(\log r)^{1/4}$ and $d\ge(s_*+\beta)\sqrt{\log r}$ is resolved.
Otherwise there are unresolved slots with $j,d\to\infty$ and $d/\sqrt{\log j}\ge d/\sqrt{\log r}\ge s_*+\beta$, contradicting Steps~2 and~3.

The remaining slots are those with $d<(\log r)^{1/4}$, those with $j<(\log r)^{1/4}$, and those with $(s_*-\beta)\sqrt{\log r}<d<(s_*+\beta)\sqrt{\log r}$.
So the number $\mathcal U_r$ of unresolved slots satisfies
\[
(s_*-\beta)\sqrt{\log r}-(\log r)^{1/4}-1\le\mathcal U_r\le(s_*+\beta)\sqrt{\log r}+2(\log r)^{1/4}+2
\]
for large $r$.
Letting $\beta\downarrow0$ gives $\mathcal U_r=(s_*+o(1))\sqrt{\log r}$.
\end{proof}

The proof uses only the leading behavior $K_d(c)\to1$ of the profile.
\section{Reciprocal partial fractions}\label{se:recip}

This section proves Theorem~\ref{th:recip}.
The entries of the table on and above $r=m+\ell+1$, after Taylor deflation, are governed by the reciprocal $1/F$.
We show that, after a finite Taylor deflation, the reciprocal is again a function of the class of Subsection~\ref{su:setting}.
Its poles are the zeros of $F$.
The large zeros are located by a scaling limit on the annuli between consecutive poles of $F$.
When the weights decay slowly compared with the nodes, the limit is a bilateral sum, and its zeros come from a theta quotient.
When the weights decay fast, the limit is governed by an inverse moment of the weights or by its partial sums.
Throughout the section we assume Hypothesis~\ref{hy:H}, and condition~\eqref{eq:C} when $|b_\ell|=a$.
We use the notation of Subsection~\ref{su:tablethm}.

\subsection{Vanishing inverse moments}\label{su:shift}

\begin{lemma}\label{le:shift}
\begin{enumerate}
\item[(a)] The integer $\ell$ is finite, and $0<|b_\ell|<1$.
\item[(b)] If $|b_\ell|<a$, the series $S_\infty=\sum_iv_i/x_i$ converges absolutely and $S_\infty\ne0$.
\item[(c)] For $z$ off the poles of $F$,
\[
F_\ell(z):=z^\ell F(z)=\sum_{i\ge1}\frac{v_i}{1-x_iz},
\]
and the series converges normally on compact sets free of poles.
The function $F_\ell$ satisfies the hypotheses of Subsection~\ref{su:setting} with empty head, node ratio $q$ and weight ratio $b_\ell$.
It has a zero of order exactly $\ell$ at $0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Each increment of $\ell$ multiplies $|b/q^\ell|$ by $1/a>1$.
An increment requires $|b/q^\ell|<a$, so only finitely many increments occur.
If $\ell=0$ then $|b_\ell|=|b|<1$.
If $\ell\ge1$, the last increment was made from $\ell-1$ with $|b_{\ell-1}|<a$, so $|b_\ell|=|b_{\ell-1}|/a<1$.

(b) The terms $w_i/x_i^{\ell+1}=v_i/x_i$ have successive ratios tending to $b_\ell/q$, of modulus less than one.
So the series converges absolutely.
If $S_\infty=0$, the rule would have incremented $\ell$ once more.

(c) We argue by induction on the number of increments.
Suppose that $z^{\ell'}F=\sum_iw_ix_i^{-\ell'}/(1-x_iz)$ for some $\ell'<\ell$, with normal convergence.
The rule made an increment at $\ell'$, so $|b_{\ell'}|<a$ and $\sum_iw_i/x_i^{\ell'+1}=0$, the series converging absolutely by the argument of (b).
The identity
\[
\frac z{1-xz}=\frac1x\Bigl(\frac1{1-xz}-1\Bigr)
\]
gives, after multiplication by $w_ix_i^{-\ell'}$ and summation,
\[
z^{\ell'+1}F(z)=\sum_i\frac{w_ix_i^{-\ell'-1}}{1-x_iz}-\sum_i\frac{w_i}{x_i^{\ell'+1}}=\sum_i\frac{w_ix_i^{-\ell'-1}}{1-x_iz}.
\]
All series converge absolutely, so the rearrangement is valid.
On a compact set free of poles we have $|x_iz|\le1/2$ for large $i$, and the weights $v_i$ are absolutely summable because $|b_\ell|<1$.
This gives normal convergence.
The nodes and the node ratio are those of $F$, and $v_{i+1}/v_i=(w_{i+1}/w_i)(x_i/x_{i+1})^\ell\to b_\ell$.
Finally $F(0)\ne0$, so the zero at the origin has order exactly $\ell$.
\end{proof}

\subsection{The function between two poles}\label{su:annular}

For $j\ge1$ put
\[
\mathcal V_j(t)=F_\ell(t/x_j)=\sum_{i\ge1}\frac{v_i}{1-tx_i/x_j}.
\]
Its poles are the points $x_j/x_i$, and the $j$-th term has its pole at $t=1$.
For the offset $h=i-j$ the ratio $x_i/x_j$ tends to $q^h$, so the poles accumulate on the lattice $q^{\mathbb Z}$.
Fix $\varepsilon_1\in(0,(1-a)/2)$, let $B_1$ be the closed disk $|t-1|\le\varepsilon_1$, and put
\[
\tilde{\mathcal V}_j(t)=\mathcal V_j(t)-\frac{v_j}{1-t}.
\]
The disk $B_1$ contains no lattice point other than $1$.
We fix $\rho_1\in(a,1)$ and $i_1>1$ such that $|x_{i+1}/x_i|\le\rho_1$ for $i\ge i_1$.
Then for $i_1\le i\le k$ we have $|x_k/x_i|\le\rho_1^{k-i}$.

We use the standard notation of basic hypergeometric series for the theta product
\[
\theta(t;q)=(t;q)_\infty(q/t;q)_\infty\qquad(t\ne0).
\]
Both products converge normally on compact subsets of $\C^*=\C\setminus\{0\}$.
The zeros of $\theta(\,\cdot\,;q)$ are the points of $q^{\mathbb Z}$, and they are simple, since the zeros $q^{-k}$, $k\ge0$, of the first factor and $q^{k+1}$, $k\ge0$, of the second are distinct and each is simple.
Replacing $t$ by $qt$ moves the factor $1-t$ from the first product to the second as $1-1/t$, so
\begin{equation}\label{eq:thetaq}
\theta(qt;q)=-\frac{\theta(t;q)}t .
\end{equation}

\begin{lemma}[The bilateral regime]\label{le:bilateral}
Suppose $|b_\ell|>a$ and put
\[
\Upsilon(t)=\sum_{h\in\mathbb Z}\frac{b_\ell^{\,h}}{1-tq^h}\qquad(t\in\C^*\setminus q^{\mathbb Z}).
\]
\begin{enumerate}
\item[(a)] The series converges absolutely and locally uniformly, and
\begin{equation}\label{eq:Upsilon}
\Upsilon(t)=\frac{(q;q)_\infty^2\,\theta(b_\ell t;q)}{\theta(b_\ell;q)\,\theta(t;q)} .
\end{equation}
The zeros of $\Upsilon$ are the points $q^h/b_\ell$, $h\in\mathbb Z$, and they are simple.
\item[(b)] On every compact subset of $\C^*\setminus q^{\mathbb Z}$ we have $\mathcal V_j/v_j\to\Upsilon$ uniformly, and on $B_1$ we have $(1-t)\mathcal V_j(t)/v_j\to(1-t)\Upsilon(t)$ uniformly.
\end{enumerate}
\end{lemma}

The identity~\eqref{eq:Upsilon} is a special case of Ramanujan's ${}_1\psi_1$ summation~\cite[(17.8.2)]{DLMF}, with numerator parameter $t$, denominator parameter $tq$ and argument $b_\ell$.
We include the short proof.

\begin{proof}
(a) For $h\ge0$ the terms are $O(|b_\ell|^h)$.
For $h=-k<0$ they are $b_\ell^{-k}/(1-tq^{-k})=O(|q/b_\ell|^k/|t|)$ locally uniformly, and $a/|b_\ell|<1$.
This proves convergence.
Since $a<|b_\ell|<1$, the number $b_\ell$ is not in $q^{\mathbb Z}$, so $\theta(b_\ell;q)\ne0$.
Denote the right-hand side of~\eqref{eq:Upsilon} by $\Upsilon^*$.
Reindexing the absolutely convergent sum gives $\Upsilon(qt)=\sum_hb_\ell^{\,h}/(1-tq^{h+1})=\Upsilon(t)/b_\ell$.
By~\eqref{eq:thetaq},
\[
\frac{\Upsilon^*(qt)}{\Upsilon^*(t)}=\frac{\theta(b_\ell qt;q)/\theta(b_\ell t;q)}{\theta(qt;q)/\theta(t;q)}=\frac{-1/(b_\ell t)}{-1/t}=\frac1{b_\ell}.
\]
Both functions are meromorphic on $\C^*$ with at most simple poles on $q^{\mathbb Z}$.
At $t=1$ we have $(1-t)\Upsilon(t)\to1$.
Also $\theta(t;q)/(1-t)=(qt;q)_\infty(q/t;q)_\infty\to(q;q)_\infty^2$, so $(1-t)\Upsilon^*(t)\to1$ as well.
Hence the difference $\Upsilon-\Upsilon^*$ is holomorphic near $1$.
It satisfies the same equation $X(qt)=X(t)/b_\ell$, so it is holomorphic near every point of $q^{\mathbb Z}$, hence on $\C^*$.
Write its Laurent series as $\sum_hc_ht^h$.
The functional equation gives $c_h(q^h-1/b_\ell)=0$.
Since $1<|1/b_\ell|<1/a$, no $q^h$ equals $1/b_\ell$, so every $c_h$ vanishes and $\Upsilon=\Upsilon^*$.
The zeros of $\Upsilon^*$ are those of $\theta(b_\ell t;q)$, namely the simple zeros $q^h/b_\ell$, and none of them lies on $q^{\mathbb Z}$.

(b) Let $K\subset\{l\le|t|\le R\}$ be compact and free of lattice points.
Fix $\gamma_1\in(|b_\ell|,1)$ and $\lambda_1\in(a/|b_\ell|,1)$, and enlarge $i_1$ so that $|v_{i+1}/v_i|\le\gamma_1$ and $|(x_{i+1}/v_{i+1})/(x_i/v_i)|\le\lambda_1$ for $i\ge i_1$.
Let $j$ be large and consider the term with index $i$ divided by $v_j$.
\begin{itemize}
\item If $i=j+h$ with $h\ge1$ and $R\rho_1^h\le1/2$, then $|tx_i/x_j|\le1/2$ and the term is at most $2|v_{j+h}/v_j|\le2\gamma_1^h$.
\item If $i=j-h$ with $i\ge i_1$ and $l\rho_1^{-h}\ge2$, then $|tx_i/x_j|\ge2$, so $|1-tx_i/x_j|\ge|tx_i/x_j|/2$, and the term is at most
\[
\frac2l\Bigl|\frac{v_i}{v_j}\Bigr|\Bigl|\frac{x_j}{x_i}\Bigr|=\frac2l\Bigl|\frac{x_j/v_j}{x_i/v_i}\Bigr|\le\frac2l\lambda_1^h.
\]
\item If $i<i_1$, then $|tx_i/x_j|\ge2$ for large $j$, and the term is at most $2|v_i||x_j/x_i|/(l|v_j|)=O(|x_j/v_j|)$.
This tends to zero, since $x_j/v_j$ has successive ratios tending to $q/b_\ell$, of modulus less than one.
\item For each of the finitely many remaining offsets $h$, the term tends to $b_\ell^{\,h}/(1-tq^h)$ uniformly on $K$, because $v_{j+h}/v_j\to b_\ell^{\,h}$, $x_{j+h}/x_j\to q^h$, and $|1-tq^h|$ is bounded below on $K$.
\end{itemize}
The first two bounds are summable majorants independent of $j$, and the third covers finitely many terms.
Dominated convergence of the series gives $\mathcal V_j/v_j\to\Upsilon$ uniformly on $K$.
On $B_1$ the term $i=j$ of $(1-t)\mathcal V_j/v_j$ equals one.
For every other offset $h$ the point $q^{-h}$ lies outside $B_1$ at distance at least $(1-a)/2$, and the same bounds apply with $l=1-\varepsilon_1$ and $R=1+\varepsilon_1$.
This gives the second assertion.
\end{proof}

Suppose now that $|b_\ell|\le a$.
Put $\mathcal M_j=S_\infty$ if $|b_\ell|<a$ and $\mathcal M_j=S_j$ if $|b_\ell|=a$.

\begin{lemma}[The moment regimes]\label{le:moment}
Suppose $|b_\ell|\le a$.
\begin{enumerate}
\item[(a)] For large $j$ we have $\mathcal M_j\ne0$, and
\[
\frac{v_j}{x_j\mathcal M_j}\to0,\qquad\frac{\mathcal M_{j+1}}{\mathcal M_j}\to1 .
\]
\item[(b)] On every compact subset of $\C^*\setminus q^{\mathbb Z}$ we have $\mathcal V_j(t)/(x_j\mathcal M_j)\to-1/t$ uniformly.
On $B_1$ we have $\tilde{\mathcal V}_j(t)/(x_j\mathcal M_j)\to-1/t$ uniformly, and $\tilde{\mathcal V}_j'=O(|x_j\mathcal M_j|)$ uniformly on the disk $|t-1|\le\varepsilon_1/2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $|b_\ell|<a$, then $\mathcal M_j=S_\infty\ne0$ by Lemma~\ref{le:shift}(b), and $v_j/x_j\to0$ because its successive ratios tend to $b_\ell/q$.
If $|b_\ell|=a$, condition~\eqref{eq:C} states that $v_j/(x_jS_j)\to0$.
In particular $S_j\ne0$ for large $j$, and $S_{j+1}/S_j=1+v_j/(x_jS_j)\to1$.

(b) Let $K\subset\{l\le|t|\le R\}$ be compact and free of lattice points.
Division by $x_j$ gives
\[
\frac{\mathcal V_j(t)}{x_j}=\sum_i\frac{v_i}{x_i}\cdot\frac1{x_j/x_i-t}.
\]
We first show that the multipliers $1/(x_j/x_i-t)$ are bounded on $K$, uniformly in $i$, for large $j$.
If $|x_j/x_i|<l/2$, then $|x_j/x_i-t|\ge l/2$.
If $|x_j/x_i|>2R$, then $|x_j/x_i-t|\ge R$.
For $i\ge i_1$ the remaining indices satisfy $l/2\le\rho_1^{|j-i|}$ when $i<j$, or $2R\ge\rho_1^{-(i-j)}$ when $i>j$, so they have bounded offsets.
For $i<i_1$ we have $x_j/x_i\to0$, so these indices fall under the first case for large $j$.
For each of the finitely many bounded offsets $h=i-j$ the point $x_j/x_i$ tends to $q^{-h}$, and $|q^{-h}-t|$ is bounded below on $K$.
This proves the bound.

\emph{The strict regime $|b_\ell|<a$.}
The numbers $v_i/x_i$ are absolutely summable, and for each fixed $i$ the multiplier tends to $-1/t$ uniformly on $K$.
Dominated convergence gives $\mathcal V_j/x_j\to-S_\infty/t$ uniformly on $K$.
On $B_1$ omit the term $i=j$.
The other offsets have $x_j/x_i\to q^{-h}$ with $h\ne0$, at distance at least $(1-a)/2$ from $B_1$, and the same argument gives $\tilde{\mathcal V}_j/x_j\to-S_\infty/t$ uniformly on $B_1$.

\emph{The critical regime $|b_\ell|=a$.}
For $i<j$ put $u=x_j/x_i$.
The term with index $i$ is $v_iu/(u-t)$, and
\[
\frac u{u-t}+\frac ut=\frac{u^2}{t(u-t)} .
\]
The sum of the terms $-v_iu/t$ over $i<j$ is $-x_jS_j/t$.
By the bound on the multipliers the error is at most $C\sum_{i<j}|v_i||x_j/x_i|^2$.
The numbers $x_i^2/v_i$ have successive ratios tending to $q^2/b_\ell$, of modulus $a$.
Fix $\lambda_2\in(a,1)$ and enlarge $i_1$ so that these ratios have modulus at most $\lambda_2$ for $i\ge i_1$.
For $i_1\le i<j$ this gives $|v_i/v_j||x_j/x_i|^2\le\lambda_2^{j-i}$, with sum at most $1/(1-\lambda_2)$.
For $i<i_1$ the terms are $O(|x_j|^2)$, and $|x_j|^2/|v_j|\to0$ because its successive ratios tend to $a^2/a=a$.
The terms with $i\ge j$ have bounded multipliers on $K$, and $\sum_{i\ge j}|v_i|=O(|v_j|)$ by the ratio limit $|b_\ell|<1$.
Hence $\mathcal V_j(t)=-x_jS_j/t+O(|v_j|)$ uniformly on $K$.
On $B_1$ the same argument, with the term $i=j$ omitted, gives $\tilde{\mathcal V}_j(t)=-x_jS_j/t+O(|v_j|)$.
By~\eqref{eq:C} the error is $o(|x_jS_j|)$.

In both regimes the derivative bound follows from Cauchy's estimate on circles of radius $\varepsilon_1/2$ about the points of $|t-1|\le\varepsilon_1/2$.
\end{proof}

\subsection{The zeros of $F$}\label{su:zeros}

Let $\iota=0$ if $|b_\ell|>a$ and $\iota=1$ if $|b_\ell|\le a$.
Fix $\varkappa\in(a,1)$, with $\varkappa>a/|b_\ell|$ in the bilateral case.
For large $j$ put $\Gamma_j=\{|z|=\varkappa/|x_j|\}$.
Since $|x_{j+1}/x_j|\le\rho_1$ for $j\ge i_1$, the radii increase strictly to infinity.
In the coordinate $t=x_jz$ the region between $\Gamma_j$ and $\Gamma_{j+1}$ is the annulus
\[
\mathcal Y_j=\{\varkappa\le|t|\le\varkappa|x_j/x_{j+1}|\},
\]
whose outer radius tends to $\varkappa/a$.

\begin{proposition}\label{pr:zeros}
There is $j_0$ such that for every $j\ge j_0$ the following hold.
\begin{enumerate}
\item[(a)] $F$ has no zero on $\Gamma_j$ and exactly one zero $z_j$ between $\Gamma_j$ and $\Gamma_{j+1}$.
It is simple.
Put $\tilde t_j=x_jz_j$.
Then $\tilde t_j\to1/b_\ell$ if $|b_\ell|>a$, and $1-\tilde t_j\sim v_j/(x_j\mathcal M_j)$ if $|b_\ell|\le a$.
\item[(b)] Inside $\Gamma_j$ the function $F$ has exactly $j-1$ poles and exactly $j-1-\ell-\iota$ zeros, counted with multiplicity.
\item[(c)] The reciprocal $1/F$ has a simple pole at $z_j$, and with $\hat x_{(j)}=1/z_j$,
\[
\hat w_{(j)}:=\lim_{z\to z_j}\frac{1-\hat x_{(j)}z}{z^{\ell+2}F(z)}=-\frac{x_j^2}{\tilde t_j^{\,3}\,\mathcal V_j'(\tilde t_j)} .
\]
\item[(d)] As $j\to\infty$,
\[
\hat w_{(j)}\sim-\frac{x_j^2\,b_\ell^{\,3}}{v_j\,\Upsilon'(1/b_\ell)}\quad(|b_\ell|>a),\qquad
\hat w_{(j)}\sim-\frac{v_j}{\mathcal M_j^2}\quad(|b_\ell|\le a),
\]
and
\[
\frac{\hat x_{(j+1)}}{\hat x_{(j)}}\to q,\qquad\frac{\hat w_{(j+1)}}{\hat w_{(j)}}\to\hat b,\qquad 0<|\hat b|<1 .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Choose $\varkappa'<\varkappa$ and $\varkappa''>\varkappa/a$ such that the closed annulus $\mathcal Y'=\{\varkappa'\le|t|\le\varkappa''\}$ contains the lattice point $1$ and no other lattice point.
This is possible because $a<\varkappa$ and $\varkappa/a<1/a$.
In the bilateral case we also require that $1/b_\ell$ is the only zero of $\Upsilon$ in $\mathcal Y'$.
The zeros of $\Upsilon$ have moduli $a^h/|b_\ell|$.
The value $h=0$ gives $1/|b_\ell|$, which lies strictly between $\varkappa$ and $\varkappa/a$, because $|b_\ell|<1$ and $\varkappa>a/|b_\ell|$.
The neighbors $a/|b_\ell|<\varkappa$ and $1/(a|b_\ell|)>1/a>\varkappa/a$ lie strictly outside, so the requirement can be met.
For large $j$ the annulus $\mathcal Y_j$ lies in $\mathcal Y'$.

For large $j$ the only pole of $\mathcal V_j$ in $\mathcal Y'$ is $t=1$.
Indeed, the pole $x_j/x_i$ with $i=j+h$ tends to $q^{-h}$ for each fixed $h$, which lies outside $\mathcal Y'$ for $h\ne0$.
For $i\ge i_1$ with $|i-j|$ large the bound $|x_k/x_i|\le\rho_1^{k-i}$ puts the pole outside $\mathcal Y'$, and for $i<i_1$ the pole tends to $0$.

Put $\Xi_j(t)=(1-t)\mathcal V_j(t)/v_j$ in the bilateral case and $\Xi_j(t)=(1-t)\mathcal V_j(t)/(x_j\mathcal M_j)$ otherwise.
In the second case $\Xi_j=v_j/(x_j\mathcal M_j)+(1-t)\tilde{\mathcal V}_j/(x_j\mathcal M_j)$ on $B_1$.
By Lemmas~\ref{le:bilateral} and~\ref{le:moment}, applied on $B_1$ and on the compact set $\mathcal Y'\setminus\{|t-1|<\varepsilon_1\}$, $\Xi_j$ converges uniformly on $\mathcal Y'$ to
\[
\Xi(t)=(1-t)\Upsilon(t)\quad(|b_\ell|>a),\qquad\Xi(t)=-\frac{1-t}t\quad(|b_\ell|\le a).
\]
Each limit has exactly one zero in $\mathcal Y'$, at $t_\infty=1/b_\ell$ or $t_\infty=1$ respectively, and it is simple.
The zeros of $\Xi_j$ in $\mathcal Y'$ are the zeros of $\mathcal V_j$ there, because the value of $(1-t)\mathcal V_j(t)$ at $t=1$ is $v_j\ne0$.

(a) The point $t_\infty$ lies strictly between the circles $|t|=\varkappa$ and $|t|=\varkappa/a$.
Choose a closed disk $B_\infty$ about $t_\infty$ inside this open annulus, so small that $\Xi$ has no other zero in it.
For large $j$ it lies inside $\mathcal Y_j$.
By Rouch\'e's theorem $\Xi_j$ has exactly one zero in $B_\infty$, and it is simple.
On the compact set $\mathcal Y'\setminus B_\infty^\circ$ the limit $\Xi$ has a positive minimum modulus, so $\Xi_j$ has no zero there for large $j$.
So $\mathcal V_j$ has exactly one zero $\tilde t_j$ in $\mathcal Y_j$, none on its boundary, and $\tilde t_j\to t_\infty$.
The zeros of $F$ away from the origin are those of $F_\ell=z^\ell F$, so $z_j=\tilde t_j/x_j$ is the only zero of $F$ between $\Gamma_j$ and $\Gamma_{j+1}$, and none lies on $\Gamma_j$.
In the moment regimes the equation $\mathcal V_j(\tilde t_j)=0$ reads $1-\tilde t_j=-v_j/\tilde{\mathcal V}_j(\tilde t_j)$.
By Lemma~\ref{le:moment}(b), $\tilde{\mathcal V}_j(\tilde t_j)=-x_j\mathcal M_j(1+o(1))$, which gives the asymptotic for $1-\tilde t_j$.

(b) A pole $1/x_i$ lies inside $\Gamma_j$ exactly when $|x_j/x_i|<\varkappa$.
For large $j$ this holds for every $i<j$, by the argument used above for the poles of $\mathcal V_j$, and it fails for every $i\ge j$.
So there are $j-1$ poles inside.
The circle $\Gamma_j$ corresponds to $|t|=\varkappa$, on which $\mathcal V_j/v_j\to\Upsilon$ or $\mathcal V_j/(x_j\mathcal M_j)\to-1/t$ uniformly.
Both limits have no zero on this circle.
So the winding number of $F_\ell$ along $\Gamma_j$ equals that of the limit along $|t|=\varkappa$.
For $-1/t$ it is $-1$.
For $\Upsilon$ it is $0$.
Indeed, by~\eqref{eq:Upsilon} it suffices to show that $t\mapsto\theta(t;q)$ and $t\mapsto\theta(b_\ell t;q)$ have winding number zero along $|t|=\varkappa$.
The arguments $t$ and $b_\ell t$ have moduli $\varkappa$ and $|b_\ell|\varkappa$, both in $(a,1)$, the latter because $\varkappa>a/|b_\ell|$.
For $|u|\in(a,1)$ every factor $1-uq^i$ and $1-q^{i+1}/u$ of $\theta(u;q)$ has the form $1-w$ with $|w|<1$, so it has a continuous logarithm on the circle, given by the principal branch.
The sum of these logarithms converges uniformly, so the infinite product has a continuous logarithm, and its winding number is zero.
By the argument principle the number of zeros of $F_\ell$ inside $\Gamma_j$ minus the number of poles is $-\iota$.
The zeros of $F_\ell$ inside $\Gamma_j$ are the zeros of $F$ together with the zero of order $\ell$ at the origin.
Hence $F$ has $j-1-\ell-\iota$ zeros inside $\Gamma_j$.

(c) Since $z_j$ is a simple zero of $F$, the function $1/F$ has a simple pole there.
In the coordinate $t=x_jz$ we have $1-\hat x_{(j)}z=-(t-\tilde t_j)/\tilde t_j$ and $z^{\ell+2}F(z)=z^2F_\ell(z)=t^2\mathcal V_j(t)/x_j^2$.
Letting $t\to\tilde t_j$ gives the formula.

(d) In the bilateral case $1/b_\ell$ is not a lattice point.
Cauchy's estimate on a small circle about $1/b_\ell$ turns the uniform convergence of Lemma~\ref{le:bilateral}(b) into $\mathcal V_j'/v_j\to\Upsilon'$ uniformly near $1/b_\ell$.
Hence $\mathcal V_j'(\tilde t_j)/v_j\to\Upsilon'(1/b_\ell)$, which is nonzero because the zero is simple.
This gives the first asymptotic.
In the moment regimes, $\mathcal V_j'(t)=v_j/(1-t)^2+\tilde{\mathcal V}_j'(t)$.
At $\tilde t_j$ the first term is asymptotic to $(x_j\mathcal M_j)^2/v_j$ by (a), and the second is $O(|x_j\mathcal M_j|)$ by Lemma~\ref{le:moment}(b).
Their ratio is $O(|v_j/(x_j\mathcal M_j)|)\to0$.
So $\mathcal V_j'(\tilde t_j)\sim(x_j\mathcal M_j)^2/v_j$, and with $\tilde t_j\to1$ this gives the second asymptotic.
Since $\tilde t_j$ has a nonzero limit, $\hat x_{(j+1)}/\hat x_{(j)}=(x_{j+1}/x_j)(\tilde t_j/\tilde t_{j+1})\to q$.
In the bilateral case $\hat w_{(j+1)}/\hat w_{(j)}\to q^2/b_\ell$, of modulus $a^2/|b_\ell|<a$.
In the moment regimes $\hat w_{(j+1)}/\hat w_{(j)}\to b_\ell$ by Lemma~\ref{le:moment}(a), and $0<|b_\ell|\le a$.
\end{proof}

\subsection{Closure and the canonical products}\label{su:closure}

\begin{proof}[Proof of Theorem~\ref{th:recip}]
Let $j_0$ be as in Proposition~\ref{pr:zeros}.
By Proposition~\ref{pr:zeros}(a),(b), the zeros of $F$ inside $\Gamma_{j_0}$ are finitely many, and for $k\ge j_0$ the zero $z_k$ is the only one between $\Gamma_k$ and $\Gamma_{k+1}$.
Inside $\Gamma_k$ there are $k-1-\ell-\iota$ zeros, so in the listing by nondecreasing modulus $z_k$ occupies the position $j=k-\ell-\iota$.
This proves (a), with $j_1=j_0-\ell-\iota$ and $\hat x_j=\hat x_{(j+\ell+\iota)}$, and $|\hat x_{j+1}|<|\hat x_j|$ for $j\ge j_1$.

(b) The function $\hat F$ is holomorphic at $0$, since $1/F$ is holomorphic there and its Taylor polynomial $\mathcal K$ of degree $\ell+1$ has been subtracted before division by $z^{\ell+2}$.
Its other poles are the zeros of $F$, with the same orders, and at each of them $\hat F$ has the principal part of $1/(z^{\ell+2}F)$.
At $z_j$ with $j\ge j_0$ this principal part is $\hat w_{(j)}/(1-\hat x_{(j)}z)$ by Proposition~\ref{pr:zeros}(c).

We bound $\hat F$ on $\Gamma_j$.
The term $\mathcal K(z)/z^{\ell+2}$ is $O(1/|z|)=O(|x_j|)$ there.
By the proof of Proposition~\ref{pr:zeros}(b), $|\mathcal V_j|\ge c|v_j|$ or $|\mathcal V_j|\ge c|x_j\mathcal M_j|$ on $|t|=\varkappa$, with some $c>0$.
Since $z^{\ell+2}F(z)=t^2\mathcal V_j(t)/x_j^2$,
\[
\sup_{\Gamma_j}|\hat F|=O(|x_j|)+O\Bigl(\frac{|x_j|^2}{|v_j|}\Bigr)\quad(|b_\ell|>a),\qquad
\sup_{\Gamma_j}|\hat F|=O(|x_j|)+O\Bigl(\frac{|x_j|}{|\mathcal M_j|}\Bigr)\quad(|b_\ell|\le a).
\]
The sequence $|x_j|^2/|v_j|$ has successive ratios tending to $a^2/|b_\ell|<1$, and $|x_j/\mathcal M_j|$ has successive ratios tending to $a$ by Lemma~\ref{le:moment}(a).
Hence $\sup_{\Gamma_j}|\hat F|\to0$.

Let $z$ be a point that is not a pole of $\hat F$, let $\varsigma_j=\varkappa/|x_j|$ be the radius of $\Gamma_j$, and let $j$ be so large that $\varsigma_j>|z|$.
By the residue theorem,
\[
\frac1{2\pi i}\int_{\Gamma_j}\frac{\hat F(\zeta)}{\zeta-z}\,d\zeta=\hat F(z)+\sum_w\operatorname{Res}_{\zeta=w}\frac{\hat F(\zeta)}{\zeta-z},
\]
the sum over the poles $w$ of $\hat F$ inside $\Gamma_j$.
Let $\pi_w$ be the principal part of $\hat F$ at $w$, a rational function vanishing at infinity.
Then $\hat F-\pi_w$ is holomorphic at $w$, so the residue at $w$ equals that of $\pi_w(\zeta)/(\zeta-z)$.
This rational function is $O(|\zeta|^{-2})$ at infinity and has poles only at $w$ and $z$.
So its residues add up to zero, and the residue at $w$ is $-\pi_w(z)$.
The integral is at most $\varsigma_j\sup_{\Gamma_j}|\hat F|/(\varsigma_j-|z|)\to0$.
Hence $\hat F(z)=\lim_j\sum_{w\text{ inside }\Gamma_j}\pi_w(z)$.
For $j\ge j_0$ the poles between $\Gamma_{j_0}$ and $\Gamma_j$ contribute $\sum_{j_0\le k<j}\hat w_{(k)}/(1-\hat x_{(k)}z)$.
By Proposition~\ref{pr:zeros}(d) the weights decay geometrically and $\hat x_{(k)}z\to0$, so this series converges normally on compact sets free of poles.
Therefore
\[
\hat F(z)=\sum_{w\text{ inside }\Gamma_{j_0}}\pi_w(z)+\sum_{j\ge j_1}\frac{\hat w_j}{1-\hat x_jz},\qquad\hat w_j=\hat w_{(j+\ell+\iota)} .
\]
A pole $w=1/\xi$ inside $\Gamma_{j_0}$ of order $h$ has $\pi_w(z)=\sum_{e=1}^hc_e(1-\xi z)^{-e}$ with $c_h\ne0$.
Since $(1-\xi z)^{-e}=\sum_k\binom{k+e-1}{e-1}\xi^kz^k$, its Taylor coefficients are $P_\xi(k)\xi^k$ with
\[
P_\xi(k)=\sum_{e=1}^hc_e\binom{k+e-1}{e-1},
\]
a polynomial of degree exactly $h-1$ in $k$, with leading coefficient $c_h/(h-1)!$.
The tail nodes $\hat x_j$, $j\ge j_1$, are distinct, smaller in modulus than every head node, and have ratio limit $q$.
The weights are nonzero and have ratio limit $\hat b$, with $0<|\hat b|<1$.
Exchanging the summations near $0$ by absolute convergence, the Taylor coefficients of $\hat F$ have the form~\eqref{eq:moments}.
The asymptotics of $\hat w_j$ are Proposition~\ref{pr:zeros}(d).

(c) The product $\mathcal D(z)=\prod_i(1-x_iz)$ converges normally since $\sum_i|x_i|<\infty$.
For $z$ off the poles,
\[
\mathcal B(z)=F(z)\mathcal D(z)=\sum_iw_i\prod_{p\ne i}(1-x_pz).
\]
On $|z|\le R$ the $i$-th term is at most $|w_i|\prod_p(1+|x_p|R)$, so the series converges normally on compact sets.
Hence $\mathcal B$ is entire.
At the pole $1/x_i$ only the $i$-th term survives, and $\mathcal B(1/x_i)=w_i\prod_{p\ne i}(1-x_p/x_i)\ne0$, since the nodes are distinct.
So the zeros of $\mathcal B$ are exactly the zeros of $F$, with the same multiplicities.

We show that $\mathcal B$ has order zero.
By Lemma~\ref{le:nodes}(a),(c) there are $C\ge1$ and $\rho<1$ with $|x_p|\le C\rho^p$ for all $p$.
Let $R\ge1$ and let $N_R$ be the least integer with $\rho^{N_R}\le1/(1+CR)$.
Then
\[
\prod_p(1+|x_p|R)\le(1+CR)^{N_R}\exp\Bigl(\sum_{p>N_R}CR\rho^p\Bigr)\le(1+CR)^{N_R}\exp\Bigl(\frac\rho{1-\rho}\Bigr).
\]
Since $N_R=O(\log(2+R))$, we get $\log\max_{|z|\le R}|\mathcal B(z)|=O(\log^2(2+R))$.
So $\mathcal B$ is an entire function of order zero.
By Hadamard's factorization theorem it equals $\mathcal B(0)$ times the canonical product of genus zero over its zeros, with multiplicity.
This product is $\prod_j(1-\hat x_jz)=\hat{\mathcal D}(z)$, which converges because $\sum_j|\hat x_j|<\infty$.
Since $\mathcal B(0)=F(0)$, we obtain $\mathcal B=F(0)\hat{\mathcal D}$.
\end{proof}

Theorem~\ref{th:recip}(c) has two consequences that we use below.
The entire functions $\mathcal B$ and $\mathcal D$ have no common zero.
Off the zeros and poles of $F$,
\begin{equation}\label{eq:Drecip}
\mathcal D=\frac{\mathcal B}F=F(0)\hat{\mathcal D}\Bigl(\mathcal K+z^{\ell+2}\hat F\Bigr)=F(0)\Bigl(\mathcal K\hat{\mathcal D}+z^{\ell+2}\hat{\mathcal B}\Bigr),\qquad\hat{\mathcal B}=\hat F\hat{\mathcal D},
\end{equation}
and by continuation this identity of entire functions holds on $\C$.

\subsection{The drift of the reciprocal grid}\label{su:recipdrift}

Theorem~\ref{th:recip} gives the ratio limits of the reciprocal nodes and weights.
The error $e_m$ in Theorem~\ref{th:tablepoles}(b) is computed from the drift of these ratios, so it is useful to bound that drift by the drift of the data.
The proof of Proposition~\ref{pr:zeros} gives such a bound once each limit in it is made quantitative.
In the moment regimes the answer contains an inverse-moment term, and an example shows that this term cannot be dropped.

We keep the notation of Subsections~\ref{su:annular} and~\ref{su:zeros} and write $\beta=b_\ell$.
For $i\ge1$ and $j\ge j_1$ put
\[
\delta(i)=\Bigl|\frac{x_{i+1}}{x_i}-q\Bigr|+\Bigl|\frac{w_{i+1}}{w_i}-b\Bigr|,\qquad
\hat\delta(j)=\Bigl|\frac{\hat x_{j+1}}{\hat x_j}-q\Bigr|+\Bigl|\frac{\hat w_{j+1}}{\hat w_j}-\hat b\Bigr|,
\]
and $\delta^*(N)=\sup_{i\ge N}\delta(i)$.
Then $\delta_r=\delta^*(\lfloor r/2\rfloor)$ in the notation of~\eqref{eq:er}, and the corresponding drift of $\hat F$ is $\hat\delta_m=\sup\{\hat\delta(j):j\ge\lfloor m/2\rfloor,\ j\ge j_1\}$.
Let $\hat e_m=\hat s^m+\hat\delta_m$ be the number $e_m$ of~\eqref{eq:er} for $\hat F$, with a number $\hat s<1$ chosen for $\hat F$ as in~\eqref{eq:er}.

\begin{proposition}\label{pr:recipdrift}
Assume Hypothesis~\ref{hy:H}, and~\eqref{eq:C} if $|\beta|=a$.
For $j\ge j_1$ put $k=j+\ell+\iota$.
Let $\sigma<1$ satisfy $\sigma>\max(|\beta|,a/|\beta|)$ in the bilateral regime and $\sigma>\max(a,|\beta|/a)$ in the strict moment regime.
\begin{enumerate}
\item[(a)] There is $C$ such that for all large $j$ the following hold.
If $|\beta|>a$, then $\hat\delta(j)\le C\bigl(\sigma^k+\sum_{i\ge1}\sigma^{|k-i|}\delta(i)\bigr)$.
If $|\beta|<a$, then $\hat\delta(j)\le C\bigl(\delta(k)+\sigma^k\bigr)$.
If $|\beta|=a$, then $\hat\delta(j)\le C\bigl(\delta(k)+|v_k/(x_kS_k)|\bigr)$.
\item[(b)] Put $N=\lfloor m/2\rfloor+\ell+\iota$.
For all large $m$ the number $\hat e_m-\hat s^m$ is at most a constant times
\[
\delta^*(\lfloor N/2\rfloor)+\sigma^{N/2},\qquad\delta^*(N)+\sigma^N,\qquad\delta^*(N)+\sup_{k\ge N}\Bigl|\frac{v_k}{x_kS_k}\Bigr|
\]
in the bilateral, the strict moment and the critical regime, respectively.
\item[(c)] Let $0<q<1$ and $x_i=w_i=q^{i-1}$.
Then $\ell=0$, the regime is critical,~\eqref{eq:C} holds, and $\delta(i)=0$ for every $i$.
Nevertheless
\[
\frac{\hat w_{j+1}}{\hat w_j}=q\Bigl(1-\frac2{k-1}+O(k^{-2})\Bigr),
\]
so that $\hat\delta(j)\ge q/j$ and $\hat e_m\ge q/m$ for all large $j$ and $m$.
\end{enumerate}
\end{proposition}

All three bounds in (b) use only the data of $F$.
The example in (c) is the function of Proposition~\ref{pr:positive} when $q=1/2$.
Its data have no drift at all, but the zeros of $F$ feel the slowly growing partial sums $S_k=k-1$, and the reciprocal grid drifts at the rate $1/m$.
So the inverse-moment term in the critical bound cannot be omitted, and no bound by the drift of the data alone holds in that regime.

\begin{proof}
Throughout, $j$ is large and $k=j+\ell+\iota$.
By the proof of Theorem~\ref{th:recip}, $\hat x_j=1/z_k$ and $\hat w_j=\hat w_{(k)}$ in the notation of Proposition~\ref{pr:zeros}, so by Proposition~\ref{pr:zeros}(c)
\begin{equation}\label{eq:recipexact}
\hat x_j=\frac{x_k}{\tilde t_k},\qquad\hat w_j=-\frac{x_k^2}{\tilde t_k^{\,3}\,\mathcal V_k'(\tilde t_k)} .
\end{equation}
The ratios $x_{i+1}/x_i$ and $w_{i+1}/w_i$ stay in a compact set that avoids zero.
So the ratios of consecutive values of $v_i=w_i/x_i^\ell$, of $x_i/v_i$ and of $x_i^2/v_i$ differ from their limits $\beta$, $q/\beta$ and $q^2/\beta$ by at most $C\delta(i)$.

\emph{The bilateral regime.}
Fix $\sigma_0$ with $\max(|\beta|,a/|\beta|)<\sigma_0<\sigma$.
Then $\sigma_0>a$, since $a/|\beta|>a$.
Enlarge $i_1$ so that for $i\ge i_1$ the consecutive ratios of $x_i$, of $v_i$ and of $x_i/v_i$ have modulus at most $\sigma_0$.
Let $B$ be a closed disk about $1/\beta$, and $B'$ the concentric closed disk of twice its radius, so small that $B'$ contains no point of $q^{\mathbb Z}$ and no zero of $\Upsilon$ other than $1/\beta$.
Put $\mathrm{Br}_k=\sigma_0^k+\sum_{i\ge1}\sigma_0^{|k-i|}\delta(i)$.
We claim that
\begin{equation}\label{eq:Vdrift}
\sup_{t\in B'}\bigl|\mathcal V_k(t)/v_k-\Upsilon(t)\bigr|\le C\,\mathrm{Br}_k .
\end{equation}
Write $i=k+h$.
For $h\ge1$ compare the term $(v_{k+h}/v_k)/(1-tx_{k+h}/x_k)$ of $\mathcal V_k/v_k$ with $\beta^h/(1-tq^h)$.
For $h\le-1$ and $i\ge1$ write the term as
\[
\frac{(x_k/v_k)/(x_i/v_i)}{x_k/x_i-t}
\]
and compare it with $\beta^h/(1-tq^h)=(q/\beta)^{-h}/(q^{-h}-t)$.
In both cases the numerator and the node ratio are products of $|h|$ consecutive ratios.
If all indices involved are at least $i_1$, then by~\eqref{eq:telescope} each product differs from its limit by at most $C\sigma_0^{|h|-1}\sum_p\delta(p)$, the sum over the $|h|$ intervening indices $p$, and the limits have modulus at most $\sigma_0^{|h|}$.
The denominators are bounded away from zero on $B'$, uniformly in $h$ and $k$.
For large $|h|$ this holds because $|tx_{k+h}/x_k|\le1/2$, respectively $|x_k/x_i|\le1/2$, while $|t|\ge1$ on $B'$.
For bounded $|h|$ it holds because the node ratios tend to $q^h$ and $B'$ has positive distance from $q^{\mathbb Z}$.
Hence each such term differs from its limit by at most $C\sigma_0^{|h|-1}\sum_p\delta(p)$.
The terms with $i<i_1$ are $O(|x_k/v_k|)=O(\sigma_0^k)$.
The limit terms with $k+h\le0$ have total modulus $O((a/|\beta|)^k)=O(\sigma_0^k)$.
Summing first over the lengths $|h|$ of the products that contain a given index $p$ gives
\[
\sum_{h\ge1}\sigma_0^{h-1}\sum_{p=k}^{k+h-1}\delta(p)+\sum_{h\ge1}\sigma_0^{h-1}\sum_{p=k-h}^{k-1}\delta(p)\le\frac{2}{\sigma_0(1-\sigma_0)}\sum_{p\ge1}\sigma_0^{|k-p|}\delta(p).
\]
This proves~\eqref{eq:Vdrift}.
Cauchy's estimate on $B'$ gives the same bound for $(\mathcal V_k/v_k)'-\Upsilon'$ on $B$.

Since $1/\beta$ is a simple zero of $\Upsilon$, there is $c>0$ with $|\Upsilon(t)|\ge c|t-1/\beta|$ on $B$.
The zero $\tilde t_k$ tends to $1/\beta$ by Proposition~\ref{pr:zeros}(a), so it lies in $B$, and $|\Upsilon(\tilde t_k)|=|\Upsilon(\tilde t_k)-\mathcal V_k(\tilde t_k)/v_k|\le C\mathrm{Br}_k$.
Hence $|\tilde t_k-1/\beta|\le C\mathrm{Br}_k$, and $\mathcal V_k'(\tilde t_k)/v_k=\Upsilon'(1/\beta)(1+O(\mathrm{Br}_k))$ with $\Upsilon'(1/\beta)\ne0$.
By~\eqref{eq:recipexact},
\[
\hat x_j=\beta x_k\bigl(1+O(\mathrm{Br}_k)\bigr),\qquad\hat w_j=-\frac{x_k^2\beta^3}{v_k\,\Upsilon'(1/\beta)}\bigl(1+O(\mathrm{Br}_k)\bigr).
\]
A shift of the convolution by one index costs at most the factor $1/\sigma_0$, so $\mathrm{Br}_{k+1}\le\sigma_0^{-1}\mathrm{Br}_k$, and $\delta(k)\le\mathrm{Br}_k$.
Taking ratios,
\[
\frac{\hat x_{j+1}}{\hat x_j}=\frac{x_{k+1}}{x_k}\bigl(1+O(\mathrm{Br}_k)\bigr),\qquad
\frac{\hat w_{j+1}}{\hat w_j}=\Bigl(\frac{x_{k+1}}{x_k}\Bigr)^2\frac{v_k}{v_{k+1}}\bigl(1+O(\mathrm{Br}_k)\bigr),
\]
and $\hat b=q^2/\beta$.
So $\hat\delta(j)\le C\mathrm{Br}_k$, and $\mathrm{Br}_k$ is at most the bound in (a) since $\sigma_0<\sigma$.

\emph{The moment regimes.}
Put $M_k=\mathcal M_k$, $\alpha_k=v_k/(x_kM_k)$ and
\[
R_k(t)=\frac{\tilde{\mathcal V}_k(t)}{x_kM_k}=\frac1{M_k}\sum_{i\ne k}\frac{v_i}{x_i}\cdot\frac1{x_k/x_i-t}.
\]
Let $\varepsilon_k=\sigma^k$ in the strict regime and $\varepsilon_k=|\alpha_k|$ in the critical regime.
We claim that, uniformly on $B_1$,
\begin{equation}\label{eq:Rk}
R_k(t)=-\frac1t+O(\varepsilon_k),\qquad|\alpha_k|=O(\varepsilon_k).
\end{equation}
By the proof of Lemma~\ref{le:moment}, the multipliers $1/(x_k/x_i-t)$ with $i\ne k$ are bounded on $B_1$, uniformly in $i$, for large $k$.
For $i<k$ put $u=x_k/x_i$.
Then
\[
\frac1{u-t}+\frac1t=\frac{u}{t(u-t)},
\]
so the term of index $i$ differs from $-(v_i/x_i)/t$ by at most $C|v_i/x_i|\,|x_k/x_i|$.
For $i>k$ the multiplier satisfies $|1/(x_k/x_i-t)|\le C|x_i/x_k|$.
Indeed, it is at most $2|x_i/x_k|$ when $|x_k/x_i|\ge2|t|$, and for the finitely many other offsets it is bounded while $|x_i/x_k|\ge\lambda^{i-k}$ is bounded below.

In the strict regime fix $\sigma_0$ with $\max(a,|\beta|/a)<\sigma_0<\sigma$.
The numbers $v_i/x_i$ have ratios tending to $\beta/q$, of modulus less than $\sigma_0$, and $|x_k/x_i|\le C\sigma_0^{k-i}$ for $i\le k$.
So $\sum_{i<k}|v_i/x_i||x_k/x_i|\le Ck\sigma_0^k$, and $\sum_{i\ge k}|v_i/x_i|=O(\sigma_0^k)$.
Comparing with $-S_\infty/t=-\sum_i(v_i/x_i)/t$, which also contains the term $i=k$, we get $\tilde{\mathcal V}_k(t)/x_k=-S_\infty/t+O(k\sigma_0^k)$.
Division by $S_\infty\ne0$ gives~\eqref{eq:Rk}, and $\alpha_k=O(\sigma_0^k)$.

In the critical regime, $S_k=\sum_{i<k}v_i/x_i$.
As in the proof of Lemma~\ref{le:moment}, $\sum_{i<k}|v_i||x_k/x_i|^2=O(|v_k|)$, so $\sum_{i<k}|v_i/x_i||x_k/x_i|=O(|v_k/x_k|)$.
For $i>k$ the bound on the multiplier gives at most $C\sum_{i>k}|v_i|/|x_k|=O(|v_k/x_k|)$, since $|\beta|<1$.
So $\tilde{\mathcal V}_k(t)/x_k=-S_k/t+O(|v_k/x_k|)$, and division by $S_k$ gives~\eqref{eq:Rk}.

By Cauchy's estimate, $R_k'(t)=1/t^2+O(\varepsilon_k)$ on $|t-1|\le\varepsilon_1/2$.
The zero $\tilde t_k$ of $\mathcal V_k=v_k/(1-t)+x_kM_kR_k$ satisfies
\begin{equation}\label{eq:zeroeq}
(1-\tilde t_k)\,R_k(\tilde t_k)=-\alpha_k .
\end{equation}
By~\eqref{eq:Rk}, $R_k(\tilde t_k)=-1/\tilde t_k+O(\varepsilon_k)$, so $1-\tilde t_k=O(\varepsilon_k)$ and then $1-\tilde t_k=\alpha_k(1+O(\varepsilon_k))$.
Using~\eqref{eq:zeroeq} in $\mathcal V_k'=v_k/(1-t)^2+x_kM_kR_k'$, and $v_k/\alpha_k^2=x_k^2M_k^2/v_k$, we obtain the exact identity
\[
\mathcal V_k'(\tilde t_k)=\frac{x_k^2M_k^2}{v_k}\Bigl(R_k(\tilde t_k)^2+\alpha_kR_k'(\tilde t_k)\Bigr).
\]
With~\eqref{eq:recipexact} this gives
\begin{equation}\label{eq:wPhi}
\hat w_j=-\frac{v_k}{M_k^2}\,\Phi_k^{-1},\qquad\Phi_k=\tilde t_k^{\,3}\Bigl(R_k(\tilde t_k)^2+\alpha_kR_k'(\tilde t_k)\Bigr)=1+O(\varepsilon_k).
\end{equation}
In both moment regimes $\hat b=\beta$.
We have $M_{k+1}/M_k=1$ in the strict regime and $M_{k+1}/M_k=1+\alpha_k$ in the critical regime.
Also $\varepsilon_{k+1}=O(\varepsilon_k)$, since $|\alpha_{k+1}/\alpha_k|=|v_{k+1}x_k/(v_kx_{k+1})|\,|S_k/S_{k+1}|\to1$ in the critical regime.
Hence
\[
\frac{\hat w_{j+1}}{\hat w_j}=\frac{v_{k+1}}{v_k}\Bigl(\frac{M_k}{M_{k+1}}\Bigr)^2\frac{\Phi_k}{\Phi_{k+1}}=\frac{v_{k+1}}{v_k}\bigl(1+O(\varepsilon_k)\bigr),\qquad
\frac{\hat x_{j+1}}{\hat x_j}=\frac{x_{k+1}}{x_k}\cdot\frac{\tilde t_k}{\tilde t_{k+1}}=\frac{x_{k+1}}{x_k}\bigl(1+O(\varepsilon_k)\bigr).
\]
So $\hat\delta(j)\le C(\delta(k)+\varepsilon_k)$, which is (a) in the two moment regimes.

(b) For $j\ge\lfloor m/2\rfloor$ we have $k\ge N$.
In the bilateral regime split the sum in (a) at $\lfloor N/2\rfloor$.
The ratios of the data are bounded, so $\delta(i)\le C$, and the indices $i<\lfloor N/2\rfloor$ contribute at most $C\sigma^{k-N/2}/(1-\sigma)\le C\sigma^{N/2}$.
The other indices contribute at most $2\delta^*(\lfloor N/2\rfloor)/(1-\sigma)$.
In the moment regimes take the supremum of (a) over $k\ge N$.

(c) The rule defining $\ell$ makes no increment, since $|b|=q=a$.
So $\ell=0$, $v_i=w_i$, $|\beta|=a$, $v_i/x_i=1$ and $S_k=k-1$, and~\eqref{eq:C} holds.
Also $F(0)=1/(1-q)\ne0$ and $\delta(i)=0$.
Here $\alpha_k=1/(k-1)$, and with $h=k-i$ or $h=i-k$,
\[
R_k(t)=\alpha_k\Bigl(\sum_{h=1}^{k-1}\frac1{q^h-t}+\sum_{h\ge1}\frac{q^h}{1-tq^h}\Bigr)
=-\frac1t+\alpha_kU(t)+\alpha_kE_k(t),
\]
where
\[
U(t)=\sum_{h\ge1}\Bigl(\frac{q^h}{t(q^h-t)}+\frac{q^h}{1-tq^h}\Bigr),\qquad E_k(t)=-\sum_{h\ge k}\frac{q^h}{t(q^h-t)} .
\]
On $B_1$ we have $|q^h-t|\ge1-a-\varepsilon_1>0$, so $U$ is holomorphic on $B_1$ and $E_k=O(q^k)$ there, with the same bounds for the derivatives on $|t-1|\le\varepsilon_1/2$.
Let $G(t,\alpha)=(1-t)(-1/t+\alpha U(t))+\alpha$.
Then $G(1,0)=0$ and $\partial_tG(1,0)=1$.
By the analytic implicit function theorem there are $\delta_0,\epsilon'>0$ and a holomorphic function $\tau$ on $|\alpha|<\delta_0$ with $\tau(0)=1$, such that $G(\tau(\alpha),\alpha)=0$ and $|\partial_tG(t,\alpha)-1|\le1/2$ for $|t-1|\le\epsilon'$ and $|\alpha|<\delta_0$.
By~\eqref{eq:zeroeq}, $G(\tilde t_k,\alpha_k)=-(1-\tilde t_k)\alpha_kE_k(\tilde t_k)=O(\alpha_kq^k)$.
Integrating $\partial_tG$ along the segment from $\tau(\alpha_k)$ to $\tilde t_k$ gives $|\tilde t_k-\tau(\alpha_k)|\le2|G(\tilde t_k,\alpha_k)|=O(\alpha_kq^k)$.
Substituting into~\eqref{eq:wPhi} gives $\Phi_k=\Phi(\alpha_k)+O(\alpha_kq^k)$ with the holomorphic function
\[
\Phi(\alpha)=\tau(\alpha)^3\Bigl(\bigl(-1/\tau(\alpha)+\alpha U(\tau(\alpha))\bigr)^2+\alpha\bigl(1/\tau(\alpha)^2+\alpha U'(\tau(\alpha))\bigr)\Bigr),\qquad\Phi(0)=1 .
\]
Hence $\Phi_k^{-1}=1+C_1\alpha_k+O(\alpha_k^2)$ with $C_1=-\Phi'(0)$, since $q^k=o(\alpha_k)$.
By~\eqref{eq:wPhi},
\[
\frac{\hat w_{j+1}}{\hat w_j}=q\Bigl(\frac{k-1}{k}\Bigr)^2\frac{1+C_1/k+O(k^{-2})}{1+C_1/(k-1)+O(k^{-2})}=q\Bigl(1-\frac2{k-1}+O(k^{-2})\Bigr).
\]
Since $\hat b=q$ and $k=j+1$, this gives $\hat\delta(j)\ge2q/(k-1)+O(k^{-2})\ge q/j$ for large $j$.
Finally $\hat e_m\ge\hat\delta(\lfloor m/2\rfloor)\ge q/m$.
\end{proof}
\section{The whole table}\label{se:table}

This section proves Corollary~\ref{co:rows}, Theorems~\ref{th:table} and~\ref{th:tablepoles}, and Proposition~\ref{pr:fixedpole}.
The rows of a function of the class are controlled by Theorems~\ref{th:main} and~\ref{th:error}.
We first turn the strong error into a statement about entire functions on the whole plane.
Then we glue the rows of $F_\ell$ to the rows of $\hat F$ by the classical duality of the Pad\'e table.
The two sectors meet on the line $r=m+\ell+1$, where both constructions produce the same pair.

\subsection{The rows on the whole plane}\label{su:rowsplane}

In this subsection $\mathcal F$ is a function satisfying the hypotheses of Subsection~\ref{su:setting}, with node ratio $q_{\mathcal F}$ and $a_{\mathcal F}=|q_{\mathcal F}|$.
All objects of Section~\ref{se:prelim} carry the subscript $\mathcal F$.
For $r\ge1$ and $n\ge0$ let $(P_{\mathcal F},Q_{\mathcal F})$ be the normalized pair of type $[n+r-1/r]$, when it exists, and let $e_{\mathcal F}$ be the coefficient of $z^{n+2r}$ in $Q_{\mathcal F}\mathcal F-P_{\mathcal F}$.
Put $\mathcal B_{\mathcal F}=\mathcal F\mathcal D_{\mathcal F}$.

\begin{lemma}\label{le:direct}
There is $r_0$ such that for all $r\ge r_0$ and $n\ge0$ the following hold.
\begin{enumerate}
\item[(a)] The normalized pair exists and is unique, $P_{\mathcal F}$ and $Q_{\mathcal F}$ are coprime, $\deg Q_{\mathcal F}=r$, and $e_{\mathcal F}\ne0$.
\item[(b)] If $n\ge1$, then $\deg P_{\mathcal F}=n+r-1$.
\item[(c)] The function $\mathcal B_{\mathcal F}$ is entire, its zeros are the zeros of $\mathcal F$ with multiplicity, and it has no common zero with $\mathcal D_{\mathcal F}$.
As $r\to\infty$, uniformly in $n\ge0$ and locally uniformly in $\C$,
\[
P_{\mathcal F}\to\mathcal B_{\mathcal F},\qquad Q_{\mathcal F}\to\mathcal D_{\mathcal F},\qquad
\frac{\mathcal B_{\mathcal F}Q_{\mathcal F}-P_{\mathcal F}\mathcal D_{\mathcal F}}{e_{\mathcal F}\,z^{n+2r}}\to1,\qquad\frac{e_{\mathcal F}}{h^0_{\mathcal F}}\to1 .
\]
\item[(d)] $\log|e_{\mathcal F}|=(r^2+nr)\log a_{\mathcal F}+o(r^2+nr)$ uniformly in $n\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is Theorem~\ref{th:main}(a).

(b) Suppose that $n\ge1$ and $\deg P_{\mathcal F}<n+r-1$.
Then $(P_{\mathcal F},Q_{\mathcal F})$ is a normalized pair of type $[(n-1)+r-1/r]$, and $Q_{\mathcal F}\mathcal F-P_{\mathcal F}$ vanishes to order at least $n+2r$.
By (a) at the shift $n-1$ this pair is the normalized pair of that type, whose contact has exact order $n-1+2r$.
This is a contradiction.

(c) By Lemma~\ref{le:mero} the poles of $\mathcal F$ are the zeros of $\mathcal D_{\mathcal F}$, with the same orders.
So $\mathcal B_{\mathcal F}$ is entire, it does not vanish at the poles, and off the poles its zeros are those of $\mathcal F$.
Let $|z|=R$ be a circle free of poles of $\mathcal F$, with $R>0$.
By Theorem~\ref{th:error}, uniformly in $n$, $Q_{\mathcal F}\to\mathcal D_{\mathcal F}$ uniformly on the closed disk $|z|\le R$, and on the circle
\[
\mathcal F-\frac{P_{\mathcal F}}{Q_{\mathcal F}}=h^0_{\mathcal F}z^{n+2r}\bigl(\mathcal D_{\mathcal F}^{-2}+o(1)\bigr),\qquad\sup_{|z|=R}\Bigl|\mathcal F-\frac{P_{\mathcal F}}{Q_{\mathcal F}}\Bigr|\to0 .
\]
Hence $P_{\mathcal F}=Q_{\mathcal F}\mathcal F-Q_{\mathcal F}(\mathcal F-P_{\mathcal F}/Q_{\mathcal F})\to\mathcal D_{\mathcal F}\mathcal F=\mathcal B_{\mathcal F}$ uniformly on the circle.
The difference $P_{\mathcal F}-\mathcal B_{\mathcal F}$ is entire, so by the maximum principle the convergence is uniform on the disk.
Next, $Q_{\mathcal F}(0)=1$ gives that the coefficient of $z^{n+2r}$ in $\mathcal F-P_{\mathcal F}/Q_{\mathcal F}$ is $e_{\mathcal F}$.
Evaluating the second limit of Theorem~\ref{th:error} at $z=0$ therefore gives $e_{\mathcal F}/h^0_{\mathcal F}\to\mathcal D_{\mathcal F}(0)^{-2}=1$, uniformly in $n$.
The function
\[
\mathcal W_{\mathcal F}=\frac{\mathcal B_{\mathcal F}Q_{\mathcal F}-P_{\mathcal F}\mathcal D_{\mathcal F}}{e_{\mathcal F}\,z^{n+2r}}
\]
is entire, since $\mathcal B_{\mathcal F}Q_{\mathcal F}-P_{\mathcal F}\mathcal D_{\mathcal F}=\mathcal D_{\mathcal F}(Q_{\mathcal F}\mathcal F-P_{\mathcal F})$ near $0$ vanishes to order $n+2r$.
On the circle,
\[
\mathcal W_{\mathcal F}=\frac{\mathcal D_{\mathcal F}Q_{\mathcal F}}{e_{\mathcal F}z^{n+2r}}\Bigl(\mathcal F-\frac{P_{\mathcal F}}{Q_{\mathcal F}}\Bigr)=\frac{h^0_{\mathcal F}}{e_{\mathcal F}}\cdot\frac{Q_{\mathcal F}}{\mathcal D_{\mathcal F}}\bigl(1+o(1)\bigr)\to1,
\]
because $\mathcal D_{\mathcal F}$ is bounded away from zero there.
The maximum principle applied to $\mathcal W_{\mathcal F}-1$ gives uniform convergence on the disk.
Since circles free of poles exist with arbitrarily large radii, the limits hold locally uniformly in $\C$.

(d) Step~4 of the proof of Theorem~\ref{th:error} gives $\log|h^0_{\mathcal F}|=(r^2+nr)\log a_{\mathcal F}+o(r^2+nr)$ uniformly in $n$, and $e_{\mathcal F}/h^0_{\mathcal F}\to1$ by (c).
\end{proof}

The analytic consequences of pair convergence are the same in all cases, and we collect them once.

\begin{lemma}\label{le:conseq}
Let $\mathcal B$ and $\mathcal D$ be entire functions without common zeros, with $\mathcal D(0)=1$, and put $F=\mathcal B/\mathcal D$.
Let $(P_\nu,Q_\nu)$ be coprime polynomials with $Q_\nu(0)=1$, let $N_\nu\ge0$ be integers and $h_\nu\ne0$ numbers, and suppose that locally uniformly in $\C$
\[
P_\nu\to\mathcal B,\qquad Q_\nu\to\mathcal D,\qquad\frac{\mathcal BQ_\nu-P_\nu\mathcal D}{h_\nu z^{N_\nu}}\to1 .
\]
\begin{enumerate}
\item[(a)] $P_\nu/Q_\nu\to F$ locally uniformly in $\C$ in the chordal metric, and locally uniformly off the zeros of $\mathcal D$ in the ordinary metric.
Near each zero of $\mathcal B$, respectively of $\mathcal D$, the function $P_\nu/Q_\nu$ eventually has as many zeros, respectively poles, as its multiplicity, and on compact sets free of zeros of $\mathcal B$, respectively $\mathcal D$, it eventually has none.
\item[(b)] Locally uniformly off the zeros of $\mathcal D$, with the quotient continued at $0$,
\[
\frac{F-P_\nu/Q_\nu}{h_\nu z^{N_\nu}}\to\frac1{\mathcal D^2}.
\]
\item[(c)] Let $\zeta$ be a zero of $\mathcal D$ of order $\mu$, and let $B$ be a closed disk about $\zeta$ containing no other zero of $\mathcal D$.
Eventually $P_\nu/Q_\nu$ has exactly $\mu$ poles in $B$, counted with multiplicity, and the sum of its residues at them tends to $\operatorname{Res}_{z=\zeta}F$.
If $\mu=1$, the pole $y_\nu$ of $P_\nu/Q_\nu$ in $B$ satisfies
\[
y_\nu-\zeta\sim-\frac{h_\nu\,\zeta^{N_\nu}}{\mathcal B(\zeta)\,\mathcal D'(\zeta)} .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For quotients of pairs the chordal distance is
\[
\chi\Bigl(\frac{P_\nu}{Q_\nu},\frac{\mathcal B}{\mathcal D}\Bigr)=\frac{|P_\nu\mathcal D-\mathcal BQ_\nu|}{\sqrt{|P_\nu|^2+|Q_\nu|^2}\,\sqrt{|\mathcal B|^2+|\mathcal D|^2}} ,
\]
also where a denominator vanishes.
On a compact set $K$ the function $|\mathcal B|^2+|\mathcal D|^2$ has a positive minimum $c^2$, since $\mathcal B$ and $\mathcal D$ have no common zero.
By uniform convergence $|P_\nu|^2+|Q_\nu|^2\ge c^2/4$ on $K$ eventually, and the numerator tends to zero uniformly.
On a compact set free of zeros of $\mathcal D$, $Q_\nu$ is eventually bounded away from zero, and $P_\nu/Q_\nu\to\mathcal B/\mathcal D$ uniformly.
The zeros and poles of $P_\nu/Q_\nu$ are the zeros of $P_\nu$ and of $Q_\nu$, since the pair is coprime.
Rouch\'e's theorem on small circles about the zeros of $\mathcal B$ and $\mathcal D$ gives the counts, and uniform convergence excludes other zeros of $P_\nu$ and $Q_\nu$ on compact sets free of zeros of $\mathcal B$ and $\mathcal D$, respectively.

(b) We have $F-P_\nu/Q_\nu=(\mathcal BQ_\nu-P_\nu\mathcal D)/(\mathcal DQ_\nu)$.
Off the zeros of $\mathcal D$ the denominator converges uniformly to $\mathcal D^2$, which is bounded away from zero on compact sets.

(c) By Rouch\'e's theorem $Q_\nu$ eventually has $\mu$ zeros in $B$ and none on $\partial B$.
These are the poles of $P_\nu/Q_\nu$ in $B$.
By (a), $P_\nu/Q_\nu\to F$ uniformly on $\partial B$, so the integrals of $(2\pi i)^{-1}P_\nu/Q_\nu$ over $\partial B$ converge to that of $(2\pi i)^{-1}F$, which is $\operatorname{Res}_{z=\zeta}F$.
Now let $\mu=1$.
Since $\mathcal D(\zeta)=0$, the last hypothesis at $z=\zeta$ gives $\mathcal B(\zeta)Q_\nu(\zeta)=h_\nu\zeta^{N_\nu}(1+o(1))$, and $\mathcal B(\zeta)\ne0$.
Also $Q_\nu(\zeta)=Q_\nu(\zeta)-Q_\nu(y_\nu)=(\zeta-y_\nu)\int_0^1Q_\nu'(y_\nu+\tau(\zeta-y_\nu))\,d\tau$.
By Weierstrass's theorem $Q_\nu'\to\mathcal D'$ uniformly on $B$, and $y_\nu\to\zeta$ by (a), so the integral tends to $\mathcal D'(\zeta)\ne0$.
Dividing gives the asymptotic.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{co:rows}]
Lemma~\ref{le:direct}(c) with $\mathcal F=F$ gives the properties of $\mathcal B$ and the limits~\eqref{eq:rowpair}.
The pairs are coprime by Lemma~\ref{le:direct}(a), and $e\ne0$.
Lemma~\ref{le:conseq}(a) with $N_\nu=n+2r$ and $h_\nu=e$ gives the remaining assertions.
The diagonal is the case $n=1$.
\end{proof}

\subsection{Gluing the two sectors}\label{su:glue}

We state the gluing in a form that also applies to the Feigenbaum resolvent, whose reciprocal is known from other sources.
The identities~\eqref{eq:sectorI} and~\eqref{eq:sectorII} below are the classical duality $[r/m]_{1/F}=1/[m/r]_F$ and polynomial-shift properties of the Pad\'e table~\cite[Section~1.5]{BakerGM}, written for normalized pairs, and we include their short proof.
The new input is the verification of hypothesis (ii) for these geometric data by Theorem~\ref{th:recip}(c), which gives the common limit pair.

\begin{proposition}\label{pr:glue}
Let $F$ be meromorphic in $\C$ and holomorphic at $0$ with $F(0)\ne0$, let $\ell\ge0$ be an integer, and define $\mathcal K$, $F_\ell$ and $\hat F$ as in~\eqref{eq:Fhat}.
Suppose that
\begin{enumerate}
\item[(i)] $F_\ell$ and $\hat F$ satisfy the hypotheses of Subsection~\ref{su:setting}, and their node ratios have the same modulus $a$;
\item[(ii)] $F\mathcal D=F(0)\hat{\mathcal D}$, where $\mathcal D=\mathcal D_{F_\ell}$ and $\hat{\mathcal D}=\mathcal D_{\hat F}$.
\end{enumerate}
Then the conclusions of Theorem~\ref{th:table}, with $\mathcal B=F\mathcal D$, and of Theorem~\ref{th:tablepoles}(a)--(c) hold.
The row conclusions in Theorem~\ref{th:tablepoles}(a)--(c) are read with the respective data of $F_\ell$ and $\hat F$, and with the signed conclusions subject to Theorem~\ref{th:signed}'s hypotheses.
More precisely, for $\min(m,r)$ large the following identities hold.
If $r-m\le\ell+1$ and $n=m+\ell+1-r$, then
\begin{equation}\label{eq:sectorI}
P=\frac{P_{F_\ell}}{z^\ell},\qquad Q=Q_{F_\ell},\qquad h_{m,r}=e_{F_\ell},
\end{equation}
with the pair of $F_\ell$ of degree $r$ and shift $n$.
If $r-m\ge\ell+1$ and $n=r-m-\ell-1$, then
\begin{equation}\label{eq:sectorII}
P=F(0)Q_{\hat F},\qquad Q=F(0)\bigl(\mathcal KQ_{\hat F}+z^{\ell+2}P_{\hat F}\bigr),\qquad h_{m,r}=-F(0)^2e_{\hat F},
\end{equation}
with the pair of $\hat F$ of degree $m$ and shift $n$.
\end{proposition}

\begin{proof}
Let $r_0$ be large enough for Lemma~\ref{le:direct} to apply both to $F_\ell$ and to $\hat F$, and let $\min(m,r)\ge r_0$.
Put $N=m+r+1$.
By (ii) and the definition of $\hat F$, off the zeros and poles of $F$,
\begin{equation}\label{eq:Dglue}
\mathcal D=\frac{F(0)\hat{\mathcal D}}F=F(0)\hat{\mathcal D}\bigl(\mathcal K+z^{\ell+2}\hat F\bigr)=F(0)\bigl(\mathcal K\hat{\mathcal D}+z^{\ell+2}\hat{\mathcal B}\bigr),\qquad\hat{\mathcal B}=\mathcal B_{\hat F},
\end{equation}
and by continuation this holds on $\C$.
Also $\mathcal B=F\mathcal D=z^{-\ell}\mathcal B_{F_\ell}$ is entire, because $F$ is holomorphic at $0$.
By Lemma~\ref{le:direct}(c) for $F_\ell$ and $\mathcal D(0)=1$, the functions $\mathcal B$ and $\mathcal D$ have no common zero.

\emph{The first sector.}
Let $r-m\le\ell+1$, so that the shift $n=m+\ell+1-r$ is nonnegative, and apply Lemma~\ref{le:direct} to $F_\ell$ with degree $r$ and shift $n$.
The type is $[n+r-1/r]=[m+\ell/r]$, and the contact has exact order $n+2r=m+r+\ell+1$.
Since $F_\ell$ vanishes to order $\ell$ at $0$ and $Q_{F_\ell}(0)=1$, the polynomial $P_{F_\ell}$ agrees with $Q_{F_\ell}F_\ell$ through degree $\ell-1$, hence is divisible by $z^\ell$.
Define $P,Q$ by~\eqref{eq:sectorI}.
Then $\deg P\le m$, $\deg Q=r$ and $Q(0)=1$.
Moreover $QF-P=(Q_{F_\ell}F_\ell-P_{F_\ell})/z^\ell$ vanishes to the exact order $N$, with leading coefficient $e_{F_\ell}$.
A common zero of $P$ and $Q$ would be a common zero of $P_{F_\ell}$ and $Q_{F_\ell}$, so $P$ and $Q$ are coprime.
If $r-m<\ell+1$, then $n\ge1$, and Lemma~\ref{le:direct}(b) gives $\deg P_{F_\ell}=m+\ell$, so $\deg P=m$.

\emph{The second sector.}
Let $r-m\ge\ell+1$, so that $n=r-m-\ell-1\ge0$, and apply Lemma~\ref{le:direct} to $\hat F$ with degree $m$ and shift $n$.
The type is $[r-\ell-2/m]$, and the contact has exact order $n+2m=m+r-\ell-1$.
Define $P,Q$ by~\eqref{eq:sectorII}.
Since $\mathcal K(0)=1/F(0)$ and $Q_{\hat F}(0)=1$, we have $Q(0)=1$.
Also $\deg P=m$ and $\deg Q\le\max(\ell+1+m,\ell+2+r-\ell-2)=r$.
From $1/F=\mathcal K+z^{\ell+2}\hat F$ we get $F\mathcal K=1-z^{\ell+2}F\hat F$, and therefore
\[
FQ-P=F(0)\bigl(F\mathcal KQ_{\hat F}+z^{\ell+2}FP_{\hat F}-Q_{\hat F}\bigr)=-F(0)\,F\,z^{\ell+2}\bigl(\hat FQ_{\hat F}-P_{\hat F}\bigr).
\]
The right-hand side vanishes to the exact order $\ell+2+m+r-\ell-1=N$, with leading coefficient $-F(0)^2e_{\hat F}$.
A common zero $w$ of $P$ and $Q$ satisfies $Q_{\hat F}(w)=0$, so $w\ne0$, and then $Q(w)=F(0)w^{\ell+2}P_{\hat F}(w)=0$ gives $P_{\hat F}(w)=0$.
This contradicts the coprimality of $P_{\hat F}$ and $Q_{\hat F}$.
If $r-m>\ell+1$, then $n\ge1$ and $\deg P_{\hat F}=r-\ell-2$ by Lemma~\ref{le:direct}(b).
Then $z^{\ell+2}P_{\hat F}$ has degree $r$ and $\mathcal KQ_{\hat F}$ has degree at most $m+\ell+1<r$, so $\deg Q=r$.

\emph{The join and uniqueness.}
Let $(P_1,Q_1)$ and $(P_2,Q_2)$ be pairs of type $[m/r]$ with $Q_kF-P_k=O(z^N)$.
Then
\[
P_1Q_2-P_2Q_1=Q_1(Q_2F-P_2)-Q_2(Q_1F-P_1)=O(z^N),
\]
and the left-hand side has degree at most $m+r=N-1$, so it vanishes.
Let $r-m=\ell+1$.
Both constructions apply with $n=0$, and they give coprime normalized pairs.
Their quotients coincide, so the pairs coincide.
The first construction gives $\deg Q=r$ and the second gives $\deg P=m$, so the common pair has both full degrees, and $e_{F_\ell}=-F(0)^2e_{\hat F}$.
In every case the constructed pair is coprime, normalized and has $\deg P=m$ or $\deg Q=r$.
If $(P',Q')$ is any normalized pair of type $[m/r]$, the identity above gives $P'Q=PQ'$.
Since $P$ and $Q$ are coprime, $P'=gP$ and $Q'=gQ$ for a polynomial $g$.
A full degree of $P$ or of $Q$ forces $g$ to be constant, and $Q'(0)=Q(0)=1$ gives $g=1$.
This proves Theorem~\ref{th:table}(a), together with~\eqref{eq:sectorI} and~\eqref{eq:sectorII}.

\emph{The limits.}
In the first sector Lemma~\ref{le:direct}(c) gives $P_{F_\ell}\to\mathcal B_{F_\ell}=z^\ell\mathcal B$ and $Q=Q_{F_\ell}\to\mathcal D$, uniformly in the shift.
On every circle $|z|=R$ with $R>0$ this gives $P\to\mathcal B$ uniformly, and the maximum principle extends this to the disk.
Moreover
\[
\frac{\mathcal BQ-P\mathcal D}{h_{m,r}z^N}=\frac{\mathcal B_{F_\ell}Q_{F_\ell}-P_{F_\ell}\mathcal D}{e_{F_\ell}z^{n+2r}}\to1 .
\]
In the second sector Lemma~\ref{le:direct}(c) for $\hat F$ and~\eqref{eq:Dglue} give
\[
P\to F(0)\hat{\mathcal D}=\mathcal B,\qquad Q\to F(0)\bigl(\mathcal K\hat{\mathcal D}+z^{\ell+2}\hat{\mathcal B}\bigr)=\mathcal D .
\]
Substituting $\mathcal B=F(0)\hat{\mathcal D}$ and~\eqref{eq:Dglue} gives the exact identity
\[
\mathcal BQ-P\mathcal D=-F(0)^2z^{\ell+2}\bigl(\hat{\mathcal B}Q_{\hat F}-P_{\hat F}\hat{\mathcal D}\bigr),
\]
since the terms with $\mathcal K$ cancel.
Dividing by $h_{m,r}z^N=-F(0)^2e_{\hat F}z^{\ell+2}z^{n+2m}$ and applying Lemma~\ref{le:direct}(c) gives the limit one.
All limits are uniform in the shift, so they hold as $\min(m,r)\to\infty$ along arbitrary paths.
This proves Theorem~\ref{th:table}(b).
Part (c) follows from Lemma~\ref{le:conseq}(a),(b), since the zeros of $\mathcal B$ are the zeros of $F$ and those of $\mathcal D$ are its poles.

\emph{The size of the error.}
In the first sector Lemma~\ref{le:direct}(d) gives $\log|h_{m,r}|=(r^2+nr)\log a+o(r^2+nr)$ with $r^2+nr=r(m+\ell+1)$.
In the second sector it gives $\log|h_{m,r}|=(m^2+nm)\log a+o(m^2+nm)$ with $m^2+nm=m(r-\ell-1)$.
In both sectors the quotient of the exponent by $mr$ tends to one as $\min(m,r)\to\infty$, and the constant $2\log|F(0)|$ is $o(mr)$.
So $\log|h_{m,r}|=mr\log a+o(mr)$.
At a fixed regular point $z\ne0$, part (c) gives $F(z)-P(z)/Q(z)=h_{m,r}z^N(\mathcal D(z)^{-2}+o(1))$ with $\mathcal D(z)\ne0$.
Since $N\log|z|=O(m+r)=o(mr)$, this proves Theorem~\ref{th:table}(d).

\emph{The moving poles and zeros.}
In the first sector $t^rQ(1/t)=t^rQ_{F_\ell}(1/t)$, which is the reversed denominator of the row entry of $F_\ell$ of degree $r$ and shift $n$.
In the second sector $t^mP(1/t)/F(0)=t^mQ_{\hat F}(1/t)$, the reversed denominator of the row entry of $\hat F$ of degree $m$ and shift $n$.
The pair $(P,Q)$ is coprime, so the zeros of these reversed polynomials are the reciprocals of the poles, respectively zeros, of $[m/r]_F$, with multiplicity.
This proves Theorem~\ref{th:tablepoles}(a)--(c).
\end{proof}

\begin{proof}[Proof of Theorems~\ref{th:table} and~\ref{th:tablepoles}]
By Lemma~\ref{le:shift}(c), $F_\ell$ satisfies the hypotheses of Subsection~\ref{su:setting} with node ratio $q$, and $\mathcal D_{F_\ell}=\mathcal D$.
By Theorem~\ref{th:recip}(b), $\hat F$ satisfies them with node ratio $q$, and by Theorem~\ref{th:recip}(c), $F\mathcal D=F(0)\hat{\mathcal D}$.
So Proposition~\ref{pr:glue} applies.
This proves Theorem~\ref{th:table} and Theorem~\ref{th:tablepoles}(a)--(c).
If $r\le m+1$, then $[m/r]_F$ is the row entry $[n+r-1/r]_F$ with $n=m+1-r\ge0$.
Under Hypothesis~\ref{hy:H} the function $F$ itself satisfies the hypotheses of Subsection~\ref{su:setting}, which gives Theorem~\ref{th:tablepoles}(d).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:fixedpole}]
Along the rows the hypotheses of Lemma~\ref{le:conseq} hold with $N_\nu=n+2r$ and $h_\nu=e$, by Lemma~\ref{le:direct}(a) and~(c).
Along the entries of Theorem~\ref{th:table} they hold with $N_\nu=m+r+1$ and $h_\nu=h_{m,r}$, by parts (a) and (b) of that theorem.
In both cases the zeros of $\mathcal D$ are the poles of $F$ with their orders.
Lemma~\ref{le:conseq}(c) gives the assertions.
\end{proof}

\subsection{The poles far above the line}\label{su:far}

This subsection proves Theorem~\ref{th:tablepoles}(e).
Above the line the denominator $Q$ is not a reversed row denominator of either $F_\ell$ or $\hat F$.
By~\eqref{eq:sectorII} it is a combination of the numerator and the denominator of a row entry of $\hat F$.
The error identity of Lemma~\ref{le:err} for $\hat F$ writes $Q$ as an exact multiple of $1/F$ plus a small explicit term.
Near the poles of $F$ the multiple of $1/F$ dominates, and it forces one pole of the approximant near each of the first $\bar m$ poles of $F$.
Farther out the two terms are of comparable size, and their balance gives the scalar profiles of Theorem~\ref{th:tablepoles}(e).
The comparison with the profiles through infinity and the matching of zeros are formulated as two lemmas, Lemmas~\ref{le:laurent} and~\ref{le:matching}.
They are used again in Subsection~\ref{su:farbelow}, which proves the mirror statement, Theorem~\ref{th:tablepoles}(f), for the zeros far below the line.

Throughout we assume the hypotheses of Theorem~\ref{th:tablepoles}(e) and use its notation.
Write $(\hat P,\hat Q)$ for the normalized pair of $\hat F$ of degree $m$ and shift $n$, so that $P=f\hat Q$ and $Q=f(\mathcal K\hat Q+z^{\ell+2}\hat P)$ by~\eqref{eq:sectorII}.
Let $\hat\lambda\le\hat\rho<1$ and $\hat\gamma<1$ be the numbers of~\eqref{eq:norm} for $\hat F$, with its head formed by the slots $j<j_1$.
Products over the slots of $\hat F$ count head slots with multiplicity.
For large $m$ the slot $m+1$ is a tail slot, and we put
\[
\hat h^0=\hat w_{m+1}R^n\prod_{i\le m}(R-\hat x_i)^2,\qquad\mathcal H_m(t)=\prod_{i\le m}\Bigl(\frac{1-R/\hat x_i}{1-R/(t\hat x_i)}\Bigr)^2 ,
\]
so that $\hat h^0$ is the number $h^0$ of Subsection~\ref{su:setting} for $\hat F$ at degree $m$ and shift $n$, and $\mathcal H_m(1)=1$.
Put $\mathcal J_k=v_k/x_k$ in the bilateral regime and $\mathcal J_k=\mathcal M_k$ in the moment regimes, and $\mathcal Z_m=\mathcal J_k\hat w_{m+1}/R$.

We record the scales.
By Theorem~\ref{th:recip}(a) with $j=m+1$ we have $k=m+1+\ell+\iota$, and $x_k/R\to1/\beta$ in the bilateral regime, while $1-x_k/R\sim\alpha_k$ with $\alpha_k=v_k/(x_k\mathcal M_k)\to0$ in the moment regimes.
With the ratio limits of the nodes this gives, for each fixed offset $p$,
\begin{equation}\label{eq:farscales}
\frac R{x_{\bar m-p}}\to\beta q^p\quad(|\beta|>a),\qquad\frac R{x_{\bar m-p}}\to q^{p+1}\quad(|\beta|\le a),\qquad\frac R{\hat x_{m+1-p}}\to q^p .
\end{equation}
In particular $|R/x_{\bar m}|$ tends to $|\beta|$ or to $a$, both less than $\vartheta_0$, while $|R/x_{\bar m+1}|$ tends to $|\beta|/a>1$ or to $1$.
By Theorem~\ref{th:recip}(b), $\mathcal Z_m\to\mathcal Z_\infty$ in the bilateral regime and $\mathcal Z_m\sim-\alpha_k\to0$ in the moment regimes.
In the moment regimes also $1-p_m=1-R/x_k=-\alpha_k(1+o(1))$, so that
\begin{equation}\label{eq:pm}
1-p_m=\mathcal Z_m\bigl(1+o(1)\bigr)\ne0 .
\end{equation}

\begin{lemma}\label{le:faridentity}
Fix $\vartheta_1$ with $1<\vartheta_1<1/a$.
For all large $m$ and $n$ the following hold.
\begin{enumerate}
\item[(a)] There is a function $C_m$, holomorphic on $|t|\le\vartheta_1$, with $C_m=1+O(\hat\rho^n)$ uniformly there, such that
\begin{equation}\label{eq:faridentity}
Q=\frac{f\hat Q}{F}-\frac{f\,\hat h^0z^N\,C_m(t)}{\hat D_{m+1}(z)}
\end{equation}
as meromorphic functions on $|t|\le\vartheta_1$.
\item[(b)] $h_{m,r}=-f^2\hat h^0\bigl(1+O(\hat\rho^n)\bigr)$.
\item[(c)] For every $c>0$ there is $C$ such that $|\hat Q/\hat D_m-1|\le C\hat\rho^n$ at every point of $|t|\le\vartheta_1$ with $|1-z\hat x_i|\ge c$ for all $i\le m$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $1/F=\mathcal K+z^{\ell+2}\hat F$, we have $f\hat Q/F=f\mathcal K\hat Q+fz^{\ell+2}\hat F\hat Q$, and hence
\[
Q-\frac{f\hat Q}{F}=-fz^{\ell+2}\bigl(\hat F\hat Q-\hat P\bigr)=-fz^{\ell+2+n+2m}\,\frac{\hat\Delta_{m+1}[1/g_z]}{\hat\Delta_m}
\]
by Lemma~\ref{le:err} for $\hat F$, where $g_z(X)=1-zX$ and the hat refers to the determinants of $\hat F$ at shift $n$.
Here $\ell+2+n+2m=N$.
Let $I=\{1,\dots,m+1\}$, a slot set of $\hat F$.
By Lemma~\ref{le:trunc}(b),(d), off the points $z=1/\hat x_i$,
\[
T_I(1/g_z)=\frac{T_I(1)}{\hat D_{m+1}(z)},\qquad T_I(1)=T_{\{1,\dots,m\}}(1)\,\hat h^0 .
\]
With the base $\hat Z_m=Z_{\{1,\dots,m\}}(1)$ of Subsection~\ref{su:base} for $\hat F$, this gives~\eqref{eq:faridentity} with $C_m=Z_I(1/g_z)/\hat Z_m$.

Let $z_l=\hat x_{m+1+l}$.
Since $|\hat x_{i+1}/\hat x_i|\to a<1/\vartheta_1$, there is $\rho_2<1/\vartheta_1$ with $|z_l/R|\le\rho_2^l$ for all $l\ge1$ and all large $m$, so $|zz_l|\le\vartheta_1\rho_2<1$ on $|t|\le\vartheta_1$.
By Lemma~\ref{le:factor}, $Z_I(1/g_z)=\det(I+\mathcal X)$.
In the tail rows the entries~\eqref{eq:entry} contain $z$ only through $g(z_l)/g(\hat x_i)=(1-z\hat x_i)/(1-zz_l)$.
In the head rows they contain $z$ through the Taylor jet of $1/\varphi=X^{-n}(1-zX)$ at the nonzero head node, as in the proof of Lemma~\ref{le:trunc}(c), and through $\omega_l$, which has the factor $1/(1-zz_l)$.
The series over $l$ converge uniformly on $|t|\le\vartheta_1$, so $Z_I(1/g_z)$ is holomorphic there, and the identity extends across the points $z=1/\hat x_i$.
We check~\eqref{eq:g5} for $g=1/g_z$ with $T=\vartheta_1/\hat\lambda$.
For a tail slot $i\le m+1$ with $a(i)=m+1-i$ slots after it, Lemma~\ref{le:nodes}(a) for $\hat F$ gives $|\hat x_i/R|\le\hat\lambda^{-a(i)}$, so
\[
\Bigl|\frac{g(z_l)}{g(\hat x_i)}\Bigr|=\frac{|1-z\hat x_i|}{|1-zz_l|}\le\frac{1+\vartheta_1\hat\lambda^{-a(i)}}{1-\vartheta_1\rho_2}\le C'T^{a(i)} .
\]
The jets of $1/g=1-zX$ at a head node are bounded by $1+|z|\xi_1$, and $|z|\le\vartheta_1/|R|\le C\hat\lambda^{-m}$ by Lemma~\ref{le:nodes} for $\hat F$.
So~\eqref{eq:g5} holds, and Lemma~\ref{le:factor} gives $Z_I(1/g_z)=1+O(\hat\rho^n)$ off the points $z=1/\hat x_i$, and by continuity on all of $|t|\le\vartheta_1$.
The multiplier $1$ satisfies~\eqref{eq:g5} with $C'=T=1$, so also $\hat Z_m=1+O(\hat\rho^n)$ and $\hat Z_{m+1}=1+O(\hat\rho^n)$.
This proves (a).

(b) By~\eqref{eq:sectorII} and Lemma~\ref{le:hankel}(a), $h_{m,r}=-f^2\hat\Delta_{m+1}/\hat\Delta_m$.
By Lemma~\ref{le:trunc}(d), $\hat\Delta_{m+1}/\hat\Delta_m=\hat h^0\hat Z_{m+1}/\hat Z_m$, and both bases are $1+O(\hat\rho^n)$.

(c) By Proposition~\ref{pr:pair} and Lemma~\ref{le:trunc}(b) with $I'=\{1,\dots,m\}$, $\hat Q=\hat D_m Z_{I'}(g_z)/\hat Z_m$ wherever $g_z$ does not vanish at the nodes of $I'$.
At the points in question, with $z_l=\hat x_{m+l}$, we have $|g_z(z_l)/g_z(\hat x_i)|\le(1+\vartheta_1)/c$.
The jets of $1/g_z=1/(1-zX)$ at a head node $\xi$ are $z^e/(1-z\xi)^{e+1}$, bounded by $c^{-m_\xi}(1+|z|)^{m_\xi}\le C(\hat\lambda^{-m_\xi})^m$.
So~\eqref{eq:g5} holds with constants depending on $c$, and Lemma~\ref{le:factor} gives the claim.
\end{proof}

Put
\begin{equation}\label{eq:Dstar}
D_*=\frac{f\hat D_m}{F}=\frac{\mathcal D\,\hat D_m}{\hat{\mathcal D}},
\end{equation}
where the second form follows from $F\mathcal D=f\hat{\mathcal D}$, Theorem~\ref{th:recip}(c).
The quotient $\hat{\mathcal D}/\hat D_m=\prod_{i>m}(1-\hat x_iz)$ has no zero in $|t|<1$, so $D_*$ is holomorphic on $|t|<1$, and its zeros there are the zeros of $\mathcal D$.
By~\eqref{eq:faridentity},
\begin{equation}\label{eq:QDstar}
\frac Q{D_*}=\frac{\hat Q}{\hat D_m}-\mathcal E,\qquad\mathcal E=\frac{f\,\hat h^0z^N\,C_m(t)\,\hat{\mathcal D}}{\hat D_m\,\hat D_{m+1}\,\mathcal D} .
\end{equation}
The key computation is the following.
Write $1-z\hat x_i=-z\hat x_i(1-R/(t\hat x_i))$ and $(R-\hat x_i)^2=\hat x_i^2(1-R/\hat x_i)^2$, and use $\hat D_{m+1}=(1-t)\hat D_m$, $N-2m=n+\ell+2$ and $z^{\ell+1}F=zF_\ell$.
This gives the exact identity
\begin{equation}\label{eq:keyform}
\frac{\hat h^0z^NF(z)}{\hat D_m(z)\hat D_{m+1}(z)}=\mathcal Z_m\,t^{n+1}\,\frac{zF_\ell(z)}{\mathcal J_k}\cdot\frac{\mathcal H_m(t)}{1-t} .
\end{equation}

\begin{lemma}\label{le:farcontours}
Let $\epsilon_0>0$ be sufficiently small.
Choose $0<\epsilon\le\epsilon_0$ such that $\epsilon\ne|x_i/\hat x_j-1|$ for all $i,j$.
Such choices exist arbitrarily close to zero.
Let $\gamma_i$ be the circle $|z/\zeta_i-1|=\epsilon$, and let $\Gamma_0$ be the circle $|t|=\vartheta_0$.
There is $c>0$, depending on $\epsilon$, such that for all large $m$ and $n$ the following hold.
\begin{enumerate}
\item[(a)] The circles $\gamma_i$, $i\le\bar m$, bound disjoint disks contained in $|t|<\vartheta_0$, and $\Gamma_0$ encloses exactly the poles $\zeta_i$ with $i\le\bar m$.
\item[(b)] On $\Gamma_0$ and on every $\gamma_i$, $i\le\bar m$, we have $|1-z\hat x_i|\ge c$ for $i\le m$, and
\[
c\le\frac{|\mathcal D_{\bar m}(z)|}{\prod_{i\le\bar m}\max(1,|zx_i|)}\le\frac1c,\qquad c\le\frac{|\hat D_{m+1}(z)|}{\prod_{i\le m+1}\max(1,|z\hat x_i|)}\le\frac1c .
\]
\item[(c)] On $|t|\le\vartheta_0$ we have $c\le|\mathcal D/\mathcal D_{\bar m}|\le1/c$ and $c\le|\hat{\mathcal D}/\hat D_m|\le1/c$.
\item[(d)] On $|t|\ge\vartheta_0$, including $t=\infty$, we have $c\le|\mathcal H_m|\le1/c$, and $\mathcal H_m\to\mathcal H$ uniformly.
\end{enumerate}
\end{lemma}

\begin{proof}
We use an elementary principle.
Let $w_1,w_2,\dots$ be complex numbers.
For a factor with $|w|\le1/2$ we have $e^{-2|w|}\le|1-w|\le e^{|w|}$, for $|w|\ge2$ we have $e^{-2/|w|}\le|1-w|/|w|\le e^{1/|w|}$, and for $1/2<|w|<2$ we have $|1-w|\le3$.
Hence, if $\sum_{|w_i|\le1/2}|w_i|$ and $\sum_{|w_i|\ge2}1/|w_i|$ are bounded by $C$, at most $C$ indices have $1/2<|w_i|<2$, and these have $|1-w_i|\ge c$, then $\prod|1-w_i|$ is comparable to $\prod\max(1,|w_i|)$ with constants depending only on $C$ and $c$.
The two sums are bounded and the middle range is bounded in number whenever $|w_{i+1}|\le\rho'|w_i|$ for all but a bounded number of indices, with a fixed $\rho'<1$.
This applies to $w_i=zx_i$, since the nodes of $F$ satisfy~\eqref{eq:norm} with empty head, and to $w_i=z\hat x_i$, since the head of $\hat F$ has $j_1-1$ slots.

(a) By Lemma~\ref{le:nodes}(b), $|1-x_{i'}/x_i|\ge c_1\max(1,|x_{i'}/x_i|)$ for $i'\ne i$, so the disks $|z/\zeta_i-1|\le\epsilon$ are disjoint when $\epsilon_0<c_1/4$.
The moduli $|x_i|$ decrease, so by~\eqref{eq:farscales} and $\max(a,|\beta|)<\vartheta_0$ the disks with $i\le\bar m$ lie in $|t|<\vartheta_0$ once $(1+\epsilon_0)\max(a,|\beta|)<\vartheta_0$.
The pole $\zeta_{\bar m+1}$ has $|R/x_{\bar m+1}|\to|\beta|/a$ or $1$, both larger than $\vartheta_0$.

(b) On $\gamma_i$ write $z=\zeta_i(1+\epsilon e^{i\phi})$.
Then $zx_{i'}=(x_{i'}/x_i)(1+\epsilon e^{i\phi})$, and $|1-zx_i|=\epsilon$.
For $i'\ne i$, Lemma~\ref{le:nodes}(b) gives $|1-zx_{i'}|\ge(c_1-2\epsilon)\max(1,|x_{i'}/x_i|)$.
So the principle applies to $\mathcal D_{\bar m}$ on $\gamma_i$.
For the reciprocal factors write $z\hat x_j=w\,\hat x_j/x_i$ with $w=1+\epsilon e^{i\phi}$.
On the middle band $1/2<|z\hat x_j|<2$ the modulus of $\hat x_j/x_i$ lies in a fixed compact subinterval of $(0,\infty)$.
Along any unbounded sequence of such index pairs, both indices tend to infinity after passage to a subsequence and $p=j+\ell+\iota-i$ lies in a bounded set, by Theorem~\ref{th:recip}(a) and geometric decay.
For each fixed $p$ in this set the ratio tends to $\beta q^p$ in the bilateral regime and to $q^p$ in the moment regimes.
All these limits have modulus different from one except $p=0$ in the moment regimes, when the limit is one.
Restrict $\epsilon_0$ so that every limiting ratio of modulus different from one stays separated from $1$ after multiplication by any $w$ with $|w-1|\le\epsilon_0$.
For a ratio tending to one the circle $|w-1|=\epsilon$ gives a lower bound $\epsilon/2$ eventually.
For the remaining finitely many pairs the choice of $\epsilon$ excludes the exact coincidence $w=x_i/\hat x_j$.
Compactness on their circles gives a common positive minimum.
Hence the principle applies to $\hat D_{m+1}$ on $\gamma_i$.
On $\Gamma_0$ the factors are $zx_i=tx_i/R$ and $z\hat x_i=t\hat x_i/R$.
By~\eqref{eq:farscales} the moduli in the middle range tend to numbers of the form $\vartheta_0|\beta|^{-1}a^p$ or $\vartheta_0a^p$ with $p\in\mathbb Z$, and none of these equals one, since $\vartheta_0\in(\max(a,|\beta|),1)$ and $|\beta|/a>1$ in the bilateral regime.
So $||zx_i|-1|$ and $||z\hat x_i|-1|$ are bounded below in the middle range, and the principle applies on $\Gamma_0$.
The bound $|1-z\hat x_i|\ge c$ for $i\le m$ is part of these estimates.

(c) For $|t|\le\vartheta_0$ we have $|zx_{\bar m+1}|\le\vartheta_0|x_{\bar m+1}/R|\to\vartheta_0a/|\beta|$ or $\vartheta_0$, both less than one, and $|zx_{\bar m+1+p}|\le\rho^p|zx_{\bar m+1}|$.
Similarly $|z\hat x_{m+1}|=|t|\le\vartheta_0$, and the later factors decrease geometrically.
So both tails are products of factors $1-w$ with $\sum|w|$ bounded and $|w|\le\vartheta'<1$.

(d) For $|t|\ge\vartheta_0$ we have $|R/(t\hat x_i)|\le|R/\hat x_i|/\vartheta_0$, which tends to $a^{m+1-i}/\vartheta_0$ for bounded offsets, is at most $(a+o(1))/\vartheta_0<1$ for $i=m$, and decreases geometrically in $m-i$.
The head slots of $\hat F$ give factors tending to one, because $R\to0$.
So the factors of $\mathcal H_m$ and their reciprocals are bounded, uniformly on $|t|\ge\vartheta_0$, and Lemma~\ref{le:prod} with $R/\hat x_{m+1-p}\to q^p$ gives $\mathcal H_m\to\prod_{p\ge1}(1-q^p)^2/(1-q^p/t)^2=\mathcal H$ uniformly.
\end{proof}

The outer zeros are compared with the profiles by two general lemmas.
The first gives a comparison through infinity when the coefficient of the monomial term tends to zero.
It works with Laurent coefficients about $t=0$, which are controlled on a circle inside the unit disk.

\begin{lemma}\label{le:laurent}
Fix numbers $a<\vartheta_0'<\vartheta_-<\vartheta_0<1$, $\vartheta_+\in(\vartheta_-,1)$, $\eta\in[\vartheta_-,1)$ and $B\ge1$.
Consider a sequence of integers $n\ge1$, complex numbers $Z$ and numbers $\varepsilon\ge0$, together with functions $U$, $L$ and $\mathcal G$ holomorphic on $|t|>\vartheta_0'$ and functions $A$ and $Y$ holomorphic on the annulus $\vartheta_0'<|t|<\vartheta_+$.
Suppose that $L$ and $\mathcal G$ are holomorphic at infinity, that $U$ has at most a pole of order $n$ there, and that on the annulus
\begin{equation}\label{eq:laurenthyp}
U=AL-\frac{Z\,t^{n+1}\,\mathcal G\,Y}{1-t} .
\end{equation}
Suppose moreover that
\begin{enumerate}
\item[(i)] $|U+1|\le\varepsilon$ on $|t|=\vartheta_-$.
\item[(ii)] The Laurent coefficients of $A$ on the annulus satisfy $|[t^j]A-Z|\le B|Z|\eta^j$ for $j\ge1$.
\item[(iii)] We have $|L-1|\le B\eta^n$, $|Y-1|\le B\eta^n$ and $|\mathcal G|\le B$ on $|t|=\vartheta_-$, and $\mathcal G(1)=1$.
\end{enumerate}
Put $W=(1-t)U$ and $\Theta_{\mathcal G}(t)=t-1+Z\{t-t^{n+1}\mathcal G(t)\}$.
If $n\to\infty$, $\varepsilon\to0$ and $Z\to0$ along the sequence, then, uniformly on $|t|\ge\vartheta_0$,
\[
W-\Theta_{\mathcal G}=o\bigl(|t-1|+|Z|+|Z|\,|t|^{n+1}\bigr).
\]
\end{lemma}

\begin{proof}
In this proof $C$ denotes constants depending only on the fixed numbers.
Write the Laurent series of $U$ about $0$, valid on $|t|>\vartheta_0'$, as $U(t)=\sum_{j\le n}u_jt^j$.
Cauchy's formula on $|t|=\vartheta_-$ and (i) give $|u_j+\delta_{j0}|\le\varepsilon\vartheta_-^{|j|}$ for $j\le0$, where $\delta_{j0}$ is the Kronecker symbol.
Hence the nonpositive part $U_-=\sum_{j\le0}u_jt^j$ satisfies $|U_-+1|\le C\varepsilon$ on $|t|\ge\vartheta_0$, including infinity.

For $1\le j\le n$ we compute $u_j$ from~\eqref{eq:laurenthyp} on the annulus.
Write $L=\sum_{p\le0}\lambda_pt^p$ on $|t|>\vartheta_0'$.
By (iii) and Cauchy's formula, $|\lambda_0-1|\le B\eta^n$ and $|\lambda_p|\le B\eta^n\vartheta_-^{|p|}$ for $p<0$.
By (ii), $|[t^i]A|\le2B|Z|$ for $i\ge1$.
Only the coefficients of $A$ of index at least $j$ enter $[t^j](AL)=\sum_{p\le0}\lambda_p[t^{j-p}]A$, so
\[
[t^j](AL)=[t^j]A+O(|Z|\eta^n)=Z+O\bigl(|Z|(\eta^j+\eta^n)\bigr).
\]
Write $\mathcal G(t)=\sum_{l\ge0}g_lt^{-l}$ on $|t|>\vartheta_0'$.
Cauchy's estimate on $|t|=\vartheta_-$ gives $|g_l|\le B\vartheta_-^l$, and $\sum_lg_l=\mathcal G(1)=1$.
On the annulus $1/(1-t)=\sum_{p\ge0}t^p$, so for $1\le j\le n$
\[
[t^j]\frac{t^{n+1}\mathcal G(t)}{1-t}=\sum_{l\ge n+1-j}g_l=1-\sum_{l=0}^{n-j}g_l .
\]
The function $t^{n+1}\mathcal G(Y-1)/(1-t)$ is at most $C\eta^n\vartheta_-^{n+1}$ on $|t|=\vartheta_-$, so its coefficient of $t^j$ is at most $C\eta^n\vartheta_-^{n+1-j}\le C\eta^n$.
Altogether
\begin{equation}\label{eq:uj}
u_j=Z\Bigl(\sum_{l=0}^{n-j}g_l+\varepsilon_j\Bigr),\qquad|\varepsilon_j|\le C(\eta^j+\eta^n)\qquad(1\le j\le n).
\end{equation}

Put $S_p=\sum_{l\le p}g_l$.
Summation by parts gives
\[
(1-t)\sum_{j=1}^nS_{n-j}t^j=tS_{n-1}-t^{n+1}\sum_{l<n}g_lt^{-l} .
\]
Hence $W-\Theta_{\mathcal G}$ is the sum of the following four terms:
\[
\begin{gathered}
(1-t)(U_-+1),\qquad-Z\,t\sum_{l\ge n}g_l,\\
Z\,t^{n+1}\sum_{l\ge n}g_lt^{-l},\qquad Z(1-t)\sum_{j=1}^n\varepsilon_jt^j .
\end{gathered}
\]
The first term is $O(\varepsilon|t-1|)$.
Fix $\vartheta_2$ with $1<\vartheta_2<1/\eta$.
The second term is $O(|Z||t|\vartheta_-^n)$, which is $o(|Z|)$ for $|t|\le\vartheta_2$ and $o(|Z||t|^{n+1})$ for $|t|\ge\vartheta_2$.
The third term is $O(|Z||t|^{n+1}(\vartheta_-/\vartheta_0)^n)$ on $|t|\ge\vartheta_0$.
For the fourth term, if $|t|\le\vartheta_2$ then $|\sum_j\varepsilon_jt^j|\le C\sum_j\bigl((\eta\vartheta_2)^j+\eta^n\vartheta_2^j\bigr)\le C$, so the term is $O(|Z||t-1|)=o(|t-1|)$, because $Z\to0$.
If $|t|\ge\vartheta_2$, then the fourth term is at most
\[
2C|Z||t|^{n+1}\sum_{j=1}^n\vartheta_2^{\,j-n}(\eta^j+\eta^n)\le C'|Z||t|^{n+1}\bigl(\vartheta_2^{-n}+\eta^n\bigr)=o\bigl(|Z||t|^{n+1}\bigr).
\]
This proves the lemma.
\end{proof}

The second lemma matches the zeros of two functions that have the same local limits in the logarithmic coordinate at scale $1/n$.
Zeros may collide, and the lemma is stated for sequences.

\begin{lemma}\label{le:matching}
On $\C^*$ put $d_n(t,t')=n\min_{l\in\mathbb Z}|\log(t/t')+2\pi il|$, for any branch of the logarithm.
Consider a sequence of integers $n\to\infty$, open sets $\Omega\subset\C^*$ and pairs of functions $W$, $\Theta^\dagger$ holomorphic on $\Omega$, each with finitely many zeros there.
Let $\mathcal A$ and $\mathcal A^\dagger$ be the lists of these zeros, with multiplicity.
Suppose that the two lists have the same length and both contain the point $1$.
Suppose also that for every subsequence and every choice of points $t_0\in\mathcal A\cup\mathcal A^\dagger$ there are numbers $\kappa>0$ and a further subsequence along which the disk $\{t_0e^{u/n}:|u|\le2\}$ lies in $\Omega$ and the functions $W(t_0e^{u/n})/\kappa$ and $\Theta^\dagger(t_0e^{u/n})/\kappa$ converge uniformly on $|u|\le2$ to the same function $\Psi_\infty\not\equiv0$.
Remove one occurrence of $1$ from each list.
Then there are bijections between the remaining points of $\mathcal A$ and of $\mathcal A^\dagger$, with multiplicity, such that the largest $d_n$-distance between paired points tends to zero.
\end{lemma}

\begin{proof}
For $|u|,|u'|\le2$ and large $n$ we have $d_n(t_0e^{u/n},t_0e^{u'/n})=|u-u'|$, and the ball $d_n(t,t_0)<\varrho$ with $\varrho\le2$ is the image of the disk $|u|<\varrho$.
We first show that there is $K$ such that, for all large indices, every ball $d_n(t,t_0)<1$ centered at a point $t_0\in\mathcal A\cup\mathcal A^\dagger$ contains at most $K$ points of $\mathcal A\cup\mathcal A^\dagger$, counted with multiplicity.
Otherwise there are a subsequence and centers $t_0$ whose balls contain more and more points.
Pass to a further subsequence as in the hypothesis and choose $\varrho\in(1,2)$ such that $\Psi_\infty$ has no zero on $|u|=\varrho$.
The disk $|u|<\varrho$ corresponds to a subset of $\Omega$, so the zeros of $W(t_0e^{u/n})$ and of $\Theta^\dagger(t_0e^{u/n})$ there are points of $\mathcal A$ and of $\mathcal A^\dagger$.
By Hurwitz's theorem their numbers are eventually equal to the finite number of zeros of $\Psi_\infty$ in $|u|<\varrho$.
This contradicts the growth of the counts.

Fix $\epsilon>0$ with $2K\epsilon<1$, and join two points of $\mathcal A\cup\mathcal A^\dagger$ when their distance is less than $\epsilon$, also across the two lists.
In a connected component, list the vertices so that each one is joined to an earlier one.
The first $K+1$ vertices of such a list would lie within distance $K\epsilon<1$ of the first, which is impossible.
So every component has at most $K$ vertices and diameter at most $K\epsilon$.
We claim that, for all large indices, every component contains as many points of $\mathcal A$ as of $\mathcal A^\dagger$.
Otherwise there is a subsequence of unbalanced components.
Center at one of their vertices, pass to a further subsequence as in the hypothesis, and choose $\varrho\in(1,2)$ such that $\Psi_\infty$ has no zero on $|u|=\varrho$.
Surround the zeros of $\Psi_\infty$ in $|u|<\varrho$ by disjoint disks of diameter less than $\epsilon/2$.
By Hurwitz's theorem, eventually each of these disks contains equally many zeros of both functions, and $|u|<\varrho$ contains no other zeros of either function.
The component lies in $|u|\le K\epsilon<1/2$, so each of its vertices lies in one of the disks.
Two points in the same disk are joined, so each disk that meets the component has all its points in the component.
Hence the component is balanced, a contradiction.

The two occurrences of $1$ lie in the same component, and we pair them first.
The remaining points of each component can then be paired bijectively.
This gives a bijection between the remaining points of the two lists, with multiplicity, in which paired points have distance at most $K\epsilon$, for all large indices.
Since $K$ does not depend on $\epsilon$, a diagonal choice of $\epsilon\to0$ gives bijections with the maximal distance tending to zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:tablepoles}(e)]
\emph{Step 1. The inner poles.}
Let $u_0=\vartheta_0/|R|$ be the radius of $\Gamma_0$ in the $z$-plane, and put
\[
\Phi(u)=\frac{|\hat h^0|\,u^N}{\prod_{i\le\bar m}\max(1,u|x_i|)\prod_{i\le m+1}\max(1,u|\hat x_i|)}\qquad(u>0).
\]
The logarithmic derivative of the denominator with respect to $\log u$ is at most $\bar m+m+1=N-n$, so $\Phi$ is increasing.
By Lemma~\ref{le:farcontours}(b),(c) and $|C_m|\le2$, on $\Gamma_0$ and on every $\gamma_i$ we have $|\mathcal E|\le C\Phi(|z|)\le C\Phi(u_0)$, since these contours lie in $|z|\le u_0$.
On $\Gamma_0$ the same comparisons give $\Phi(u_0)\le C|\hat h^0z^N\hat{\mathcal D}/(\hat D_m\hat D_{m+1}\mathcal D)|$, and by $\hat{\mathcal D}/\mathcal D=F/f$ and~\eqref{eq:keyform} this is at most
\[
C\,|\mathcal Z_m|\,\vartheta_0^{n+1}\sup_{|t|=\vartheta_0}\Bigl|\frac{zF_\ell(z)}{\mathcal J_k}\Bigr|\cdot\sup_{|t|=\vartheta_0}\frac{|\mathcal H_m(t)|}{|1-t|} .
\]
Put $s=x_kz=(x_k/R)t$.
On $\Gamma_0$ the modulus $|s|$ tends to $\vartheta_0/|\beta|\in(1,1/a)$ in the bilateral regime and to $\vartheta_0\in(a,1)$ in the moment regimes, so $s$ stays in a compact subset of $\C^*\setminus q^{\mathbb Z}$.
Since $zF_\ell(z)=s\mathcal V_k(s)/x_k$, Lemmas~\ref{le:bilateral}(b) and~\ref{le:moment}(b) give $|zF_\ell(z)/\mathcal J_k|\le C$ on $\Gamma_0$.
With Lemma~\ref{le:farcontours}(d) and the boundedness of $\mathcal Z_m$ we obtain $\sup|\mathcal E|\le C\vartheta_0^{n+1}\to0$ on all these contours.
By Lemma~\ref{le:faridentity}(c) and Lemma~\ref{le:farcontours}(b), $\hat Q/\hat D_m=1+O(\hat\rho^n)$ there.
So $Q/D_*\to1$ uniformly on $\Gamma_0$ and on every $\gamma_i$, $i\le\bar m$.

The function $D_*$ is holomorphic on $|t|\le\vartheta_0$, and by Lemma~\ref{le:farcontours}(a) its zeros there are the simple zeros $\zeta_i$, $i\le\bar m$.
Rouch\'e's theorem on $\Gamma_0$ shows that $Q$ has no zero on $\Gamma_0$ and exactly $\bar m$ zeros inside, and Rouch\'e's theorem on $\gamma_i$ shows that the disk bounded by $\gamma_i$ contains exactly one of them.
Since admissible $\epsilon$ can be arbitrarily small, this zero $z_i'$ satisfies $z_i'/\zeta_i\to1$ uniformly in $i\le\bar m$.
For an arbitrary small $\epsilon>0$ choose an admissible $\epsilon'<\epsilon$.
The $\bar m$ disks of radius $\epsilon'$ each contain one zero, and these are all the zeros inside $\Gamma_0$.
The disks of radius $\epsilon$ are disjoint for small $\epsilon$, so each of them contains exactly one zero, which is the assertion of the theorem for every small disk.
The pair $(P,Q)$ is coprime by Theorem~\ref{th:table}(a), so these zeros are poles of $P/Q$.

For the displacement fix one admissible radius $\epsilon$ and fix $i\le\bar m$.
Let $G_i(z)=D_*(z)/(z-\zeta_i)$, which is holomorphic and zero-free on the closed disk bounded by $\gamma_i$.
In the coordinate $w=z/\zeta_i$ put $\psi(w)=Q(\zeta_iw)/(\zeta_iG_i(\zeta_iw))$, a holomorphic function on $|w-1|\le\epsilon$.
On $|w-1|=\epsilon$ we have $\psi(w)=(w-1)Q/D_*=(w-1)(1+o(1))$.
By the maximum principle $\psi(w)-(w-1)=o(1)$ on the closed disk, and by Cauchy's estimate $\psi'=1+o(1)$ on $|w-1|\le\epsilon/2$, uniformly in $i$.
The zero $w_i'=z_i'/\zeta_i$ of $\psi$ lies in the smaller disk, so $\psi(1)=\psi(1)-\psi(w_i')=(1-w_i')(1+o(1))$.
Hence
\[
z_i'-\zeta_i=-\frac{Q(\zeta_i)}{D_*'(\zeta_i)}\bigl(1+o(1)\bigr).
\]
The first term of~\eqref{eq:faridentity} vanishes at $\zeta_i$, because $f\hat Q/F=D_*\hat Q/\hat D_m$.
So
\[
Q(\zeta_i)=-\frac{f\hat h^0\zeta_i^NC_m(R\zeta_i)}{\hat D_{m+1}(\zeta_i)},\qquad D_*'(\zeta_i)=\frac{\mathcal D'(\zeta_i)\hat D_m(\zeta_i)}{\hat{\mathcal D}(\zeta_i)},
\]
the second by~\eqref{eq:Dstar}.
With $f\hat h^0=-h_{m,r}(1+o(1))/f$ from Lemma~\ref{le:faridentity}(b), $C_m=1+o(1)$ and $\mathcal B=f\hat{\mathcal D}$, this gives~\eqref{eq:innerdisp}.

\emph{Step 2. The outer equation.}
The polynomial $Q$ has degree $r$ by Theorem~\ref{th:table}(a), so exactly $r-\bar m=n$ of its zeros lie in $|t|>\vartheta_0$.
On $|t|\ge\vartheta_0$ put
\[
U(t)=\frac{\mathcal J_k\,Q(z)}{f\,z^{\ell+1}\hat D_m(z)},\qquad W(t)=(1-t)U(t),\qquad A(t)=\frac{\mathcal J_k}{zF_\ell(z)},\qquad L(t)=\frac{\hat Q(z)}{\hat D_m(z)} .
\]
The zeros of $\hat D_m$ have $|t|=|R/\hat x_i|\le a+o(1)<\vartheta_0$.
Fix $\vartheta_0'$ with $a<\vartheta_0'<\vartheta_0$, to be specified in Step~4.
For large $m$ the function $U$ is holomorphic on $|t|>\vartheta_0'$, with a pole of order $r-\ell-1-m=n$ at infinity.
The function $W$ has exactly $n+1$ zeros in $|t|>\vartheta_0$, counted with multiplicity: the $n$ zeros of $Q$ and the zero $t=1$.
By~\eqref{eq:faridentity} and~\eqref{eq:keyform}, wherever both sides are defined in $|t|\le\vartheta_1$,
\begin{equation}\label{eq:Wident}
W(t)=(1-t)A(t)L(t)-\mathcal Z_m\,t^{n+1}\,\mathcal H_m(t)\,C_m(t) .
\end{equation}
On $|t|\ge\vartheta_-$, for any fixed $\vartheta_-\in(a,1)$, we have $|z\hat x_i|\ge(\vartheta_-/a)(1+o(1))>1$ for $i\le m$, with the moduli increasing geometrically as $i$ decreases.
So Lemma~\ref{le:faridentity}(c) gives $L=1+O(\hat\rho^n)$ on $\vartheta_-\le|t|\le\vartheta_1$, and $L$ is holomorphic on $|t|>\vartheta_-$, including infinity.
The zeros of $F$ in $\vartheta_0\le|t|\le\vartheta_1$ are the points $t=R/\hat x_j$ in this annulus, and by~\eqref{eq:farscales} only $j=m+1$, that is $t=1$, qualifies.
So $(1-t)A$ is holomorphic on the annulus $\vartheta_0\le|t|\le\vartheta_1$.

As in Step 1, with $s=(x_k/R)t$ and Lemmas~\ref{le:bilateral}(b) and~\ref{le:moment}(b), $A(t)\to1/((t/\beta)\Upsilon(t/\beta))$ in the bilateral regime and $A(t)\to-1$ in the moment regimes, uniformly on every compact subset of the region $\vartheta_-\le|t|\le\vartheta_1$ on which the limiting value of $s$ avoids $q^{\mathbb Z}$ and the zeros of the limit function.

\emph{Step 3. The bilateral regime.}
Here we also require $\vartheta_1<|\beta|/a$, as in the theorem.
Then for $\vartheta_0\le|t|\le\vartheta_1$ the limiting variable $t/\beta$ has modulus in $(1,1/a)$, so it avoids $q^{\mathbb Z}$, and the only zero of $\Upsilon(t/\beta)$ in the annulus is $t=1$.
Put
\[
\Xi(t)=\frac{1-t}{(t/\beta)\Upsilon(t/\beta)} .
\]
It is holomorphic on the annulus, with $\Xi(1)=-\beta^2/\Upsilon'(1/\beta)=\mathcal Z_\infty$, and it has no zero there, since its only candidates are the poles of $\Upsilon(t/\beta)$.
So $|\Xi|\ge c>0$ on the annulus.
Let $D_1$ be a small closed disk about $1$.
By Step 2, $(1-t)A\to\Xi$ uniformly on the annulus minus the interior of $D_1$, and by the maximum principle also on $D_1$, since both functions are holomorphic there.
With $L=1+o(1)$, $C_m=1+o(1)$, $\mathcal Z_m\to\mathcal Z_\infty$ and Lemma~\ref{le:farcontours}(d), the identity~\eqref{eq:Wident} gives
\begin{equation}\label{eq:Wbil}
W-\Theta=o\bigl(1+|t|^{n+1}\bigr)\qquad\text{uniformly on }\vartheta_0\le|t|\le\vartheta_1 .
\end{equation}
On $|t|=\vartheta_0$ both $W$ and $\Theta$ equal $\Xi+o(1)$.
The winding number of $W$ along this circle is $\bar m-(\ell+1)-m=0$, counting the zeros of $Q$, of $z^{\ell+1}$ and of $\hat D_m$ inside.
So the winding number of $\Xi$, and of $\Theta$, is zero there.
On $|t|=\vartheta_1$ both functions equal $-\mathcal Z_\infty t^{n+1}\mathcal H(t)(1+o(1))$.
The function $\mathcal H$ has no zero and no pole on $|t|\ge\vartheta_0$, including infinity, so its winding number along $|t|=\vartheta_1$ is zero, and both functions have winding number $n+1$ there.
Both are holomorphic on the annulus, so each has exactly $n+1$ zeros in $\vartheta_0<|t|<\vartheta_1$.
For $W$ these are all its zeros in $|t|>\vartheta_0$.
Also $\Theta(1)=\mathcal Z_\infty-\mathcal Z_\infty\mathcal H(1)=0$.
At a zero of either function, $|\Xi(t)|$ and $|\mathcal Z_\infty t^{n+1}\mathcal H(t)|$ differ by $o(1+|t|^{n+1})$, so $|t|^{n+1}$ is bounded above and below, and $\log|t|=O(1/n)$.

\emph{Step 4. The moment regimes: an auxiliary profile.}
Here $\mathcal Z_m\to0$, and the outer zeros may tend to infinity.
We obtain estimates through infinity from Lemma~\ref{le:laurent}.
Fix $\vartheta_-$ with $a<\vartheta_-<\vartheta_0$ and $\vartheta_+\in(\vartheta_-,1)$, choose $\vartheta_0'\in(a,\vartheta_-)$ in Step~2, and put $\eta=\max(\hat\rho,\vartheta_-)<1$.
We apply the lemma with $U$, $A$ and $L$ of Step~2, $\mathcal G=\mathcal H_m$, $Y=C_m$ and $Z=\mathcal Z_m$.
The function $L$ is holomorphic on $|t|>\vartheta_0'$, including infinity, since $\deg\hat Q=m$.
The function $\mathcal H_m$ is holomorphic there, including infinity, since its poles $t=R/\hat x_i$ have modulus at most $a+o(1)$.
On the annulus $\vartheta_0'<|t|<\vartheta_+$ the function $A$ is holomorphic, because the zeros $t=R/\hat x_j$ of $F$ with $j\le m$ have modulus at most $a+o(1)$ and the next one is $t=1$.
The identity~\eqref{eq:Wident} divided by $1-t$ is~\eqref{eq:laurenthyp}.

On $|t|=\vartheta_-$ the variable $s$ stays in a compact subset of $\C^*\setminus q^{\mathbb Z}$, so $A=-1+o(1)$ there by Step 2.
Also $L=1+O(\hat\rho^n)$, $\mathcal H_m$ is bounded on $|t|=\vartheta_-$ by the argument of Lemma~\ref{le:farcontours}(d), since $a<\vartheta_-$, and the last term of~\eqref{eq:Wident} divided by $1-t$ is $O(|\mathcal Z_m|\vartheta_-^{n+1})$.
Hence $U=-1+o(1)$ uniformly on $|t|=\vartheta_-$, which is hypothesis~(i).
Hypothesis~(iii) holds by Lemma~\ref{le:faridentity}(a),(c) and $\mathcal H_m(1)=1$.

For hypothesis~(ii) we compute the Laurent coefficients of $A$ on the annulus.
Since $1/F=\mathcal K+z^{\ell+2}\hat F$,
\[
A=\mathcal J_k\Bigl(\frac{\mathcal K(z)}{z^{\ell+1}}+z\hat F(z)\Bigr).
\]
The first term has only nonpositive powers of $t$.
By Theorem~\ref{th:recip}(b), $z\hat F$ is the sum of $z$ times the principal parts at the head slots and of $z\hat w_i/(1-\hat x_iz)$ over the tail slots.
On the annulus $|z\hat x_i|>1$ for $i\le m$ and for the head, so these terms expand in nonpositive powers of $t$, while $|z\hat x_i|<1$ for $i\ge m+1$.
So for $j\ge1$
\[
[t^j]A=\mathcal J_k\sum_{i\ge m+1}\frac{\hat w_i\hat x_i^{\,j-1}}{R^j}=\mathcal Z_m\Bigl(1+\sum_{l\ge1}\frac{\hat w_{m+1+l}}{\hat w_{m+1}}\Bigl(\frac{\hat x_{m+1+l}}{R}\Bigr)^{j-1}\Bigr)=\mathcal Z_m\bigl(1+O(\hat\rho^{\,j})\bigr),
\]
where we used $|\hat w_{m+1+l}/\hat w_{m+1}|\le\hat\gamma^l$ and $|\hat x_{m+1+l}/R|\le\hat\rho^l$.

Define the auxiliary profile $\Theta_{\rm aux}(t)=t-1+\mathcal Z_m\{t-t^{n+1}\mathcal H(t)\}$.
Lemma~\ref{le:laurent} gives the estimate of its conclusion for $\Theta_{\mathcal H_m}$.
The difference $\Theta_{\mathcal H_m}-\Theta_{\rm aux}=\mathcal Z_mt^{n+1}(\mathcal H-\mathcal H_m)$ is $o(|\mathcal Z_m||t|^{n+1})$ by Lemma~\ref{le:farcontours}(d).
Hence, uniformly on $|t|\ge\vartheta_0$,
\begin{equation}\label{eq:aux}
W-\Theta_{\rm aux}=o\bigl(|t-1|+|\mathcal Z_m|+|\mathcal Z_m|\,|t|^{n+1}\bigr).
\end{equation}

The estimate~\eqref{eq:aux} can lose precision near the unit circle.
If $t-1$ is close to $-\mathcal Z_mt$ with $|\mathcal Z_m|$ much larger than $1/n$ and $t^{n+1}$ small, then two large terms of $\Theta_{\rm aux}$ cancel, and the error in~\eqref{eq:aux} need not be small compared with the change of $\Theta_{\rm aux}$ over one angular spacing $2\pi/n$.
This is why the profile $\Theta^*$ uses the exact zero $p_m$ of the first factor.

\emph{Step 5. The moment regimes: the profile $\Theta^*$.}
Fix $\vartheta_1\in(1,1/a)$.
We claim that, uniformly on $|t|\ge\vartheta_0$,
\begin{equation}\label{eq:momentprofile}
W-\Theta^*=o\bigl(|t-p_m|+|1-p_m|\,|t|^{n+1}\bigr).
\end{equation}
On the annulus $\vartheta_0\le|t|\le\vartheta_1$ the function $(1-t)A$ is holomorphic.
It vanishes at $t=p_m$, because $z=1/x_k$ is a pole of $F$, and $p_m\to1$ lies inside the annulus.
By~\eqref{eq:farscales} no other pole of $F$ lies in the annulus.
On both boundary circles $A=-1+o(1)$, so $(1-t)A/(t-p_m)\to1$ uniformly there.
This quotient is holomorphic on the annulus, so by the maximum principle $(1-t)A=(t-p_m)(1+o(1))$ throughout.
With $L=1+o(1)$, $C_m=1+o(1)$,~\eqref{eq:pm} and Lemma~\ref{le:farcontours}(d), the identity~\eqref{eq:Wident} gives~\eqref{eq:momentprofile} on the annulus.
For $|t|\ge\vartheta_1$ we have
\[
\Theta_{\rm aux}-\Theta^*=\mathcal Z_m(t-1)+\bigl(\mathcal Z_m-(1-p_m)\bigr)\bigl(1-t^{n+1}\mathcal H(t)\bigr),
\]
and $|t-1|$, $|t-p_m|$ and $|t|$ are comparable there.
By~\eqref{eq:pm} and $\mathcal Z_m\to0$, the right-hand side is $o(|t-p_m|+|1-p_m||t|^{n+1})$, and so is the error in~\eqref{eq:aux}.
This proves~\eqref{eq:momentprofile}.

By~\eqref{eq:pm}, $1-p_m\ne0$ for large $m$.
The function $\Theta^*$ is holomorphic on $|t|\ge\vartheta_0$ with a pole of order $n+1$ at infinity, since $\mathcal H(\infty)=(q;q)_\infty^2\ne0$.
On $|t|=\vartheta_0$ it equals $t-p_m+O(|1-p_m|\vartheta_0^{n+1})$, whose winding number is zero because $|p_m|>\vartheta_0$.
So $\Theta^*$ has exactly $n+1$ zeros in $|t|>\vartheta_0$, and $\Theta^*(1)=0$ since $\mathcal H(1)=1$.
Let $\vartheta'=(1+\vartheta_0)/2$.
On $\vartheta_0\le|t|\le\vartheta'$ we have $|\Theta^*|\ge(1-\vartheta')/2$ for large $m$, and $W-\Theta^*=o(1)$ there by~\eqref{eq:momentprofile}.
So all zeros of $W$ and of $\Theta^*$ in $|t|>\vartheta_0$ lie in $|t|>\vartheta'$.

\emph{Step 6. Local limits.}
Write $\Theta^\dagger=\Theta$ in the bilateral regime and $\Theta^\dagger=\Theta^*$ in the moment regimes.
Let $\Omega$ be the annulus $\vartheta_0<|t|<\vartheta_1$ in the bilateral regime and the region $|t|>\vartheta_0$ in the moment regimes.
Let $\mathcal A$ and $\mathcal A^\dagger$ be the lists of the $n+1$ zeros of $W$ and of $\Theta^\dagger$ found above, with multiplicity.
They are all the zeros of these functions in $\Omega$, and both contain the point $1$.
We verify the hypothesis of Lemma~\ref{le:matching}.
Consider a sequence of pairs $(m,n)$ with $m,n\to\infty$ and a choice of points $t_0\in\mathcal A\cup\mathcal A^\dagger$.

In the bilateral regime take $\kappa=1+|t_0|^{n+1}$.
For $|u|\le2$ the point $t=t_0e^{u/n}$ lies in $\Omega$ for large $n$, since $\log|t_0|=O(1/n)$, and $|t|^{n+1}\le e^3|t_0|^{n+1}$.
The functions $\Xi$ and $\mathcal H$ are uniformly continuous on the annulus, and $|t-t_0|\le C/n$.
So along a subsequence $\Theta(t)/\kappa\to c_0+c_2e^u$, where $c_0$ is a limit of $\Xi(t_0)/\kappa$ and $c_2$ a limit of $-\mathcal Z_\infty t_0^{n+1}\mathcal H(t_0)/\kappa$.
Both are nonzero, because $|\Xi|$ is bounded below and $|t_0|^{n+1}$ is bounded above and below.
By~\eqref{eq:Wbil}, $W(t)/\kappa$ has the same limit.

In the moment regimes take $\kappa=|t_0-p_m|+|t_0|/n+|(1-p_m)t_0^{n+1}|$.
For $|u|\le2$ we have $|t|\ge\vartheta'e^{-2/n}>\vartheta_0$, so the disk lies in $\Omega$, and
\[
t-p_m=(t_0-p_m)+t_0\frac un+O\Bigl(\frac{|t_0|}{n^2}\Bigr),\qquad t^{n+1}=t_0^{n+1}e^u\bigl(1+o(1)\bigr).
\]
The function $\mathcal H$ is continuous on $|t|\ge\vartheta_0$ in the chordal metric, including infinity, and $t/t_0\to1$ uniformly, so $\mathcal H(t)-\mathcal H(t_0)\to0$ uniformly.
The three numbers $(t_0-p_m)/\kappa$, $t_0/(n\kappa)$ and $(1-p_m)t_0^{n+1}/\kappa$ have moduli adding up to one, and $|\mathcal H(t_0)|$ is bounded above and below.
So along a subsequence $\Theta^*(t)/\kappa\to c_0+c_1u+c_2e^u$ with $(c_0,c_1,c_2)\ne0$, and this function is not identically zero, since $1$, $u$ and $e^u$ are linearly independent.
On the disk, $|t-p_m|\le C\kappa$ and $|1-p_m||t|^{n+1}\le e^3\kappa$, so by~\eqref{eq:momentprofile} $W(t)/\kappa$ has the same limit.

\emph{Step 7. Matching.}
Lemma~\ref{le:matching} gives bijections between $\mathcal A$ and $\mathcal A^\dagger$, each with one occurrence of $1$ removed, with multiplicity, such that the largest $d_n$-distance between paired points tends to zero.
Distance $o(1)$ means $t/t'=1+o(1/n)$.
The points of $\mathcal A$ other than the removed $1$ are the values $t=Rz'$ at the zeros $z'$ of $Q$ in $|t|>\vartheta_0$, so $z'=R^{-1}t_\nu(1+o(1/n))$ for the paired label $t_\nu$.
These zeros are poles of $P/Q$, since the pair is coprime.
\end{proof}

\subsection{The zeros far below the line}\label{su:farbelow}

This subsection proves Theorem~\ref{th:tablepoles}(f).
Below the line the approximant is a row entry of $F_\ell$, by~\eqref{eq:sectorI}.
Its poles are described by Theorem~\ref{th:tablepoles}(a), but its numerator $P=P_{F_\ell}/z^\ell$ is not a reversed row denominator.
The error identity of Lemma~\ref{le:err} for $F_\ell$ writes $P$ as $F$ times the denominator plus a small explicit term.
Compared with Subsection~\ref{su:far} the roles of $F$ and $1/F$ are exchanged.
Near the zeros of $F$ the multiple of $F$ dominates, and it forces the zeros of the approximant near the first $\bar r$ zeros of $F$.
Farther out the two terms balance, and the balance gives the profiles of Theorem~\ref{th:tablepoles}(f).
The function $F_\ell$ has an empty head, so the determinant estimates are simpler than those of Subsection~\ref{su:far}.

Throughout we assume the hypotheses of Theorem~\ref{th:tablepoles}(f) and use its notation.
In this subsection $t=\check Rz$, with $\check R=x_{r+1}$.
By~\eqref{eq:sectorI}, $Q=Q_{F_\ell}$, $P=P_{F_\ell}/z^\ell$ and $h_{m,r}=e_{F_\ell}$, where $(P_{F_\ell},Q_{F_\ell})$ is the normalized pair of $F_\ell$ of degree $r$ and shift $n$.
By Lemma~\ref{le:shift}(c) the function $F_\ell$ satisfies the hypotheses of Subsection~\ref{su:setting} with empty head, nodes $x_i$ and weights $v_i$.
Let $\lambda\le\rho<1$ and $\gamma<1$ be its numbers in~\eqref{eq:norm}.
Put
\[
\check h^0=v_{r+1}\check R^{\,n}\prod_{i\le r}(\check R-x_i)^2,\qquad\check{\mathcal H}_r(t)=\prod_{i\le r}\Bigl(\frac{1-\check R/x_i}{1-\check R/(tx_i)}\Bigr)^2 ,
\]
so that $\check h^0$ is the number $h^0$ of Subsection~\ref{su:setting} for $F_\ell$ at degree $r$ and shift $n$, and $\check{\mathcal H}_r(1)=1$.
Put $\check{\mathcal J}=v_{r+1}/\check R$ in the bilateral regime and $\check{\mathcal J}=\mathcal M_{r+1}$ in the moment regimes, and $\check{\mathcal Z}=v_{r+1}/(\check R\check{\mathcal J})$.
Thus $\check{\mathcal Z}=1$ in the bilateral regime, and $\check{\mathcal Z}=v_{r+1}/(x_{r+1}\mathcal M_{r+1})\to0$ in the moment regimes by Lemma~\ref{le:moment}(a).

We record the scales.
Theorem~\ref{th:recip}(a) with $j=\bar r+1$ gives $k=j+\ell+\iota=r+1$.
So $x_{r+1}/\hat x_{\bar r+1}\to1/\beta$ in the bilateral regime, and $1-\check p\sim v_{r+1}/(x_{r+1}\mathcal M_{r+1})$ in the moment regimes, since $\check p=x_{r+1}/\hat x_{\bar r+1}$.
In the moment regimes this reads
\begin{equation}\label{eq:checkp}
1-\check p=\check{\mathcal Z}\bigl(1+o(1)\bigr)\ne0 .
\end{equation}
With the ratio limits of the nodes we obtain, for each fixed offset $p$,
\begin{equation}\label{eq:belowscales}
\frac{\check R}{x_{r+1-p}}\to q^p,\qquad\frac{\check R}{\hat x_{\bar r+1-p}}\to\frac{q^p}\beta\quad(|\beta|>a),\qquad\frac{\check R}{\hat x_{\bar r+1-p}}\to q^p\quad(|\beta|\le a).
\end{equation}
In particular $|\check R\hat\zeta_{\bar r}|$ tends to $a/|\beta|$ or to $a$, both less than $\vartheta_0$.
The next zero has $|\check R\hat\zeta_{\bar r+1}|\to1/|\beta|>\vartheta_1$ in the bilateral regime and $\check R\hat\zeta_{\bar r+1}=\check p\to1$ in the moment regimes.
The poles satisfy $|\check R\zeta_r|\to a$ and $\check R\zeta_{r+1}=1$.

\begin{lemma}\label{le:belowidentity}
Fix $\vartheta_1$ with $1<\vartheta_1<1/a$.
For all large $r$ and $n$ the following hold.
\begin{enumerate}
\item[(a)] There is a function $\check C_r$, holomorphic on $|t|\le\vartheta_1$, with $\check C_r=1+O(\rho^n)$ uniformly there, such that
\begin{equation}\label{eq:belowidentity}
P=FQ-\frac{\check h^0z^N\,\check C_r(t)}{\mathcal D_{r+1}(z)}
\end{equation}
as meromorphic functions on $|t|\le\vartheta_1$.
\item[(b)] $h_{m,r}=\check h^0\bigl(1+O(\rho^n)\bigr)$.
\item[(c)] For every $c>0$ there is $C$ such that $|Q/\mathcal D_r-1|\le C\rho^n$ at every point of $|t|\le\vartheta_1$ with $|1-zx_i|\ge c$ for all $i\le r$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $F_\ell=z^\ell F$, Lemma~\ref{le:err} for $F_\ell$ gives
\[
FQ-P=z^{-\ell}\bigl(Q_{F_\ell}F_\ell-P_{F_\ell}\bigr)=z^{N}\,\frac{\Delta_{r+1}[1/g_z]}{\Delta_r},
\]
where $g_z(X)=1-zX$, the determinants are those of $F_\ell$ at shift $n$, and $n+2r-\ell=N$.
Let $I=\{1,\dots,r+1\}$.
By Lemma~\ref{le:trunc}(b),(d), off the points $z=1/x_i$,
\[
T_I(1/g_z)=\frac{T_I(1)}{\mathcal D_{r+1}(z)},\qquad T_I(1)=T_{\{1,\dots,r\}}(1)\,\check h^0 .
\]
With the base $\check Z_r=Z_{\{1,\dots,r\}}(1)$ of Subsection~\ref{su:base} for $F_\ell$, this gives~\eqref{eq:belowidentity} with $\check C_r=Z_I(1/g_z)/\check Z_r$.

Let $z_l=x_{r+1+l}$.
Since $|x_{i+1}/x_i|\to a<1/\vartheta_1$, there is $\rho_2<1/\vartheta_1$ with $|z_l/\check R|\le\rho_2^l$ for all $l\ge1$ and all large $r$, so $|zz_l|\le\vartheta_1\rho_2<1$ on $|t|\le\vartheta_1$.
The head of $F_\ell$ is empty, so every row of the correction matrix of Lemma~\ref{le:factor} is a tail row.
Its entries~\eqref{eq:entry} contain $z$ only through $g(z_l)/g(x_i)=(1-zx_i)/(1-zz_l)$ for $g=1/g_z$.
The series over $l$ converge uniformly on $|t|\le\vartheta_1$, so $Z_I(1/g_z)$ is holomorphic there, and the identity extends across the points $z=1/x_i$.
We check~\eqref{eq:g5} with $T=\vartheta_1/\lambda$.
For $i\le r+1$ with $a(i)=r+1-i$ slots after it, Lemma~\ref{le:nodes}(a) for $F_\ell$ gives $|x_i/\check R|\le\lambda^{-a(i)}$, so
\[
\Bigl|\frac{1-zx_i}{1-zz_l}\Bigr|\le\frac{1+\vartheta_1\lambda^{-a(i)}}{1-\vartheta_1\rho_2}\le C'T^{a(i)} .
\]
So Lemma~\ref{le:factor} gives $Z_I(1/g_z)=1+O(\rho^n)$ off the points $z=1/x_i$, and by continuity on all of $|t|\le\vartheta_1$.
The multiplier $1$ satisfies~\eqref{eq:g5} with $C'=T=1$, so also $\check Z_r=1+O(\rho^n)$ and $\check Z_{r+1}=1+O(\rho^n)$.
This proves (a).

(b) By~\eqref{eq:sectorI} and Lemma~\ref{le:hankel}(a), $h_{m,r}=e_{F_\ell}=\Delta_{r+1}/\Delta_r$.
By Lemma~\ref{le:trunc}(d) this equals $\check h^0\check Z_{r+1}/\check Z_r$, and both bases are $1+O(\rho^n)$.

(c) By Proposition~\ref{pr:pair} and Lemma~\ref{le:trunc}(b) with $I'=\{1,\dots,r\}$, $Q=\mathcal D_rZ_{I'}(g_z)/\check Z_r$ wherever $g_z$ does not vanish at the nodes of $I'$.
At the points in question, with $z_l=x_{r+l}$, we have $|g_z(z_l)/g_z(x_i)|\le(1+\vartheta_1)/c$, since $|zx_{r+l}|\le|t|$.
So~\eqref{eq:g5} holds with $T=1$ and a constant depending on $c$, and Lemma~\ref{le:factor} gives the claim.
\end{proof}

The next lemma is the analogue of Lemma~\ref{le:farcontours}.
Recall that $\hat D_s(z)=\prod_{j\le s}(1-\hat x_jz)$.

\begin{lemma}\label{le:belowcontours}
Let $\epsilon_0>0$ be sufficiently small.
Choose $0<\epsilon\le\epsilon_0$ such that $\epsilon\ne|\hat x_j/x_i-1|$ for all $i,j$.
Such choices exist arbitrarily close to zero.
For each distinct zero $\hat\zeta$ of $F$ with $|\check R\hat\zeta|<\vartheta_0$ let $\hat\gamma$ be the circle $|z/\hat\zeta-1|=\epsilon$, and let $\Gamma_0$ be the circle $|t|=\vartheta_0$.
For all large $r$ and $n$, (a)--(c) hold with a constant $c>0$ depending on $\epsilon$, and (d) holds as stated.
\begin{enumerate}
\item[(a)] The circles $\hat\gamma$ bound disjoint disks contained in $|t|<\vartheta_0$, and $\Gamma_0$ encloses exactly the zeros $\hat\zeta_j$ with $j\le\bar r$ and the poles $\zeta_i$ with $i\le r$.
\item[(b)] On $\Gamma_0$ and on every $\hat\gamma$ we have $|1-zx_i|\ge c$ for $i\le r+1$, and
\[
c\le\frac{|\mathcal D_{r+1}(z)|}{\prod_{i\le r+1}\max(1,|zx_i|)}\le\frac1c,\qquad c\le\frac{|\hat D_{\bar r}(z)|}{\prod_{j\le\bar r}\max(1,|z\hat x_j|)}\le\frac1c .
\]
\item[(c)] On $|t|\le\vartheta_0$ we have $c\le|\mathcal D/\mathcal D_r|\le1/c$ and $c\le|\hat{\mathcal D}/\hat D_{\bar r}|\le1/c$.
\item[(d)] For each fixed $\vartheta'\in(a,1)$ there are $c_{\vartheta'}>0$ and $r_0(\vartheta')$ such that for $r\ge r_0(\vartheta')$ and $|t|\ge\vartheta'$, including $t=\infty$, we have $c_{\vartheta'}\le|\check{\mathcal H}_r(t)|\le1/c_{\vartheta'}$, and $\check{\mathcal H}_r\to\mathcal H$ uniformly on that region.
\end{enumerate}
\end{lemma}

\begin{proof}
We use the elementary principle stated at the beginning of the proof of Lemma~\ref{le:farcontours}.
It applies to $w_i=zx_i$ and to $w_j=z\hat x_j$, since both sequences of nodes have geometric ratios except for finitely many indices.

(a) By Lemma~\ref{le:nodes}(b) for $\hat F$, $|1-\hat x_{j'}/\hat x_j|\ge c_1\max(1,|\hat x_{j'}/\hat x_j|)$ for distinct nodes, so the disks $|z/\hat\zeta-1|\le\epsilon$ are disjoint when $\epsilon_0<c_1/4$.
The moduli $|\hat x_j|$ decrease for $j\ge j_1$, and the head zeros satisfy $\check R\hat\zeta\to0$.
So by~\eqref{eq:belowscales} the disks about the zeros $\hat\zeta_j$ with $j\le\bar r$ lie in $|t|<\vartheta_0$ once $(1+\epsilon_0)$ times the limit of $|\check R\hat\zeta_{\bar r}|$ is less than $\vartheta_0$.
The zeros $\hat\zeta_j$ with $j>\bar r$ have $|\check R\hat\zeta_j|\ge|\check R\hat\zeta_{\bar r+1}|$, whose limit $1/|\beta|$ or $1$ exceeds $\vartheta_0$.
The poles $\zeta_i$ have $|\check R\zeta_i|=|x_{r+1}/x_i|$, which is at most $a+o(1)$ for $i\le r$ and at least one for $i\ge r+1$.

(b) On $\hat\gamma$, with $\hat\zeta=1/\hat x_j$, write $z=\hat\zeta w$ with $w=1+\epsilon e^{i\phi}$.
For $\hat x_{j'}\ne\hat x_j$, Lemma~\ref{le:nodes}(b) for $\hat F$ gives $|1-z\hat x_{j'}|\ge(c_1-2\epsilon)\max(1,|\hat x_{j'}/\hat x_j|)$, and the factors with $\hat x_{j'}=\hat x_j$ have modulus $\epsilon$.
So the principle applies to $\hat D_{\bar r}$ on $\hat\gamma$.
For the factors of $\mathcal D_{r+1}$ write $zx_i=w\,x_i/\hat x_j$.
On the middle band $1/2<|zx_i|<2$ the modulus of $x_i/\hat x_j$ lies in a fixed compact subinterval of $(0,\infty)$.
Along any unbounded sequence of such index pairs, both indices tend to infinity after passage to a subsequence and $p=i-j-\ell-\iota$ lies in a bounded set, by Theorem~\ref{th:recip}(a) and geometric decay.
For each fixed $p$ in this set the ratio $x_i/\hat x_j$ tends to $q^p/\beta$ in the bilateral regime and to $q^p$ in the moment regimes.
All these limits have modulus different from one except $p=0$ in the moment regimes, when the limit is one.
Restrict $\epsilon_0$ so that every limiting ratio of modulus different from one stays separated from $1$ after multiplication by any $w$ with $|w-1|\le\epsilon_0$.
For a ratio tending to one the circle $|w-1|=\epsilon$ gives a lower bound $\epsilon/2$ eventually.
For the remaining finitely many pairs the choice of $\epsilon$ excludes the exact coincidence $w=\hat x_j/x_i$.
Compactness on their circles gives a common positive minimum.
Hence the principle applies to $\mathcal D_{r+1}$ on $\hat\gamma$, and $|1-zx_i|\ge c$ there.
On $\Gamma_0$ the factors are $zx_i=tx_i/\check R$ and $z\hat x_j=t\hat x_j/\check R$.
By~\eqref{eq:belowscales} the moduli in the middle range tend to numbers of the form $\vartheta_0a^p$ for the nodes of $F$, and $\vartheta_0|\beta|a^p$ or $\vartheta_0a^p$ for the reciprocal nodes, with $p\in\mathbb Z$.
None of these equals one, since $\vartheta_0\in(a,1)$, and $\vartheta_0|\beta|\in(a,1)$ in the bilateral regime because $\vartheta_0>a/|\beta|$.
So the principle applies on $\Gamma_0$, and the bound $|1-zx_i|\ge c$ for $i\le r+1$ is part of these estimates.

(c) For $|t|\le\vartheta_0$ we have $|zx_{r+1}|=|t|\le\vartheta_0$, and $|zx_{r+1+p}|\le\rho^p\vartheta_0$.
Similarly $|z\hat x_{\bar r+1}|\le\vartheta_0|\hat x_{\bar r+1}/\check R|\to\vartheta_0|\beta|$ or $\vartheta_0$, both less than one, and the later factors decrease geometrically.
So both tails are products of factors $1-w$ with $\sum|w|$ bounded and $|w|\le\vartheta''<1$.

(d) For $|t|\ge\vartheta'$ we have $|\check R/(tx_i)|\le|x_{r+1}/x_i|/\vartheta'$, which tends to $a^{r+1-i}/\vartheta'$ for bounded offsets, is at most $(a+o(1))/\vartheta'<1$ for $i=r$, and decreases geometrically in $r-i$.
So the factors of $\check{\mathcal H}_r$ and their reciprocals are bounded, uniformly on $|t|\ge\vartheta'$.
Lemma~\ref{le:prod} with $\check R/x_{r+1-p}\to q^p$ gives $\check{\mathcal H}_r\to\prod_{p\ge1}(1-q^p)^2/(1-q^p/t)^2=\mathcal H$ uniformly.
\end{proof}

Factoring the sampled products gives the analogue of~\eqref{eq:keyform}.
Write $1-zx_i=-zx_i(1-\check R/(tx_i))$ and $(\check R-x_i)^2=x_i^2(1-\check R/x_i)^2$, and use $\mathcal D_{r+1}=(1-t)\mathcal D_r$ and $N+\ell+1-2r=n+1$.
This gives the exact identity
\begin{equation}\label{eq:belowkey}
\frac{\check h^0z^{N+\ell+1}}{\mathcal D_r(z)\,\mathcal D_{r+1}(z)}=\frac{v_{r+1}}{\check R}\cdot\frac{t^{n+1}\,\check{\mathcal H}_r(t)}{1-t} .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{th:tablepoles}(f)]
\emph{Step 1. The inner zeros.}
Put $P_*=F\mathcal D_r$.
By Theorem~\ref{th:recip}(c), $P_*=f\hat{\mathcal D}\mathcal D_r/\mathcal D$.
The poles of $F$ in $|t|\le\vartheta_0$ are the points $\zeta_i$, $i\le r$, so $P_*$ is holomorphic there, and by Lemma~\ref{le:belowcontours}(a),(c) its zeros there are the zeros $\hat\zeta_j$, $j\le\bar r$, with multiplicity.
By~\eqref{eq:belowidentity},
\begin{equation}\label{eq:PPstar}
\frac P{P_*}=L-\check{\mathcal E},\qquad L=\frac Q{\mathcal D_r},\qquad\check{\mathcal E}=\frac{\check h^0z^N\,\check C_r(t)}{\mathcal D_{r+1}\,P_*} .
\end{equation}
Let $u_0=\vartheta_0/|\check R|$ be the radius of $\Gamma_0$ in the $z$-plane, and put
\[
\check\Phi(u)=\frac{|\check h^0|\,u^N}{\prod_{i\le r+1}\max(1,u|x_i|)\prod_{j\le\bar r}\max(1,u|\hat x_j|)}\qquad(u>0).
\]
The logarithmic derivative of the denominator with respect to $\log u$ is at most $r+1+\bar r=N-(m-\bar r)\le N$, so $\check\Phi$ is nondecreasing.
By Lemma~\ref{le:belowcontours}(b),(c) and $|\check C_r|\le2$, on $\Gamma_0$ and on every $\hat\gamma$ we have $|\check{\mathcal E}|\le C\check\Phi(|z|)\le C\check\Phi(u_0)$, since these contours lie in $|z|\le u_0$.
On $\Gamma_0$ the same comparisons give $\check\Phi(u_0)\le C|\check h^0z^N/(\mathcal D_{r+1}P_*)|$.
Put $A(t)=zF_\ell(z)/\check{\mathcal J}$.
Since $z^{\ell+1}F=zF_\ell$, the identity~\eqref{eq:belowkey} gives
\begin{equation}\label{eq:Ebelow}
\frac{\check h^0z^N}{\mathcal D_{r+1}P_*}=\frac{\check{\mathcal Z}\,t^{n+1}\,\check{\mathcal H}_r(t)}{(1-t)A(t)} .
\end{equation}
Here $x_{r+1}z=t$, so $zF_\ell(z)=t\mathcal V_{r+1}(t)/x_{r+1}$ in the notation of Subsection~\ref{su:annular}.
On $|t|=\vartheta_0$, which avoids $q^{\mathbb Z}$, Lemma~\ref{le:bilateral}(b) gives $A=t\mathcal V_{r+1}(t)/v_{r+1}\to t\Upsilon(t)$ in the bilateral regime.
This limit has no zero on the circle, since the zeros $q^p/\beta$ of $\Upsilon$ have moduli $a^p/|\beta|$, and these are at least $1/|\beta|>1$ for $p\le0$ and at most $a/|\beta|<\vartheta_0$ for $p\ge1$.
In the moment regimes Lemma~\ref{le:moment}(b) gives $A=t\mathcal V_{r+1}(t)/(x_{r+1}\mathcal M_{r+1})\to-1$.
So $|1/A|\le C$ on $\Gamma_0$.
With Lemma~\ref{le:belowcontours}(d) and the boundedness of $\check{\mathcal Z}$ we obtain $\sup|\check{\mathcal E}|\le C\vartheta_0^{n+1}\to0$ on all these contours.
By Lemma~\ref{le:belowidentity}(c) and Lemma~\ref{le:belowcontours}(b), $L=1+O(\rho^n)$ there.
So $P/P_*\to1$ uniformly on $\Gamma_0$ and on every $\hat\gamma$.

Rouch\'e's theorem on $\Gamma_0$ shows that $P$ has no zero on $\Gamma_0$ and exactly $\bar r$ zeros inside.
Rouch\'e's theorem on $\hat\gamma$ shows that the disk bounded by $\hat\gamma$ contains exactly as many zeros of $P$ as the multiplicity of $\hat\zeta$.
These multiplicities add up to $\bar r$, so $P$ has no other zeros in $|t|<\vartheta_0$.
For an arbitrary small $\epsilon>0$ choose an admissible $\epsilon'<\epsilon$.
The disks of radius $\epsilon'$ contain all $\bar r$ zeros in the stated numbers, and the disks of radius $\epsilon$ are disjoint for small $\epsilon$, which gives the assertion for every small disk.
Since admissible radii can be arbitrarily small, the zeros $z'$ in the disk about $\hat\zeta$ satisfy $z'/\hat\zeta\to1$, uniformly in $\hat\zeta$.
The pair $(P,Q)$ is coprime by Theorem~\ref{th:table}(a), so these zeros are zeros of $P/Q$.

For the displacement let $j\le\bar r$ with $\hat\zeta_j$ simple.
Fix one admissible radius $\epsilon$.
Let $G_j(z)=P_*(z)/(z-\hat\zeta_j)$, which is holomorphic and zero-free on the closed disk bounded by $\hat\gamma$.
In the coordinate $w=z/\hat\zeta_j$ put $\psi(w)=P(\hat\zeta_jw)/(\hat\zeta_jG_j(\hat\zeta_jw))$, a holomorphic function on $|w-1|\le\epsilon$.
On $|w-1|=\epsilon$ we have $\psi(w)=(w-1)P/P_*=(w-1)(1+o(1))$.
By the maximum principle $\psi(w)-(w-1)=o(1)$ on the closed disk, and by Cauchy's estimate $\psi'=1+o(1)$ on $|w-1|\le\epsilon/2$, uniformly in $j$.
The zero $w_j'=z_j'/\hat\zeta_j$ of $\psi$ lies in the smaller disk, so $\psi(1)=\psi(1)-\psi(w_j')=(1-w_j')(1+o(1))$.
Hence
\[
z_j'-\hat\zeta_j=-\frac{P(\hat\zeta_j)}{P_*'(\hat\zeta_j)}\bigl(1+o(1)\bigr).
\]
The first term of~\eqref{eq:belowidentity} vanishes at $\hat\zeta_j$, because $Q$ is a polynomial and $F(\hat\zeta_j)=0$.
Also $\mathcal D_{r+1}(\hat\zeta_j)\ne0$, since the zeros and the poles of $F$ are distinct.
So
\[
P(\hat\zeta_j)=-\frac{\check h^0\hat\zeta_j^{\,N}\check C_r(\check R\hat\zeta_j)}{\mathcal D_{r+1}(\hat\zeta_j)},\qquad P_*'(\hat\zeta_j)=(F\mathcal D_r)'(\hat\zeta_j).
\]
With $\check h^0=h_{m,r}(1+o(1))$ from Lemma~\ref{le:belowidentity}(b) and $\check C_r=1+o(1)$, this gives~\eqref{eq:belowdisp}.

\emph{Step 2. The outer equation.}
The polynomial $P$ has degree $m$ by Theorem~\ref{th:table}(a), so exactly $m-\bar r=n-1+\iota$ of its zeros lie in $|t|>\vartheta_0$.
On $|t|\ge\vartheta_0$ put
\[
U(t)=\frac{z^{\ell+1}P(z)}{\check{\mathcal J}\,\mathcal D_r(z)},\qquad W(t)=(1-t)U(t),
\]
with $A$ as in Step~1 and $L=Q/\mathcal D_r$.
The zeros of $\mathcal D_r$ have $|t|=|x_{r+1}/x_i|\le a+o(1)<\vartheta_0$.
Fix $\vartheta_0'$ with $a<\vartheta_0'<\vartheta_0$, to be specified in Step~4.
For large $r$ the function $U$ is holomorphic on $|t|>\vartheta_0'$, with a pole of order $m+\ell+1-r=n$ at infinity.
The function $L$ is holomorphic on $|t|>\vartheta_0'$, including infinity, since $\deg Q=r$.
By Step~1 the winding number of $W$ along $|t|=\vartheta_0$ is $\bar r+(\ell+1)-r=1-\iota$, counting the zeros of $P$, of $z^{\ell+1}$ and of $\mathcal D_r$ inside.
So $W$ has exactly $n+\iota$ zeros in $|t|>\vartheta_0$, counted with multiplicity: the $m-\bar r$ zeros of $P$ and the zero $t=1$.
By~\eqref{eq:belowidentity} and~\eqref{eq:belowkey}, wherever both sides are defined in $|t|\le\vartheta_1$,
\begin{equation}\label{eq:Wbelow}
W(t)=(1-t)A(t)L(t)-\check{\mathcal Z}\,t^{n+1}\,\check{\mathcal H}_r(t)\,\check C_r(t) .
\end{equation}
On $|t|\ge\vartheta_-$, for any fixed $\vartheta_-\in(a,1)$, we have $|zx_i|\ge(\vartheta_-/a)(1+o(1))>1$ for $i\le r$, with the moduli increasing geometrically as $i$ decreases.
So Lemma~\ref{le:belowidentity}(c) gives $L=1+O(\rho^n)$ on $\vartheta_-\le|t|\le\vartheta_1$.
The poles of $F$ in $\vartheta_0\le|t|\le\vartheta_1$ are the points $t=\check R/x_i$ in this annulus, and by~\eqref{eq:belowscales} only $i=r+1$, that is $t=1$, qualifies.
By~\eqref{eq:belowscales} the annulus contains no zero of $F$ in the bilateral regime and only the zero $t=\check p$ in the moment regimes.
So $(1-t)A$ is holomorphic on the annulus.
The region $\vartheta_-\le|t|\le\vartheta_1$ meets $q^{\mathbb Z}$ only at $t=1$.
By Lemmas~\ref{le:bilateral}(b) and~\ref{le:moment}(b), $A(t)\to t\Upsilon(t)$ in the bilateral regime and $A(t)\to-1$ in the moment regimes, uniformly on every compact subset of this region that avoids $t=1$.
In the bilateral regime also $(1-t)A\to(1-t)t\Upsilon(t)$ uniformly on the disk $B_1$ about $1$ of Subsection~\ref{su:annular}.

\emph{Step 3. The bilateral regime.}
Put $\Xi(t)=(1-t)t\Upsilon(t)$.
The pole of $\Upsilon$ at $t=1$ is simple with $(1-t)\Upsilon(t)\to1$, so $\Xi$ is holomorphic on the annulus $\vartheta_0\le|t|\le\vartheta_1$ and $\Xi(1)=1$.
The zeros $q^p/\beta$ of $\Upsilon$ have moduli $a^p/|\beta|$, and $a/|\beta|<\vartheta_0<1<\vartheta_1<1/|\beta|$, so $\Xi$ has no zero on the annulus and $|\Xi|\ge c>0$ there.
By Step~2, $(1-t)A\to\Xi$ uniformly on the annulus.
With $L=1+o(1)$, $\check C_r=1+o(1)$, $\check{\mathcal Z}=1$ and Lemma~\ref{le:belowcontours}(d), the identity~\eqref{eq:Wbelow} gives
\begin{equation}\label{eq:Wbilbelow}
W-\check\Theta=o\bigl(1+|t|^{n+1}\bigr)\qquad\text{uniformly on }\vartheta_0\le|t|\le\vartheta_1 .
\end{equation}
On $|t|=\vartheta_0$ both $W$ and $\check\Theta$ equal $\Xi+o(1)$, and the winding number of $W$ there is one by Step~2.
So the winding number of $\Xi$, and of $\check\Theta$, is one there.
On $|t|=\vartheta_1$ both functions equal $-t^{n+1}\mathcal H(t)(1+o(1))$, and their winding number is $n+1$, since $\mathcal H$ has no zero and no pole on $|t|\ge\vartheta_0$, including infinity.
Both are holomorphic on the annulus, so each has exactly $n$ zeros in $\vartheta_0<|t|<\vartheta_1$.
For $W$ these are all its zeros in $|t|>\vartheta_0$.
Also $\check\Theta(1)=\Xi(1)-\mathcal H(1)=0$.
At a zero of either function, $|\Xi(t)|$ and $|t^{n+1}\mathcal H(t)|$ differ by $o(1+|t|^{n+1})$, so $|t|^{n+1}$ is bounded above and below, and $\log|t|=O(1/n)$.

\emph{Step 4. The moment regimes: an auxiliary profile.}
Here $\check{\mathcal Z}\to0$.
Fix $\vartheta_-$ with $a<\vartheta_-<\vartheta_0$ and $\vartheta_+\in(\vartheta_-,1)$, choose $\vartheta_0'\in(a,\vartheta_-)$ in Step~2, and put $\eta=\max(\rho,\vartheta_-)<1$.
We apply Lemma~\ref{le:laurent} with $U$, $A$ and $L$ of Step~2, $\mathcal G=\check{\mathcal H}_r$, $Y=\check C_r$ and $Z=\check{\mathcal Z}$.
The function $\check{\mathcal H}_r$ is holomorphic on $|t|>\vartheta_0'$, including infinity, since its poles $t=\check R/x_i$ have modulus at most $a+o(1)$.
On the annulus $\vartheta_0'<|t|<\vartheta_+$ the function $A$ is holomorphic, because the poles $t=\check R/x_i$ of $F$ with $i\le r$ have modulus at most $a+o(1)$ and the next one is $t=1$.
The identity~\eqref{eq:Wbelow} divided by $1-t$ is~\eqref{eq:laurenthyp}.
On $|t|=\vartheta_-$ we have $A=-1+o(1)$ by Step~2, $L=1+O(\rho^n)$, $\check{\mathcal H}_r$ is bounded by Lemma~\ref{le:belowcontours}(d), and the last term of~\eqref{eq:Wbelow} divided by $1-t$ is $O(|\check{\mathcal Z}|\vartheta_-^{n+1})$.
So $U=-1+o(1)$ there, which is hypothesis~(i).
Hypothesis~(iii) holds by Lemma~\ref{le:belowidentity}(a),(c) and $\check{\mathcal H}_r(1)=1$.
For hypothesis~(ii), note that on the annulus $|zx_i|>1$ for $i\le r$ and $|zx_i|<1$ for $i\ge r+1$.
By Lemma~\ref{le:shift}(c), $zF_\ell(z)=\sum_iv_iz/(1-x_iz)$, and the terms with $i\le r$ expand in nonpositive powers of $t$.
So for $j\ge1$
\[
[t^j]A=\frac1{\check{\mathcal J}}\sum_{i\ge r+1}\frac{v_ix_i^{\,j-1}}{\check R^{\,j}}=\check{\mathcal Z}\Bigl(1+\sum_{l\ge1}\frac{v_{r+1+l}}{v_{r+1}}\Bigl(\frac{x_{r+1+l}}{\check R}\Bigr)^{j-1}\Bigr)=\check{\mathcal Z}\bigl(1+O(\rho^{\,j})\bigr),
\]
where we used $|v_{r+1+l}/v_{r+1}|\le\gamma^l$ and $|x_{r+1+l}/\check R|\le\rho^l$.
Put $\check\Theta_{\rm aux}(t)=t-1+\check{\mathcal Z}\{t-t^{n+1}\mathcal H(t)\}$.
Lemma~\ref{le:laurent}, with $\check{\mathcal H}_r$ replaced by $\mathcal H$ at the cost $o(|\check{\mathcal Z}||t|^{n+1})$ by Lemma~\ref{le:belowcontours}(d), gives, uniformly on $|t|\ge\vartheta_0$,
\begin{equation}\label{eq:auxbelow}
W-\check\Theta_{\rm aux}=o\bigl(|t-1|+|\check{\mathcal Z}|+|\check{\mathcal Z}|\,|t|^{n+1}\bigr).
\end{equation}

\emph{Step 5. The moment regimes: the profile $\check\Theta^*$.}
We claim that, uniformly on $|t|\ge\vartheta_0$,
\begin{equation}\label{eq:momentbelow}
W-\check\Theta^*=o\bigl(|t-\check p|+|1-\check p|\,|t|^{n+1}\bigr).
\end{equation}
On the annulus $\vartheta_0\le|t|\le\vartheta_1$ the function $(1-t)A$ is holomorphic by Step~2.
It vanishes at $t=\check p$, because $\hat\zeta_{\bar r+1}$ is a zero of $F$, and $\check p\to1$ lies inside the annulus.
It has no other zero there.
On both boundary circles $A=-1+o(1)$, so $(1-t)A/(t-\check p)\to1$ uniformly there.
This quotient is holomorphic on the annulus, so by the maximum principle $(1-t)A=(t-\check p)(1+o(1))$ throughout.
With $L=1+o(1)$, $\check C_r=1+o(1)$,~\eqref{eq:checkp} and Lemma~\ref{le:belowcontours}(d), the identity~\eqref{eq:Wbelow} gives~\eqref{eq:momentbelow} on the annulus.
For $|t|\ge\vartheta_1$ we have
\[
\check\Theta_{\rm aux}-\check\Theta^*=\check{\mathcal Z}(t-1)+\bigl(\check{\mathcal Z}-(1-\check p)\bigr)\bigl(1-t^{n+1}\mathcal H(t)\bigr),
\]
and $|t-1|$, $|t-\check p|$ and $|t|$ are comparable there.
By~\eqref{eq:checkp} and $\check{\mathcal Z}\to0$, the right-hand side is $o(|t-\check p|+|1-\check p||t|^{n+1})$, and so is the error in~\eqref{eq:auxbelow}.
This proves~\eqref{eq:momentbelow}.

The function $\check\Theta^*$ is holomorphic on $|t|\ge\vartheta_0$ with a pole of order $n+1$ at infinity, since $\mathcal H(\infty)=(q;q)_\infty^2\ne0$.
On $|t|=\vartheta_0$ it equals $t-\check p+O(|1-\check p|\vartheta_0^{n+1})$, whose winding number is zero because $|\check p|>\vartheta_0$.
So $\check\Theta^*$ has exactly $n+1$ zeros in $|t|>\vartheta_0$, and $\check\Theta^*(1)=0$ since $\mathcal H(1)=1$.
By Step~2, $W$ also has exactly $n+1$ zeros there.
Let $\vartheta'=(1+\vartheta_0)/2$.
On $\vartheta_0\le|t|\le\vartheta'$ we have $|\check\Theta^*|\ge(1-\vartheta')/2$ for large $r$, and $W-\check\Theta^*=o(1)$ there by~\eqref{eq:momentbelow}.
So all zeros of $W$ and of $\check\Theta^*$ in $|t|>\vartheta_0$ lie in $|t|>\vartheta'$.

\emph{Step 6. Local limits and matching.}
Write $\check\Theta^\dagger=\check\Theta$ in the bilateral regime and $\check\Theta^\dagger=\check\Theta^*$ in the moment regimes.
Let $\Omega$ be the annulus $\vartheta_0<|t|<\vartheta_1$ in the bilateral regime and the region $|t|>\vartheta_0$ in the moment regimes.
Let $\mathcal A$ and $\mathcal A^\dagger$ be the lists of the zeros of $W$ and of $\check\Theta^\dagger$ in $\Omega$, with multiplicity.
By Steps~3 and~5 both lists have $n+\iota$ points and contain the point $1$.
We verify the hypothesis of Lemma~\ref{le:matching}, exactly as in Step~6 of the proof of Theorem~\ref{th:tablepoles}(e).
Consider a sequence of pairs $(r,n)$ with $r,n\to\infty$ and a choice of points $t_0\in\mathcal A\cup\mathcal A^\dagger$.

In the bilateral regime take $\kappa=1+|t_0|^{n+1}$.
For $|u|\le2$ the point $t=t_0e^{u/n}$ lies in $\Omega$ for large $n$, since $\log|t_0|=O(1/n)$, and $|t|^{n+1}\le e^3|t_0|^{n+1}$.
The functions $\Xi$ and $\mathcal H$ are uniformly continuous on the annulus, and $|t-t_0|\le C/n$.
So along a subsequence $\check\Theta(t)/\kappa\to c_0+c_2e^u$, where $c_0$ is a limit of $\Xi(t_0)/\kappa$ and $c_2$ a limit of $-t_0^{n+1}\mathcal H(t_0)/\kappa$.
Both are nonzero, because $|\Xi|$ is bounded below and $|t_0|^{n+1}$ is bounded above and below.
By~\eqref{eq:Wbilbelow}, $W(t)/\kappa$ has the same limit.

In the moment regimes take $\kappa=|t_0-\check p|+|t_0|/n+|(1-\check p)t_0^{n+1}|$.
For $|u|\le2$ we have $|t|\ge\vartheta'e^{-2/n}>\vartheta_0$, so the disk lies in $\Omega$.
Moreover $t-\check p=(t_0-\check p)+t_0u/n+O(|t_0|/n^2)$ and $t^{n+1}=t_0^{n+1}e^u(1+o(1))$, and $\mathcal H(t)-\mathcal H(t_0)\to0$ uniformly, as in Step~6 of the proof of Theorem~\ref{th:tablepoles}(e).
The three numbers $(t_0-\check p)/\kappa$, $t_0/(n\kappa)$ and $(1-\check p)t_0^{n+1}/\kappa$ have moduli adding up to one, and $|\mathcal H(t_0)|$ is bounded above and below.
So along a subsequence $\check\Theta^*(t)/\kappa\to c_0+c_1u+c_2e^u$ with $(c_0,c_1,c_2)\ne0$, which is not identically zero.
On the disk, $|t-\check p|\le C\kappa$ and $|1-\check p||t|^{n+1}\le e^3\kappa$, so by~\eqref{eq:momentbelow} $W(t)/\kappa$ has the same limit.

Lemma~\ref{le:matching} now gives bijections between $\mathcal A$ and $\mathcal A^\dagger$, each with one occurrence of $1$ removed, with multiplicity, such that the largest $d_n$-distance between paired points tends to zero, that is $t/t'=1+o(1/n)$.
The points of $\mathcal A$ other than the removed $1$ are the values $t=\check Rz'$ at the zeros $z'$ of $P$ in $|t|>\vartheta_0$.
So $z'=\check R^{-1}t_\nu(1+o(1/n))$ for the paired label $t_\nu$.
These zeros are zeros of $P/Q$, since the pair is coprime.
\end{proof}

\subsection{The critical regime without condition~\eqref{eq:C}}\label{su:alternating}

This subsection shows that condition~\eqref{eq:C} is needed in Theorem~\ref{th:table}.
It is the direct test of that hypothesis in the critical regime $|b_\ell|=a$.
In this subsection $0<q<10^{-4}$, $s=\sqrt q$, and
\[
F(z)=\sum_{j\ge1}\frac{(-q)^{j-1}}{1-q^{j-1}z},\qquad u_k=[z^k]F=\frac1{1+q^{k+1}} .
\]
Thus $x_j=q^{j-1}$, $w_j=(-q)^{j-1}$, $b=-q$, and $F(0)=1/(1+q)\ne0$, so Hypothesis~\ref{hy:H} holds.
The rule of Subsection~\ref{su:tablethm} gives $\ell=0$ and $|b_\ell|=a$.
Since $v_j/x_j=(-1)^{j-1}$, the partial sums $S_j$ alternate between $0$ and $1$, and~\eqref{eq:C} fails.
We show that the conclusions of Theorem~\ref{th:table} fail for one explicitly specified $q$.
So condition~\eqref{eq:C} cannot be dropped from Theorem~\ref{th:table}.

\begin{proposition}[An alternating grid]\label{pr:alternating}
\begin{enumerate}
\item[(a)] For every $q\in(0,10^{-4})$ the zeros of $F$ are simple and form conjugate pairs $z_k,\bar z_k$, $k\ge1$, with $\Im z_k>0$, exactly one pair between the circles $|z|=q^{-2k+2}/2$ and $|z|=q^{-2k}/2$, and $F$ has no zero in $|z|<1/2$.
Moreover $q^{2k}z_k/s=i+s+O(s^2)$ uniformly in $k$, and for each $k$ the argument of $z_k$ is a real-analytic, nonconstant function of $q$ on every subinterval.
\item[(b)] There are $q_*\in[1/40000,1/20000]$, specified by the construction in the proof, and integers $n_k>k^2$, $k\ge1$, with the following property.
Let $m=2k-1$ and $r=m+1+n_k$.
The normalized pair $(P,Q)$ of type $[m/r]$ for $F$ at $q=q_*$ exists and is unique, it is coprime, $\deg P=m$, and its contact has the exact order $m+r+1$.
Its leading coefficient and first error coefficient satisfy
\[
|[z^m]P|>F(0)\,2^{m^2},\qquad|h_{m,r}|>F(0)^2\,2^{m^2},
\]
and $P$ has a zero of modulus at most $2^{-m}$.
\end{enumerate}
In particular, along these entries $P$ does not converge locally uniformly, $\log|h_{m,r}|=mr\log a+o(mr)$ fails, and $[m/r]_F$ does not converge to $F$ in the chordal metric near $0$.
\end{proposition}

\begin{proof}
(a) Put $\mathcal G(z)=zF(z)=\sum_{i\ge0}(-q)^iz/(1-q^iz)$.
For $k\ge0$ write $z=q^{-2k}t$ and $j=i-2k$.
The term of index $i$ becomes $(-1)^jq^jt/(1-q^jt)$.
For $j=-h<0$ we have $q^{-h}t/(1-q^{-h}t)=1/(1-q^{-h}t)-1$, and the constants $-(-1)^h$, $1\le h\le2k$, add up to zero.
Hence
\[
\mathcal G(q^{-2k}t)=\sum_{j\ge0}\frac{(-1)^jtq^j}{1-tq^j}+\sum_{h=1}^{2k}\frac{(-1)^h}{1-tq^{-h}} .
\]
On $|t|=1/2$ the forward terms with $j\ge1$ have sum at most $\sum_{j\ge1}q^j$, and the backward terms have sum at most $\sum_{h\ge1}4q^h$, since $|1-tq^{-h}|\ge q^{-h}/2-1\ge q^{-h}/4$.
So the difference from $t/(1-t)$ is at most $5q/(1-q)<1/3$, while $|t/(1-t)|\ge1/3$.
The function $t/(1-t)$ has one zero and no pole in $|t|<1/2$.
The poles of $\mathcal G(q^{-2k}t)$ in this disk are the $2k$ simple poles $t=q^h$, $1\le h\le2k$.
By the argument principle $\mathcal G$ has $2k+1$ zeros in $|z|<q^{-2k}/2$, one of them the simple zero at $0$.
So $F$ has exactly $2k$ zeros there and none on the circle, for every $k\ge0$.

Now let $k\ge1$ and put $t=su$.
The term $j=0$ divided by $s$ is $u/(1-su)=u+su^2+O(s^2)$.
The term $h=1$ divided by $s$ is $1/(u-s)=1/u+s/u^2+O(s^2)$.
On $3/4\le|u|\le5/4$ the remaining forward terms, divided by $s$, have sum at most $2\sum_{j\ge1}q^j\le3s^2$.
The remaining backward terms satisfy $|1-suq^{-h}|\ge\frac34s^{1-2h}-1$, and after division by $s$ their sum is at most $2s^2$.
So, uniformly in $k$ on this annulus,
\begin{equation}\label{eq:altexp}
\frac{\mathcal G(q^{-2k}su)}s=u+\frac1u+s\Bigl(u^2+\frac1{u^2}\Bigr)+O(s^2),
\end{equation}
and the difference from $u+1/u$ is at most $5s$.
On the circles $|u\mp i|=1/4$ we have $|u+1/u|=|u-i|\,|u+i|/|u|\ge(1/4)(7/4)/(5/4)>5s$.
The disks $|u\mp i|<1/4$ contain no pole, since the poles in the $u$-coordinate are the points $s^{2l-1}$, $l\in\mathbb Z$.
By Rouch\'e's theorem each disk contains exactly one zero, and it is simple.
They are conjugate because $F$ has real coefficients.
Their moduli lie in $q^{-2k}s[3/4,5/4]$, strictly between the circles $|z|=q^{-2k+2}/2$ and $|z|=q^{-2k}/2$.
The counts on these circles differ by two, so this pair exhausts the zeros between them.

The function $u+1/u+s(u^2+u^{-2})$ has the value $0$ and the derivative $2$ at $u=i$ when $s=0$, and $u^2+u^{-2}=-2$ at $u=i$.
By the implicit function theorem it has a zero $i+s+O(s^2)$.
Its derivative stays near $2$ on $|u-i|\le1/8$, so by~\eqref{eq:altexp} and Rouch\'e's theorem on a circle of radius $Cs^2$ the zero $u_k$ of $\mathcal G(q^{-2k}su)$ in the upper disk satisfies $u_k=i+s+O(s^2)$.
This is the expansion of $q^{2k}z_k/s=u_k$.
For fixed $k$ the function $\mathcal G(q^{-2k}su)$ is analytic in $(u,q)$ near $(u_k,q)$ and its zero is simple, so $u_k$ and $\arg z_k=\arg u_k$ are real-analytic in $q\in(0,10^{-4})$.
Since $\arg z_k=\pi/2-s+O(s^2)$ as $q\to0$, it is nonconstant, hence nonconstant on every subinterval.
Also $|u_k-i|<1/4$ gives $\sin\arg z_k\ge\sqrt{15}/4$.

(b) Let $\hat F=(1/F-\mathcal K)/z^2$ with $\mathcal K$ the Taylor polynomial of degree one of $1/F$, as in~\eqref{eq:Fhat} with $\ell=0$.
Write $\hat u_j=[z^j]\hat F$ and $D_l(n)=\det(\hat u_{n+i+i'})_{0\le i,i'<l}$, the Hankel determinant of $\hat F$ at shift $n$.
These are rational functions of $q$ with rational coefficients, obtained from the $u_j$ by formal division, and their denominators are products of factors $1+q^{e}$, which do not vanish for $q>0$.

\emph{Determinant asymptotics.}
Fix $k\ge1$, $m=2k-1$, and a compact interval $I\subset(0,10^{-4})$.
Put $\alpha_i=1/z_i$ and let $a_i=\lim_{z\to z_i}(1-\alpha_iz)\hat F(z)\ne0$, the residue datum of the simple pole.
By (a) the poles of $\hat F$ in $|z|<q^{-2k}/2$ are $z_i,\bar z_i$, $i\le k$, and none lies on the circle.
Subtracting the $2k$ simple fractions and applying Cauchy's estimate on this circle gives
\[
\hat u_j=\sum_{i=1}^k\bigl(a_i\alpha_i^j+\bar a_i\bar\alpha_i^j\bigr)+O\bigl((2q^{2k})^j\bigr),
\]
with a constant uniform on $I$, since the circle stays free of poles and everything depends continuously on $q$.
Here $|\alpha_1|>|\alpha_2|>\cdots>|\alpha_k|\ge q^{2k}/(\frac54s)>2q^{2k}$.
List the $2k$ nodes $\gamma_\nu\in\{\alpha_i,\bar\alpha_i\}$ with their coefficients $c_\nu\in\{a_i,\bar a_i\}$.
Expand the Hankel determinant by multilinearity in its columns, choosing for each column either a vector $c_\nu\gamma_\nu^{n+i'}(\gamma_\nu^i)_i$ or the remainder column.
Terms that use a node twice vanish, since they contain proportional columns.
For a set $S$ of $l$ distinct nodes the terms using exactly $S$ add up to $\prod_{\nu\in S}c_\nu\gamma_\nu^n\cdot V(S)^2$, where $V(S)$ is the Vandermonde determinant of $S$.
A term with $\rho\ge1$ remainder columns is bounded by Hadamard's inequality by a constant times the product of the $l-\rho$ largest node moduli to the power $n$ times $(2q^{2k})^{\rho n}$.

For $l=m$ the largest products come from the two sets consisting of all the nodes of the first $k-1$ pairs and one of $\alpha_k,\bar\alpha_k$.
They are complex conjugate.
Every other node set omits a node of modulus larger than $|\alpha_k|$, and every term with a remainder column loses at least a factor $(2q^{2k}/|\alpha_k|)^n$.
With $\mathcal L_k=\prod_{i<k}|\alpha_i|^2$ and $\theta=\arg z_k$, so that $\alpha_k^n=|\alpha_k|^ne^{-in\theta}$, this gives
\[
D_m(n)=(\mathcal L_k|\alpha_k|)^n\bigl\{2\Re\bigl(C(q)e^{-in\theta}\bigr)+O(\eta^n)\bigr\},\qquad
D_{m+1}(n)=(\mathcal L_k|\alpha_k|^2)^n\bigl\{C_+(q)+O(\eta^n)\bigr\},
\]
uniformly on $I$, with some $\eta<1$.
Here $C=\prod_{i<k}|a_i|^2\,a_kV(S_k)^2$ for the set $S_k$ containing $\alpha_k$, and $C_+$ is the product of all $2k$ coefficients times the squared Vandermonde of all nodes.
Both are continuous and nonzero on $I$, since the residues are nonzero and the nodes are distinct.

\emph{Sign changes.}
Choose a continuous argument $\varphi$ of $C$ on $I$, so that $2\Re(Ce^{-in\theta})=2|C|\cos(n\theta-\varphi)$.
Since $\theta$ is nonconstant on every subinterval, the range of $n\theta-\varphi$ over any nondegenerate subinterval of $I$ has length tending to infinity.
So for all large $n$ the factor $\cos(n\theta-\varphi)$ takes the values $1$ and $-1$ in the interior of $I$, and $D_m(n)$ changes sign in the interior of $I$.
At a zero $q_0$ of $D_m(n)$ the cosine is $O(\eta^n)$.
Since $|\sin\theta|\ge\sqrt{15}/4$, the value $|\cos((n+1)\theta-\varphi)|$ at $q_0$ is at least $\sqrt{15}/4-O(\eta^n)$.
Hence $D_m(n+1)(q_0)\ne0$, and also $D_{m+1}(n)(q_0)\ne0$, for all large $n$.

\emph{The parameter.}
Put $I_0=[1/40000,1/20000]$.
At stage $k\ge1$, with $m=2k-1$, search among the integers $n>k^2$ and the closed nondegenerate intervals with rational endpoints lying in the interior of $I_{k-1}$ and of length less than $2^{-k}$, in order of increasing sum of $n$ and of the numerators and denominators of the reduced endpoints, with lexicographic order for ties.
Take the first pair $(n,I)$ such that, for every $q\in I$,
\begin{equation}\label{eq:altstage}
0<|D_m(n)|<2^{-m^2}\min\bigl(|D_m(n+1)|,\ |D_{m+1}(n)|\bigr).
\end{equation}
These are sign conditions on polynomials with rational coefficients on a rational interval, after clearing the nonvanishing denominators, and they are decidable, for instance by Sturm's theorem.
A pair exists.
Indeed, apply the preceding paragraph on a compact interval in the interior of $I_{k-1}$.
For large $n$ it gives a zero $q_0$ of $D_m(n)$ at which $D_m(n+1)$ and $D_{m+1}(n)$ do not vanish.
The rational function $D_m(n)$ is not identically zero, so its zeros are isolated.
Points arbitrarily close to $q_0$ satisfy~\eqref{eq:altstage}, and so does a small rational interval around such a point.
Let $(n_k,I_k)$ be the first pair found.
The intervals $I_k$ are nested and their lengths tend to zero, so they meet in a single point $q_*\in I_0$, and~\eqref{eq:altstage} holds at $q_*$ with $n=n_k$ for every $k$.

\emph{The approximants.}
Fix $k$, put $q=q_*$, $n=n_k$, $f=F(0)$ and $r=m+1+n$.
The functional of $\hat F$ at shift $n$ has $\Delta_m^{(n)}=D_m(n)\ne0$, $\Delta_m^{(n+1)}=D_m(n+1)\ne0$ and $\Delta_{m+1}^{(n)}=D_{m+1}(n)\ne0$.
By Lemma~\ref{le:hankel} the normalized pair $(\hat P,\hat Q)$ of type $[n+m-1/m]$ for $\hat F$ exists and is unique, it is coprime, $\deg\hat Q=m$, and $\hat F\hat Q-\hat P$ vanishes to the exact order $n+2m$ with leading coefficient $D_{m+1}(n)/D_m(n)$.
The leading coefficient of $\hat Q$ is $(-1)^mD_m(n+1)/D_m(n)$.
Put
\[
P=f\hat Q,\qquad Q=f\bigl(\mathcal K\hat Q+z^2\hat P\bigr).
\]
As in the second sector of the proof of Proposition~\ref{pr:glue}, which uses only these properties of $(\hat P,\hat Q)$, we have $Q(0)=1$, $\deg P=m$, $\deg Q\le r$, $P$ and $Q$ coprime, and
\[
FQ-P=-f\,F\,z^2\bigl(\hat F\hat Q-\hat P\bigr),
\]
which vanishes to the exact order $m+r+1$, with leading coefficient
\[
h_{m,r}=-f^2\,\frac{D_{m+1}(n)}{D_m(n)} .
\]
The full degree of $P$ and the cross multiplication in that proof show that $(P,Q)$ is the unique normalized pair of type $[m/r]$.
By~\eqref{eq:altstage},
\[
|[z^m]P|=f\Bigl|\frac{D_m(n+1)}{D_m(n)}\Bigr|>f\,2^{m^2},\qquad|h_{m,r}|=f^2\Bigl|\frac{D_{m+1}(n)}{D_m(n)}\Bigr|>f^2\,2^{m^2}.
\]
The product of the $m$ zeros of $P$ has modulus $|P(0)/[z^m]P|=f/|[z^m]P|<2^{-m^2}$, since $P(0)=f$.
So some zero has modulus at most $2^{-m}$.

Finally, if $P$ converged uniformly on $|z|\le1$, Cauchy's estimate would bound $|[z^m]P|$, which is not the case.
The bound on $|h_{m,r}|$ contradicts $\log|h_{m,r}|=mr\log a+o(mr)$.
The zero of $P$ of modulus at most $2^{-m}$ is a zero of $[m/r]_F$, since the pair is coprime, while $F$ is bounded away from zero near $0$.
So the approximants do not converge to $F$ in the chordal metric on any neighborhood of $0$.
\end{proof}

All the hypotheses of Theorem~\ref{th:table} other than~\eqref{eq:C} hold for this function, and the entries of Proposition~\ref{pr:alternating}(b) satisfy $\min(m,r)=m\to\infty$.
So in the critical regime condition~\eqref{eq:C} cannot be dropped from Theorem~\ref{th:table}.
The proposition does not assert failure for every $q\in(0,10^{-4})$.
\section{Two classical examples}\label{se:examples}

This section applies the whole-table theorems to two classical functions.
The first is the Lambert-series $q$-logarithm, which lies in the critical regime for every complex base with $0<|q|<1$.
The second is a quotient of two infinite $q$-products, which lies in the bilateral regime and for which both grids are known exactly.

\subsection{The Lambert-series $q$-logarithm}\label{su:lambert}

For $0<|q|<1$ put
\begin{equation}\label{eq:lambert}
\mathcal L_q(z)=\sum_{h\ge0}\frac{q^h}{1-q^hz}=\sum_{k\ge0}\frac{z^k}{1-q^{k+1}}\qquad(|z|<1).
\end{equation}
The two series agree because $\sum_{h,k}a^h|z|^k<\infty$ for $|z|<1$ and $\sum_hq^{h(k+1)}=1/(1-q^{k+1})$.
Borwein's Lambert-series convention is $(1-q)z\mathcal L_q(z)$, denoted $L_q$ there, and his Section~4 gives explicit Pad\'e approximants~\cite[Section~4]{Borwein88}.
Van Assche uses little $q$-Legendre approximants for Lambert values~\cite[Sections~2--4]{VanAssche01}.
Euler's entire $q$-logarithm $S_q$ is described separately~\cite[Sections~1, 2 and~6]{KoelinkVanAssche}.
The next theorem concerns arbitrary paths in the table and both grids, for every complex base with $0<|q|<1$.
We make no claim of novelty for explicit diagonal formulas or for the interlacing of positive zeros.
For real $0<q<1$ the nodes and weights are positive, so $\mathcal L_q$ is a Stieltjes function.
Markov's theorem gives the convergence of each fixed row off the ray $[1,\infty)$~\cite[Chapter~5]{BakerGM}. Edrei~\cite{Edrei75RMJ} studied the complete Pad\'e tables of series of simple fractions, and we claim no novelty for the convergence in Theorem~\ref{th:lambert} in this positive case; the new content is the exact contact, the normalized error law and the individual labels.
For nonreal $q$, and for $-1<q<0$, we know no earlier convergence result for the entries with $r>m+1$.

\begin{theorem}[The Lambert-series $q$-logarithm]\label{th:lambert}
Let $0<|q|<1$ and $a=|q|$.
\begin{enumerate}
\item[(a)] The function $\mathcal L_q$ satisfies Hypothesis~\ref{hy:H} with $x_i=w_i=q^{i-1}$ and $F(0)=1/(1-q)$.
It has $\ell=0$, it lies in the critical regime with $S_j=j-1$, and condition~\eqref{eq:C} holds.
So Theorems~\ref{th:table} and~\ref{th:tablepoles} apply, and the two sectors meet on the line $r=m+1$.
\item[(b)] Listing the zeros of $\mathcal L_q$ as in Theorem~\ref{th:recip}, for large $j$ the zero $1/\hat x_j$ is simple and
\[
\frac1{\hat x_j}=q^{-j}\Bigl(1-\frac{1+o(1)}j\Bigr),\qquad\hat w_j\sim-\frac{q^j}{j^2} .
\]
The reciprocal function $\hat F=(1/\mathcal L_q-(1-q)+(1-q)^2z/(1-q^2))/z^2$ has node ratio $q$ and weight ratio $\hat b=q$.
\item[(c)] In the two sectors (a) and (b) of Theorem~\ref{th:tablepoles} the weight ratio is $q$, and $c=q^{n+1}$.
The data of part (a) form the exact geometric grid with $b=q$.
If $-2/5\le q<0$, Theorem~\ref{th:signed} applies in the two sectors.
If $q=1/2$, Proposition~\ref{pr:positive} applies to the poles of the entries with $r\le m+1$.
\item[(d)] For $m\ge1$ and $\min(m,r)$ large, $[m/r]_{z\mathcal L_q}=z\,[m-1/r]_{\mathcal L_q}$.
If $(P,Q)$ is the normalized pair of $[m-1/r]_{\mathcal L_q}$, then $(zP,Q)$ is that of $[m/r]_{z\mathcal L_q}$, it is coprime with both degrees full, and its contact has exact order $m+r+1$ with the coefficient $h_{m-1,r}$.
As $\min(m,r)\to\infty$, $(zP,Q)\to(z\mathcal B,\mathcal D)$ locally uniformly in $\C$, and at every fixed regular point $z\ne0$
\[
\log\bigl|z\mathcal L_q(z)-[m/r]_{z\mathcal L_q}(z)\bigr|=mr\log a+o(mr).
\]
The same holds for every nonzero constant multiple of $z\mathcal L_q$, in particular for Borwein's function: a nonzero multiple $\lambda z\mathcal L_q$ has normalized pair $(\lambda zP,Q)$, limit pair $(\lambda z\mathcal B,\mathcal D)$ and defect $\lambda h_{m-1,r}$, with the same logarithmic law.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) The nodes $q^{i-1}$ are distinct and nonzero, the weights are nonzero, and both ratios equal $q$.
By~\eqref{eq:lambert}, $F(0)=1/(1-q)\ne0$.
Since $|b|=a$ is not less than $a$, the rule gives $\ell=0$, $v_i=w_i$ and $b_\ell=q$, so the regime is critical.
Here $v_i/x_i=1$, so $S_j=j-1$ and $|S_j|/|v_j/x_j|=j-1\to\infty$.

(b) In the critical regime $\iota=1$, so the slot $j$ of $\hat F$ corresponds to $k=j+1$, with $x_k=v_k=q^j$ and $\mathcal M_k=S_k=j$.
Theorem~\ref{th:recip}(a) gives $x_k/\hat x_j=1-(1+o(1))/j$, which is the first formula.
Theorem~\ref{th:recip}(b) gives $\hat w_j\sim-v_k/\mathcal M_k^2=-q^j/j^2$ and $\hat b=b_\ell=q$.
The Taylor polynomial of $1/\mathcal L_q$ of degree one is $(1-q)-(1-q)^2z/(1-q^2)$, from the first two coefficients $1/(1-q)$ and $1/(1-q^2)$ of $\mathcal L_q$.

(c) The weight ratio is $b_\ell=q$ in part (a) of Theorem~\ref{th:tablepoles} and $\hat b=q$ in part (b).
For $-2/5\le q<0$ it is real with modulus $a\le2/5$, so the hypotheses of Theorem~\ref{th:signed} hold in both parts.
For $q=1/2$ the function $\mathcal L_{1/2}$ is the function of Proposition~\ref{pr:positive}, and the entries with $r\le m+1$ are its rows.

(d) Let $(P,Q)$ be the normalized pair of $[m-1/r]_{\mathcal L_q}$.
Then $Q\,z\mathcal L_q-zP=z(Q\mathcal L_q-P)$ vanishes to order one more than $Q\mathcal L_q-P$, with the same leading coefficient.
So $(zP,Q)$ is a normalized pair of type $[m/r]$ for $z\mathcal L_q$, with contact of exact order $m+r+1$ by Theorem~\ref{th:table}(a).
It is coprime because $Q(0)=1$ and $P,Q$ are coprime, and both degrees are full.
Uniqueness follows by the cross multiplication in the proof of Proposition~\ref{pr:glue}.
Theorem~\ref{th:table}(b) gives the pair limit.
At a regular point $z\ne0$, part (c) of that theorem gives $z\mathcal L_q(z)-zP(z)/Q(z)=z\cdot h_{m-1,r}z^{m+r}(\mathcal D(z)^{-2}+o(1))$, and $\log|h_{m-1,r}|=(m-1)r\log a+o(mr)=mr\log a+o(mr)$ by part (d).
A constant factor $\lambda\ne0$ replaces the pair $(zP,Q)$ by $(\lambda zP,Q)$ and the error by $\lambda$ times the error.
\end{proof}

\subsection{Quotients of $q$-products}\label{su:product}

For $a<|\alpha|<1$ put
\[
F_\alpha(z)=\frac{(\alpha z;q)_\infty}{(z;q)_\infty} .
\]
Its poles are the points $q^{-h}$, $h\ge0$, and its zeros are the points $\alpha^{-1}q^{-h}$, $h\ge0$.

\begin{proposition}[Quotients of $q$-products]\label{pr:product}
Let $0<|q|<1$, $a=|q|$ and $a<|\alpha|<1$.
\begin{enumerate}
\item[(a)] Near $0$, $F_\alpha(z)=\sum_{k\ge0}\frac{(\alpha;q)_k}{(q;q)_k}z^k$, and
\[
F_\alpha(z)=\sum_{i\ge1}\frac{w_i}{1-q^{i-1}z},\qquad w_{i}=\frac{(\alpha;q)_\infty}{(q;q)_\infty}\cdot\frac{\alpha^{i-1}(q/\alpha;q)_{i-1}}{(q;q)_{i-1}},
\]
with absolute convergence off the poles.
\item[(b)] $F_\alpha$ satisfies Hypothesis~\ref{hy:H} with $x_i=q^{i-1}$, weight ratio $b=\alpha$ and $F_\alpha(0)=1$.
It has $\ell=0$ and lies in the bilateral regime.
\item[(c)] The zeros of $F_\alpha$ are simple, $\hat x_j=\alpha q^{j-1}$ exactly for $j\ge1$, and the weights of $\hat F=(1/F_\alpha-1+(1-\alpha)z/(1-q))/z^2$ are
\[
\hat w_j=(\alpha q^{j-1})^2g_{j-1},\qquad g_h=\frac{(1/\alpha;q)_\infty}{(q;q)_\infty}\cdot\frac{(\alpha q;q)_h}{\alpha^h(q;q)_h},
\]
so that
\[
\frac{\hat w_{j+1}}{\hat w_j}=\frac{q^2(1-\alpha q^j)}{\alpha(1-q^j)}\to\frac{q^2}\alpha .
\]
\item[(d)] Theorems~\ref{th:table} and~\ref{th:tablepoles} apply to $F_\alpha$, with exact geometric nodes on both sides, $q^{i-1}$ for the poles and $\alpha q^{j-1}$ for the zeros, and with weight ratios $\alpha$ and $q^2/\alpha$.
In Theorem~\ref{th:main} for $F_\alpha$ and for $\hat F$ one may take $e_r=O(s^r)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Put $f_k=(\alpha;q)_k/(q;q)_k$ and $\phi(z)=\sum_kf_kz^k$ for $|z|<1$.
The recurrence $f_k(1-q^k)=f_{k-1}(1-\alpha q^{k-1})$ is equivalent to $(1-z)\phi(z)=(1-\alpha z)\phi(qz)$.
The function $F_\alpha$ is holomorphic in $|z|<1$ with $F_\alpha(0)=1$, and it satisfies the same functional equation, since $F_\alpha(z)/F_\alpha(qz)=(1-\alpha z)/(1-z)$.
Comparing Taylor coefficients, both are determined by the recurrence from the value $1$ at $0$, so $\phi=F_\alpha$.
Splitting the products at $k$ gives
\[
f_k=\frac{(\alpha;q)_\infty}{(q;q)_\infty}\cdot\frac{(q^{k+1};q)_\infty}{(\alpha q^k;q)_\infty} .
\]
Apply the expansion just proved with $q/\alpha$ in place of $\alpha$, which is allowed since $|q/\alpha|<1$, at the point $\alpha q^k$, which has modulus less than one:
\[
\frac{(q^{k+1};q)_\infty}{(\alpha q^k;q)_\infty}=\frac{((q/\alpha)\alpha q^k;q)_\infty}{(\alpha q^k;q)_\infty}=\sum_{h\ge0}\frac{(q/\alpha;q)_h}{(q;q)_h}\alpha^hq^{hk}.
\]
Hence $f_k=\sum_{i\ge1}w_i(q^{i-1})^k$.
The weights satisfy $|w_i|\le C|\alpha|^{i-1}$, so the double series converges absolutely for $|z|<1$, and $\sum_iw_i/(1-q^{i-1}z)$ is a meromorphic function on $\C$ equal to $F_\alpha$ near $0$.
By continuation it equals $F_\alpha$ off the poles.

(b) The weights are nonzero, since $(\alpha;q)_\infty\ne0$ and $(q/\alpha;q)_{i-1}\ne0$ for $|\alpha|<1$ and $|q/\alpha|<1$.
Their ratios $w_{i+1}/w_i=\alpha(1-q^i/\alpha)/(1-q^i)$ tend to $\alpha$, and $a<|\alpha|<1$.
So $|b|=|\alpha|>a$ and $\ell=0$, and the regime is bilateral.

(c) The zeros of $F_\alpha$ are those of $(\alpha z;q)_\infty$, namely $1/(\alpha q^h)$, $h\ge0$, each simple.
None is a pole, since $\alpha q^h=q^k$ would give $|\alpha|=a^{k-h}$ with an integer exponent, which is impossible for $a<|\alpha|<1$.
So $\hat x_j=\alpha q^{j-1}$ and the moduli decrease strictly.
The function $G=1/F_\alpha=(z;q)_\infty/(\alpha z;q)_\infty$ has a simple pole at $1/(\alpha q^h)$, and we put $g_h=\lim(1-\alpha q^hz)G(z)$ there.
Deleting the factor $1-\alpha z$ from $(\alpha z;q)_\infty$ and evaluating at $z=1/\alpha$ gives $g_0=(1/\alpha;q)_\infty/(q;q)_\infty$.
The functional equation reads $G(qz)=(1-\alpha z)G(z)/(1-z)$.
Near $z_0=1/(\alpha q^{h+1})$ the left-hand side is $g_h/(1-\alpha q^{h+1}z)$ plus a holomorphic function, and the right-hand side is $(1-\alpha z_0)g_{h+1}/((1-z_0)(1-\alpha q^{h+1}z))$ plus a holomorphic function.
Comparing the principal parts gives
\[
\frac{g_{h+1}}{g_h}=\frac{1-z_0}{1-\alpha z_0}=\frac{1-\alpha q^{h+1}}{\alpha(1-q^{h+1})},
\]
and the product formula for $g_h$ follows.
The Taylor polynomial of degree one of $G$ is $1-(1-\alpha)z/(1-q)$, by (a).
The principal part of $\hat F$ at $1/\hat x_j$ is that of $G/z^2$, and $1/z^2\to\hat x_j^2$ there, so $\hat w_j=\hat x_j^2g_{j-1}$.
The ratio formula follows.

(d) By (b) and Theorem~\ref{th:recip} the theorems apply, and by (c) the nodes of $\hat F$ are exactly geometric.
The ratio formulas in (b) and (c) differ from their limits by $O(a^i)$ and $O(a^j)$, so the quantity $\delta_r$ of~\eqref{eq:er} is $O(a^{r/2})$ for both functions.
This is $O(s^r)$ because $\sqrt a<s$, which follows from $a\le\rho$ and $s>\rho^{1/8}$.
\end{proof}

This example has two exactly known grids.
By part (a), $F_\alpha={}_1\phi_0(\alpha;-;q,z)$.
Wynn's series (III), with his exponents written $\alpha'$ and $\beta$, is ${}_2\phi_1(A^{-1}q^{\alpha'},q;C^{-1}q^{\beta};q,AC^{-1}z)$, and for $A=C=1$ and $\beta=1$ it reduces to ${}_1\phi_0(q^{\alpha'};-;q,z)$~\cite{Wynn67}, see also~\cite[Section~3]{LubinskyCurious}.
In the hypergeometric parameters, take $A=C=1$, $\beta=1$ and replace $q^{\alpha'}$ by $\alpha$.
A specialization using real $\alpha'$ for every allowed $\alpha$ is $A=1/\alpha$, $\alpha'=0$, $C=1$, $\beta=1$, with argument $\alpha z$ in Wynn's series.
The continued fraction is explicit.
Driver and Lubinsky studied series (III) under their unit-circle hypotheses~\cite{DriverLubinsky}.
For real $0<q<1$ and $-1<\alpha<-q$ the function $F_\alpha=\prod_{k\ge0}(1-\alpha q^kz)/\prod_{k\ge0}(1-q^kz)$ is a P\'olya frequency series, and the convergence of its Pad\'e approximants is due to Arms and Edrei~\cite{ArmsEdrei}.
Saff's statement of the Arms--Edrei ray theorem~\cite[Theorem~3.3]{SaffConvergence} gives the same normalized pair limit on all rays for this product, because its exponential factor is absent.
Thus it gives convergence along every path with $\min(m,r)\to\infty$.
Proposition~\ref{pr:product} uses the two exact geometric node grids to give whole-table strong asymptotics and sectorwise individual labels for complex parameters.
\section{Entire summands}\label{se:sharp}

This section proves Theorem~\ref{th:sharp}(a), the whole-diagonal counterexample.
Part~(b), the growth theorem for subsequences, is proved in Appendix~\ref{se:appentire}.
The construction freezes, one stage at a time, a finite Taylor jet of $F+E$ that agrees with a rational function having a pole at $-1$.
The jets are frozen by polynomial additions that are small on growing disks, so that their sum converges to an entire function.
Such finite-jet constructions of spurious poles are classical, see~\cite{Lubinsky18}.
The point here is that every pole and every principal part of $F$ is kept, and that the bad entries have full degrees and exact contact.

For a polynomial $f(z)=\sum_ic_iz^i$ and $\varrho>0$ put $\|f\|_\varrho=\sum_i|c_i|\varrho^i$, so that $\max_{|z|\le\varrho}|f(z)|\le\|f\|_\varrho$.
For a function $g$ holomorphic at $0$ let $T_Ng$ be its Taylor polynomial of degree $N$.
Let $F$ be as in Theorem~\ref{th:sharp}, with nodes $x_i=2^{1-i}$, so that its poles are the points $2^{i-1}$.
For $k\ge1$ let $F_k=\sum_{i\le k}x_i/(1-x_iz)$ and $V_k=F-F_k$, which is holomorphic in $|z|<2^k$.
Put $z_0=-1$.

\begin{proof}[Proof of Theorem~\ref{th:sharp}(a)]
We construct polynomials $L_0=0,L_1,L_2,\dots$ and integers $0=\sigma_0<\sigma_1<\sigma_2<\cdots$ such that, for $k\ge1$, the polynomial $L_k-L_{k-1}$ has no terms of degree at most $\sigma_{k-1}$, $\|L_k-L_{k-1}\|_k<2^{-k}$, and the following holds with $\sigma_k=2N_k+1$.
There is a coprime pair $(P_k,Q_k)$ with $\deg P_k=\deg Q_k=N_k$, $Q_k(0)=1$ and $Q_k(z_0)=0$, such that
\begin{equation}\label{eq:frozen}
F+L_k-\frac{P_k}{Q_k}=\eta_kz^{2N_k+1}+O(z^{2N_k+2}),\qquad\eta_k\ne0 .
\end{equation}

\emph{Stage $k$.}
Let $L=L_{k-1}$ and $\sigma=\sigma_{k-1}$ be given.
Fix $R_k$ with $k<R_k<2^k$ and put $M_k=\max_{|z|=R_k}|V_k|$.
Choose an integer $N$ so large that $J=N-k-1$ satisfies $J>\max(\sigma,\deg L)$ and
\[
M_k\frac{(k/R_k)^{J+1}}{1-k/R_k}\le\frac{2^{-k}}4 .
\]
Then choose $\varepsilon\ne0$ with $|\varepsilon|\sum_{i=J+1}^{2N+1}k^i\le2^{-k}/4$, and put
\[
R^{(0)}=F_k+L+T_JV_k+\frac{\varepsilon z^{J+1}}{1-z/z_0} .
\]
We have $R^{(0)}-F-L=T_JV_k-V_k+\varepsilon z^{J+1}/(1-z/z_0)=O(z^{J+1})$.
By Cauchy's estimate the coefficients of $V_k$ satisfy $|[z^i]V_k|\le M_kR_k^{-i}$.
The coefficients of $\varepsilon z^{J+1}/(1-z/z_0)$ have modulus $|\varepsilon|$, since $|z_0|=1$.
Hence
\[
\bigl\|T_{2N+1}\bigl(R^{(0)}-F-L\bigr)\bigr\|_k\le M_k\sum_{i>J}\Bigl(\frac k{R_k}\Bigr)^i+|\varepsilon|\sum_{i=J+1}^{2N+1}k^i\le\frac{2^{-k}}2 .
\]

Put $Q^{(0)}(z)=(1-z/z_0)\prod_{i\le k}(1-x_iz)$, of degree $k+1$, and $P^{(0)}=Q^{(0)}R^{(0)}$.
The products of $Q^{(0)}$ with $F_k$, $L$, $T_JV_k$ and $\varepsilon z^{J+1}/(1-z/z_0)$ are polynomials of degrees at most $k$, $\deg L+k+1<N$, $J+k+1=N$ and $J+1+k=N$.
So $P^{(0)}$ is a polynomial of degree at most $N$.
At each zero $1/x_i$, $i\le k$, of $Q^{(0)}$ the function $R^{(0)}$ has the pole of $F_k$, with nonzero residue, because the other three summands are holomorphic there.
At $z_0$ it has the pole of the last summand, with nonzero residue, because $F_k$ has its poles at positive points.
So $R^{(0)}$ has $k+1$ simple poles, and $P^{(0)}$ and $Q^{(0)}$ are coprime.

If $\deg P^{(0)}<N$, put $P=P^{(0)}+\tau z^N$ with $\tau\ne0$, avoiding the finitely many values for which $P$ vanishes at a zero of $Q^{(0)}$.
If $\deg P^{(0)}=N$, put $P=P^{(0)}$.
Then put $Q=Q^{(0)}(1+\delta z^J)$ with $\delta\ne0$, avoiding the values $\delta=-w^{-J}$ for the nonzero zeros $w$ of $P$ and for $w=z_0$.
Then $\deg P=\deg Q=N$, $Q(0)=1$, $Q(z_0)=0$, and $P,Q$ are coprime.
The changes from $(P^{(0)},Q^{(0)})$ to $(P,Q)$ alter the Taylor coefficients of the quotient only in degrees at least $J>\sigma$.
The Taylor coefficients of $P/Q$ up to degree $2N+1$ are polynomials in $\tau$, $\delta$ and the coefficients of $P^{(0)}$ and $Q^{(0)}$, since $Q(0)=1$.
So we may choose $\tau$ and $\delta$ so small that $\|T_{2N+1}(P/Q-R^{(0)})\|_k\le2^{-k}/4$.
Finally choose $\eta\ne0$ with $|\eta|k^{2N+1}<2^{-k}/4$ and put
\[
L_k=L+T_{2N+1}\Bigl(\frac PQ-F-L\Bigr)+\eta z^{2N+1},\qquad(P_k,Q_k)=(P,Q),\quad N_k=N,\quad\eta_k=\eta .
\]
The increment $L_k-L$ has no terms of degree at most $\sigma$, because $P/Q-F-L=O(z^J)$ and $J>\sigma$.
Its norm is less than $2^{-k}/2+2^{-k}/4+2^{-k}/4=2^{-k}$.
By construction $F+L_k-P/Q=\eta z^{2N+1}+O(z^{2N+2})$, which is~\eqref{eq:frozen}.
Also $\sigma_k=2N+1>J>\sigma_{k-1}$.

\emph{The limit.}
Let $\varrho>0$.
For $k\ge\varrho$ we have $\max_{|z|\le\varrho}|L_k-L_{k-1}|\le\|L_k-L_{k-1}\|_k<2^{-k}$.
So $L_k$ converges uniformly on compact sets to an entire function $E$.
For $k'>k$ the increment $L_{k'}-L_{k'-1}$ has no terms of degree at most $\sigma_{k'-1}\ge\sigma_k$.
Hence $E-L_k=O(z^{2N_k+2})$, and~\eqref{eq:frozen} holds with $E$ in place of $L_k$.
Multiplying by $Q_k$, which has $Q_k(0)=1$, gives $Q_k(F+E)-P_k=\eta_kz^{2N_k+1}+O(z^{2N_k+2})$.
So $(P_k,Q_k)$ is a normalized pair of type $[N_k/N_k]$ for $F+E$ with contact of exact order $2N_k+1$.
By the cross multiplication in the proof of Proposition~\ref{pr:glue}, every normalized pair of this type defines the same quotient, and since $(P_k,Q_k)$ is coprime with full degrees, it is the normalized pair.
Its quotient has a pole at $z_0=-1$, because $Q_k(z_0)=0$ and $P_k(z_0)\ne0$.

The function $E$ is entire, so $F+E$ has the poles and principal parts of $F$, and it is holomorphic at $-1$.
Along the infinitely many indices $N_k$ the diagonal takes the value $\infty$ at $-1$, while $(F+E)(-1)$ is finite.
So the diagonal does not converge at $-1$ in the chordal metric.
\end{proof}

Theorem~\ref{th:sharp}(a) and the growth theorem of Theorem~\ref{th:sharp}(b) together mark the boundary of the hypothesis that $F$ is the sum of its principal parts.
Part~(a) shows that the whole diagonal can fail once an entire summand is allowed.
Part~(b) shows that subsequences survive unless the summand grows very fast.
Its proof, the proof of Corollary~\ref{co:entire-finite-order} and the further results on entire summands with the principal parts of $F$ prescribed are given in Appendix~\ref{se:appentire}.
The proof of part~(b) first reduces the existence of a convergent subsequence to the avoidance of fixed compact sets by the poles of the reduced approximants (Proposition~\ref{pr:compact-avoidance}).
It then compares the errors of the diagonal pairs across a geometric sequence of radii (Lemma~\ref{le:annular-comparison} and Proposition~\ref{pr:entire-multiscale}).
The appendix also proves that the whole diagonal converges for nonconstant polynomial summands $L$ with $F(0)+L(0)\ne0$ (Proposition~\ref{pr:polyadd}).
A dense $G_\delta$ set of summands gives a convergent subsequence while the bad indices have upper density one (Propositions~\ref{pr:category} and~\ref{pr:badblocks}).
Entire summands whose positive Taylor support $d_j$ satisfies $\liminf_{j\to\infty}d_{j+1}/d_j>2$ give a convergent subsequence with no growth condition (Proposition~\ref{pr:entire-support-gaps}).
If the diagonal Hankel determinants are eventually nonzero, the normalized denominators cannot alternate between two fixed regular sites at every sufficiently late index (Proposition~\ref{pr:twosite}).
The necessity of condition~\eqref{eq:C} in the critical regime is shown in Subsection~\ref{su:alternating}.
\section{The Feigenbaum resolvent and its companion}\label{se:feig}

This section treats the example that motivates the paper: a scalar resolvent attached to the period-doubling fixed point, and a companion built from it.
Both have exactly the moment structure~\eqref{eq:moments}, with node ratio and weight ratio equal to the negative number $q=g(1)$.
So Theorems~\ref{th:main}--\ref{th:error} apply to both, with the signed form of Theorem~\ref{th:signed} at every slot, and Theorem~\ref{th:resol} applies to the companion.
The inputs about the operator are proved in the preprint~\cite{Resolvent}, and we state each where it is used.
The section makes no arithmetic statement about the Taylor coefficients.

\subsection{The two functions}\label{su:feigfunctions}

In this section $g$ denotes the even fixed point of period-doubling renormalization with a quadratic critical point, normalized by $g(0)=1$ and $g(g(qx))=qg(x)$ with $q=g(1)\in(-1,0)$.
Write $g(x)=f(x^2)$ and $a=-q=|q|$.
Numerically $a=0.3995\ldots$, and we use only $a<2/5$.
Let $\mathbf T$ be the derivative of the renormalization operator at $g$ with the scale held fixed, in the coordinate of~\cite[Sections~1 and~2]{Resolvent}, and let
\[
\mathcal R(z)=\bigl[(I-z\mathbf T)^{-1}1\bigr](1)=\sum_{k\ge0}d_kz^k,\qquad d_k=(\mathbf T^k1)(1).
\]
Thus $d_0=1$.
The companion is
\[
\mathcal C(z)=\frac{1-d_1z-1/\mathcal R(z)}{z^2},
\]
which is regular at $0$, as in~\cite[definition preceding Theorem~2]{Resolvent}.

We use the following facts from~\cite{Resolvent}.
\begin{enumerate}
\item[(R1)] \emph{The pole census}~\cite[Theorem~1]{Resolvent}.
The function $\mathcal R$ is meromorphic in the plane and has only simple poles.
Its poles are $1/\delta$, where $\delta=4.669\ldots$ is the expanding eigenvalue, and the points $1/\lambda_m$, $m\ge1$.
Here $\lambda_m$ is real, $\lambda_m=q^{2l}$ for $m=2l+1$, and $\lambda_m<0$ for even $m$.
There are exactly ten eigenvalues of modulus greater than $1.6a^9$, namely $\delta,\lambda_1,\dots,\lambda_9$.
For every $m\ge6$ the eigenvalue $\lambda_m$ is the only eigenvalue in the annulus $(5/8)a^{m-1}\le|\lambda|\le(8/5)a^{m-1}$, and
\[
\Bigl|\frac{\lambda_m}{q^{m-1}}-1\Bigr|<0.02\quad(10\le m\le15),\qquad
\Bigl|\frac{\lambda_m}{q^{m-1}}-1\Bigr|<0.031\,(0.823)^{m-16}\quad(m\ge16).
\]
\item[(R2)] \emph{The amplitudes}~\cite[Theorem~1(e) and Proposition~5.5]{Resolvent}.
Every amplitude $\mathbf a_m=\lim_{z\to1/\lambda_m}(1-\lambda_mz)\mathcal R(z)$ is nonzero, and so is the amplitude $\mathbf a_\delta$ at $1/\delta$.
As $m\to\infty$,
\[
\mathbf a_m=C_*q^{m-1}m^{-3/2}\bigl(1+O(1/m)\bigr),\qquad C_*=\frac{2W_*(0)}{\sqrt{\pi\beta}}\ne0,
\]
where $\beta=-h'(1)$ for the branch $h$ of $f^{-1}$ with $h(1)=0$, and $W_*(0)\in(-0.12,-0.105)$ is the constant defined there.
\item[(R3)] \emph{The function between the poles}~\cite[Proposition~4.2(c), Lemma~5.2, Corollary~5.3 and Lemma~5.4]{Resolvent}.
Write $1/z=q^{m-1}\zeta$ and consider the band $5/8\le|\zeta|\le8/5$.
There is $m_1$ such that for $m\ge m_1$ there are functions $\hat s,d^*,\psi,\varphi$ of $\zeta$, holomorphic on the band, with
\begin{equation}\label{eq:exact}
z\mathcal R(z)=\varphi(\zeta)+\frac{d^*(\zeta)\psi(\zeta)}{\hat s(\zeta)}
\end{equation}
wherever $\hat s(\zeta)\ne0$.
In the notation of~\cite{Resolvent}, $\hat s=s$, $d^*=d_m^*$, $\psi=\mathcal EU$ and $\varphi=-\mathcal E Y_m$.
Uniformly on the band, with a constant $0<\vartheta<1$,
\begin{equation}\label{eq:asym}
\hat s=1-\zeta+O(\vartheta^m),\quad \hat s'=-1+O(\vartheta^m),\quad d^*=\varpi_m+O(\vartheta^m),\quad \psi=-2+O(\vartheta^m),
\end{equation}
\begin{equation}\label{eq:phi}
\varphi=-B_*+2\sum_{i\ge0}(1-\hat p_i)\varpi_i+O(\vartheta^m),\qquad B_*=2q^2\varrho(1)\ne0 .
\end{equation}
Here $\varrho=1/h'$.
The numbers $\varpi_i$ do not depend on $\zeta$, and $\varpi_i=\tfrac12C_*i^{-3/2}(1+O(1/i))$.
The multipliers are $\hat p_m=0$ and $\hat p_i=(1-\zeta q^{m-i})^{-1}$ for $i\ne m$.
They satisfy $|1-\hat p_i|\le4.45(0.4)^{m-i}$ for $i<m$ and $|\hat p_i|\le4.45(0.4)^{i-m}$ for $i>m$.
These estimates follow directly from the displayed multiplier formula, $|q|<0.4$ and $5/8\le|\zeta|\le8/5$; see \cite[Lemma~4.1 and its proof]{Resolvent} for the comparison with the multipliers in the elimination.
The function $\hat s$ has exactly one zero $\zeta_m$ in the band, and $\lambda_m=q^{m-1}\zeta_m$.
\end{enumerate}
The proofs of~(R1) and of the sign of $W_*(0)$ in~(R2) are computer assisted in~\cite{Resolvent}.
The other facts are proved there by analysis.

\subsection{The moment structure}\label{su:feigmoments}

The functions $\mathcal R$ and $\mathcal C$ are meromorphic in the plane.
To show that they belong to the class~\eqref{eq:moments} we must also exclude an entire summand.
The next lemma does this by residues.

\begin{lemma}\label{le:residues}
Let $F$ be meromorphic in $\C$ and holomorphic at $0$, with $F(z)=\sum_ku_kz^k$ near $0$.
Suppose there are radii $\varsigma_m\uparrow\infty$ such that $F$ has no pole on $|z|=\varsigma_m$ and $\varsigma_m\max_{|z|=\varsigma_m}|F(z)|\le K$ for all $m$.
At a pole $1/\xi$ of order $\mu$ write the principal part as $\sum_{e=1}^{\mu}\beta_{\xi,e}(1-\xi z)^{-e}$ and put $P_\xi(k)=\sum_{e=1}^\mu\beta_{\xi,e}\binom{k+e-1}{e-1}$.
Then $P_\xi$ is a polynomial of degree exactly $\mu-1$, and for every $k\ge0$
\[
u_k=\lim_{m\to\infty}\sum_{|1/\xi|<\varsigma_m}P_\xi(k)\,\xi^k .
\]
\end{lemma}

\begin{proof}
The polynomial $\binom{k+e-1}{e-1}$ has degree $e-1$ in $k$, so $P_\xi$ has degree $\mu-1$.
By the residue theorem, $u_k+\sum_{|1/\xi|<\varsigma_m}\operatorname{Res}_{z=1/\xi}F(z)z^{-k-1}$ equals the integral of $F(z)z^{-k-1}/(2\pi i)$ over $|z|=\varsigma_m$, which is at most $K\varsigma_m^{-k-1}\to0$ in modulus.
The rational function $(1-\xi z)^{-e}z^{-k-1}$ is $O(|z|^{-2})$ at infinity, so its residues at $1/\xi$ and at $0$ add up to zero, and the latter is $\binom{k+e-1}{e-1}\xi^k$.
Hence $\operatorname{Res}_{z=1/\xi}F(z)z^{-k-1}=-P_\xi(k)\xi^k$.
\end{proof}

For $m\ge1$ let $\Gamma_m$ be the circle $|z|=\tfrac56a^{1-m}$.
In the coordinate of~(R3) it is the circle $|\zeta|=6/5$, which lies in the band.

\begin{lemma}\label{le:feigcircle}
There is $m_2\ge\max(10,m_1)$ such that for $m\ge m_2$ the following hold.
\begin{enumerate}
\item[(a)] Uniformly on the band, $\varphi=-B_*+O(m^{-1/2})$, and $\varphi'=O(m^{-1/2})$, $d^{*\prime}=O(\vartheta^m)$, $\psi'=O(\vartheta^m)$ on the disk $|\zeta-1|\le1/5$.
\item[(b)] Uniformly on $\Gamma_m$, $z\mathcal R(z)=-B_*+O(m^{-1/2})$. In particular $\mathcal R$ has neither zeros nor poles on $\Gamma_m$, and $|z\mathcal R(z)|\ge|B_*|/2$ there.
\item[(c)] Inside $\Gamma_m$ the function $\mathcal R$ has exactly $m$ poles, all simple, at $1/\delta$ and $1/\lambda_k$ for $1\le k\le m-1$.
\item[(d)] Inside $\Gamma_m$ the function $\mathcal R$ has exactly $m-1$ zeros, counted with multiplicity.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By (R3), $|\varpi_i|\le C(i+1)^{-3/2}$ for all $i\ge0$.
In~\eqref{eq:phi} split the sum at $i=m$.
For $i<m$ the bound $|1-\hat p_i|\le4.45(0.4)^{m-i}$ gives a contribution $O(m^{-3/2})$.
For $i\ge m$ we have $|1-\hat p_i|\le1+4.45\cdot0.4<3$, so the contribution is at most $3C\sum_{i\ge m}(i+1)^{-3/2}=O(m^{-1/2})$.
This gives the bound for $\varphi$.
The disk $|\zeta-1|\le3/8$ lies in the band.
Cauchy's estimate on circles of radius $1/8$ about the points of $|\zeta-1|\le1/5$ turns the bounds $\varphi+B_*=O(m^{-1/2})$, $d^*-\varpi_m=O(\vartheta^m)$ and $\psi+2=O(\vartheta^m)$ into the derivative bounds, since $\varpi_m$ is constant in $\zeta$.

(b) On $|\zeta|=6/5$ we have $|1-\zeta|\ge1/5$, so $|\hat s|\ge1/10$ for $m$ large.
Also $d^*\psi=O(m^{-3/2})$.
So~\eqref{eq:exact} and part~(a) give $z\mathcal R(z)=-B_*+O(m^{-1/2})$.
The remaining assertions follow for $m$ large.

(c) The poles of $\mathcal R$ inside $\Gamma_m$ are the points $1/\lambda$ with $\lambda\in\{\delta\}\cup\{\lambda_k\}$ and $|\lambda|>\tfrac65a^{m-1}$.
Let $m\ge10$.
The ten eigenvalues $\delta,\lambda_1,\dots,\lambda_9$ have modulus greater than $1.6a^9\ge\tfrac65a^{m-1}$.
Every other eigenvalue has modulus at most $1.6a^9$.
The annuli $(5/8)a^{k-1}\le|\lambda|\le(8/5)a^{k-1}$ overlap and cover $0<|\lambda|\le1.6a^9$ for $k\ge10$.
So every other eigenvalue is one of the $\lambda_k$ with $k\ge10$.
For $k\ge10$, (R1) gives $|\lambda_k/q^{k-1}-1|<0.04$.
So for $10\le k\le m-1$ we get $|\lambda_k|>0.96a^{k-1}\ge0.96a^{m-2}>\tfrac65a^{m-1}$, since $\tfrac65a<0.96$.
For $k\ge m$ we get $|\lambda_k|<1.04a^{k-1}\le1.04a^{m-1}<\tfrac65a^{m-1}$.
This proves~(c).

(d) By~(b), the function $z\mathcal R(z)$ stays in the disk of radius $|B_*|/2$ about $-B_*$ on $\Gamma_m$.
So its winding number on $\Gamma_m$ is $0$, and the winding number of $\mathcal R$ is $-1$.
By the argument principle the number of zeros minus the number of poles inside $\Gamma_m$ is $-1$.
Part~(c) gives $m-1$ zeros.
\end{proof}

\begin{proposition}\label{pr:feigzeros}
For every $m\ge m_2$, after enlarging $m_2$ if necessary, the function $\mathcal R$ has exactly one zero between $\Gamma_{m+1}$ and $\Gamma_m$.
It is simple and equals $1/\nu_m$, where
\begin{equation}\label{eq:nu}
\nu_m=q^{m-1}\Bigl(1+\frac{C_*}{B_*}m^{-3/2}\bigl(1+O(m^{-1/2})\bigr)\Bigr).
\end{equation}
The companion $\mathcal C$ has a simple pole at $1/\nu_m$, and
\begin{equation}\label{eq:omega}
\omega_m:=\lim_{z\to1/\nu_m}(1-\nu_mz)\,\mathcal C(z)=\frac{C_*}{B_*^2}\,q^{m-1}m^{-3/2}\bigl(1+O(m^{-1/2})\bigr).
\end{equation}
\end{proposition}

\begin{proof}
Put $\mathcal N=\varphi\hat s+d^*\psi$.
By~\eqref{eq:exact}, $z\mathcal R(z)=\mathcal N(\zeta)/\hat s(\zeta)$ wherever $\hat s\ne0$.
At $\zeta_m$ we have $\mathcal N(\zeta_m)=d^*(\zeta_m)\psi(\zeta_m)\ne0$ for $m$ large, by~\eqref{eq:asym} and $\varpi_m\ne0$.
So the zeros of $\mathcal R$ in the band are the points $z=q^{1-m}/\zeta$ with $\mathcal N(\zeta)=0$, with the same multiplicities, because $\hat s\ne0$ there.

Consider the circle $|\zeta-1|=1/10$, which lies in the band.
By Lemma~\ref{le:feigcircle}(a), $\varphi\ne0$ on the closed disk for $m$ large, and $\mathcal N/\varphi=\hat s+d^*\psi/\varphi$.
On the circle $|\hat s-(1-\zeta)|=O(\vartheta^m)$ and $|d^*\psi/\varphi|=O(m^{-3/2})$, while $|1-\zeta|=1/10$.
By Rouch\'e's theorem $\mathcal N/\varphi$ has exactly one zero $\zeta'_m$ in the disk $|\zeta-1|<1/10$, and it is simple.
At this zero
\begin{align*}
\hat s(\zeta'_m)&=-\frac{d^*\psi}{\varphi}(\zeta'_m)
=-\frac{\tfrac12C_*m^{-3/2}(1+O(1/m))\cdot(-2)}{-B_*}\bigl(1+O(m^{-1/2})\bigr)\\
&=-\frac{C_*}{B_*}m^{-3/2}\bigl(1+O(m^{-1/2})\bigr).
\end{align*}
Since $\hat s(\zeta'_m)=1-\zeta'_m+O(\vartheta^m)$ and $\vartheta^m=o(m^{-2})$, we get $\zeta'_m-1=(C_*/B_*)m^{-3/2}(1+O(m^{-1/2}))$.
Put $\nu_m=q^{m-1}\zeta'_m$.
This is~\eqref{eq:nu}.
The point $1/\nu_m$ is a simple zero of $\mathcal R$.
Its modulus satisfies $|\nu_m|\in(0.9,1.1)\,a^{m-1}$, so $1/\nu_m$ lies inside $\Gamma_{m+1}$ and outside $\Gamma_m$.
By Lemma~\ref{le:feigcircle}(d) for $m$ and $m+1$, there are exactly $m-(m-1)=1$ zeros of $\mathcal R$ between the two circles.
So $1/\nu_m$ is the only one.

In the definition of $\mathcal C$ only the term $-1/(z^2\mathcal R)$ is singular at $1/\nu_m$.
Near this point $z^2\mathcal R(z)=z\mathcal N(\zeta)/\hat s(\zeta)$.
With $z=q^{1-m}/\zeta$ we have $1-\nu_mz=(\zeta-\zeta'_m)/\zeta$ and $\zeta z=q^{1-m}$.
Hence
\[
(1-\nu_mz)\,\mathcal C(z)=(1-\nu_mz)\frac{1-d_1z}{z^2}-\frac{q^{m-1}\,\hat s(\zeta)\,(\zeta-\zeta'_m)}{\mathcal N(\zeta)}.
\]
As $z\to1/\nu_m$ the first term tends to $0$ and the second tends to $-q^{m-1}\hat s(\zeta'_m)/\mathcal N'(\zeta'_m)$.
So $\mathcal C$ has a simple pole there, provided $\mathcal N'(\zeta'_m)\ne0$, which we now check.
We have $\mathcal N'=\varphi'\hat s+\varphi\hat s'+d^{*\prime}\psi+d^*\psi'$.
At $\zeta'_m$, Lemma~\ref{le:feigcircle}(a) and~\eqref{eq:asym} give $\varphi'\hat s=O(m^{-2})$, $\varphi\hat s'=B_*+O(m^{-1/2})$, $d^{*\prime}\psi=O(\vartheta^m)$ and $d^*\psi'=O(\vartheta^m)$.
So $\mathcal N'(\zeta'_m)=B_*(1+O(m^{-1/2}))$.
Substituting the value of $\hat s(\zeta'_m)$ gives~\eqref{eq:omega}.
\end{proof}

\begin{proposition}\label{pr:feigmoments}
\begin{enumerate}
\item[(a)] The coefficients of $\mathcal R$ are
\[
d_k=\mathbf a_\delta\delta^k+\sum_{m\ge1}\mathbf a_m\lambda_m^k\qquad(k\ge0),
\]
with absolute convergence.
With the slots $x_1=\delta$, $w_1=\mathbf a_\delta$ and $x_{m+1}=\lambda_m$, $w_{m+1}=\mathbf a_m$ for $m\ge1$, the function $\mathcal R$ satisfies the hypotheses of Subsection~\ref{su:setting} with $b=q$ and every slot simple.
The eigenvalue $\lambda_m$ occupies the slot $j=m+1$.
\item[(b)] Let $m_2$ be as in Proposition~\ref{pr:feigzeros}.
The coefficients $c_k^{\mathcal C}$ of $\mathcal C$ are
\[
c^{\mathcal C}_k=\sum_\xi P_\xi(k)\xi^k+\sum_{m\ge m_2}\omega_m\nu_m^k\qquad(k\ge0),
\]
with absolute convergence.
The first sum is finite.
It runs over the reciprocals $\xi$ of the zeros of $\mathcal R$ inside $\Gamma_{m_2}$, and $P_\xi$ is a nonzero polynomial whose degree is the order of the zero minus one.
With these $m_2-1$ head slots, counted with multiplicity, and the tail $x_m=\nu_m$, $w_m=\omega_m$ for $m\ge m_2$, the function $\mathcal C$ satisfies the hypotheses of Subsection~\ref{su:setting} with $b=q$.
The node $\nu_m$ occupies the slot $j=m$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Apply Lemma~\ref{le:residues} to $F=\mathcal R$ with $\varsigma_m=\tfrac56a^{1-m}$.
By Lemma~\ref{le:feigcircle}(b), $\varsigma_m\max_{\Gamma_m}|\mathcal R|\le|B_*|+1$ for $m\ge m_2$.
All poles are simple, so $P_\xi$ is the constant amplitude.
By Lemma~\ref{le:feigcircle}(c) the poles inside $\Gamma_m$ are $1/\delta$ and $1/\lambda_k$, $k<m$.
So $d_k$ is the limit of the partial sums $\mathbf a_\delta\delta^k+\sum_{l<m}\mathbf a_l\lambda_l^k$.
By (R1) and (R2), $|\mathbf a_l\lambda_l^k|\le C(1.04a)^{(l-1)(k+1)}$ for $l\ge6$, so the series converges absolutely.
The nodes are distinct and nonzero, and the amplitudes are nonzero by (R2).
By (R1), $\lambda_{m+1}/\lambda_m=q(1+o(1))$.
By (R2), $\mathbf a_{m+1}/\mathbf a_m=q(1+o(1))$.
Hence the ratio limits are $q$ for the nodes and $b=q$ for the weights, and $0<|q|<1$.
The index of $\lambda_m$ is $m+1$ because $\delta$ occupies the first slot.

(b) By Lemma~\ref{le:feigcircle}(b), on $\Gamma_m$ we have $|1/\mathcal R(z)|=|z|/|z\mathcal R(z)|\le2|z|/|B_*|$.
Hence $|\mathcal C(z)|\le\bigl(1+|d_1||z|+2|z|/|B_*|\bigr)/|z|^2$, and $\varsigma_m\max_{\Gamma_m}|\mathcal C|$ is bounded.
The poles of $\mathcal C$ are the zeros of $\mathcal R$, since $\mathcal C$ is regular at $0$ and at the poles of $\mathcal R$, where $1/\mathcal R$ vanishes.
The order of a pole of $\mathcal C$ equals the order of the zero of $\mathcal R$.
Lemma~\ref{le:residues} gives $c^{\mathcal C}_k$ as the limit of the sums over the zeros of $\mathcal R$ inside $\Gamma_m$.
By Lemma~\ref{le:feigcircle}(d) and Proposition~\ref{pr:feigzeros}, these are the zeros inside $\Gamma_{m_2}$ together with $1/\nu_l$ for $m_2\le l<m$.
The zeros inside $\Gamma_{m_2}$ number $m_2-1$ with multiplicity.
Their reciprocals have modulus greater than $\tfrac65a^{m_2-1}$, while $|\nu_m|<1.1a^{m-1}$ for $m\ge m_2$.
So the head nodes are distinct from the tail nodes and larger in modulus.
By~\eqref{eq:nu} and~\eqref{eq:omega}, $\nu_{m+1}/\nu_m\to q$ and $\omega_{m+1}/\omega_m\to q$, and the tail series converges absolutely.
The head occupies the slots $1,\dots,m_2-1$, so $\nu_m$ occupies the slot $(m_2-1)+1+(m-m_2)=m$.
\end{proof}

\subsection{Consequences for the Pad\'e table}\label{su:feigcons}

For the companion the slot index and the eigenvalue index agree.
For $\mathcal R$ they differ by one, and using the wrong offset would change the reference grid by a factor of $q$.

\begin{theorem}[The Feigenbaum functions]\label{th:feig}
Let $F$ be $\mathcal R$ or $\mathcal C$, let $n\ge0$, and let $(x_i,w_i)$ be the slots of Proposition~\ref{pr:feigmoments}.
Put $\epsilon_r=r^{-1}$ for $F=\mathcal R$ and $\epsilon_r=r^{-1/2}$ for $F=\mathcal C$, and let $u_d$ be the zero of $E_{q^{n+1}}$ in $\Omega_d$ given by Theorem~\ref{th:signed}.
\begin{enumerate}
\item[(a)] For all large $r$ and every $n\ge0$ the normalized pair of $[n+r-1/r]_F$ exists, is coprime, has $\deg Q=r$ and contact of exact order $n+2r$.
For every simple slot $j\le r$ there is a reciprocal pole $y_j$ with
\[
1-\frac{y_j}{x_j}=D_{rj}\,K_d(q^{n+1};u_d)\,\bigl(1+O(\epsilon_r)\bigr),
\]
uniformly in $n$ and $j$, and $\inf_{n,d}|K_d(q^{n+1};u_d)|>0$.
The zeros $u_d$ are simple and real, with sign $(-1)^d$.
For $F=\mathcal C$ and a head node $\xi$ of multiplicity $m_\xi\ge2$, exactly $m_\xi$ reciprocal poles lie within $C\exp(-\kappa_0r^2/m_\xi)$ of $\xi$.
\item[(b)] For every $U>0$ and all large $r$, $|p(x_ru)/p(0)-E_{q^{n+1}}(u)|\le C_U\epsilon_r$ for $|u|\le U$, uniformly in $n$.
For fixed $d$ and $n$,
\[
y_{r-d}=q^{r-d-2}\bigl\{q^du_d+O(r^{-1})\bigr\}\quad(F=\mathcal R),\qquad
y_{r-d}=q^{r-d-1}\bigl\{q^du_d+O(r^{-1/2})\bigr\}\quad(F=\mathcal C).
\]
For the diagonal, $n=1$, the limit function is $E_{q^2}$.
\item[(c)] Uniformly in $n$, $Q\to\prod_i(1-zx_i)$ locally uniformly in the plane and $(F-P/Q)/(z^{n+2r}h^0)\to\prod_i(1-zx_i)^{-2}$ locally uniformly off the poles of $F$.
At every nonzero regular point $\log|F(z)-P(z)/Q(z)|=(\log a)(r^2+nr)+o(r^2+nr)$.
\item[(d)] There is $k_0$ such that for all large $r$, every $n\ge0$ and every $J\ge1$ with $r-J\ge k_0$, exactly $J$ reciprocal poles lie in $|t|<\varrho_{r-J}$, and exactly $J$ lie in $|t|<a^{1/2-J}|x_r|$.
\item[(e)] Let $F=\mathcal C$ and fix $n$.
The nodes satisfy $x_j=q^{-1}q^j\bigl(1+(C_*/B_*)j^{-3/2}+o(j^{-3/2})\bigr)$ and the weights satisfy $w_j\sim C_*B_*^{-2}q^{-1}q^jj^{-3/2}$.
So Theorem~\ref{th:resol} applies with $A=q^{-1}$, $\alpha=C_*/B_*$, $W=C_*B_*^{-2}q^{-1}$, $b=q$ and $\sigma=\tau=3/2$.
As $j,d=r-j\to\infty$ with $d=O(\sqrt{\log j})$, the relative displacement is asymptotic to $-q^{(d+1)(d+n+1)}/(q;q)_\infty^2$, and the crossover lies at $d=\sqrt{3\log j/(2\log(1/a))}-(n+2)/2+O(1/\sqrt{\log j})$.
For each fixed $\epsilon>0$ the number of slots $j\le r$ at which no reciprocal pole $y$ satisfies $|j^{3/2}(qy/q^j-1)-C_*/B_*|<\epsilon$ is
\[
\Bigl(\sqrt{\frac{3}{2\log(1/a)}}+o(1)\Bigr)\sqrt{\log r}.
\]
\end{enumerate}
\end{theorem}

Theorem~33 of the original combined Pad\'e paper (Hexagon 2612.05210v1) gives exact contact and full denominator degree in (a), with $1-y_j/x_j\sim D_{rj}$ when $n+r-j\to\infty$, the limit in (b) with error $o(1)$, part (c), the extrapolated-circle count at fixed $n$ and sufficiently large fixed $J$, and the fixed-shift count in (e). The current statement is Theorem~\ref{th:feig}.

\begin{proof}
By Proposition~\ref{pr:feigmoments} both functions satisfy the hypotheses of Subsection~\ref{su:setting}, after absorbing finitely many tail terms into the head, with $q=b=g(1)$.
Since $0<a<2/5$ and $|b|=a$, the hypotheses of Theorem~\ref{th:signed} hold, and $c=bq^n=q^{n+1}$.

\emph{The rate $e_r$.}
For $\mathcal R$ and $i\ge17$ we have $x_{i+1}/x_i=\lambda_i/\lambda_{i-1}=q(1+\epsilon'_i)/(1+\epsilon'_{i-1})$ with $|\epsilon'_m|\le0.031(0.823)^{m-16}$ by (R1), so $|x_{i+1}/x_i-q|\le C(0.823)^i$.
By (R2), $w_{i+1}/w_i=q\,(1-1/i)^{3/2}(1+O(1/i))=q+O(1/i)$.
Hence $\delta_r=O(1/r)$ and $e_r=O(r^{-1})$.
For $\mathcal C$, \eqref{eq:nu} gives $x_{i+1}/x_i=q(1+O(i^{-3/2}))$ and~\eqref{eq:omega} gives $w_{i+1}/w_i=q(1+O(i^{-1/2}))$, since a quotient of two factors $1+O(i^{-p})$ is $1+O(i^{-p})$.
Hence $e_r=O(r^{-1/2})$.

(a) The first assertions are Theorem~\ref{th:main}(a) and Theorem~\ref{th:signed}, and the head clusters are Theorem~\ref{th:main}(d).

(b) The first assertion is Theorem~\ref{th:main}(b).
For fixed $d,n$ and $j=r-d$, the zero $y_j$ satisfies $|y_j/x_r-u_d|\le Ce_r$.
For $d+n<M$ this is Theorem~\ref{th:signed}(c).
For $d+n\ge M$ it follows as in the proof of Theorem~\ref{th:main}(g), from Proposition~\ref{pr:isolated}, Proposition~\ref{pr:modeldisp}(d) and Lemma~\ref{le:Dend}.
For $\mathcal R$ we have $x_r=\lambda_{r-1}=q^{r-2}(1+O(0.823^r))$, and for $\mathcal C$ we have $x_r=\nu_r=q^{r-1}(1+O(r^{-3/2}))$.
Multiplying gives the two formulas.

(c) is Theorem~\ref{th:error}.

(d) The first count is Theorem~\ref{th:count}(a),(d).
For the second, $|x_i|/a^i$ tends to $a^{-2}$ for $\mathcal R$ and to $a^{-1}$ for $\mathcal C$, so Theorem~\ref{th:count}(c),(d) applies.

(e) The slot of $\nu_m$ is $j=m$, so~\eqref{eq:nu} reads $x_j=q^{j-1}(1+(C_*/B_*)j^{-3/2}(1+O(j^{-1/2})))$.
Similarly~\eqref{eq:omega} gives the weights.
Here $A\alpha W\ne0$, because $C_*\ne0$ and $B_*\ne0$.
Theorem~\ref{th:resol} gives the remaining statements, with $T_d=q^{d+1}q^{(d+1)(d+n)}/(q;q)_\infty^2$, $\log(1/|b|)/L_0=1$ and $s_*=\sqrt{\sigma/\log(1/a)}=\sqrt{3/(2\log(1/a))}$.
\end{proof}

For $\mathcal R$ itself Theorem~\ref{th:resol} does not apply.
By~(R1) its nodes are $x_j=q^{j-2}(1+O(0.823^j))$, with an exponentially small relative perturbation and no power term.
For the companion the deformation $(C_*/B_*)j^{-3/2}$ is a power of $j$.
Theorem~\ref{th:feig}(e) says that the diagonal leaves about $\sqrt{3\log r/(2\log(1/a))}$ of the final slots unresolved at every fixed precision, while part (a) gives each of these poles with a relative error $O(r^{-1/2})$ in units of its own displacement.

\subsection{The whole table of the resolvent}\label{su:feigtable}

The relation $1/\mathcal R=1-d_1z-z^2\mathcal C$ says that the companion is, up to sign, the deflated reciprocal of the resolvent.
So Proposition~\ref{pr:glue} applies with $\ell=0$, and the poles of the approximants of $\mathcal R$ below the line $r=m+1$ and their zeros above it are given by Theorem~\ref{th:feig} for $\mathcal R$ and for $\mathcal C$.
On the line $r=m+1$ both descriptions hold for the same approximant.
In this subsection $m$ denotes the numerator degree.
The slots are those of Proposition~\ref{pr:feigmoments}, so that $\lambda_{j-1}$ occupies the slot $j$ of $\mathcal R$ and $\nu_j$ the slot $j$ of $\mathcal C$ for large $j$.

\begin{theorem}[The table of the resolvent]\label{th:feigtable}
Let $P/Q=[m/r]_{\mathcal R}$, let $h_{m,r}$ be the coefficient of $z^{m+r+1}$ in $Q\mathcal R-P$, and let $\mathcal D$ and $\mathcal D_{\mathcal C}$ be the products over the slots of $\mathcal R$ and of $\mathcal C$.
In (b)--(d) take $\min(m,r)$ sufficiently large.
\begin{enumerate}
\item[(a)] The conclusions of Theorem~\ref{th:table} hold for $F=\mathcal R$, with $\mathcal B=\mathcal R\mathcal D=\mathcal D_{\mathcal C}$.
In particular, as $\min(m,r)\to\infty$ along any path, the pair is eventually coprime with full degrees and exact contact, $(P,Q)\to(\mathcal D_{\mathcal C},\mathcal D)$ locally uniformly in $\C$, and $\log|h_{m,r}|=mr\log a+o(mr)$.
\item[(b)] Let $r\le m+1$.
Then $[m/r]_{\mathcal R}$ is the row entry of $\mathcal R$ with degree $r$ and shift $n=m+1-r$, and Theorem~\ref{th:feig}(a),(b),(d) describe its poles.
\item[(c)] Let $r\ge m+1$, put $n=r-m-1$, and let $(P_{\mathcal C},Q_{\mathcal C})$ be the normalized pair of $[r-2/m]_{\mathcal C}$, the row entry of $\mathcal C$ with degree $m$ and shift $n$.
Then
\[
P=Q_{\mathcal C},\qquad Q=(1-d_1z)Q_{\mathcal C}-z^2P_{\mathcal C},\qquad h_{m,r}=e_{\mathcal C}.
\]
So the zeros of $[m/r]_{\mathcal R}$ are the poles of $[r-2/m]_{\mathcal C}$, and Theorem~\ref{th:feig}(a),(b),(d),(e) for $\mathcal C$, with $m$ in place of $r$, describe them.
In particular every simple slot $j\le m$ of $\mathcal C$ carries a zero $1/y_j$ of $[m/r]_{\mathcal R}$ with
\[
1-\frac{y_j}{x_j}=D_{mj}\,K_{m-j}(q^{n+1};u_{m-j})\bigl(1+O(m^{-1/2})\bigr),
\]
uniformly in $n$ and $j$, where $x_j$ and $D_{mj}$ refer to the data of $\mathcal C$.
\item[(d)] On the line $r=m+1$ both (b) and (c) hold with $n=0$, and the limit function of both is $E_q$.
For fixed $d$, the reciprocal pole and the reciprocal zero at distance $d$ from the respective ends are
\[
y_{r-d}=q^{r-d-2}\bigl\{q^du_d+O(r^{-1})\bigr\}\quad\text{(poles)},\qquad y_{m-d}=q^{m-d-1}\bigl\{q^du_d+O(m^{-1/2})\bigr\}\quad\text{(zeros)},
\]
where $u_d$ is the zero of $E_q$ in $\Omega_d$.
\item[(e)] Fix $n\ge0$ and let $r=m+1+n$.
As $j,d=m-j\to\infty$ with $d=O(\sqrt{\log j})$, the zero $1/y_j$ of (c) satisfies $(y_j-\nu_j)/\nu_j\sim-q^{(d+1)(d+n+1)}/(q;q)_\infty^2$, and the crossover lies at
\[
d=\sqrt{\frac{3\log j}{2\log(1/a)}}-\frac{n+2}2+O\Bigl(\frac1{\sqrt{\log j}}\Bigr).
\]
For each fixed $\epsilon>0$ the number of $j\le m$ for which no zero $1/y$ of $[m/r]_{\mathcal R}$ satisfies $|j^{3/2}(qy/q^j-1)-C_*/B_*|<\epsilon$ is
\[
\Bigl(\sqrt{\frac3{2\log(1/a)}}+o(1)\Bigr)\sqrt{\log m}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Since $\mathcal R(z)=1+d_1z+O(z^2)$, the Taylor polynomial of degree one of $1/\mathcal R$ is $\mathcal K(z)=1-d_1z$.
So, with $\ell=0$, the function $\hat F$ of~\eqref{eq:Fhat} is $(1/\mathcal R-1+d_1z)/z^2=-\mathcal C$.
By Proposition~\ref{pr:feigmoments}, $\mathcal R$ and $-\mathcal C$ satisfy the hypotheses of Subsection~\ref{su:setting}, both with node ratio $q$.
The slots of $-\mathcal C$ are those of $\mathcal C$, so $\mathcal D_{\hat F}=\mathcal D_{\mathcal C}$.

We check hypothesis (ii) of Proposition~\ref{pr:glue}.
By Proposition~\ref{pr:feigmoments}(a), $\mathcal R=\sum_iw_i/(1-x_iz)$ near $0$ with simple poles at distinct nodes, $\sum_i|w_i|<\infty$ and $|x_i|\le C\rho^i$.
By continuation this holds off the poles.
The proof of Theorem~\ref{th:recip}(c) uses only these properties.
It shows that $\mathcal R\mathcal D$ is entire of order zero, that its zeros are the zeros of $\mathcal R$ with multiplicity, and that $\mathcal R\mathcal D$ is $\mathcal R(0)=1$ times the canonical product over these zeros.
The zeros of $\mathcal R$, with multiplicity, are the poles of $\mathcal C$ with their orders, by the proof of Proposition~\ref{pr:feigmoments}(b), and these are the slots of $\mathcal C$ counted with multiplicity.
So $\mathcal R\mathcal D=\mathcal D_{\mathcal C}$.

(a) Proposition~\ref{pr:glue} gives the conclusions of Theorem~\ref{th:table}.

(b) For $r\le m+1$ the entry is the row entry of $\mathcal R$ named in the statement, and Theorem~\ref{th:feig} applies to it.

(c) The normalized pair of the row entry of $-\mathcal C$ is $(-P_{\mathcal C},Q_{\mathcal C})$, and its error coefficient is $-e_{\mathcal C}$.
Substituting into~\eqref{eq:sectorII} with $F(0)=1$ and $\mathcal K=1-d_1z$ gives the formulas for $P$, $Q$ and $h_{m,r}$.
Since $P$ and $Q$ are coprime, the zeros of $[m/r]_{\mathcal R}$ are the zeros of $Q_{\mathcal C}$, which are the poles of $[r-2/m]_{\mathcal C}$.
In Theorem~\ref{th:feig} for $\mathcal C$ the scale $D_{mj}$ and the profile depend on the weights only through the ratios $w_{m+1}/w_j$ and the weight ratio, so the sign of $\hat F=-\mathcal C$ plays no role.
The displayed formula is Theorem~\ref{th:feig}(a) for $\mathcal C$ with degree $m$ and shift $n$.

(d) For $r=m+1$ both shifts are zero, and $c=bq^n=q$ for both functions.
The two formulas are Theorem~\ref{th:feig}(b) for $\mathcal R$ with degree $r$ and for $\mathcal C$ with degree $m$.

(e) This is Theorem~\ref{th:feig}(e) for $\mathcal C$ with degree $m$ and shift $n$, since the reciprocal poles of $[n+m-1/m]_{\mathcal C}$ are the reciprocal zeros of $[m/r]_{\mathcal R}$.
\end{proof}

The application inherits the operator inputs (R1)--(R3) of~\cite{Resolvent}, including their computer-assisted parts.
The Pad\'e argument itself is structural.
Condition~\eqref{eq:C} and Theorem~\ref{th:recip} are not needed here, because Proposition~\ref{pr:feigmoments} supplies the reciprocal directly.
\section{Open problems}\label{se:open}

The following question remains open.

\medskip
\noindent\emph{Entire summands.}
Let $F$ be the half-grid function of Theorem~\ref{th:sharp} and let $E$ be entire.
Must the reduced diagonal Pad\'e approximants to $F+E$ have a subsequence converging to $F+E$ uniformly on compact subsets of $\C\setminus\{2^j:j\geq0\}$?
Equivalently, by Proposition~\ref{pr:compact-avoidance}, does each compact set avoiding these poles admit arbitrarily large diagonal indices at which the reduced approximant has no pole in the set?

Theorem~\ref{th:sharp}(a) permits a fixed spurious pole along infinitely many indices.
A negative answer here would require one entire $E$ and one compact set avoiding the true poles that contains a pole of every sufficiently late reduced diagonal.
By Theorem~\ref{th:sharp}(b), any such $E$ must satisfy $\log\log M(r,E)\geq c\log r\,\log\log r$ eventually, for an absolute $c>0$.
This gives an affirmative answer for every finite-order summand and for some infinite-order summands.
The answer is also affirmative for entire summands with Taylor support $0<d_1<d_2<\cdots$ satisfying $\liminf_{j\to\infty}d_{j+1}/d_j>2$, where the constant term is unrestricted (Proposition~\ref{pr:entire-support-gaps}).
Lubinsky's criterion~\cite{Lubinsky96} gives an affirmative answer if the type-$(n,n)$ best rational errors of $F+E$ on a fixed disk about zero have $\limsup_{n\to\infty}E_{nn}(\rho)^{1/n^2}<1$.
Long blocks of bad indices, of upper density one, coexist with good subsequences (Proposition~\ref{pr:badblocks}).
If the diagonal Hankel determinants are eventually nonzero, the normalized denominators cannot alternate between two fixed regular sites at every sufficiently late index (Proposition~\ref{pr:twosite}).
The abstract arrays in Remark~\ref{re:entire-limits} show that the comparison inequalities alone can incur a cost of order $N\log N/\log\log N$.
The question remains open for arbitrary entire summands.

\appendix
\section{The rate calculations}\label{se:apprate}

This appendix proves Propositions~\ref{pr:ratefail} and~\ref{pr:rateattained} and the formula of Remark~\ref{re:latticedrift}.
We keep the notation of Subsection~\ref{su:rate}.
The first two subsections give the two tools: an expansion of the exact grid to second order in $q^r$, and an expansion of the reversed denominator over subsets of nodes.

\subsection{The exact grid to second order}\label{su:exactcoef}
The next lemma expands $\Psi_r^\circ$ in powers of $q^r$.
The coefficient of $q^r$ is the quantity that survives in the comparisons below.

\begin{lemma}\label{le:exactcoef}
There are $c_1\in(0,|b|]$, $\delta_0>0$, $r_1$ and $C$, and functions $K_*$ and $\mathcal J$ analytic on $|c|<c_1$, with the following properties.
For $|c|\le c_1$ and $r\ge r_1$ the polynomial $\mathcal P_r^\circ$ has exactly one zero $z_r(c)$ in $|u-1|<\delta_0$, it is simple, and $z_r(c)$ is analytic in $c$.
For $0<|c|\le c_1/2$ and $r\ge r_1$, the quotient $\Psi^\circ_r(c)=(1-z_r(c))/D^\circ_{rr}$ satisfies
\begin{equation}\label{eq:exactcoef}
\bigl|\Psi_r^\circ(c)-K_*(c)-\mathcal J(c)\,q^r\bigr|\le Ca^{2r} .
\end{equation}
Moreover
\[
K_*(c)=1-\frac{qc}{(1-q)(1-q^2)}+O(c^2),\qquad\mathcal J(c)=\frac{2c}{(1-q)(1-q^2)}+O(c^2).
\]
If $c=bq^n$ with $n\ge M_0$ and $|c|\le c_1$, then $z_r(c)$ is the zero of Proposition~\ref{pr:modeldisp}(d) with $j=r$, and $K_*(c)=K_0(c)$.
\end{lemma}

\begin{proof}
\emph{The zeros.}
The function $E_0(u)=(u;q)_\infty$ has a simple zero at $u=1$, and its other zeros $q^{-h}$, $h\ge1$, satisfy $|q^{-h}-1|\ge a^{-1}-1$.
Choose $\delta_0\in(0,\min(\eta,(a^{-1}-1)/2))$ so small that $|E_0'|\ge2\mu$ on $|u-1|\le2\delta_0$ for some $\mu>0$.
By Lemma~\ref{le:Ec}(a) and Cauchy's estimates, $E_c$ and $E_c'$ depend continuously on $c$, uniformly on $|u-1|\le2\delta_0$.
So there is $c_1\in(0,|b|]$ such that for $|c|\le c_1$ we have $|E_c'|\ge\mu$ on $|u-1|\le\delta_0$ and $|E_c-E_0|<\frac12\min_{|u-1|=\delta_0}|E_0|$.
By Rouch\'e's theorem $E_c$ has exactly one zero $u_0(c)$ in $|u-1|<\delta_0$, it is simple, and it is analytic in $c$, as the integral of $u\,\partial_uE_c/(2\pi iE_c)$ over $|u-1|=\delta_0$ shows.
By Lemma~\ref{le:modelEc} the same holds for $\mathcal P_r^\circ$ when $r\ge r_1$, with a zero $z_r(c)$.
The second derivatives of $E_c$ are bounded on $|u-1|\le\delta_0/2$, uniformly in $|c|\le c_1$.
So Taylor's formula at $u_0(c)$ gives $|E_c(u)|\ge(\mu/2)|u-u_0(c)|$ for $|u-u_0(c)|\le\delta_1$, with some $\delta_1>0$.
Since $|\mathcal P_r^\circ-E_c|\le C a^r$ by Lemma~\ref{le:modelEc}, Rouch\'e's theorem on the circle $|u-u_0(c)|=K_1a^r$ with $K_1=4C/\mu$ shows $|z_r(c)-u_0(c)|\le K_1a^r$.

At $c=0$ all three of $u_0$, $z_r$ and $\mathcal E_0(u_0)$ are explicit.
By~\eqref{eq:model}, $A_{r,k}(0)=(-1)^kq^{k(k-1)/2}\genfrac{[}{]}{0pt}{}{r}{k}_q$, so~\eqref{eq:qbinom} gives $\mathcal P_r^\circ(u)=(u;q)_r$ at $c=0$.
Hence $z_r(0)=u_0(0)=1$.
By~\eqref{eq:calE}, $\mathcal E_0(1)=qE_0(1/q)-qE_0(1)=q(q^{-1};q)_\infty=0$.

\emph{The first-order term.}
Write $u_0=u_0(c)$ and $\zeta=z_r(c)$.
By Lemma~\ref{le:firstorder} with $U=2$,
\[
0=\mathcal P_r^\circ(\zeta)=E_c(\zeta)-\frac{q^r}{1-q}\mathcal E_c(\zeta)+O(a^{2r}).
\]
Since $|\zeta-u_0|\le K_1a^r$, Taylor's formula gives $E_c(\zeta)=E_c'(u_0)(\zeta-u_0)+O(a^{2r})$ and $\mathcal E_c(\zeta)=\mathcal E_c(u_0)+O(a^r)$, uniformly in $|c|\le c_1$.
Put $\phi(c)=\mathcal E_c(u_0(c))/((1-q)E_c'(u_0(c)))$, analytic on $|c|<c_1$ with $\phi(0)=0$.
Then
\[
\Phi_r(c):=\bigl(1-z_r(c)\bigr)-\bigl(1-u_0(c)\bigr)+q^r\phi(c)
\]
is analytic on $|c|<c_1$, satisfies $|\Phi_r|\le Ca^{2r}$ on $|c|\le c_1$, and vanishes at $c=0$.
By Schwarz's lemma $|\Phi_r(c)|\le Ca^{2r}|c|/c_1$ for $|c|\le c_1$.

Define $K_*(c)=(1-q)(1-u_0(c))/c$ and $\mathcal J(c)=2K_*(c)-(1-q)\phi(c)/c$.
Both have removable singularities at $c=0$, because $u_0(0)=1$ and $\phi(0)=0$.
For $0<|c|\le c_1/2$,
\[
\Psi_r^\circ(c)=\frac{(1-q)(1-z_r(c))}{c(1-q^r)^2}=(1-q^r)^{-2}\Bigl(K_*(c)-q^r\frac{(1-q)\phi(c)}c+\frac{(1-q)\Phi_r(c)}c\Bigr).
\]
With $(1-q^r)^{-2}=1+2q^r+O(a^{2r})$ and the boundedness of $K_*$ and $\phi(c)/c$ on $|c|\le c_1/2$, this gives~\eqref{eq:exactcoef}.

\emph{The coefficients at $c=0$.}
Fix $r\ge r_1$ and write $Q=q^r$.
The quotient $\Psi_r^\circ$ extends analytically to $c=0$.
Indeed $w(c)=1-z_r(c)$ is analytic with $w(0)=0$, and we now compute its first two Taylor coefficients.
By Lemma~\ref{le:regular} and the proof of Proposition~\ref{pr:modeldisp}(d), the zero $z_r(c)$ is the zero near $1$ of the function $\mathcal S_r$ of~\eqref{eq:Sr} with $d=0$, $j=r$.
Its terms with $l=0,1,2$ are
\[
1-v,\qquad-\frac{c(1-Q)(1-vQ)}{1-q},\qquad\frac{c^2q\,(1-Q)(1-Q/q)(1-vQ)(1-vqQ)}{(1-q)(1-q^2)(1-vq)} ,
\]
since $N_1(v)=(1-Q)(1-vQ)$ and $N_2(v)=(1-Q)(1-Q/q)(1-vQ)(1-vqQ)$.
The terms with $l\ge3$ are $O(|c|^3)$ on $|v-1|\le\delta_0$, by Lemma~\ref{le:regular} and $|\chi_l(c)|\le C|c|^l$.
Substituting $v=1-w$ with $w=O(c)$ into $\mathcal S_r(v)=0$, and evaluating the term $l=2$ at $v=1$ at the cost $O(|c|^3)$, gives
\[
w=\frac{c(1-Q)(1-Q+wQ)}{1-q}-\frac{c^2q(1-Q)^2(1-Q/q)(1-qQ)}{(1-q)^2(1-q^2)}+O(|c|^3).
\]
Hence $w=c(1-Q)^2/(1-q)+O(c^2)$, and inserting this into the term $wQ$ gives
\[
\Psi_r^\circ(c)=\frac{(1-q)w}{c(1-Q)^2}=1+c\,\mathsf h(Q)+O(c^2),\qquad\mathsf h(Q)=\frac{Q(1-Q)}{1-q}-\frac{q(1-Q/q)(1-qQ)}{(1-q)(1-q^2)} .
\]
On the other hand $R_r=\Psi_r^\circ-K_*-\mathcal Jq^r$ is analytic on $|c|<c_1/2$ and bounded there by $Ca^{2r}$, so its Taylor coefficients of order $0$ and $1$ at $c=0$ are $O(a^{2r})$ by Cauchy's estimates.
Comparing coefficients gives, for every $r\ge r_1$,
\[
1=K_*(0)+\mathcal J(0)Q+O(a^{2r}),\qquad\mathsf h(Q)=K_*'(0)+\mathcal J'(0)Q+O(a^{2r}).
\]
Letting $r\to\infty$ gives $K_*(0)=1$ and then $\mathcal J(0)=0$.
Likewise $K_*'(0)=\mathsf h(0)=-q/((1-q)(1-q^2))$, and then $\mathcal J'(0)=\mathsf h'(0)$.
A direct computation gives
\[
\mathsf h'(0)=\frac1{1-q}+\frac{1+q^2}{(1-q)(1-q^2)}=\frac2{(1-q)(1-q^2)} .
\]

\emph{Identification.}
If $c=bq^n$ with $n\ge M_0$, Proposition~\ref{pr:modeldisp}(c),(d) gives zeros $u_0$ of $E_c$ and $z_r$ of $\mathcal P_r^\circ$ within $\eta/8$ of $1$, each the only zero in $|u-1|<\eta$.
Since $\delta_0<\eta$, the zeros $u_0(c)$ and $z_r(c)$ lie in $|u-1|<\eta$, so they are these zeros, and $K_*(c)=(1-u_0(c))/L_0(c)=K_0(c)$.
Since both sides are analytic in $c$, we write $K_0$ for $K_*$ on $|c|<c_1$.
\end{proof}

In particular $\mathcal J(c)\ne0$ and $K_0'(c)\ne0$ for all sufficiently small $c\ne0$.

\subsection{An expansion over subsets}\label{su:subsets}
For positive data the reversed denominator is an average of products over subsets of the nodes, with positive weights.
This classical formula of Heine type makes the dependence on individual nodes explicit.

In the rest of this subsection the data are real with $x_1>x_2>\cdots>0$ and $w_i>0$, and there are $\rho,\gamma\in(0,1)$, an integer $k_w\ge1$ and $C_w\ge1$ with
\begin{equation}\label{eq:subsethyp}
\frac{x_{i+1}}{x_i}\le\rho,\qquad\frac{w_i}{w_k}\le\gamma^{i-k}\ (i\ge k\ge k_w),\qquad\frac{w_i}{w_k}\le C_w\gamma^{i-k}\ (i\ge k,\ k<k_w).
\end{equation}
Then $\Lambda(f)=\sum_iw_ix_i^nf(x_i)$ is positive on nonzero real polynomials, so every $\Delta_r$ is positive and $p$ exists.
For a set $I=\{i_1<\dots<i_r\}$ of positive integers put $s_k=i_k-k$, $I_0=\{1,\dots,r\}$, $\mathsf V(I)=\prod_{k<k'}(x_{i_k}-x_{i_{k'}})$,
\[
\mathsf W(I)=\prod_{k=1}^r\frac{w_{i_k}x_{i_k}^n}{w_kx_k^n}\cdot\frac{\mathsf V(I)^2}{\mathsf V(I_0)^2},\qquad F_I(u)=\prod_{k=1}^r\frac{x_{i_k}-x_ru}{x_k},
\]
and let $p_I$ be the number of elements of $I\setminus I_0$.
The map $I\mapsto(s_1,\dots,s_r)$ is a bijection onto the nondecreasing sequences of nonnegative integers.

\begin{lemma}[Subset expansion]\label{le:subsets}
Assume~\eqref{eq:subsethyp} and let $r\ge1$, $n\ge0$.
\begin{enumerate}
\item[(a)] $\mathsf W(I)\le C_w^{k_w}C_1^{p_I}\gamma^{\sum_ks_k}\rho^{2\sum_k(r-k)s_k}$, with $C_1=(\rho;\rho)_\infty^{-4}$.
\item[(b)] For every $U>0$ there is $C_U$, depending only on $\rho$, $\gamma$, $k_w$, $C_w$ and $U$, with
\[
\sum_I\mathsf W(I)\,|F_I(u)|\,\gamma^{-\frac12\sum_ks_k}\rho^{-\sum_k(r-k)s_k}\le C_U\qquad(|u|\le U),
\]
the sum over all $r$-element sets $I$.
\item[(c)] The series $\mathsf G_r(u)=\sum_I\mathsf W(I)F_I(u)$ converges absolutely and locally uniformly, $\mathsf G_r(0)\ge1$, and $\mathsf G_r(u)=\mathsf G_r(0)\,p(x_ru)/p(0)$.
\item[(d)] Let $L\le r$ and $N>r$ be integers.
The terms of $\mathsf G_r$ with $I\not\supset\{1,\dots,r-L\}$ have sum at most $C_U\rho^{L(L+1)/2}$ in modulus on $|u|\le U$, and those with $i_r\ge N$ have sum at most $C_U\gamma^{(N-r)/2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $k<k'$ factor the larger node from each difference, $x_{i_k}-x_{i_{k'}}=x_{i_k}(1-x_{i_{k'}}/x_{i_k})$.
Then
\[
\frac{\mathsf V(I)}{\mathsf V(I_0)}=\prod_{k=1}^r\Bigl(\frac{x_{i_k}}{x_k}\Bigr)^{r-k}\cdot\frac{\prod(1-x_j/x_i)}{\prod(1-x_j/x_i)},
\]
where the products in the last quotient run over the pairs $i<j$ of elements of $I$, respectively of $I_0$.
The first product is at most $\rho^{\sum_k(r-k)s_k}$, since $x_{i_k}/x_k\le\rho^{s_k}$.
In the quotient the pairs contained in $I\cap I_0$ cancel.
Every factor $1-x_j/x_i$ with $i<j$ lies in $[1-\rho^{j-i},1)$.
The remaining factors of the numerator are therefore at most one.
The remaining factors of the denominator belong to pairs in $I_0$ that contain one of the $p_I$ elements of $I_0\setminus I$.
Their product is at least the product, over these elements $e$, of $\prod_{j\ne e}(1-\rho^{|j-e|})\ge(\rho;\rho)_\infty^2$, because all factors lie in $(0,1)$.
So the quotient is at most $(\rho;\rho)_\infty^{-2p_I}$, and its square at most $C_1^{p_I}$.
Finally $x_{i_k}\le x_k$, so the factors $(x_{i_k}/x_k)^n$ are at most one, and~\eqref{eq:subsethyp} gives $\prod_kw_{i_k}/w_k\le C_w^{k_w}\gamma^{\sum_ks_k}$.

(b) For $|u|\le U$ each factor of $F_I$ satisfies $|x_{i_k}-x_ru|/x_k\le1+U\rho^{r-k}$, so $|F_I(u)|\le P_U=\prod_{h\ge0}(1+U\rho^h)$.
The elements of $I\setminus I_0$ are the $p_I$ largest elements of $I$, and they exceed $r$.
So $s_k\ge p_I$ for $k>r-p_I$, and $\sum_ks_k\ge p_I^2$.
By (a) the summand in (b) is at most
\[
C_w^{k_w}P_U\,C_1^{p_I}\gamma^{\frac12\sum_ks_k}\le C_w^{k_w}P_U\,\Bigl(\sup_{p\ge0}C_1^p\gamma^{p^2/4}\Bigr)\gamma^{\frac14\sum_ks_k}.
\]
A nondecreasing sequence of $r$ nonnegative integers with sum $S$ is a partition of $S$ into at most $r$ parts.
Hence $\sum_I\gamma^{\frac14\sum_ks_k}\le\prod_{h\ge1}(1-\gamma^{h/4})^{-1}$.

(c) Absolute and locally uniform convergence follows from (b).
For a function $g$ the matrix $(\Lambda(X^{i+k}g))_{i,k<r}$ is the absolutely convergent sum over $\nu$ of the rank-one matrices $w_\nu x_\nu^ng(x_\nu)\,a_\nu a_\nu^{\mathsf T}$, with $a_\nu=(x_\nu^i)_{i<r}$.
By multilinearity of the determinant in the columns,
\[
\Delta_r[g]=\sum_I\prod_{i\in I}w_ix_i^ng(x_i)\,\mathsf V(I)^2 ,
\]
since a choice of columns with a repeated index gives zero and the determinant of $(a_{i_1},\dots,a_{i_r})$ is $\pm\mathsf V(I)$.
The series converges absolutely for $g=t-X$ by (b).
With $g=t-X$ and $t=x_ru$, Lemma~\ref{le:hankel}(a) gives
\[
p(x_ru)=\frac{\Delta_r[x_ru-X]}{\Delta_r}=\frac{(-1)^r\prod_{k\le r}w_kx_k^{n+1}\,\mathsf V(I_0)^2}{\Delta_r}\,\mathsf G_r(u).
\]
So $\mathsf G_r$ is a constant multiple of $p(x_ru)$.
All terms of $\mathsf G_r(0)=\sum_I\mathsf W(I)\prod_kx_{i_k}/x_k$ are positive, and the term $I=I_0$ equals one.
So $\mathsf G_r(0)\ge1$, hence $p(0)\ne0$, and $\mathsf G_r(u)=\mathsf G_r(0)p(x_ru)/p(0)$.

(d) If $I\not\supset\{1,\dots,r-L\}$, let $e\le r-L$ be the least element of $\{1,\dots,r\}$ not in $I$.
Then $i_e>e$, so $s_e\ge1$, and $s_k\ge1$ for all $k\ge e$ by monotonicity.
Hence $\sum_k(r-k)s_k\ge\sum_{h=0}^Lh=L(L+1)/2$.
If $i_r\ge N$, then $\sum_ks_k\ge s_r\ge N-r$.
In both cases (b) gives the bound.
\end{proof}

The last node $x_r$ in $F_I$ may be replaced by any fixed reference node.
Multiplying all nodes by a constant $\lambda>0$ and all weights by a constant $\mu>0$ multiplies $\Lambda$ by $\mu\lambda^n$ and replaces $p(t)$ by $\lambda^rp(t/\lambda)$.
So the scaled polynomial $p(x_ru)/p(0)$, the zeros $y/x_r$ and the scale $D_{rr}$ do not change.
We use this to compare degree $r$ with degree $r+1$ on the exact grid.

\subsection{Proof of Proposition~\ref{pr:ratefail}}\label{su:ratefailproof}

\begin{proof}[Proof of Proposition~\ref{pr:ratefail}]
\emph{The data.}
The consecutive node ratios are $q$, $q/(1+\varepsilon_l)$ or $q(1+\varepsilon_l)$, so~\eqref{eq:norm} holds with empty head, $\lambda=1/3$, $\rho=3/5$ and $\gamma=1/2$, and~\eqref{eq:subsethyp} holds with $k_w=1$.
The ratios tend to $q$ and $b$.
Choose $n_0\ge M$ such that $c=bq^n$ satisfies $0<c\le c_1/2$, $n\ge M_0$ and $\mathcal J(c)\ne0$ for $n\ge n_0$, by Lemma~\ref{le:exactcoef}.
Fix such an $n$, and let $l$ be large.
Write $m=m_l$, $r=2m+4$, $L=\lfloor m/4\rfloor$ and $\omega=\omega_l$.
The node $x_r$ is unperturbed, since $m<r<10m$.
For a perturbed index $e=m_{l'}\le m$ we have $1/x_e-1/x_e^\circ=\varepsilon_{l'}q^{1-e}$, so
\[
\omega=\sum_{l'\le l}q^{r-m_{l'}/2},
\]
and the terms with $l'<l$ are $o(q^{r-m/2})$ because $m_{l'}\le m/10$.
The drift $\delta_r$ involves only indices $i\ge m+2$, and the first perturbed index there is $10m$, so $\delta_r\le2q\varepsilon_{l+1}=O(q^{5m})$.

\emph{Three grids.}
Besides the actual data and the exact grid we use the \emph{augmented grid}, the exact grid with one more node $x_0=q^{-1}$ of weight $w_0=b^{-1}$ in front, at degree $r+1$.
It is the exact grid with all nodes multiplied by $q^{-1}$ and all weights by $b^{-1}$.
By the remark after Lemma~\ref{le:subsets}, its scaled polynomial at degree $r+1$, formed with its $(r+1)$-st node $x_r$, is $\mathcal P_{r+1}^\circ$, and its scale at the last slot is $D^\circ_{r+1,r+1}$.
We apply Lemma~\ref{le:subsets} to all three grids, for the augmented one with the indices shifted by one.
Its sets $I^+$ have $r+1$ elements, its base set is $\{0,\dots,r\}$, and $F_{I^+}$ is formed with $x_r$.
Symbols for the exact and the augmented grid carry the superscripts $\circ$ and $+$.

\emph{Removing sets.}
Call $I$ \emph{retained} if $I\supset\{1,\dots,r-L\}$ and $i_r<10m$, and $I^+$ retained if $I^+=\{0\}\cup I$ with $I$ retained.
Put
\[
\Pi(u)=\prod_{i\le r-L}\Bigl(1-\frac{x_ru}{x_i}\Bigr),
\]
and define $\Pi^\circ$ in the same way and $\Pi^+=(1-qx_ru)\Pi^\circ$.
Let $B_0=\{|u-1|\le\eta/2\}$.
Since $x_r/x_i\le\rho^{r-i}$ and $r-i\ge L$, each of the three products is $1+O(\rho^L)$ on $B_0$.
For retained $I$ the factors of $F_I$ with $k\le r-L$ multiply to $\Pi(u)$, so $F_I=\Pi\,F_I'$ with
\[
F_I'(u)=\prod_{r-L<k\le r}\frac{x_{i_k}-x_ru}{x_k} .
\]
All indices in $(r-L,10m)$ are unperturbed, so $F_I'$ is the same for the three grids.
By Lemma~\ref{le:subsets}(d) the sets that are not retained contribute $O(\rho^{L(L+1)/2}+\gamma^{(10m-r)/2})=o(q^r)$ on $B_0$, for each grid.
Hence, uniformly on $B_0$,
\begin{equation}\label{eq:retained}
\begin{gathered}
\frac{\mathsf G_r}{\Pi}=\sum_{I\text{ ret}}\mathsf W(I)F_I'+o(q^r),\qquad
\frac{\mathsf G_r^\circ}{\Pi^\circ}=\sum_{I\text{ ret}}\mathsf W^\circ(I)F_I'+o(q^r),\\
\frac{\mathsf G^+_{r+1}}{\Pi^+}=\sum_{I\text{ ret}}\mathsf W^+(\{0\}\cup I)F_I'+o(q^r).
\end{gathered}
\end{equation}

\emph{The weights of retained sets.}
Let $I$ be retained, and put $I'=I\setminus\{1,\dots,r-L\}$ and $I_0'=\{r-L+1,\dots,r\}$.
In $\mathsf W(I)$ the weights and the mutual differences of the indices $i\le r-L$ cancel against those of $I_0$.
The weights and mutual differences of $I'$ and $I_0'$ are the same on the actual and the exact grid.
So $\mathsf W(I)/\mathsf W^\circ(I)$ is the product, over the perturbed indices $e\le m$, of
\[
\prod_{i\in I'}\frac{(1-x_i/x_e)^2}{(1-x_i/x_e^\circ)^2}\Big/\prod_{i\in I_0'}\frac{(1-x_i/x_e)^2}{(1-x_i/x_e^\circ)^2},
\]
where we factored $x_e$ or $x_e^\circ$ out of each difference and used that $I'$ and $I_0'$ have $L$ elements each.
For $i>r-L$ the numbers $y=x_i/x_e$ and $y^\circ=x_i/x_e^\circ$ are at most $4q^{r-L-m}\le1/2$.
So
\[
\log(1-y)-\log(1-y^\circ)=-(y-y^\circ)(1+\vartheta),\qquad|\vartheta|\le2\max(y,y^\circ)\le Cq^{r-L-m},
\]
and $y-y^\circ=x_i(1/x_e-1/x_e^\circ)>0$.
Summing over $e$ and over $i$, and using $\sum_{i>r-L}x_i\le2x_{r-L+1}\le Cq^{-L}x_r$, we obtain
\[
\log\frac{\mathsf W(I)}{\mathsf W^\circ(I)}=-2\omega\,\sigma_I+O\bigl(\omega q^{r-m-2L}\bigr),\qquad\sigma_I=\sum_{i\in I'}\frac{x_i}{x_r}-\sum_{i\in I_0'}\frac{x_i}{x_r},
\]
with $|\sigma_I|\le Cq^{-L}$.
Here $\omega q^{-L}\to0$, since $r-m/2-L\ge3m/2$.
Exponentiating,
\[
\frac{\mathsf W(I)}{\mathsf W^\circ(I)}=1-2\omega\sigma_I+\tau_I,\qquad|\tau_I|\le C\omega\bigl(q^{r-m-2L}+\omega q^{-2L}\bigr)=o(\omega),
\]
uniformly in retained $I$, because $r-m-2L\ge m/2$ and $\omega q^{-2L}\le q^{m}$.

The augmented grid is treated in the same way.
In $\mathsf W^+(\{0\}\cup I)/\mathsf W^\circ(I)$ the weight $w_0x_0^n$ cancels, and only the differences of $x_0$ with the elements of $I'$ and of $I_0'$ remain.
With $y=x_i/x_0=qx_i$ and $y^\circ=0$ the same computation gives
\[
\frac{\mathsf W^+(\{0\}\cup I)}{\mathsf W^\circ(I)}=1-2q^r\sigma_I+\tau_I^+,\qquad|\tau_I^+|\le Cq^r\,q^{r-2L}=o(q^r),
\]
because $qx_r=q^r$.

\emph{The polynomials.}
Put $g=\mathsf G_r/\Pi$, $g^\circ=\mathsf G_r^\circ/\Pi^\circ$ and $g^+=\mathsf G_{r+1}^+/\Pi^+$.
By Lemma~\ref{le:subsets}(b) for the exact grid, $\sum_{I\text{ ret}}\mathsf W^\circ(I)|F_I'|\le C$ on $B_0$, since $|\Pi^\circ|\ge1/2$ there.
By~\eqref{eq:retained}, uniformly on $B_0$,
\[
g-g^\circ=\sum_{I\text{ ret}}\mathsf W^\circ(I)(-2\omega\sigma_I+\tau_I)F_I'+o(q^r),\qquad g^+-g^\circ=\sum_{I\text{ ret}}\mathsf W^\circ(I)(-2q^r\sigma_I+\tau_I^+)F_I'+o(q^r).
\]
The main terms differ only by the factors $\omega$ and $q^r$.
Since $q^r\le\omega$, this gives
\begin{equation}\label{eq:polycomp}
\frac{g-g^\circ}{\omega}=\frac{g^+-g^\circ}{q^r}+o(1),\qquad\sup_{B_0}|g-g^\circ|\le C\omega q^{-L},\qquad\sup_{B_0}|g^+-g^\circ|\le Cq^{r-L},
\end{equation}
uniformly on $B_0$.

\emph{The zeros.}
By Lemma~\ref{le:subsets}(c), $g^\circ=\mathsf G_r^\circ(0)\mathcal P_r^\circ/\Pi^\circ$ with $1\le\mathsf G_r^\circ(0)\le C$.
The zero $z^\circ=z_r$ of $\mathcal P_r^\circ$ near $1$ is simple, and by Proposition~\ref{pr:modeldisp} and Lemma~\ref{le:modelEc} it tends to the simple zero $u_0$ of $E_c$, with $|u_0-1|\le\eta/8$.
Since $\mathcal P_r^\circ\to E_c$ and $\Pi^\circ\to1$ uniformly on $B_0$, Cauchy's estimates give $|g^{\circ\prime}(z^\circ)|\ge c_0>0$ and $|g^{\circ\prime\prime}|\le C$ near $z^\circ$, for large $l$.
Let $\Delta=g-g^\circ$ and $\beta=C\omega q^{-L}$, so that $|\Delta|\le\beta$ on $B_0$, and $|\Delta'|\le C\beta$ on a smaller disk by Cauchy's estimate.
On the circle $|u-z^\circ|=4\beta/c_0$ we have $|g^\circ(u)|\ge c_0|u-z^\circ|-C|u-z^\circ|^2>\beta\ge|\Delta(u)|$ for large $l$.
By Rouch\'e's theorem $g$ has exactly one zero $z$ in this disk.
The zeros of $g$ in $B_0$ are the points $y/x_r$ for the zeros $y$ of $p$, and $p$ has only the zero $y_r$ in $|t/x_r-1|<\eta$ by Theorem~\ref{th:main}(c).
So $z=y_r/x_r$.
Taylor's formula at $z^\circ$ gives
\[
0=g(z)=g^{\circ\prime}(z^\circ)(z-z^\circ)+\Delta(z^\circ)+O(|z-z^\circ|^2+\beta|z-z^\circ|),
\]
so $z-z^\circ=-\Delta(z^\circ)/g^{\circ\prime}(z^\circ)+O(\beta^2)$.
In the same way the zero $z^+$ of $g^+$ near $z^\circ$ satisfies $z^+-z^\circ=-(g^+-g^\circ)(z^\circ)/g^{\circ\prime}(z^\circ)+O(q^{2r-2L})$.
By the scaling remark $z^+=z_{r+1}$, the zero of $\mathcal P^\circ_{r+1}$ near $1$.
Since $\beta^2/\omega\le C\omega q^{-2L}\to0$ and $q^{2r-2L}/q^r\to0$, \eqref{eq:polycomp} gives
\begin{equation}\label{eq:zerocomp}
\frac{z-z^\circ}{\omega}=\frac{z_{r+1}-z_r}{q^r}+o(1).
\end{equation}

\emph{The scales.}
By Lemma~\ref{le:Dfactor}(a) with $j=r$,
\[
D_{rr}=\frac{w_{r+1}}{w_r}\Bigl(\frac{x_{r+1}}{x_r}\Bigr)^n\Bigl(1-\frac{x_{r+1}}{x_r}\Bigr)U_-^2,\qquad U_-=\prod_{i<r}\frac{1-x_{r+1}/x_i}{1-x_r/x_i}.
\]
The first three factors are the same on the actual and the exact grid.
In $U_-/U_-^\circ$ only the perturbed indices $e\le m$ contribute, and by the logarithmic estimate above
\[
\log\frac{U_-}{U_-^\circ}=-(x_{r+1}-x_r)\sum_e\Bigl(\frac1{x_e}-\frac1{x_e^\circ}\Bigr)\bigl(1+O(q^{r-m})\bigr)=(1-q)\,\omega\bigl(1+O(q^{r-m})\bigr).
\]
Hence $D_{rr}/D_{rr}^\circ=1+2(1-q)\omega+o(\omega)$.
On the exact grid $D^\circ_{r+1,r+1}/D^\circ_{rr}=(1-q^{r+1})^2/(1-q^r)^2=1+2(1-q)q^r+O(q^{2r})$.

\emph{Conclusion.}
We have $D_{rr}^\circ=c(1-q^r)^2/(1-q)$, which is bounded and bounded away from zero, and $\Psi_r^\circ$ is bounded.
So
\[
\Psi_r-\Psi_r^\circ=\frac{1-z}{D_{rr}}-\frac{1-z^\circ}{D_{rr}^\circ}=-\frac{z-z^\circ}{D_{rr}^\circ}-2(1-q)\,\omega\,\Psi_r^\circ+o(\omega),
\]
and in the same way
\[
\Psi_{r+1}^\circ-\Psi_r^\circ=-\frac{z_{r+1}-z_r}{D_{rr}^\circ}-2(1-q)q^r\Psi_r^\circ+o(q^r).
\]
With~\eqref{eq:zerocomp} this gives $(\Psi_r-\Psi_r^\circ)/\omega=(\Psi_{r+1}^\circ-\Psi_r^\circ)/q^r+o(1)$.
By~\eqref{eq:exactcoef}, $\Psi_{r+1}^\circ-\Psi_r^\circ=\mathcal J(c)(q^{r+1}-q^r)+O(q^{2r})$.
Hence $(\Psi_r-\Psi_r^\circ)/\omega\to(q-1)\mathcal J(c)$.

Finally $|\Psi_r^\circ-K_0(c)|\le Cq^r$ by~\eqref{eq:exactcoef}, so
\[
|\Psi_r-K_0(c)|\ge\tfrac12(1-q)|\mathcal J(c)|\,\omega-Cq^r
\]
for large $l$.
Since $\omega/q^r\ge q^{-m/2}\to\infty$ and $\delta_r=O(q^{5m})=o(q^r)$, the ratio $|\Psi_r-K_0(c)|/(a^r+\delta_r)$ tends to infinity.
\end{proof}

\subsection{Proof of Proposition~\ref{pr:rateattained}}\label{su:rateattainedproof}

\begin{proof}[Proof of Proposition~\ref{pr:rateattained}]
\emph{The data.}
For $i\ge2$ the weight ratio is $(i+1)b/i\le3/4$.
So~\eqref{eq:norm} holds with the head node $\xi=1$, $m_\xi=1$, $\kappa=1$, $\rho=\lambda=1/2$ and $\gamma=3/4$.
Moreover $\delta_r=\sup_{i\ge\lfloor r/2\rfloor}b/i=b/\lfloor r/2\rfloor$, and $s^r=o(1/r)$, so $e_r=(2b/r)(1+o(1))$.
For $i\ge k\ge2$ we have $i/k\le(1+1/k)^{i-k}\le(3/2)^{i-k}$, so $w_i/w_k\le(3/4)^{i-k}$, and $w_i/w_1=i2^{1-i}\le C_w(3/4)^{i-1}$.
So~\eqref{eq:subsethyp} holds with $\rho=1/2$, $\gamma=3/4$ and $k_w=2$.

\emph{The model.}
Put $b_r=b(1+1/r)$ and $c_r=b_rq^n$.
We compare with the exact grid with node ratio $q$ and weight ratio $b_r$, that is $x_i$ and $w_i^{(r)}=b_r^{i-1}$, at degree $r$.
For $r\ge2$ it satisfies~\eqref{eq:subsethyp} with $\rho=1/2$, $\gamma=3/4$ and $k_w=1$.
Choose $n_1\ge\max(M,1)$ such that $bq^n\le c_1/4$ and $K_0'(c)\ne0$ for $n\ge n_1$, by Lemma~\ref{le:exactcoef}.
Fix such an $n$.
Then $0<c_r\le2c\le c_1/2$, and $c_r\le b$.
By Lemma~\ref{le:exactcoef}, the model has the simple zero $z_r(c_r)$ in $|u-1|<\delta_0$, and $\Psi_r^\circ(c_r)=K_0(c_r)+O(a^r)$.
The derivative of $\mathcal P_r^\circ(\cdot\,;c_r)$ at $z_r(c_r)$ is bounded away from zero, uniformly in $r$, since $|E_{c'}'|\ge\mu$ on $|u-1|\le\delta_0$ for $|c'|\le c_1$ and $\mathcal P_r^\circ\to E_{c'}$ uniformly in $c'$ by Lemma~\ref{le:modelEc}.

\emph{The comparison.}
Let $L=\lceil C_*\log r\rceil$ with $C_*$ so large that $\gamma^{L/2}\le r^{-2}$ and $\rho^{L(L+1)/2}\le r^{-2}$.
Call $I$ retained if $I\supset\{1,\dots,r-L\}$ and $i_r\le r+L$.
By Lemma~\ref{le:subsets}(d) for both grids, the other sets contribute $O(r^{-2})$ to $\mathsf G_r$ and to $\mathsf G_r^{(r)}$ on $|u|\le2$.
The nodes of the two grids coincide, so $F_I$ and the Vandermonde factors coincide, and
\[
\frac{\mathsf W(I)}{\mathsf W^{(r)}(I)}=\frac{\prod_{i\in I\setminus I_0}\varphi(i)}{\prod_{i\in I_0\setminus I}\varphi(i)},\qquad\varphi(i)=\frac{w_i}{w_i^{(r)}}=i\Bigl(1+\frac1r\Bigr)^{-(i-1)} .
\]
The two difference sets have the same number of elements, so we may divide each factor by $\varphi(r)$.
For a retained set all their elements satisfy $|i-r|\le L$, and
\[
\log\frac{\varphi(i)}{\varphi(r)}=\log\frac ir-(i-r)\log\Bigl(1+\frac1r\Bigr)=O\Bigl(\frac{L^2}{r^2}\Bigr),
\]
because both terms equal $(i-r)/r$ up to $O(L^2/r^2)$.
There are at most $2L$ such factors, so $\mathsf W(I)/\mathsf W^{(r)}(I)=1+O(L^3/r^2)$ uniformly in retained $I$.
By Lemma~\ref{le:subsets}(b) for the model, $\sum_I\mathsf W^{(r)}(I)|F_I|\le C$ on $|u|\le2$.
Hence $|\mathsf G_r-\mathsf G_r^{(r)}|\le\beta_r=C(L^3/r^2+r^{-2})=o(1/r)$ on $|u|\le2$.

By Lemma~\ref{le:subsets}(c), $\mathsf G_r^{(r)}=\mathsf G_r^{(r)}(0)\mathcal P_r^\circ(\cdot\,;c_r)$ with $\mathsf G_r^{(r)}(0)\ge1$, and $\mathsf G_r=\mathsf G_r(0)p(x_r\cdot)/p(0)$.
As in the proof of Proposition~\ref{pr:ratefail}, Rouch\'e's theorem and Taylor's formula show that $\mathsf G_r$ has exactly one zero $z$ within $C\beta_r$ of $z_r(c_r)$, and that $z=y_r/x_r$ by Theorem~\ref{th:main}(c), since $n\ge M$.
So $|y_r/x_r-z_r(c_r)|=o(1/r)$.

\emph{The scales.}
By Lemma~\ref{le:Dfactor}(a) with $j=r$, $D_{rr}$ depends on the weights only through $w_{r+1}/w_r=(1+1/r)b=b_r$, which is also the weight ratio of the model.
So $D_{rr}$ equals the scale of the model, $c_r(1-q^r)^2/(1-q)$, which is bounded away from zero.
Hence
\[
\Psi_r=\frac{1-y_r/x_r}{D_{rr}}=\Psi_r^\circ(c_r)+o\Bigl(\frac1r\Bigr)=K_0(c_r)+o\Bigl(\frac1r\Bigr).
\]
Since $c_r-c=c/r$ and $K_0$ is analytic, $K_0(c_r)=K_0(c)+cK_0'(c)/r+O(r^{-2})$.
This proves the expansion, and $cK_0'(c)\ne0$ by the choice of $n_1$.
\end{proof}

\subsection{The lattice zero of Remark~\ref{re:latticedrift}}\label{su:latticedriftproof}

The proof is that of Proposition~\ref{pr:rateattained} in Subsection~\ref{su:rateattainedproof}, with the model of weight ratio $b_r=b(1+1/r)$, the simple zero $u=1$ of $E_c$ in place of $u_0(c)$, and a small disk about $1$ in place of $|u-1|<\delta_0$.
Here $c_r=b_r$ may exceed $b$, but the proof of Lemma~\ref{le:modelEc} applies without change on every disk $|c'|\le c''$ with $c''<1$, so $\mathcal P_r^\circ(\cdot\,;c')\to E_{c'}$ uniformly near $1$ for $c'$ near $c$.
The zero $z_\infty(c')$ is simple and analytic in $c'$ near $c$, with $z_\infty(c)=1$, and the zero of the model near $1$ is $z_\infty(c_r)+O(a^r)$.
The derivative $z_\infty'(c)$ is nonzero by Proposition~\ref{pr:latticeexample}(c) and the simplicity of the zero $u=1$.
The weight hypothesis~\eqref{eq:subsethyp} holds with some $\gamma<1$, a finite $k_w$ and the node ratio $\rho=q$.
The scale is $D_{rr}=c_r(1-q^r)^2/(1-q)$ for both grids, as above.
Hence $(1-y/x_r)/D_{rr}=(1-q)(1-z_\infty(c_r))/c+o(1/r)$, and $1-z_\infty(c_r)=-z_\infty'(c)\,c/r+O(r^{-2})$.
\section{Entire summands with prescribed principal parts}\label{se:appentire}

This appendix concerns subsequences of the diagonal of $F+E$, where $F$ is the function of Theorem~\ref{th:sharp} and $E$ is entire.
The first five subsections prove Theorem~\ref{th:sharp}(b) and Corollary~\ref{co:entire-finite-order}.
Subsection~\ref{su:entire-limits} records the limits of that comparison.
The remaining subsections prove the results on polynomial, typical and lacunary summands, on long blocks of spurious poles, and on two fixed sites, which are summarized at the end of Section~\ref{se:sharp}.

\subsection{Subsequences and compact avoidance}\label{su:avoid}

We first reduce the existence of a convergent subsequence to a statement about the poles of the reduced approximants on compact sets.
If it fails, a fixed compact set off the true poles contains a pole of every late reduced approximant.
Together with the true poles this forces many zeros of every diagonal denominator inside each circle.
We then compare the logarithmic errors of the diagonal pairs at different indices on a geometric sequence of radii.
A one-sided estimate on annuli (Lemma~\ref{le:annular-comparison}) and a shortest-path argument (Proposition~\ref{pr:entire-multiscale}) bound the total change of the error between the indices $m$ and $N$ by $O((K+L)N)$, where $K$ is the number of radii and $L^{\lfloor K/2\rfloor}>N$.
At the top index the error must pay about $N\log U$, where $U$ is a radius up to which $E$ is controlled.
At a low index the fixed compact set keeps the error from being too small (Lemma~\ref{le:entire-first-endpoint}).
Comparing the three estimates bounds $\log U$ by a constant times $\log N/\log\log N$, which is the growth inequality.

In this section a Pad\'e pair of type $[n/n]$ for a function $G$ holomorphic at $0$ is a pair of polynomials $(P,Q)$ with $\deg P,\deg Q\le n$, $Q\ne0$ and $QG-P=O(z^{2n+1})$, as in Subsection~\ref{su:padeprelim}.
The reduced approximant $[n/n]_G$ is $P/Q$ after cancellation of all common factors.
For a polynomial or a bounded function $f$ on a disk we write $\|f\|_s=\max_{|z|\le s}|f(z)|$ in this section.

\begin{proposition}[Compact avoidance]\label{pr:compact-avoidance}
Let $G$ be meromorphic in $\C$ and holomorphic at zero, and write $\Omega_G$ for the complement of its poles.
The diagonal Pad\'e approximants to $G$ have a subsequence converging to $G$ uniformly on compact subsets of $\Omega_G$ if and only if each compact subset of $\Omega_G$ is free of poles of the reduced approximant at arbitrarily large indices.
\end{proposition}

\begin{proof}
If a subsequence converges uniformly on a compact set $K\subset\Omega_G$, then for its late terms $|G-[n/n]_G|<1$ on $K$, so these approximants have no pole on $K$.

Conversely, suppose that every compact subset of $\Omega_G$ is free of poles of $[n/n]_G$ for arbitrarily large $n$.
Choose compact sets $K_1\subset K_2\subset\cdots$ with union $\Omega_G$ and with $K_j$ contained in the interior of $K_{j+1}$.
Choose indices $n_1<n_2<\cdots$ such that $[n_j/n_j]_G$ has no pole on $K_{j+1}$.

Let $n=n_j$ and let $(P,Q)$ be a Pad\'e pair of type $[n/n]$.
Write $P=gA'$ and $Q=gB'$ with $g$ the greatest common divisor, so that $[n/n]_G=A'/B'$ with $A',B'$ coprime.
Write $g=z^{s}g_1$ with $g_1(0)\ne0$, and put $A=z^{s}A'$, $B=z^{s}B'$, scaled by a common constant so that $\max_{|z|=1}|B|=1$.
Then $\deg A\le\deg P\le n$ and $\deg B\le n$, so $s\le n$.
Moreover $BG-A$ is a constant multiple of $(QG-P)/g_1$, and since $g_1(0)\ne0$ it vanishes to order at least $2n+1$.
So $(A,B)$ is a Pad\'e pair with full contact, and its quotient is the reduced approximant.
No normality of the entry is used.

Fix $T\ge1$ and choose $r_0\in(0,1)$ such that $G$ is holomorphic on $|z|\le r_0$, with $|G|\le M_0$ there.
By the maximum principle $|B|\le1$ on $|z|\le r_0$.
Since $\deg A\le n$ and $GB-A=O(z^{2n+1})$, the polynomial $A$ is the Taylor polynomial of degree $n$ of $GB$.
Cauchy's estimate gives $|[z^k](GB)|\le M_0r_0^{-k}$.
So for $R>1$, on $|z|=R$,
\[
|A|\le M_0(n+1)(R/r_0)^n,\qquad|B|\le R^n,
\]
the second by the maximum principle for $z^{-n}B$ on $|z|\ge1$.
Let $R>T$ be such that no pole of $G$ lies on $|z|=R$, and let $D_R$ be the polynomial with the poles of $G$ in $|z|<R$ as zeros, with their orders, and $D_R(0)=1$.
Then $D_RG$ is holomorphic on $|z|\le R$, and the function $D_R(GB-A)z^{-2n-1}$ is holomorphic there.
Its modulus on $|z|=R$ is at most $C_R(n+1)(R/r_0)^nR^{-2n-1}$, since $R^n\le(R/r_0)^n$.
By the maximum principle,
\begin{equation}\label{eq:avoid-res}
\max_{|z|\le T}|D_R(GB-A)|\le C_R(n+1)\Bigl(\frac R{r_0}\Bigr)^n\Bigl(\frac TR\Bigr)^{2n+1}.
\end{equation}

Let $K\subset\Omega_G$ be compact with $0\notin K$ and $K\subset\{|z|\le T\}$.
Choose $\varepsilon\in(0,1)$ such that $K^\varepsilon=\{z:\operatorname{dist}(z,K)\le\varepsilon\}$ lies in $\Omega_G$ and does not contain $0$.
Then $K^\varepsilon\subset K_{j_0}$ for some $j_0$, and for $j\ge j_0$ the polynomial $B'$ has no zero on $K^\varepsilon$.
So no zero $\xi$ of $B=z^sB'$ lies in $K^\varepsilon$.
Write $B=C'\prod_\xi(z-\xi)$.
For $|z|=1$ we have $|B(z)|\le|C'|\prod_\xi(1+|\xi|)$, so $|C'|\prod_\xi(1+|\xi|)\ge1$.
For $z\in K$, a zero with $|\xi|\le2T$ satisfies $|z-\xi|/(1+|\xi|)\ge\varepsilon/(1+2T)$.
A zero with $|\xi|>2T$ satisfies $|z-\xi|\ge|\xi|/2$, so $|z-\xi|/(1+|\xi|)\ge1/4$.
Hence $|B|\ge c_K^n$ on $K$ with $c_K=\varepsilon/(4+8T)$, which does not depend on $R$.
Also $|D_R|\ge c'_{K,R}>0$ on $K$.
By~\eqref{eq:avoid-res},
\[
\sup_K\Bigl|G-\frac{A'}{B'}\Bigr|=\sup_K\frac{|D_R(GB-A)|}{|D_R|\,|B|}\le C_{K,R}(n+1)\Bigl(\frac{T^2}{r_0Rc_K}\Bigr)^n.
\]
Choose $R$ with $T^2/(r_0Rc_K)<1/2$.
Then the right-hand side tends to zero along $n=n_j$.

If $0\in K$, choose $r_1>0$ such that $|z|\le r_1$ lies in $\Omega_G$.
For large $j$ the reduced approximant has no pole on this disk, and by the maximum principle its error on the disk is bounded by its error on $|z|=r_1$, which tends to zero by the case just proved.
The rest of $K$ is a compact set avoiding $0$.
\end{proof}

\subsection{A one-sided comparison on an annulus}\label{su:entire-annular}

For a nonzero polynomial $f$ and $s>0$ we write $m_s(f)=(2\pi)^{-1}\int_0^{2\pi}\log|f(se^{i\theta})|\,d\theta$ and $Z_s(f)$ for the number of zeros of $f$ in $|z|\le s$, counted with multiplicity.
By Jensen's formula $m_s(f)$ is a continuous function of $\log s$, and its derivative is $Z_s(f)$ except at the moduli of the zeros.
If $f=C\prod_\xi(z-\xi)$, then $m_s(f)=\log|C|+\sum_\xi\log\max(s,|\xi|)$ and $\log\|f\|_s\le\log|C|+\sum_\xi\log(s+|\xi|)$.
Hence
\begin{equation}\label{eq:normmean}
m_s(f)\le\log\|f\|_s\le m_s(f)+(\deg f)\log2 .
\end{equation}

The next lemma bounds the mean of $\log|A/B|$ from above when $A$ and $A-B$ have different zero counts.
A zero count on a large disk alone does not control the means on smaller circles.
For instance $A=1-e^{M(z-R)}$ and $B=-e^{M(z-R)}$ satisfy $A-B=1$, the function $A$ has one zero in $|z|\le R$ and $B$ has none, and yet the mean of $\log|A/B|$ on $|z|=R/2$ is $MR+\log(1-e^{-MR})$, unbounded as $M\to\infty$ at fixed $R$.
For polynomials the lemma shows that the excess is controlled by the zeros in a fixed annulus.

\begin{lemma}[One-sided annular comparison]\label{le:annular-comparison}
Let $R>0$, let $A,B$ be nonzero polynomials, and put $W=A-B\ne0$.
Fix $0<\lambda\le1$.
Suppose that on an interval $J\subset[R,2R]$ of length at least $\lambda R$, each circle $|z|=s$, $s\in J$, avoiding the zeros of $A,B,W$ contains a point with $|A/B|\le2$.
If $\nu$ is the total zero count of $A,B,W$ in $R/4<|z|<8R$, then
\[
\int_1^2\bigl(m_{rR}(A)-m_{rR}(B)\bigr)\,dr\le C_\lambda(1+\nu).
\]
The small-value hypothesis holds if $Z_s(A)>Z_s(W)$ for all $s\in J$.
\end{lemma}

\begin{proof}
For the last assertion, suppose that $|A|>2|B|$ on a circle $|z|=s$ avoiding the zeros.
Then $|A-W|=|B|<|A|$ there, and Rouch\'e's theorem gives $Z_s(A)=Z_s(W)$.

Replacing $A(z),B(z)$ by $A(Rz),B(Rz)$ we may assume $R=1$.
Put $V=A/B$.
If $V$ is a constant $\kappa$, then $\kappa\ne1$ since $W\ne0$, and the hypothesis gives $|\kappa|\le2$, so the integral is at most $\log2$.
Let $V$ be nonconstant.
A zero of $V$ of local degree $d$ is a zero of $A$ of order at least $d$, a pole of $V$ of order $d$ is a zero of $B$ of order at least $d$, and a point where $V$ takes the value $1$ with local degree $d$ is a zero of $W=B(V-1)$ of order at least $d$.
So the preimages of $0,1,\infty$ in $\{1/4<|z|<8\}$ number at most $\nu$, also counted with local degree.

In this proof $\Delta$ denotes the Laplacian.
On $\C\setminus\{0,1\}$ put
\[
\sigma(w)=\frac{(1+|w|^{1/2})^{1/4}(1+|w-1|^{1/2})^{1/4}}{|w|^{3/4}|w-1|^{3/4}} .
\]
For the radial function $\log(1+\varrho^{1/2})$ of $\varrho=|w|$ one computes
\[
\Delta\log(1+|w|^{1/2})=\frac{|w|^{-3/2}}{4(1+|w|^{1/2})^2},
\]
and $\log|w|$, $\log|w-1|$ are harmonic.
So $\Delta\log\sigma$ is positive and continuous on $\C\setminus\{0,1\}$.
Near $0$ and near $1$ both $\Delta\log\sigma$ and $\sigma^2$ have the order $|w|^{-3/2}$, respectively $|w-1|^{-3/2}$, and near infinity both have the order $|w|^{-5/2}$.
By compactness on the rest of the plane,
\begin{equation}\label{eq:sigma}
\Delta\log\sigma\ge c_1\sigma^2,\qquad\sigma(w)\ge\frac{c_1}{1+|w|^2}\qquad(w\ne0,1),
\end{equation}
with an absolute $c_1>0$, the second inequality because $\sigma(w)\asymp|w|^{-5/4}$ at infinity and $\sigma\to\infty$ at $0$ and $1$.

Let $S$ be the finite set of points of $\{1/4<|z|<8\}$ where $V$ takes one of the values $0,1,\infty$ or where $V'=0$.
Off $S$ put $\phi=\log(\sigma(V)|V'|)$.
Since $\log|V'|$ is harmonic and $\Delta(g\circ V)=(\Delta g)(V)|V'|^2$ for smooth $g$,
\[
\Delta\phi=(\Delta\log\sigma)(V)\,|V'|^2\ge c_1\sigma(V)^2|V'|^2=c_1e^{2\phi}.
\]
Put $v=\max(0,\phi)$.
Let $\chi_\varepsilon$ be convex with $\chi_\varepsilon'(x)=\min(1,\max(0,x/\varepsilon))$ and $\chi_\varepsilon(0)=0$.
Then $\Delta\chi_\varepsilon(\phi)\ge\chi_\varepsilon'(\phi)\Delta\phi\ge c_1\chi'_\varepsilon(\phi)e^{2\phi}$ off $S$.
Letting $\varepsilon\to0$, with monotone convergence on the right, gives $\Delta v\ge c_1\mathbf 1_{v>0}e^{2v}$ in the sense of distributions off $S$.

Now let $u_0\in S$.
If $V(u_0)\notin\{0,1,\infty\}$, then $V'$ vanishes at $u_0$, so $\phi\to-\infty$ there and $v=0$ near $u_0$.
If $V(u_0)=0$ with local degree $d$, then $\sigma(V)=|V|^{-3/4}g(V)$ with $g$ continuous and positive near $0$, and $V'\sim d\alpha(z-u_0)^{d-1}$ where $V\sim\alpha(z-u_0)^d$.
So $\phi=(d/4-1)\log|z-u_0|+\beta(z)$ with $\beta$ bounded near $u_0$.
The same holds at a point where $V=1$, and at a pole of order $d$, where $\sigma(V)\asymp|V|^{-5/4}\asymp|z-u_0|^{5d/4}$ and $|V'|\asymp|z-u_0|^{-d-1}$.
If $d\ge5$, then $\phi\to-\infty$ and $v=0$ near $u_0$.
If $d=4$, then $v$ is bounded and subharmonic on a punctured disk about $u_0$, so it extends to a subharmonic function across $u_0$, and its Laplacian there is a positive measure whose restriction to the punctured disk is the one already found.
If $d\le3$, then $v=\phi$ near $u_0$, and $\beta=v-(d/4-1)\log|z-u_0|$ is bounded and subharmonic on the punctured disk, hence subharmonic across $u_0$.
Since $\Delta\log|z-u_0|=2\pi\delta_{u_0}$ and $-3/4\le d/4-1<0$, we get $\Delta v\ge c_1\mathbf 1_{v>0}e^{2v}-2\pi\delta_{u_0}$ near $u_0$.
Here $e^{2v}\asymp|z-u_0|^{d/2-2}$ is integrable because $d/2-2>-2$.
So, as distributions on $\{1/4<|z|<8\}$,
\begin{equation}\label{eq:vineq}
\Delta v\ge c_1\mathbf 1_{v>0}e^{2v}-2\pi\sum_{u_0}\delta_{u_0},
\end{equation}
the sum over the at most $\nu$ points where $V\in\{0,1,\infty\}$.

Fix a smooth $\psi$ with $0\le\psi\le1$, compactly supported in $\{1/4<|z|<8\}$ and equal to $1$ on $U=\{1/2<|z|<4\}$.
Since $\Delta(\psi^4)=4\psi^3\Delta\psi+12\psi^2|\nabla\psi|^2$, we have $|\Delta\psi^4|\le C_2\psi^2$.
Test~\eqref{eq:vineq} against $\psi^4$.
As $v\ge0$,
\[
c_1\int\mathbf 1_{v>0}e^{2v}\psi^4\,dA\le\int v\,\Delta(\psi^4)\,dA+2\pi\nu\le C_2\int_{\{v>0\}}v\psi^2\,dA+2\pi\nu .
\]
Where $v>0$ we have $C_2v\psi^2\le C_2e^v\psi^2\le(c_1/2)e^{2v}\psi^4+C_2^2/(2c_1)$.
The support of $\psi$ has area at most $64\pi$, so
\[
\int_U\mathbf 1_{v>0}e^{2v}\,dA\le C(1+\nu).
\]
Let $V^\#=|V'|/(1+|V|^2)$ be the spherical derivative.
By the second inequality in~\eqref{eq:sigma}, $V^\#\le c_1^{-1}\sigma(V)|V'|=c_1^{-1}e^\phi$.
Where $v>0$ this is at most $c_1^{-1}e^v$, and where $v=0$ it is at most $c_1^{-1}$.
Therefore
\begin{equation}\label{eq:sphericalarea}
\int_U(V^\#)^2\,dA\le C(1+\nu).
\end{equation}

Put $u=\frac12\log(1+|V|^2)$, let $\alpha=\pi^{-1}(V^\#)^2\,dA$ on $U$, and let $\beta$ be the sum of the point masses $d\,\delta_{u_0}$ over the poles $u_0$ of $V$ in $U$, with their orders $d$.
For a holomorphic function $f$ one has $\Delta\log(1+|f|^2)=4|f'|^2/(1+|f|^2)^2$, and the spherical derivative is unchanged when $V$ is replaced by $1/V$.
Near a pole $u=\log|V|+\frac12\log(1+|V|^{-2})$, and $\log|V|$ is $-d\log|z-u_0|$ plus a harmonic function.
Hence $\Delta u=2\pi(\alpha-\beta)$ on $U$.
For a positive measure $\gamma$ on $U$ put
\[
p_\gamma(z)=\int_U\log\frac8{|z-w|}\,d\gamma(w).
\]
For $z,w\in U$ we have $|z-w|<8$, so $p_\gamma\ge0$ on $U$, and $\Delta p_\gamma=-2\pi\gamma$.
So $h=u+p_\alpha-p_\beta$ is harmonic on $U$.
By~\eqref{eq:sphericalarea}, $\alpha(U)\le C(1+\nu)$, and $\beta(U)\le\nu$.

We bound $h$ from below on $\{3/4<|z|<3\}$.
For such $z$ the disk $D(z,1/4)$ lies in $U$.
By the mean value property and $u\ge0$, $p_\alpha\ge0$,
\[
h(z)\ge-\frac{16}{\pi}\int_{D(z,1/4)}p_\beta\,dA\ge-\frac{16}\pi\,\beta(U)\sup_{w}\int_{|z'-w|<8}\log\frac8{|z'-w|}\,dA(z')\ge-C_3\nu .
\]

Next, for $|z|=r$ we have $|z-w|\ge|r-|w||$.
Since $\int_1^2\log(8/|r-t|)\,dr$ is bounded uniformly in $0\le t\le4$, Fubini's theorem gives
\begin{equation}\label{eq:potsup}
\int_1^2\sup_{|z|=r}p_\gamma(z)\,dr\le C_4\gamma(U).
\end{equation}
By~\eqref{eq:potsup} with $\gamma=\alpha$ there is $s\in J$ such that the circle $|z|=s$ avoids the zeros of $A,B,W$ and $\sup_{|z|=s}p_\alpha\le2C_4\alpha(U)/\lambda$.
Indeed, if $\alpha(U)=0$, the potential $p_\alpha$ vanishes identically.
Otherwise, by~\eqref{eq:potsup}, the bound holds on a subset of $J$ of measure at least $\lambda/2$, so excluding the finitely many radii of zeros is possible.
By hypothesis there is a point $z_0$ on this circle with $|V(z_0)|\le2$.
Then $u(z_0)\le\frac12\log5$ and $p_\beta(z_0)\ge0$, so $h(z_0)\le\frac12\log5+C(1+\nu)/\lambda$.
The function $h+C_3\nu+1$ is positive and harmonic on $\{3/4<|z|<3\}$.
By Harnack's inequality on the compact connected set $\{1\le|z|\le2\}$, which contains $z_0$,
\[
\sup_{1\le|z|\le2}h\le C_5\bigl(h(z_0)+C_3\nu+1\bigr)\le C_\lambda(1+\nu).
\]
Finally $\log|V|\le u=h-p_\alpha+p_\beta\le h+p_\beta$.
For almost every $r\in[1,2]$ the mean $m_r(A)-m_r(B)$ is the mean of $\log|V|$ on $|z|=r$, which is at most $C_\lambda(1+\nu)+\sup_{|z|=r}p_\beta$.
Integrating over $r$ and using~\eqref{eq:potsup} with $\gamma=\beta$ proves the lemma.
\end{proof}

\subsection{Comparison across radii}\label{su:multiscale}

We now compare the errors of Pad\'e pairs at different indices.
In the application the rational function $\mathcal T/D$ below agrees with $F+E$ to high order, and $D$ cancels the true poles on a large disk.
For indices $i<j$ the cross product of two pairs is a polynomial of degree less than $j-i$ after division by $z^{2i+1}$.
Lemma~\ref{le:annular-comparison} turns this into a bound on the change of the error from $i$ to $j$ whenever the denominators have enough zeros.
A backward comparison from $j$ to $i$ is always available, because of the extra factor $z^{2(j-i)}$.

\begin{proposition}[Comparison across radii]\label{pr:entire-multiscale}
Let $D(0)=1$ and suppose all zeros of $D$ are simple and lie in $\{2^j:j\ge0\}$.
Let $\mathcal T$ be a polynomial.
For integers $0\le a<b\le N$, let $(P_i,Q_i)$, $a\le i\le b$, be Pad\'e pairs of type $[i/i]$ for $\mathcal T/D$, with
\[
S_i=\mathcal TQ_i-DP_i=z^{2i+1}H_i,\qquad H_i\ne0,\qquad\deg H_i\le C_0N.
\]
Take $R_0=\sqrt2\,2^{t_0}$, where $t_0\ge1$ is an integer, and put $R_k=64^kR_0$ for $0\le k\le K$.
Assume
\begin{equation}\label{eq:counthyp}
Z_s(Q_i)\ge Z_s(D)\quad(R_0/2\le s\le2R_K),\qquad Z_{2R_k}(Q_i)\ge Z_{2R_k}(D)+1\quad(0\le k\le K).
\end{equation}
Define $X_i(k)=\int_1^2[m_{rR_k}(Q_i)-m_{rR_k}(S_i)]\,dr$.
If $K,L\ge2$ are integers with $L^{\lfloor K/2\rfloor}>N$, then
\[
X_b(k)-X_a(k)\le C(1+C_0)(K+L)N\qquad(k=0,K)
\]
for an absolute $C$.
\end{proposition}

The quantity $X_i(k)$ measures the accuracy of the quotient $P_i/Q_i$ near the circles of radius about $R_k$, after the true poles are cleared by $D$.
It does not depend on the choice of the pair at the index $i$, since two pairs differ by a common polynomial factor, which cancels in $m_s(Q_i)-m_s(S_i)$.

\begin{proof}
Every interval $(s_1,s_2]$ with $s_2/s_1\le2^{11}$ contains at most $11$ zeros of $D$.
The radii $2R_k=\sqrt2\,2^{t_0+6k+1}$ are not powers of $2$, and the interval $[2R_k,\frac94R_k]$ contains no power of $2$, since $\frac98\sqrt2<2$.
So $Z_s(D)=Z_{2R_k}(D)$ for $s\in[2R_k,\frac94R_k]$.

\emph{Counts.}
For $0\le k\le K$ put
\[
p_i(k)=Z_{2R_k}(H_i),\qquad q_i(k)=Z_{2R_k}(Q_i)-Z_{2R_k}(D),
\]
so that $q_i(k)\ge1$, $q_i(k)\le\deg Q_i\le N$ and $p_i(k)\le C_0N$.
For an integer interval $I\subset[a,b]$ of positive length $|I|$ put
\[
\omega(I,k)=|I|+\max_{i\in I}\bigl(p_i(k)+q_i(k)\bigr).
\]
Let $k<K$ and $i\in I$.
For $R_k/2\le s\le2R_{k+1}$ the hypothesis~\eqref{eq:counthyp} and the count of zeros of $D$ give
\begin{equation}\label{eq:excess}
0\le Z_s(Q_i)-Z_s(D)\le Z_{2R_{k+1}}(Q_i)-Z_{R_k/2}(D)\le q_i(k+1)+11,
\end{equation}
and $Z_{2R_{k+1}}(Q_i)-Z_{R_k/2}(Q_i)\le q_i(k+1)+11$.
Also $Z_s(H_i)\le p_i(k+1)$ for $s\le2R_{k+1}$.

\emph{The cross identity.}
Let $i<j$ in $I$ and $h=j-i$.
As power series, $Q_iP_j-P_iQ_j=(Q_jS_i-Q_iS_j)/D$ vanishes to order at least $2i+1$.
It has degree at most $i+j=2i+h$.
So $W_{ij}=(Q_iP_j-P_iQ_j)/z^{2i+1}$ is a polynomial of degree at most $h-1$, or zero.
With
\[
A=H_iQ_j,\qquad B=z^{2h}H_jQ_i
\]
we have $A-B=DW_{ij}$.
Since $m_s(S_i)=(2i+1)\log s+m_s(H_i)$, for every radius $R$
\begin{equation}\label{eq:ABmean}
\int_1^2\bigl(m_{rR}(A)-m_{rR}(B)\bigr)dr=\int_1^2\bigl([m_{rR}(Q_j)-m_{rR}(S_j)]-[m_{rR}(Q_i)-m_{rR}(S_i)]\bigr)dr .
\end{equation}
If $W_{ij}=0$, then $A=B$ and the accuracies at $i$ and $j$ agree on every circle.

\emph{The slope.}
Put $\Delta_{ij}(s)=[m_s(Q_j)-m_s(S_j)]-[m_s(Q_i)-m_s(S_i)]$ for any $i,j\in I$.
By Jensen's formula, for almost every $s$,
\begin{equation}\label{eq:slope}
\frac{d\Delta_{ij}}{d\log s}=\bigl[Z_s(Q_j)-Z_s(D)\bigr]-\bigl[Z_s(Q_i)-Z_s(D)\bigr]-Z_s(H_j)+Z_s(H_i)-2(j-i).
\end{equation}
For $R_k\le s\le2R_{k+1}$, by~\eqref{eq:excess}, the modulus of the right-hand side is at most $C\omega(I,k+1)$.

\emph{Edges.}
At a level $k<K$ we say that $i\to j$ is an edge in $I$ if $i,j\in I$ and either $j<i$, or $0<j-i\le p_i(k)+q_j(k)$.
Since $q_j(k)\ge1$, every step $i\to i+1$ is an edge.
We claim that for every edge $i\to j$ in $I$ at level $k$,
\begin{equation}\label{eq:edge}
X_j(k)-X_i(k)\le C\omega(I,k+1),
\end{equation}
and that for any $i,j\in I$,
\begin{equation}\label{eq:levelchange}
\bigl|[X_j(k+1)-X_i(k+1)]-[X_j(k)-X_i(k)]\bigr|\le C\omega(I,k+1).
\end{equation}
The second claim follows from~\eqref{eq:slope}, since the two quantities are integrals of $\Delta_{ij}$ over circles whose radii differ by the factor $64$ and lie in $[R_k,2R_{k+1}]$.

For the first claim let $\varsigma<\varsigma'$ be the two vertices of the edge, put $h=\varsigma'-\varsigma$ and $W=W_{\varsigma\varsigma'}$, and form $A,B$ for this pair, so that $A-B=DW$.
We may assume $W\ne0$.
Take $R=2R_k$ and $J=[2R_k,\frac94R_k]$ in Lemma~\ref{le:annular-comparison}, with $\lambda=1/8$.
For a forward edge $\varsigma\to\varsigma'$ and $s\in J$,
\[
Z_s(A)\ge Z_{2R_k}(H_\varsigma)+Z_{2R_k}(Q_{\varsigma'})=p_\varsigma(k)+q_{\varsigma'}(k)+Z_s(D)\ge h+Z_s(D)>Z_s(DW).
\]
The lemma applied to $A,B$ bounds the left side of~\eqref{eq:ABmean} at $R=2R_k$ from above.
For a backward edge $\varsigma'\to\varsigma$ we apply the lemma to $B,A$ and $B-A=-DW$.
For $s\in J$ the hypothesis~\eqref{eq:counthyp} gives
\[
Z_s(B)\ge2h+Z_s(Q_\varsigma)\ge2h+Z_s(D)>Z_s(DW).
\]
In both cases the zeros of $A$, $B$ and $DW$ in $R_k/2<|z|<16R_k$ number at most $p_\varsigma(k+1)+p_{\varsigma'}(k+1)+q_\varsigma(k+1)+q_{\varsigma'}(k+1)+33+h$, since the factor $z^{2h}$ has no zero there.
This is at most $3\omega(I,k+1)+33$.
So the lemma gives the bound~\eqref{eq:edge} at the radius $2R_k$ instead of $R_k$.
The change from $2R_k$ to $R_k$ costs at most $C\omega(I,k+1)$ by~\eqref{eq:slope}, which proves~\eqref{eq:edge}.

\emph{Shortest paths.}
Let $I=[u,v]$ be an integer interval and $1\le k\le K$.
Take a shortest path $v_0=u,v_1,\dots,v_\mu=v$ from $u$ to $v$ along edges in $I$ at level $k-1$.
It exists because the unit steps are edges.
It has no repeated vertex.
If $\tau-\tau'\ge2$, then $v_{\tau'}<v_\tau$, since otherwise the backward edge $v_{\tau'}\to v_\tau$ would shorten the path.
Let $s_0<s_1<\dots<s_\mu$ be the vertices in increasing order, so $s_0=u$ and $s_\mu=v$.
The rank of $v_\tau$ in this order is $\tau-1+\epsilon_-+\epsilon_+$ with $\epsilon_\pm\in\{0,1\}$, because all vertices at path distance at least two before $v_\tau$ are smaller and all at distance at least two after are larger.
So the path position of $s_\varrho$ differs from $\varrho$ by at most one.

The intervals $J_\varrho=[s_\varrho,s_{\varrho+1}]$, $0\le\varrho<\mu$, are the \emph{children} of $I$, at level $k-1$.
Let $\tau$ be the first position with $v_{\tau+1}\ge s_{\varrho+1}$.
Then $v_\tau\le s_\varrho$, since no vertex lies strictly between $s_\varrho$ and $s_{\varrho+1}$, and $v_\tau\to v_{\tau+1}$ is a forward edge.
The backward edge $s_\varrho\to v_\tau$, this forward edge and the backward edge $v_{\tau+1}\to s_{\varrho+1}$, omitting steps of length zero, join $s_\varrho$ to $s_{\varrho+1}$.
By~\eqref{eq:edge},
\begin{equation}\label{eq:child}
X_{s_{\varrho+1}}(k-1)-X_{s_\varrho}(k-1)\le3C\omega(I,k).
\end{equation}
By telescoping and~\eqref{eq:levelchange},
\begin{equation}\label{eq:telescopechild}
X_v(k)-X_u(k)\le C\omega(I,k)+\sum_{\varrho<\mu}\bigl(X_{s_{\varrho+1}}(k-1)-X_{s_\varrho}(k-1)\bigr).
\end{equation}

Call the child $J_\varrho$ \emph{interior} if $\varrho\ge5$ and $\varrho+6\le\mu$.
We claim that for every integer $x\in J_\varrho$ of an interior child,
\[
p_x(k-1)<s_{\varrho+6}-x,\qquad q_x(k-1)<x-s_{\varrho-5}.
\]
The vertex $s_{\varrho+1}$ has path position at most $\varrho+2$, and $s_{\varrho+6}$ has position at least $\varrho+5$.
If $p_x(k-1)\ge s_{\varrho+6}-x$, then $x\to s_{\varrho+6}$ is a forward edge, and $s_{\varrho+1}\to x$ is a backward edge or $x=s_{\varrho+1}$.
So $s_{\varrho+6}$ could be reached from $s_{\varrho+1}$ in at most two steps instead of at least three, contradicting minimality.
Similarly $s_{\varrho-5}$ has position at most $\varrho-4$ and $s_\varrho$ has position at least $\varrho-1$.
If $q_x(k-1)\ge x-s_{\varrho-5}$, then $s_{\varrho-5}\to x$ is a forward edge, followed by the backward edge $x\to s_\varrho$ unless $x=s_\varrho$, again a shortcut.
Consequently $\omega(J_\varrho,k-1)<|J_\varrho|+s_{\varrho+6}-s_{\varrho-5}$.
Each elementary length $|J_\tau|$ occurs in at most eleven of the differences $s_{\varrho+6}-s_{\varrho-5}$, so
\begin{equation}\label{eq:interior}
\sum_{\text{interior }J}\omega(J,k-1)\le12|I| .
\end{equation}
At most ten children are not interior.

\emph{The tree.}
Start from the root $[a,b]$ at level $K$ and form the children of every node of level $k\ge1$ as above.
Continue only through interior children.
At each level the nodes of this tree have disjoint interiors and total length at most $N$.
By~\eqref{eq:interior} the sum of $\omega$ over the nodes at any level below the root is at most $12N$.
The root has $\omega([a,b],K)\le(2+C_0)N$.
So the sum of $\omega(I,k)$ over all nodes $I$ of the tree, each at its own level $k$, is at most $(2+C_0)N+12KN$.

Put $K_*=\lfloor K/2\rfloor\ge1$, and call a child $J$ of $I$ \emph{large} if $|J|\ge|I|/L$.
A node has at most $L$ large children.
Along a branch of the tree from the root to level $0$ there are $K$ steps, and each step to a child that is not large divides the length by more than $L$.
A branch with fewer than $K_*$ large steps would therefore end with a length below $N/L^{K_*}<1$, which is impossible for an integer interval of positive length.

Fix $j\in\{1,\dots,K_*\}$.
Apply~\eqref{eq:telescopechild} at the root, and again at every interior child that is not the $j$-th large child on its branch, for as long as the level is at least one.
Stop at every child that is not interior, and at every interior child that is the $j$-th large child on its branch, and bound its difference by~\eqref{eq:child}.
By the preceding paragraph no branch reaches level $0$ without being stopped.
This expresses $X_b(K)-X_a(K)$ as a sum of at most the following terms.
For each expanded node $I$ at level $k$ there is the term $C\omega(I,k)$ of~\eqref{eq:telescopechild} and at most ten terms $3C\omega(I,k)$ for its children that are not interior.
For each stopped large child there is a term $3C\omega(I,k)$ for its parent $I$.
The expanded nodes belong to the tree, so the first two kinds sum to at most $31C((2+C_0)N+12KN)$.
A large child of a node of the tree is the $j$-th large step on its branch for exactly one value of $j$.
Averaging the bound over $j=1,\dots,K_*$, the third kind contributes at most
\[
\frac1{K_*}\sum_{I}3CL\,\omega(I,k)\le\frac{3CL}{K_*}\bigl((2+C_0)N+12KN\bigr)\le C'(1+C_0)LN,
\]
since $K_*\ge K/3$.
This proves the bound at $k=K$.
Applying~\eqref{eq:levelchange} on the root interval for the $K$ level changes costs at most $CK(2+C_0)N$ and gives the bound at $k=0$.
The arguments use signed differences only in the telescoping identities, so they are valid whatever the signs of the individual terms.
\end{proof}

\subsection{The true poles and the low endpoint}\label{su:entire-lemmas}

From now on $F$ is the function of Theorem~\ref{th:sharp}.
Its poles are the points $2^j$, $j\ge0$, each with residue $-1$, since $F(z)=\sum_{j\ge0}1/(2^j-z)$.
Let $E$ be entire and $G=F+E$.
We assume that for some compact set $K_*\subset\Omega$ and some integer $a_0\ge1$ the reduced approximant $[i/i]_G$ has a pole in $K_*$ for every $i\ge a_0$.
Fix an integer $t_0\ge1$ such that $K_*\subset\{|z|<R_0/2\}$ with $R_0=\sqrt2\,2^{t_0}$, and fix $\eta\in(0,1/100)$ such that the disks $|z-t|\le2\eta t$ about the poles $t=2^j$ are disjoint from $K_*$.
These disks are pairwise disjoint.

Let $N$ be large, let $U$ be a number with $64\le U\le N$, and put $m=\lfloor N^{1/3}\rfloor$.
Put
\[
D(z)=\prod_{t=2^j\le2U}\Bigl(1-\frac zt\Bigr),\qquad\mathcal T(z)=T_{4N}(DG)(z)+\Bigl(\frac zU\Bigr)^{4N+1},
\]
where $T_{4N}$ is the Taylor polynomial of degree $4N$ at $0$.
Then $D(0)=1$, the zeros of $D$ are simple, and $\deg D=O(1+\log U)\le m$ for large $N$.
The function $DG$ is holomorphic on $|z|\le2U$.
For $a_0\le i\le N$ let $(P_i,Q_i)$ be a Pad\'e pair of type $[i/i]$ for $G$.
Since $\mathcal T\equiv DG$ modulo $z^{4N+1}$ and $2i+1\le4N+1$, we have $\mathcal TQ_i-DP_i\equiv D(GQ_i-P_i)$ modulo $z^{4N+1}$.
So $(P_i,Q_i)$ is also a Pad\'e pair for $\mathcal T/D$, and $S_i=\mathcal TQ_i-DP_i=z^{2i+1}H_i$ with a polynomial $H_i$.
The degree of $\mathcal TQ_i$ is $4N+1+\deg Q_i$, which exceeds $\deg D+i\ge\deg DP_i$.
So $H_i\ne0$ and $\deg H_i\le5N$.
Let $X_i(k)$ be defined as in Proposition~\ref{pr:entire-multiscale} with these data.

\begin{lemma}\label{le:entire-norms}
Suppose that $\log^+M(U,E)\le N^{1/4}$.
Then $\|\mathcal T\|_U\le e^{o(m)}$, $|\mathcal T-DG|\le e^{o(m)}2^{-4N}$ on $|z|\le U/2$, and, if $\|Q_i\|_U=1$,
\begin{equation}\label{eq:Sbound}
\|S_i\|_r\le e^{o(m)}\Bigl(\frac rU\Bigr)^{2i+1}\qquad(0<r\le U,\ m\le i\le N).
\end{equation}
The terms $o(m)$ are uniform in $i$ and $r$.
\end{lemma}

\begin{proof}
On $|z|\le U$ we have $\|D\|_U\le\prod_{t\le2U}(1+U/t)\le(1+U)^{O(1+\log U)}=e^{O(1+\log^2U)}$.
For a pole $t\le2U$ the function $D(z)/(t-z)=t^{-1}\prod_{t'\ne t}(1-z/t')$ is a polynomial with the same bound.
For $t>2U$ we have $|t-z|\ge t/2$ on $|z|\le U$, and $\sum_{t>2U}2/t\le2$.
So $\|DF\|_U\le e^{O(1+\log^2U)}$, and $\|DG\|_U\le e^{O(1+\log^2U)}(1+M(U,E))$.
Since $\log U\le\log N$ and $\log^+M(U,E)\le N^{1/4}$, this is $e^{o(m)}$.
Cauchy's estimate gives $|[z^k](DG)|\le\|DG\|_UU^{-k}$.
Hence $\|T_{4N}(DG)\|_U\le(4N+1)\|DG\|_U$ and $\|\mathcal T\|_U\le e^{o(m)}$.
On $|z|\le U/2$ the Taylor tail is at most $\|DG\|_U\sum_{k>4N}2^{-k}$, and the added monomial is at most $2^{-4N-1}$.

Since $\deg(DP_i)\le\deg D+i\le2i$ and $\mathcal TQ_i-DP_i=O(z^{2i+1})$, the polynomial $DP_i$ is the Taylor polynomial of degree $2i$ of $\mathcal TQ_i$.
So $S_i$ consists of the terms of degree between $2i+1$ and $5N+1$ of $\mathcal TQ_i$, whose coefficients are at most $\|\mathcal T\|_UU^{-k}$ by Cauchy's estimate and $\|Q_i\|_U=1$.
Hence $\|S_i\|_U\le(5N+1)\|\mathcal T\|_U=e^{o(m)}$.
The maximum principle for $S_i/z^{2i+1}$ on $|z|\le U$ gives~\eqref{eq:Sbound}.
\end{proof}

\begin{lemma}[The true poles]\label{le:entire-truepoles}
Let $U=U_N\to\infty$ as $N\to\infty$, suppose that $\log^+M(U,E)\le N^{1/4}$, and let $K\ge1$ with $R_K=64^KR_0\le U^{1/2}$.
For all large $N$, every $i$ with $m\le i\le N$ and every pole $t=2^j\le4R_K$, the polynomial $Q_i$ has a zero in $|z-t|<2\eta t$.
Consequently, for $m\le i\le N$ the pairs $(P_i,Q_i)$ satisfy~\eqref{eq:counthyp}.
\end{lemma}

\begin{proof}
Scale the pair so that $\|Q_i\|_U=1$.
Write $Q_i=C\prod_\xi(z-\xi)$ with $\deg Q_i=d_i\le i$.
Since $\|Q_i\|_U\le|C|\prod_\xi(U+|\xi|)$, we have $|C|\prod_\xi(U+|\xi|)\ge1$, so $|Q_i(z)|\ge\prod_\xi|z-\xi|/(U+|\xi|)$.
Let $t\le4R_K\le4U^{1/2}\le U/2$, and let $z$ lie on the circle $|z-t|=st$ with $\eta\le s\le2\eta$.
A zero with $|\xi|\le3t$ gives a factor at least $t\,|s-v_\xi|/(U+3t)$ with $v_\xi=|\xi-t|/t$.
A zero with $|\xi|>3t$ satisfies $|z-\xi|\ge|\xi|/2$, so its factor is at least $\min(1/4,3t/(4U))\ge t/(4U)$.
For every $v\ge0$ we have $\eta^{-1}\int_\eta^{2\eta}\log|s-v|\,ds\ge\log(\eta/2)-1$.
Averaging the logarithm of the lower bound over $s\in[\eta,2\eta]$ and using $d_i\le i$ and $c_\eta t/U<1$, we obtain a radius $s$ such that on the whole circle
\[
|Q_i|\ge(c_\eta t/U)^i,\qquad c_\eta=\eta e^{-1}/10 .
\]
On the same circle $|1-z/t|=s\ge\eta$.
For a pole $t'\le t/4$ we have $|1-z/t'|\ge(1-2\eta)t/t'-1\ge1$, for $t'=t/2$ we have $|1-z/t'|\ge1-4\eta$, and for $t'=2^lt$, $l\ge1$, the factors have product at least $\prod_{l\ge1}(1-(1+2\eta)2^{-l})>0$.
So $|D|\ge c'_\eta>0$ on the circle.

Suppose $Q_i$ has no zero in the closed disk $|z-t|\le st$.
By~\eqref{eq:Sbound} with $r=(1+2\eta)t$, on the circle
\[
\Bigl|\frac{\mathcal T}D-\frac{P_i}{Q_i}\Bigr|=\frac{|S_i|}{|D||Q_i|}\le\frac{e^{o(m)}}{c'_\eta}\Bigl(\frac{(1+2\eta)t}U\Bigr)^{2i+1}\Bigl(\frac U{c_\eta t}\Bigr)^i\le e^{o(m)}C_\eta^{\,i+1}\Bigl(\frac tU\Bigr)^{i+1}.
\]
Since $t/U\le4U^{-1/2}$ and $i\ge m$, this is at most $(t/U)\,e^{o(m)}(4C_\eta U^{-1/2})^m$ for large $U$, and $t/U\le16/t$.
Since $U\to\infty$, the bound is $o(1/t)$ uniformly, and the contour integral of the difference divided by $2\pi i$ is $o(1)$.
Inside the circle $P_i/Q_i$ is holomorphic, and $\mathcal T/D$ has the single simple pole $t$, with residue $\mathcal T(t)/D'(t)$.
Writing $D(z)=(1-z/t)D_t(z)$, we have $(DG)(t)=D_t(t)/t=-D'(t)$, because only the term $1/(t-z)$ of $F$ is singular at $t$.
Also $t|D'(t)|=\prod_{t'\ne t}|1-t/t'|\ge\prod_{l\ge1}(1-2^{-l})$, since the factors with $t'<t$ are at least one.
By Lemma~\ref{le:entire-norms}, $|\mathcal T(t)-(DG)(t)|\le e^{o(m)}2^{-4N}$, so $\mathcal T(t)/D'(t)=-1+o(1)$.
This contradicts the bound on the integral.
So $Q_i$ has a zero in $|z-t|<st\le2\eta t$.

For the counts, the reduced denominator of $[i/i]_G$ divides $Q_i$, so $Q_i$ also has a zero in $K_*$, which lies in $|z|<R_0/2$ and outside the disks about the poles.
Let $R_0/2\le s\le2R_K$.
The zeros of $D$ in $|z|\le s$ are the poles $t\le s$.
Each pole $t\le s/(1+2\eta)$ contributes a zero of $Q_i$ in $|z|\le s$, and these zeros are distinct.
At most one pole lies in $(s/(1+2\eta),s]$, since $1+2\eta<2$.
With the zero in $K_*$ this gives $Z_s(Q_i)\ge Z_s(D)$.
For $s=2R_k=\sqrt2\,2^{t_0+6k+1}$ no pole lies in $(s/(1+2\eta),s]$, since $\sqrt2/(1+2\eta)>1$, so $Z_s(Q_i)\ge Z_s(D)+1$.
\end{proof}

The next lemma is the low endpoint.
It uses only the fixed compact set $K_*$ and the fact that every late entry has a genuine reduced pole there.

\begin{lemma}[First endpoint]\label{le:entire-first-endpoint}
Let $G=F+E$, and suppose that a fixed compact set $K_*\subset\Omega$ contains a pole of every reduced diagonal approximant at index $i\ge a_0$.
Let $R_0$ be as in Proposition~\ref{pr:entire-multiscale} with $K_*\subset\{|z|<R_0/2\}$.
For $U=U_N\to\infty$ let $D=\prod_{2^j\le2U}(1-z/2^j)$, and suppose $\mathcal T$ has degree $4N+1$ and agrees with $DG$ through degree $4N$.
Assume $\deg D\le N$.
For the Pad\'e pairs of type $[i/i]$ of $G$ let $X_i(0)$ be as in Proposition~\ref{pr:entire-multiscale}.
For all sufficiently large $N$ and $a_0\le m\le N$,
\[
X_m(0)\le C_{G,K_*,R_0}(m^2+N).
\]
\end{lemma}

\begin{proof}
As before, $(P_i,Q_i)$ is a Pad\'e pair for $\mathcal T/D$, and $S_i=z^{2i+1}H_i$ with $H_i\ne0$ and $\deg H_i\le5N$, since $\deg D+i<4N+1$.
Fix a pair at the index $a_0$ independent of $N$, and arbitrary pairs at the other indices.

The finite products $D$ converge locally uniformly to $\prod_{j\ge0}(1-z/2^j)$ as $U\to\infty$.
This entire function does not vanish on $K_*$.
So for large $N$ we have $|D|\ge c_*>0$ on $K_*$ and $\|D\|_{2R_0}\le C_*$.

Let $a_0\le i<m$.
The cross polynomial $W_{i,i+1}$ of the proof of Proposition~\ref{pr:entire-multiscale} has degree at most zero, so it is a constant $c_i$, and
\[
H_iQ_{i+1}-z^2H_{i+1}Q_i=c_iD .
\]
Let $\xi\in K_*$ be a pole of $[i+1/i+1]_G$.
It is a zero of $Q_{i+1}$, so $c_iD(\xi)=-\xi^2H_{i+1}(\xi)Q_i(\xi)$.
For $R_0\le s\le2R_0$ the maximum principle gives $|c_i|\le c_*^{-1}s^2\|H_{i+1}Q_i\|_s$, and therefore
\[
\|H_iQ_{i+1}\|_s\le(1+C_*/c_*)s^2\|H_{i+1}Q_i\|_s,
\]
also when $c_i=0$.
Put $Y_i(s)=\log\|H_iQ_i\|_s-2m_s(Q_i)$, which is unchanged when the pair at $i$ is multiplied by a constant.
Let $V=Q_i/Q_{i+1}$, and let $|z|=s$ avoid the zeros of $Q_i$ and $Q_{i+1}$.
Then $\|H_iQ_i\|_s\le\|H_iQ_{i+1}\|_s\sup_{|z|=s}|V|$ and $\|H_{i+1}Q_i\|_s\le\|H_{i+1}Q_{i+1}\|_s\sup_{|z|=s}|V|$.
Taking logarithms and subtracting $2m_s(Q_i)-2m_s(Q_{i+1})=2m_s(V)$,
\[
Y_i(s)-Y_{i+1}(s)\le\log\bigl((1+C_*/c_*)s^2\bigr)+2\Bigl(\sup_{|z|=s}\log|V|-m_s(V)\Bigr)\le C+2\operatorname*{osc}_{|z|=s}\log|V| .
\]
The oscillation of $\log|V|$ on the circle is at most the sum, over the zeros $\xi$ of $Q_i$ and $Q_{i+1}$, of the oscillation of $\log|z-\xi|$, which is $\log((s+|\xi|)/|s-|\xi||)$.
With $s=rR_0$ and $v=|\xi|/R_0$, the integral $\int_1^2\log((r+v)/|r-v|)\,dr$ is bounded uniformly in $v\ge0$.
For $v\le4$ the singularity is integrable, and for $v>4$ the integrand is at most $\log3$.
There are at most $2i+1$ zeros, so
\[
\int_1^2\bigl(Y_i(rR_0)-Y_{i+1}(rR_0)\bigr)\,dr\le C(1+i).
\]

At the index $a_0$ the germ $Q_{a_0}G-P_{a_0}$ is not zero, because $G$ has infinitely many poles.
Let $\gamma z^\omega$ be its first nonzero term.
Since $S_{a_0}=D(Q_{a_0}G-P_{a_0})+(\mathcal T-DG)Q_{a_0}$, $D(0)=1$ and $\mathcal T-DG=O(z^{4N+1})$, for $4N+1>\omega$ the first term of $S_{a_0}$ is $\gamma z^\omega$.
So the first nonzero coefficient of $H_{a_0}Q_{a_0}$ and its order are fixed and independent of $N$, even if $Q_{a_0}(0)=0$.
Cauchy's estimate bounds $\|H_{a_0}Q_{a_0}\|_s$ from below on $R_0\le s\le2R_0$, and $m_s(Q_{a_0})\le\log\|Q_{a_0}\|_s$ is bounded above.
Hence $Y_{a_0}\ge-C$ there, and summing the increments gives
\[
\int_1^2Y_m(rR_0)\,dr\ge-C_{G,K_*}\,m^2 .
\]
Finally, since $m_s(S_m)=(2m+1)\log s+m_s(H_m)$,
\[
m_s(Q_m)-m_s(S_m)=-Y_m(s)-(2m+1)\log s+\bigl(\log\|H_mQ_m\|_s-m_s(H_mQ_m)\bigr).
\]
By~\eqref{eq:normmean} the last bracket lies between $0$ and $6N\log2$, since $\deg(H_mQ_m)\le6N$.
As $(2m+1)\log s\ge0$ for $s\ge R_0\ge1$, integrating over $s=rR_0$ gives $X_m(0)\le C_{G,K_*}m^2+6N\log2$.
\end{proof}

\subsection{Proof of Theorem~\ref{th:sharp}(b)}\label{su:entire-proof}

\begin{proof}[Proof of Theorem~\ref{th:sharp}(b)]
Let $E$ be entire and $G=F+E$.
The poles of $G$ are those of $F$, so $\Omega_G=\Omega$.
Suppose that no subsequence of the reduced diagonal approximants converges to $G$ uniformly on compact subsets of $\Omega$.
By Proposition~\ref{pr:compact-avoidance} there are a compact set $K_*\subset\Omega$ and an integer $a_0$ such that $[i/i]_G$ has a pole in $K_*$ for every $i\ge a_0$.
Fix $t_0$, $R_0$ and $\eta$ as in Subsection~\ref{su:entire-lemmas}.

\emph{Step 1: a bound on $\log U$.}
Let $N\to\infty$ and let $U=U_N$ satisfy $U\to\infty$, $U\le N$ and $\log^+M(U,E)\le N^{1/4}$.
Put $m=\lfloor N^{1/3}\rfloor$,
\[
K=\Bigl\lceil\frac{6\log N}{\log\log N}\Bigr\rceil,\qquad L=\bigl\lceil(\log N)^{1/2}\bigr\rceil .
\]
Then $\lfloor K/2\rfloor\log L\ge(3\log N/\log\log N-1)\cdot\frac12\log\log N>\log N$ for large $N$, so $L^{\lfloor K/2\rfloor}>N$.
We claim that for large $N$
\begin{equation}\label{eq:logUbound}
\log U\le C_*\frac{\log N}{\log\log N}
\end{equation}
with an absolute constant $C_*$.
If $R_K>U^{1/2}$, then $\log U<2\log R_0+2K\log64$, which implies~\eqref{eq:logUbound} for large $N$.
Let $R_K\le U^{1/2}$.
By Lemma~\ref{le:entire-truepoles} the pairs at the indices $m\le i\le N$ satisfy the hypotheses of Proposition~\ref{pr:entire-multiscale} with $a=m$, $b=N$ and $C_0=5$.
So
\[
X_N(0)-X_m(0)\le6C(K+L)N .
\]
For the top index, scale $Q_N$ so that $\|Q_N\|_U=1$ and write $Q_N=C'\prod_\xi(z-\xi)$, with $|C'|\prod_\xi(U+|\xi|)\ge1$.
For $R_0\le r\le2R_0$ Jensen's formula gives
\[
m_r(Q_N)\ge-\sum_\xi\log\frac{U+|\xi|}{\max(r,|\xi|)}\ge-N\log\Bigl(1+\frac Ur\Bigr),
\]
and~\eqref{eq:Sbound} gives $m_r(S_N)\le\log\|S_N\|_r\le o(m)+(2N+1)\log(r/U)$.
Since $\log(1+U/r)\le\log2+\log U-\log r$ for $r\le U$, we obtain
\[
X_N(0)\ge N\log U-C_{K_*}N .
\]
By Lemma~\ref{le:entire-first-endpoint}, $X_m(0)\le C_{G,K_*}(m^2+N)\le2C_{G,K_*}N$.
Combining the three estimates,
\[
\log U\le6C(K+L)+C_{G,K_*}'.
\]
Since $K+L\le7\log N/\log\log N$ for large $N$, this proves~\eqref{eq:logUbound}, with the fixed constants absorbed for large $N$.

\emph{Step 2: the growth.}
For large $r$ put $U=r$ and $N=\lceil\max(r,(1+\log^+M(r,E))^4)\rceil$.
Then $U\le N$, $\log^+M(U,E)\le N^{1/4}$ and $U\to\infty$, so~\eqref{eq:logUbound} holds for all large $r$.
If $N=\lceil r\rceil$ along an unbounded set of radii, then~\eqref{eq:logUbound} reads $\log r\le C_*\log(r+1)/\log\log r$ there, which is false for large $r$.
So for all large $r$ we have $N=\lceil(1+\log^+M(r,E))^4\rceil>r$.
In particular $E$ is not constant, and $M(r,E)\to\infty$.
Then $\log\log N\ge\log\log r$ and $\log N\le4\log(1+\log M(r,E))+1\le4\log\log M(r,E)+5$ for large $r$.
By~\eqref{eq:logUbound},
\[
\log r\,\log\log r\le C_*\bigl(4\log\log M(r,E)+5\bigr),
\]
which gives $\log\log M(r,E)\ge c\log r\log\log r$ for large $r$, with $c=1/(8C_*)$.
The last assertion of Theorem~\ref{th:sharp}(b) is the contrapositive.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{co:entire-finite-order}]
Constant summands are covered by Theorem~\ref{th:sharp}(b).
If $E$ is nonconstant of finite order $\varrho$, then $\log M(r,E)\le r^{\varrho+1}$ for large $r$, so $\log\log M(r,E)\le(\varrho+1)\log r$ and the lower limit in Theorem~\ref{th:sharp}(b) is zero.

For the example put $\varphi(x)=\log(x+16)/\sqrt{\log\log(x+16)}$ for $x\ge1$.
With $y=x+16\ge17$,
\[
\frac{d}{dy}\frac{\log y}{\sqrt{\log\log y}}=\frac{\log\log y-\frac12}{y(\log\log y)^{3/2}}>0,
\]
since $\log\log17>1/2$, so $\varphi$ is increasing, and $\varphi(x)\to\infty$.
The coefficients are $e^{-n\varphi(n)}$, so $E$ is entire.
They are positive, so $M(r,E)=E(r)$.
For $A>0$ and $x=\exp(As\sqrt{\log s})$ one has $\log(x+16)=As\sqrt{\log s}+o(1)$ and $\log\log(x+16)=\log s\,(1+o(1))$, so $\varphi(x)=As(1+o(1))$ as $s\to\infty$.

Let $s=\log r$ be large.
Put $n_1=\lceil\exp(4s\sqrt{\log s})\rceil$.
For $n\ge n_1$ we have $\varphi(n)\ge2s$, so the terms satisfy $e^{-n\varphi(n)}r^n\le e^{-ns}$, with sum at most one.
The terms with $n<n_1$ are at most $r^{n_1}$ each.
So $\log E(r)\le\log n_1+n_1s+1\le2n_1s$ and $\log\log E(r)\le4s\sqrt{\log s}+\log s+2$.
Put $n_2=\lfloor\exp(s\sqrt{\log s}/2)\rfloor$.
Then $\varphi(n_2)\le3s/4$, and the single term of index $n_2$ gives $\log E(r)\ge n_2(s-\varphi(n_2))\ge n_2s/4$.
So $\log\log E(r)\ge s\sqrt{\log s}/2-\log2+\log(s/4)$.
Hence $\log\log M(r,E)\asymp\log r\sqrt{\log\log r}$.
In particular $E$ has infinite order, and the ratio in Theorem~\ref{th:sharp}(b) is $O((\log\log r)^{-1/2})$, which tends to zero.
\end{proof}

\subsection{Limits of the comparison}\label{su:entire-limits}

The open problem for arbitrary entire summands (Section~\ref{se:open}) concerns summands growing faster than Theorem~\ref{th:sharp}(b) allows.
The following remark records why the inequalities used above cannot by themselves reach them, and an exact three-index identity that supplies additional information under pointwise relative-error bounds.

\begin{remark}\label{re:entire-limits}
(a) In the proof, the cost $O((K+L)N)$ of Proposition~\ref{pr:entire-multiscale} is compared with the gain $N\log U$.
With $L=\lfloor N^{1/\lfloor K/2\rfloor}\rfloor+1$, the minimum order of $K+L$ is $\log N/\log\log N$.
The choice of $K,L$ in the proof gives the upper order, and $L^{\lfloor K/2\rfloor}>N$ implies $K\log(K+L)>2\log N$, giving the lower order.
This order cannot be improved by using only the inequalities~\eqref{eq:edge} and~\eqref{eq:levelchange} together with the edge rule.
For large $N$ take $K=\lfloor\log N/(2\log\log N)\rfloor$, $d=\lceil100K\rceil$, and for $\lceil N/2\rceil\le i\le N$ and $0\le k\le K$ put
\[
p_i(k)=q_i(k)=d^k,\qquad X_i(k)=\bigl(1+2(K-k)\log64\bigr)i .
\]
Since $K\log d=(\frac12+o(1))\log N$, all counts are at most $N^{3/4}<\lceil N/2\rceil$ for large $N$, and they are nondecreasing in $k$ with $q_i(k)\ge1$.
A forward edge at level $k<K$ has length at most $2d^k$, so it raises $X(k)$ by at most $2d^k(1+2K\log64)\le d^{k+1}\le\omega(I,k+1)$.
Backward edges lower $X(k)$.
A change of level changes a difference $X_j-X_i$ by $2|j-i|\log64\le2\log64\,\omega(I,k+1)$.
Yet $X_N(0)-X_{\lceil N/2\rceil}(0)=(1+2K\log64)(N-\lceil N/2\rceil)\asymp N\log N/\log\log N$.
These data concern only the inequalities, and no Pad\'e pairs or Taylor series realizing them are asserted.
So an extension to faster growth needs a further relation between the pairs.

(b) One such relation is exact.
For the pairs of Proposition~\ref{pr:entire-multiscale} put $e_i=\mathcal T/D-P_i/Q_i$ and $W_{li}=(Q_lP_i-P_lQ_i)/z^{2l+1}$ for $l<i$.
If $l<i<j$ and $W_{li}W_{lj}\ne0$, then meromorphically
\[
\frac{Q_i}{Q_j}=\frac{W_{li}}{W_{lj}}\cdot\frac{1-e_j/e_l}{1-e_i/e_l}.
\]
Indeed $e_l-e_j=P_j/Q_j-P_l/Q_l=z^{2l+1}W_{lj}/(Q_lQ_j)$, and the same holds with $i$ in place of $j$, so the quotient of the two identities is the displayed one.
On a circle on which both $|e_i/e_l|$ and $|e_j/e_l|$ are at most $1/2$, the last fraction has modulus between $1/3$ and $3$, so the logarithm of its modulus has oscillation at most $2\log3$.
The polynomials $W_{li},W_{lj}$ have degrees less than $j-l$, and as in the proof of Lemma~\ref{le:entire-first-endpoint} the integral in the scaled radius of the oscillation of $\log|W_{li}/W_{lj}|$ over a fixed-factor annulus is $O(j-l)$.
This controls the angular variation of $Q_i/Q_j$ without zero counts on a larger annulus.
It requires pointwise bounds on the relative errors on the same circles, and bounds on their logarithmic means, which is what the comparison above provides, do not imply such pointwise bounds.
\end{remark}
\subsection{Polynomial summands and typical summands}\label{su:polyadd}

Theorem~\ref{th:sharp}(a) shows that an entire summand can spoil infinitely many diagonal entries.
We now show that this needs a summand of a special kind.
For a nonconstant polynomial summand the whole diagonal still converges, because the reciprocal of $F+L$ is again a function of the class of Subsection~\ref{su:setting}.
A category argument then gives a convergent diagonal subsequence for a dense $G_\delta$ set of entire summands.
In this subsection $F(z)=\sum_{i\ge1}x_i/(1-x_iz)$ with $x_i=2^{1-i}$, as in Theorem~\ref{th:sharp}, and $\Omega=\C\setminus\{2^j:j\ge0\}$.

\begin{proposition}[Polynomial summands]\label{pr:polyadd}
Let $L$ be a polynomial of degree $D\ge1$, put $G=F+L$, and suppose that $G(0)\ne0$.
Then for all large $n$ the normalized pair $(P_n,Q_n)$ of type $[n/n]$ for $G$ exists and is unique, $P_n$ and $Q_n$ are coprime, $\deg P_n=n$, and $Q_nG-P_n$ vanishes to the exact order $2n+1$.
As $n\to\infty$ the approximants $[n/n]_G$ converge to $G$ locally uniformly in $\C$ in the chordal metric, and locally uniformly on $\Omega$ in the ordinary metric.
\end{proposition}

\begin{proof}
Let $l\ne0$ be the leading coefficient of $L$.
\emph{The zeros of $G$.}
For $i\ge1$ let $\Gamma_i$ be the circle $|z|=\sqrt2/x_i$, which lies between the poles $1/x_i$ and $1/x_{i+1}$.
On $\Gamma_i$ we have $|x_kz|=\sqrt2\,2^{i-k}$.
For $k\le i$ this gives $|1-x_kz|\ge(1-2^{-1/2})|x_kz|$, so the term of index $k$ of $F$ is at most $C/|z|$.
For $k>i$ it gives $|1-x_kz|\ge1-2^{-1/2}$, so these terms have sum at most $Cx_{i+1}$.
Hence $|F|\le C(i+1)/|z|\to0$ on $\Gamma_i$, while $|L(z)|\sim|l||z|^D\to\infty$.
So for large $i$ the function $G$ has no zero on $\Gamma_i$, $1/G=O(|z|^{-D})$ there, and the winding number of $G$ along $\Gamma_i$ is $D$.
The circle $\Gamma_i$ encloses the $i$ poles $1/x_k$, $k\le i$, so by the argument principle $G$ has exactly $i+D$ zeros inside $\Gamma_i$, counted with multiplicity.

Next fix $\varepsilon\in(0,1/4)$ and consider the disk $|t-1|\le\varepsilon$ in the coordinate $t=x_iz$.
There
\[
G(t/x_i)=\frac{x_i}{1-t}+B_i(t),\qquad B_i(t)=\sum_{k\ne i}\frac{x_k}{1-tx_k/x_i}+L(t/x_i).
\]
For $k<i$ we have $|tx_k/x_i|\ge(1-\varepsilon)2^{i-k}\ge3/2$, so the term of index $k$ is at most $3x_i$.
For $k>i$ we have $|tx_k/x_i|\le(1+\varepsilon)/2\le5/8$, so these terms have sum at most $3x_i$.
Hence the sum over $k\ne i$ is $O(ix_i)$, and $x_i^DB_i(t)\to lt^D$ uniformly on the disk.
By Cauchy's estimate the derivatives converge uniformly on $|t-1|\le\varepsilon/2$.
The function $(1-t)x_i^DG(t/x_i)=x_i^{D+1}+(1-t)x_i^DB_i(t)$ converges uniformly to $(1-t)lt^D$, which has a single simple zero in the disk.
By Rouch\'e's theorem $G(t/x_i)$ has exactly one zero $t_i$ in the disk, it is simple, and $t_i\to1$.
The equation $G(t_i/x_i)=0$ reads $1-t_i=-x_i/B_i(t_i)$, so $1-t_i\sim-x_i^{D+1}/l$.
The point $t_i/x_i$ lies between $\Gamma_{i-1}$ and $\Gamma_i$.
The counts inside $\Gamma_{i-1}$ and $\Gamma_i$ differ by one, so for large $i$ it is the only zero of $G$ between these circles.

\emph{The reciprocal.}
Put $H(z)=(1/G(z)-1/G(0))/z$.
It is holomorphic at $0$, and its poles are the zeros of $G$, with the same orders.
At the zero $\zeta_i=t_i/x_i$ put $\hat x_i=1/\zeta_i=x_i/t_i$.
Since $\zeta_i$ is a simple zero, the principal part of $H$ there is $\hat w_i/(1-\hat x_iz)$ with
\[
\hat w_i=\lim_{z\to\zeta_i}\frac{1-z/\zeta_i}{zG(z)}=-\frac1{\zeta_i^2G'(\zeta_i)}=-\frac{x_i}{t_i^2\,\partial_tG(t/x_i)|_{t=t_i}} .
\]
Here $\partial_tG(t/x_i)=x_i/(1-t)^2+B_i'(t)$.
At $t_i$ the first term is asymptotic to $l^2x_i^{-2D-1}$, and the second is $O(x_i^{-D})$ by the derivative convergence.
Hence $\hat w_i\sim-x_i^{2D+2}/l^2$.
So $\hat x_{i+1}/\hat x_i\to1/2$ and $\hat w_{i+1}/\hat w_i\to2^{-2D-2}$, and all these weights are nonzero.

On $\Gamma_i$ we have $|H|\le(|1/G|+|1/G(0)|)/|z|=O(1/|z|)\to0$.
The residue argument in the proof of Theorem~\ref{th:recip}(b) therefore applies verbatim.
It shows that $H$ is the sum of its principal parts, the series over the large zeros converging normally on compact sets free of poles.
The finitely many zeros of $G$ inside a fixed circle $\Gamma_{i_0}$ form a head as in Subsection~\ref{su:setting}, possibly with multiple nodes.
They are larger in modulus than every tail node $\hat x_i$, $i>i_0$, since they lie inside $\Gamma_{i_0}$ and the tail zeros lie outside it.
So $H$ satisfies the hypotheses of Subsection~\ref{su:setting}, with node ratio $1/2$ and weight ratio $2^{-2D-2}$.

\emph{Gluing.}
By Lemma~\ref{le:direct} and Corollary~\ref{co:rows} for $H$ at shift $0$, for large $n$ the normalized pair $(p,d)$ of type $[n-1/n]$ for $H$ exists and is unique, it is coprime, $\deg d=n$, and $Hd-p$ vanishes to the exact order $2n$, with leading coefficient $e_H\ne0$.
Moreover $p\to\mathcal B_H$, $d\to\mathcal D_H$ and $(\mathcal B_Hd-p\mathcal D_H)/(e_Hz^{2n})\to1$ locally uniformly in $\C$.
Put
\[
P_n=G(0)\,d,\qquad Q_n=d+G(0)\,z\,p .
\]
Then $\deg P_n=n$, $\deg Q_n\le n$ and $Q_n(0)=1$.
From $1/G=1/G(0)+zH$ we get
\[
Q_nG-P_n=G(0)\,G\Bigl(\frac d{G(0)}+zp-\frac dG\Bigr)=G(0)\,G\,z\,(p-dH),
\]
which vanishes to the exact order $2n+1$, with leading coefficient $-G(0)^2e_H$.
A common zero $w$ of $P_n$ and $Q_n$ has $d(w)=0$, so $w\ne0$, and then $G(0)wp(w)=0$ gives $p(w)=0$.
This contradicts the coprimality of $p$ and $d$.
If $(P',Q')$ is another normalized pair of type $[n/n]$, the cross multiplication in the proof of Proposition~\ref{pr:glue} gives $P'Q_n=P_nQ'$.
Coprimality, $\deg P_n=n$ and $Q'(0)=1$ then give $(P',Q')=(P_n,Q_n)$.

\emph{The limits.}
Put $\mathcal B=G(0)\mathcal D_H$ and $\mathcal D=G(0)\mathcal D_H/G$.
The zeros of $\mathcal D_H$ are the zeros of $G$ with multiplicity, so $\mathcal D$ is entire, its zeros are the poles of $G$, and $\mathcal D(0)=1$.
The functions $\mathcal B$ and $\mathcal D$ have no common zero.
Since $\mathcal B_H=H\mathcal D_H$, we have $\mathcal D=\mathcal D_H(1+G(0)zH)=\mathcal D_H+G(0)z\mathcal B_H$.
Hence $P_n\to\mathcal B$ and $Q_n\to\mathcal D$ locally uniformly in $\C$.
The same substitution gives the exact identity
\[
\mathcal BQ_n-P_n\mathcal D=G(0)^2z\,\mathcal D_H(p-dH)=-G(0)^2z\,(\mathcal B_Hd-p\mathcal D_H),
\]
so $(\mathcal BQ_n-P_n\mathcal D)/(-G(0)^2e_Hz^{2n+1})\to1$ locally uniformly.
Lemma~\ref{le:conseq}(a) with $N_\nu=2n+1$ and $h_\nu=-G(0)^2e_H$ gives the convergence statements.
\end{proof}

The diagonal therefore converges for a dense set of summands, and this extends to a residual set.
Let $\mathcal O(\C)$ be the space of entire functions with the topology of locally uniform convergence.
It is a complete metric space, so Baire's theorem applies in it.
Lubinsky proved that the Baker--Gammel--Wills conjecture holds for most entire functions in the sense of category, as recounted in~\cite[Section~3]{Lubinsky18}. The next proposition is the analogue with the principal parts of $F$ prescribed.

\begin{proposition}[Typical summands]\label{pr:category}
The set of $E\in\mathcal O(\C)$ for which some subsequence of the diagonal $[n/n]_{F+E}$ converges to $F+E$ uniformly on compact subsets of $\Omega$ contains a dense $G_\delta$ subset of $\mathcal O(\C)$.
\end{proposition}

\begin{proof}
For $j\ge1$ let $K_j=\{|z|\le j,\ \operatorname{dist}(z,\{2^i:i\ge0\})\ge1/j\}$.
These compact sets increase, and every compact subset of $\Omega$ lies in some $K_j$.
Write $G=F+E$ and $u_k=[z^k]G$.
A normalized pair of type $[n/n]$ is determined by the coefficients $q_1,\dots,q_n$ of $Q$, which solve the square linear system $\sum_{k=0}^nq_ku_{n+i-k}=0$, $1\le i\le n$, with $q_0=1$.
The pair is unique exactly when this system is nonsingular, since distinct solutions give distinct pairs.
Let $U_j$ be the set of $E\in\mathcal O(\C)$ for which there is $n>j$ such that this system is nonsingular, $Q_n$ has no zero on $K_j$, and $\sup_{K_j}|G-P_n/Q_n|<1/j$.

Each $U_j$ is open.
The coefficients $u_k$, $k\le2n$, depend continuously on $E$ by Cauchy's estimate.
So nonsingularity persists near $E$, the coefficients of $P_n$ and $Q_n$ depend continuously on $E$, the condition $Q_n\ne0$ on $K_j$ persists by compactness, and so does the strict error bound, since $F+E$ depends continuously on $E$ uniformly on $K_j$.

Each $U_j$ is dense.
Given $E_0\in\mathcal O(\C)$, a radius $R$ and $\varepsilon>0$, take a Taylor polynomial $L_0$ of $E_0$ with $|L_0-E_0|<\varepsilon/2$ on $|z|\le R$.
Add a small nonconstant term and adjust the constant term slightly, to obtain a nonconstant polynomial $L$ with $|L-E_0|<\varepsilon$ on $|z|\le R$ and $F(0)+L(0)\ne0$.
By Proposition~\ref{pr:polyadd} the normalized pairs of $F+L$ are eventually unique, so the systems are eventually nonsingular.
The limit $\mathcal D$ in that proof vanishes only at the poles of $F$, so $Q_n$ has no zero on $K_j$ for large $n$, and $[n/n]_{F+L}\to F+L$ uniformly on $K_j$.
Hence $L\in U_j$.

By Baire's theorem $\bigcap_jU_j$ is a dense $G_\delta$ set.
Let $E$ belong to it, and for each $j$ choose an index $n(j)>j$ as in the definition of $U_j$.
Pass to a strictly increasing subsequence of the indices $n(j)$.
If $K\subset\Omega$ is compact, then $K\subset K_j$ for large $j$, and along the subsequence the approximant has no pole on $K$ and is within $1/j'$ of $G$ there, where $j'\ge j$ is the corresponding stage.
So the subsequence converges uniformly on $K$.
\end{proof}

\subsection{Long blocks of spurious poles}\label{su:badblocks}

A good subsequence leaves room for many bad entries.
The next proposition shows that the bad diagonal indices can even have upper density one.
We call an index $n$ \emph{bad} for $E$ if the normalized pair of type $[n/n]$ for $F+E$ exists and is unique, it is coprime with both degrees equal to $n$, its contact has the exact order $2n+1$, and its quotient has a pole in the interior of the closed disk $K$ of radius $1/4$ about $-1$.
The disk $K$ lies in $\Omega$, so such a pole is spurious.

\begin{proposition}[Long bad blocks]\label{pr:badblocks}
For each integer $j\ge2$ let $\mathcal U_j$ be the set of $E\in\mathcal O(\C)$ for which there are integers $N>j$ and $M>jN$ such that every index in $[N,M]$ is bad for $E$.
Then $\mathcal U_j$ is open and dense in $\mathcal O(\C)$.
Consequently there is a dense $G_\delta$ set of $E\in\mathcal O(\C)$ for which the bad indices have upper density one and, at the same time, a subsequence of the diagonal of $F+E$ converges to $F+E$ uniformly on compact subsets of $\Omega$.
\end{proposition}

\begin{proof}
\emph{Openness.}
Let $E\in\mathcal U_j$ with the block $[N,M]$, and let $N\le s\le M$.
The coefficients of $F+E$ up to degree $2M+1$ depend continuously on $E$.
So for $E'$ near $E$ the linear system for the pair of type $[s/s]$ stays nonsingular, and the coefficients of the pair move continuously.
The leading coefficients, the resultant of the two polynomials and the coefficient of $z^{2s+1}$ in the contact stay nonzero.
Take a small circle in the interior of $K$ about a zero of $Q_s$ on which $Q_s$ has no zero.
By Rouch\'e's theorem a zero stays inside it.
These are finitely many conditions, so a neighborhood of $E$ lies in $\mathcal U_j$.

\emph{Density.}
Let $E_0\in\mathcal O(\C)$, $R>0$ and $\varepsilon>0$.
Fix an integer $k\ge\max(2,R)$ and a polynomial $L$ with $|L-E_0|<\varepsilon/2$ on $|z|\le k$.
It suffices to find a polynomial $E\in\mathcal U_j$ with $\|E-L\|_k<\varepsilon/2$.
We use the notation of the proof of Theorem~\ref{th:sharp}(a).
Fix $R_k$ with $k<R_k<2^k$ and put $M_k=\max_{|z|=R_k}|V_k|$.
Choose $N>j$ so large that $J=N-k-1>\deg L$ and $M_k(k/R_k)^{J+1}/(1-k/R_k)\le\varepsilon/16$.
Then choose any $M>jN$, and choose $\varepsilon'\ne0$ with $|\varepsilon'|\sum_{i=J+1}^{2M+1}k^i\le\varepsilon/16$.
Put $R^{(0)}=F_k+L+T_JV_k+\varepsilon'z^{J+1}/(1-z/z_0)$.
As in that proof, $\|T_{2M+1}(R^{(0)}-F-L)\|_k\le\varepsilon/8$.
Form $P,Q$ from $R^{(0)}$ exactly as there, with $\tau$ and $\delta$ so small that $\|T_{2M+1}(P/Q-R^{(0)})\|_k\le\varepsilon/16$.
This is possible because the Taylor coefficients of $P/Q$ up to the finite degree $2M+1$ depend continuously on $\tau$ and $\delta$.
Put $R_N=P/Q$ and $(P_N,Q_N)=(P,Q)$.
Then $P_N$ and $Q_N$ are coprime, both have degree $N$, $Q_N(0)=1$, and $Q_N(z_0)=0$ with $z_0=-1$.

We extend $R_s=P_s/Q_s$ from $s$ to $s+1$ for $N\le s\le M$, keeping the following properties: $P_s,Q_s$ are coprime of degree $s$, $Q_s(0)=1$, and $Q_s$ has a zero in the interior of $K$.
Consider the linear map $(A,B)\mapsto AQ_s-BP_s$ on pairs of polynomials of degree at most $s+1$.
Its domain has dimension $2s+4$.
If $AQ_s=BP_s$, coprimality gives $A=gP_s$ and $B=gQ_s$ with $\deg g\le1$, so the kernel has dimension two.
The image has dimension $2s+2$ and consists of polynomials of degree at most $2s+1$.
So it is the whole space of such polynomials, and there is $(A,B)$ with $AQ_s-BP_s=z^{2s+1}$.
Subtracting $B(0)(P_s,Q_s)$ we may assume $B(0)=0$.
Fix $c\ne0$ with $1/c\notin K$, and for $\lambda\ne0$ put
\[
(P_{s+1},Q_{s+1})=(1-cz)(P_s,Q_s)+\lambda(A,B),\qquad P_{s+1}Q_s-Q_{s+1}P_s=\lambda z^{2s+1}.
\]
Then $Q_{s+1}(0)=1$.
For small $\lambda$ both degrees equal $s+1$, since the leading coefficients of $(1-cz)P_s$ and $(1-cz)Q_s$ are nonzero.
By Hurwitz's theorem $Q_{s+1}$ keeps a zero in the interior of $K$, because $Q_s$ has one there and $1/c\notin K$.
A common zero $w$ of $P_{s+1}$ and $Q_{s+1}$ would satisfy $\lambda w^{2s+1}=0$, so $w=0$, which is impossible since $Q_{s+1}(0)=1$.
Finally
\[
R_{s+1}-R_s=\frac{\lambda z^{2s+1}}{Q_sQ_{s+1}}=\lambda z^{2s+1}+O(z^{2s+2}),
\]
and its Taylor coefficients up to degree $2M+1$ tend to zero with $\lambda$.
We choose $\lambda=\lambda_s$ so small that $\|T_{2M+1}(R_{s+1}-R_s)\|_k\le\varepsilon2^{N-s}/64$.

Put $E=T_{2M+1}(R_{M+1}-F)$, a polynomial.
Since $\deg L<2M+1$,
\[
\|E-L\|_k\le\|T_{2M+1}(R_N-F-L)\|_k+\sum_{s=N}^M\|T_{2M+1}(R_{s+1}-R_s)\|_k<\frac\varepsilon2 .
\]
Let $N\le s\le M$.
The increments $R_{t+1}-R_t$ with $t>s$ vanish to order $2t+1\ge2s+3$, so $R_{M+1}-R_s=\lambda_sz^{2s+1}+O(z^{2s+2})$.
The series $F+E$ agrees with $R_{M+1}$ through degree $2M+1\ge2s+1$.
Hence $Q_s(F+E)-P_s=\lambda_sz^{2s+1}+O(z^{2s+2})$.
So $(P_s,Q_s)$ is a coprime normalized pair of type $[s/s]$ with full degrees and contact of the exact order $2s+1$.
By the cross multiplication in the proof of Proposition~\ref{pr:glue} it is the unique normalized pair, so the linear system is nonsingular.
Its quotient has a pole in the interior of $K$.
So every index in $[N,M]$ is bad, and $E\in\mathcal U_j$.

\emph{The intersection.}
By Baire's theorem the intersection of all $\mathcal U_j$ with all the sets $U_j$ of the proof of Proposition~\ref{pr:category} is a dense $G_\delta$ set.
For $E$ in it and each $j$ there is a block $[N_j,M_j]$ of bad indices with $M_j>jN_j$.
The proportion of bad indices in $[1,M_j]$ is at least $(M_j-N_j+1)/M_j>1-1/j$, so the upper density is one.
The sets $U_j$ give the good subsequence as in Proposition~\ref{pr:category}.
\end{proof}

The construction produces whole blocks of consecutive bad indices.
It does not join consecutive blocks.
A counterexample would require a single regular compact set meeting the reduced poles at every sufficiently late index, with defects and moving pole sites allowed.

\subsection{Summands with support gaps}\label{su:gaps}

For lacunary summands the subsequence question has an affirmative answer with no condition on the size of the coefficients.
The gaps in the support make the moment functional of $F+E$, up to the order needed at a well chosen index, the sum of a discrete measure and a single jet at the origin, and both pieces can be handled exactly.

\begin{proposition}[Support gaps]\label{pr:entire-support-gaps}
Let $E(z)=e_0+\sum_{j\ge1}e_{d_j}z^{d_j}$ be entire, with $e_{d_j}\ne0$, strictly increasing positive integers $d_j$, and $\liminf_{j\to\infty}d_{j+1}/d_j>2$.
Then the reduced diagonal Pad\'e approximants to $F+E$ have a subsequence converging uniformly on compact subsets of $\Omega$.
\end{proposition}

\begin{proof}
Put $G=F+E$.
Let $E_{nn}(\rho)$ be the best uniform error of rational approximation of type $(n,n)$ on $|z|\le\rho$, as in Subsection~\ref{su:lit}.

\emph{Fast coefficient decay.}
Suppose first that the support is finite, or that $\limsup_j|e_{d_j}|^{1/d_j^2}<1$.
Truncating the Taylor series of $E$ gives polynomials of degree $n$ with error on $|z|\le\rho$ at most $\sum_{d_j>n}|e_{d_j}|\rho^{d_j}$.
So $E$ satisfies $\limsup_nE_{nn}(\rho)^{1/n^2}<1$.
So does $F$, by Subsection~\ref{su:lit}.
The sum of two rational functions of type $(n,n)$ has type $(2n,2n)$, and $E_{NN}(\rho)$ does not increase with $N$.
Hence $G$ satisfies the same condition, and Lubinsky's theorem~\cite{Lubinsky96} gives the subsequence.

\emph{The main case.}
Otherwise $\limsup_j|e_{d_j}|^{1/d_j^2}\ge1$, and we may pass to a subsequence of supports $d=d_j$ along which $1/|e_d|=\exp(o(d^2))$.
Fix $\lambda>0$ with $2(1+\lambda)<\liminf_jd_{j+1}/d_j$.
Then eventually $2(1+\lambda)d_j<d_{j+1}$, and also $d_{j-1}<d_j/2$.
For $d=d_j$ in the subsequence put $l=\lfloor\lambda d\rfloor$, $n=d+l$ and $u=x_l=2^{1-l}$.
We show that $Q_n$, the normalized denominator of $[n/n]_G$, exists for large $n$ in this sequence and that $Q_n\to\mathcal D$ locally uniformly in $\C$, where $\mathcal D(z)=\prod_i(1-x_iz)$.

The diagonal entries use the functional $\Lambda(X^k)=[z^{k+1}]G$ at shift one, for $k\le2n-1$.
Here $[z^{k+1}]F=\sum_ix_i^{k+2}$, and $[z^{k+1}]E$ vanishes for $d<k+1\le2n$ because $d_{j+1}>2n$.
So for polynomials $f$ of degree at most $2n-1$,
\[
\Lambda(f)=\sum_{i\ge1}x_i^2f(x_i)+\Lambda_{\rm jet}(f),\qquad\Lambda_{\rm jet}(f)=\sum_{k=0}^{d-1}e_{k+1}\,[X^k]f,
\]
where $e_{k+1}=0$ unless $k+1$ belongs to the support.
For $g$ equal to $1$ or to $1-zX$, the determinant $\Delta_n[g]$ of Subsection~\ref{su:padeprelim} is the determinant of the bilinear form $(f,h)\mapsto\Lambda(fhg)$ on polynomials of degree less than $n$, in the monomial basis.

\emph{Coordinates.}
Put $Y=X/u$.
A polynomial of degree less than $n$ is determined by its Taylor coefficients in $Y$ at $0$ of orders below $d$ and by its values at the $l$ nodes $x_1,\dots,x_l$, since $d+l=n$.
Let $\phi_1,\dots,\phi_l$ and $\psi_0,\dots,\psi_{d-1}$ be the corresponding cardinal polynomials.
In this basis the determinant changes by the square of the determinant of the change of basis, which is the same for both choices of $g$.
So $\Delta_n[g]/\Delta_n[1]$ is the same quotient computed in the cardinal basis.
Write $\Lambda=\Lambda_{\rm ret}+\Lambda_{\rm om}$, where $\Lambda_{\rm ret}$ consists of $\Lambda_{\rm jet}$ and the nodes $i\le l$, and $\Lambda_{\rm om}$ of the nodes $i>l$.

\emph{The retained form.}
Each $\phi_i$ has zero Taylor coefficients below $d$, so every product with $\phi_i$ is invisible to $\Lambda_{\rm jet}$.
Each $\psi_a$ vanishes at the retained nodes.
Hence the matrix $W[g]$ of $\Lambda_{\rm ret}$ is block diagonal.
The node block is $\operatorname{diag}(x_i^2g(x_i))$.
The jet block is $J[g]_{ab}=\Lambda_{\rm jet}(Y^{a+b}g)$, $0\le a,b<d$, since $\Lambda_{\rm jet}$ sees only Taylor coefficients below $d$.
For $g=1$ we have $J_{ab}=u^{-(a+b)}e_{a+b+1}$ when $a+b\le d-1$ and $J_{ab}=0$ otherwise.
Reverse the order of the columns.
The block becomes triangular, with every diagonal entry equal to $e_du^{1-d}$.
After division by this diagonal the coefficient on the $s$-th off-diagonal is $e_{d-s}u^s/e_d$, for $1\le s<d$.
It is nonzero only if $d-s$ is in the support, which forces $d-s\le d_{j-1}<d/2$, so $s>d/2$.
The coefficients of the entire function $E$ are bounded, so the sum of the moduli of these off-diagonal coefficients is at most $Cd\,u^{d/2}/|e_d|$.
Since $u^{d/2}=2^{-(l-1)d/2}=\exp(-\Omega(d^2))$ and $1/|e_d|=\exp(o(d^2))$, this tends to zero.
For $g=1-zX=1-zuY$, multiplication by $1-zuY$ adds $-zu$ times the original sequence shifted one diagonal off the main diagonal.
The original main diagonal supplies the first of those shifted terms, and the new main diagonal stays $e_du^{1-d}$.
After division the new terms contribute $|z|u$ on the first off-diagonal and at most $|z|Cd\,u^{d/2}/|e_d|$ elsewhere.
So on every bounded set of $z$ the normalized off-diagonal part tends to zero, and a Neumann series gives
\[
\det J[1-zX]=\det J[1],\qquad\|J[g]^{-1}\|_1\le2u^{d-1}/|e_d|
\]
for large $d$, in the maximum column-sum norm.
Consequently
\begin{equation}\label{eq:gapret}
\frac{\det W[1-zX]}{\det W[1]}=\prod_{i\le l}(1-zx_i).
\end{equation}

\emph{Cardinal values at the omitted nodes.}
Let $t=x_{l+p}$ with $p\ge1$, and put $v=t/u=2^{-p}$.
We have $\phi_i(X)=(X/x_i)^d\ell_i(X)$, where $\ell_i$ is the ordinary Lagrange cardinal polynomial of the nodes $x_1,\dots,x_l$.
For $0<t<x_l$ each factor $|t-x_k|$ is at most $x_k$, so
\[
|\ell_i(t)|\le\prod_{k<i}\frac1{1-2^{k-i}}\prod_{k>i}\frac{2^{i-k}}{1-2^{i-k}}\le C,
\]
and $|\phi_i(t)|\le C2^{-d(l+p-i)}$.
For the jet cardinals put $B(Y)=\prod_{i\le l}(1-uY/x_i)$, which vanishes at the retained nodes and has $B(0)=1$.
Then $\psi_a=B\,S_a$, where $S_a$ is the Taylor polynomial of degree $d-1$ of $Y^a/B(Y)$.
The function $1/B(Y)=\prod_{h<l}(1-2^{-h}Y)^{-1}$ has nonnegative Taylor coefficients, and $0<v\le1/2$.
So $0\le S_a(v)\le v^a/B(v)$ and $|\psi_a(t)|\le v^a$.
Hence the vector $c(t)$ of all cardinal values satisfies $\|c(t)\|_1\le C'$, independently of $d$ and $p$.

\emph{The omitted nodes.}
In the cardinal basis the matrix of $\Lambda_{\rm om}$ is $\Omega[g]=\sum_{p\ge1}t^2g(t)\,c(t)c(t)^{\mathsf T}$, with $t=x_{l+p}$.
Fix a circle $|z|=R$ free of poles of $F$.
Then $|g(x_i)|=|1-zx_i|$ is bounded below on it uniformly in $i$, and $|g(t)|$ is bounded.
Using the block form of $W[g]^{-1}$, the sum of the moduli of the entries of $W[g]^{-1}\Omega[g]$ is at most
\[
C\sum_{p\ge1}2^{-2p}\Bigl(\sum_{i\le l}2^{-d(l+p-i)}+\frac{u^{d+1}}{|e_d|}\Bigr)=o(1),
\]
because $t^2/x_i^2=2^{-2(l+p-i)}$ for the node block and $t^2\|J[g]^{-1}\|_1\le2^{1-2p}u^{d+1}/|e_d|$ for the jet block.
The same bound holds at $z=0$.
By Lemma~\ref{le:det},
\[
\frac{\Delta_n[1-zX]}{\Delta_n[1]}=\frac{\det W[1-zX]}{\det W[1]}\cdot\frac{\det(I+W[1-zX]^{-1}\Omega[1-zX])}{\det(I+W[1]^{-1}\Omega[1])}=\prod_{i\le l}(1-zx_i)\,(1+o(1))
\]
uniformly on the circle, and $\Delta_n[1]\ne0$ for large $d$.
By Lemma~\ref{le:hankel}(a) the normalized pair exists and is unique, and $Q_n=\Delta_n[1-zX]/\Delta_n[1]$.
Since $\prod_{i\le l}(1-zx_i)\to\mathcal D$, we get $Q_n\to\mathcal D$ on the circle, and by the maximum principle on the disk.
Such circles exist with arbitrarily large radii.

\emph{The numerators.}
The function $\mathcal DG=\mathcal B+\mathcal DE$ is entire, where $\mathcal B=F\mathcal D$.
The entire function $\mathcal D(Q_nG-P_n)$ vanishes at $0$ to order at least $2n+1$.
Fix $r_0\in(0,1)$.
On $|z|\le r_0$ the function $G$ is holomorphic and $Q_nG$ is uniformly bounded.
Since $P_n$ is the Taylor polynomial of degree $n$ of $Q_nG$, Cauchy's estimate gives $|P_n|\le C(n+1)\max(1,R/r_0)^n$ on $|z|=R$.
Given $T>0$, choose $R>\max(T,r_0,T^2/r_0)$ with the circle $|z|=R$ free of poles.
On this circle $\mathcal DGQ_n$ is bounded, so $|\mathcal D(Q_nG-P_n)|\le C(n+1)(R/r_0)^n$ there.
Dividing by $z^{2n+1}$ and applying the maximum principle gives, on $|z|\le T$,
\[
|\mathcal D(Q_nG-P_n)|\le C(n+1)\frac TR\Bigl(\frac{T^2}{Rr_0}\Bigr)^n\to0 .
\]
Hence $\mathcal DP_n-\mathcal D^2G\to0$ uniformly on $|z|\le T$.
On a circle $|z|=T$ free of poles, $\mathcal D$ is bounded away from zero, so $P_n\to\mathcal DG$ there, and by the maximum principle on the disk.
On a compact set $K\subset\Omega$, $Q_n$ is eventually bounded away from zero, so the reduced approximant has no pole on $K$ and $P_n/Q_n\to G$ uniformly on $K$.
This argument does not use $G(0)\ne0$.
\end{proof}

The proposition applies, for instance, to $E(z)=\sum_{j\ge1}z^{3^j}/(3^j)!$.
Here $|e_d|^{1/d^2}\to1$, so the coefficient condition of the first case fails, while the support condition holds.
No statement about the best rational approximation errors of $F+E$ is needed or claimed.
The gap is used twice, once for the inverse of the jet block and once for the contact equations, and without it neither use is justified.

\subsection{Two mechanisms that cannot join the blocks}\label{su:twosite}

By Proposition~\ref{pr:compact-avoidance}, a negative answer to the subsequence question for some entire summand needs a compact subset of $\Omega$ that contains a pole of every sufficiently late reduced diagonal entry.
Proposition~\ref{pr:badblocks} gives poles in a fixed compact set along arbitrarily long blocks.
We show that two natural ways of making such a pole persist at every late index are impossible.

Let $G$ be meromorphic in $\C$ and holomorphic at $0$, put $m_j=[z^{j+1}]G$ and $\Lambda(X^j)=m_j$, the diagonal functional at shift one.
At an index $n$ with $\Delta_n^{(1)}\ne0$ the reversed normalized denominator $p_n(x)=x^nQ_n(1/x)$ of $[n/n]_G$ is the monic orthogonal polynomial of $\Lambda$, by Lemma~\ref{le:hankel}(a).
So a pole of $[n/n]_G$ at $1/\omega$, $\omega\ne0$, requires $p_n(\omega)=0$.

\begin{remark}[Parity]\label{re:parity}
Suppose that $m_{2j+1}=\omega m_{2j}$ for all $j\ge0$.
For odd $n=2s+1$ a polynomial $(X-\omega)R(X^2)$ is automatically orthogonal to the even monomials, since the odd moments are $\omega$ times the preceding even ones.
Orthogonality to the odd monomials of degree below $n$ reduces to orthogonality of $R$ against $Y^i$, $i<s$, for the functional $R\mapsto\Lambda_e((Y-\omega^2)R)$, where $\Lambda_e(Y^i)=m_{2i}$.
So whenever this reduced system is nonsingular and $\Delta_n^{(1)}\ne0$, and $\omega\ne0$, the normalized denominator of $[n/n]_G$ vanishes at $1/\omega$.
This mechanism cannot be used on top of prescribed poles.
Writing $M(z)=\sum_jm_jz^j=(G(z)-G(0))/z$, exact parity gives $(1-\omega z)M(z)=(1+\omega z)M(-z)$.
Thus the true pole sets must agree under $z\mapsto-z$ away from the two exceptional points $\pm1/\omega$ (with no exceptional points if $\omega=0$).
This excludes the parity mechanism on the prescribed half-grid.
\end{remark}

Indeed, with $M_e(w)=\sum_jm_{2j}w^j$ parity gives $M(z)=(1+\omega z)M_e(z^2)$ and $M(-z)=(1-\omega z)M_e(z^2)$, which proves the identity.
For $G=F+E$ the points $2^i$ are poles while the points $-2^i$ are regular, and only two points are exceptional.

\begin{proposition}[Two fixed sites]\label{pr:twosite}
Let $G$ be meromorphic in $\C$ and holomorphic at $0$, and suppose that $\Delta_n^{(1)}\ne0$ for all $n\ge n_0$.
Let $\omega_1\ne\omega_2$ be nonzero numbers such that $G$ is holomorphic at $1/\omega_1$ and at $1/\omega_2$.
Then it is impossible that, for all sufficiently large $n$, the normalized denominator of $[n/n]_G$ vanishes at $1/\omega_1$ for the $n$ of one parity and at $1/\omega_2$ for the $n$ of the other parity.
\end{proposition}

\begin{proof}
Let $\mu(x)=G(1/x)-G(0)=\sum_{j\ge0}m_jx^{-j-1}$.
It is holomorphic near $x=\infty$ and meromorphic on $\C\setminus\{0\}$.
For a polynomial $p$ let $u[p]$ be the polynomial part of $\mu p$ at infinity, and $e[p]=\mu p-u[p]$.
Then $u[p](x)=\Lambda\bigl((p(x)-p(X))/(x-X)\bigr)$ and $e[p](x)=\sum_{i\ge0}\Lambda(X^ip)x^{-i-1}$.
For $j\ge n_0$ write $p_j$ for the monic orthogonal polynomial of degree $j$, $u_j=u[p_j]$ and $e_j=e[p_j]$.
By Lemma~\ref{le:hankel}(a) at shift one,
\[
e_j(x)=h_jx^{-j-1}+O(x^{-j-2}),\qquad h_j=\Lambda(X^jp_j)=\Delta_{j+1}^{(1)}/\Delta_j^{(1)}\ne0 .
\]

\emph{The recurrence.}
Let $j\ge n_0+1$.
Choose $\alpha_j$ so that $\varrho=p_{j+1}-(x-\alpha_j)p_j$ has degree at most $j-1$.
For $i\le j-2$ we have $\Lambda(X^i\varrho)=\Lambda(X^ip_{j+1})-\Lambda(X^{i+1}p_j)+\alpha_j\Lambda(X^ip_j)=0$.
Let $\kappa$ be the coefficient of $x^{j-1}$ in $\varrho$.
Then $\varrho-\kappa p_{j-1}$ has degree at most $j-2$ and is orthogonal to $X^i$, $i\le j-2$.
Since $\Delta_{j-1}^{(1)}\ne0$, it vanishes.
Pairing $\varrho=\kappa p_{j-1}$ with $X^{j-1}$ gives $-h_j=\kappa h_{j-1}$.
Hence, with $\beta_j=h_j/h_{j-1}\ne0$,
\[
p_{j+1}=(x-\alpha_j)p_j-\beta_jp_{j-1}.
\]
Since $xe_j=O(x^{-j})$ has no polynomial part, the same recurrence holds for the $u_j$ and for the $e_j$.
Also
\[
u_jp_{j-1}-u_{j-1}p_j=e_{j-1}p_j-e_jp_{j-1}.
\]
The left side is a polynomial and the right side is $h_{j-1}+O(1/x)$ at infinity.
So both sides equal the constant $h_{j-1}\ne0$.
In particular $p_j$ and $p_{j-1}$ have no common zero.

\emph{Alternation.}
Suppose the conclusion fails.
Since $Q_n(1/\omega)=\omega^{-n}p_n(\omega)$, there is $n_1\ge n_0+1$ such that for $j\ge n_1$ the polynomial $p_j$ vanishes at $\omega_1$ for $j$ of one parity and at $\omega_2$ for the other.
For $j>n_1$ let $\omega$ be the common zero of $p_{j-1}$ and $p_{j+1}$.
Then $p_j(\omega)\ne0$, and the recurrence at $\omega$ gives $\alpha_j=\omega$.
So $\{\alpha_j,\alpha_{j+1}\}=\{\omega_1,\omega_2\}$ for $j>n_1$.

\emph{A continued fraction.}
For $j>n_1$ put $\tau_j=e_j/(\beta_je_{j-1})$, a meromorphic function on $\C\setminus\{0\}$, which is not identically zero.
The recurrence for the $e_j$ gives $\tau_j=(x-\alpha_j-\beta_{j+1}\tau_{j+1})^{-1}$.
Put $T_j=(x-\alpha_j)\tau_j$.
Then
\[
T_j=\Bigl(1-\frac{\beta_{j+1}T_{j+1}}{(x-\omega_1)(x-\omega_2)}\Bigr)^{-1},
\]
and $T_j=1+O(1/x)$ at infinity, since $e_j/e_{j-1}=\beta_jx^{-1}(1+O(1/x))$.
Let $\Phi_j(w)=(1-\beta_{j+1}w/((x-\omega_1)(x-\omega_2)))^{-1}$.
For $w,w'$ equal to $1+O(1/x)$ we have $\Phi_j(w)-\Phi_j(w')=\beta_{j+1}(w-w')\Phi_j(w)\Phi_j(w')/((x-\omega_1)(x-\omega_2))$, which gains a factor $O(x^{-2})$.
Hence $T_j$ and $\Phi_j\circ\cdots\circ\Phi_{j+K-1}(1)$ agree at infinity up to $O(x^{-2K-1})$.
The latter is a rational function of $(x-\omega_1)(x-\omega_2)$, so it is invariant under $x\mapsto\omega_1+\omega_2-x$.
Since $K$ is arbitrary, the function $T_j(x)-T_j(\omega_1+\omega_2-x)$ is holomorphic at infinity and vanishes there to infinite order.
So it is identically zero near infinity, and by the identity theorem
\[
T_j(x)=T_j(\omega_1+\omega_2-x)\qquad\text{on }\C\setminus\{0,\omega_1+\omega_2\}.
\]
Both $\omega_1$ and $\omega_2$ lie in this set.

\emph{The contradiction.}
Take a large $j$ with $\alpha_j=\omega_1$.
Then $p_{j-1}(\omega_1)=p_{j+1}(\omega_1)=0$ and $p_j(\omega_2)=0$.
The function $\mu$ is holomorphic at $\omega_1$ and $\omega_2$.
So $e_{j-1}(\omega_1)=-u_{j-1}(\omega_1)$, and the determinant identity at $\omega_1$ reads $-u_{j-1}(\omega_1)p_j(\omega_1)=h_{j-1}\ne0$.
Hence $e_{j-1}(\omega_1)\ne0$, while $e_j(\omega_1)$ is finite, and $T_j=(x-\omega_1)e_j/(\beta_je_{j-1})$ vanishes at $\omega_1$.
By the symmetry $T_j(\omega_2)=T_j(\omega_1)=0$.
But $e_j(\omega_2)=-u_j(\omega_2)$, and the determinant identity with index $j+1$ at $\omega_2$ reads $-u_j(\omega_2)p_{j+1}(\omega_2)=h_j\ne0$.
So $e_j(\omega_2)\ne0$, while $e_{j-1}(\omega_2)$ is finite and $\omega_2-\omega_1\ne0$.
Hence $T_j(\omega_2)\ne0$, a contradiction.
\end{proof}

Proposition~\ref{pr:twosite} excludes exactly the stated pattern, at two fixed sites and at indices with nonsingular Hankel determinants.
It does not exclude spurious poles that move within a compact set, nor patterns that use indices with vanishing determinants.
In particular the extension step in the proof of Proposition~\ref{pr:badblocks} cannot be continued indefinitely by alternating between two fixed spurious positions.
\section{Ratios tending to one}\label{se:appqone}

The main theorems concern a fixed node ratio $q$ with $|q|<1$.
This appendix treats grids whose node ratio tends to one, summarized in Subsection~\ref{su:qone}.
It proves Proposition~\ref{pr:noendlaw}, which shows that the ratio limit alone determines no law at the end of the row on the scale $x_r$, already for positive data.
For the exact geometric grid with $q\uparrow1$ there are local laws.
In the bulk of the parameter range the smallest reciprocal poles follow the zeros of the Airy function (Proposition~\ref{pr:airy}).
When $c=q^\nu$ with fixed $\nu>0$, a hard-edge scaling gives the zeros of a Bessel-type function ${}_0F_1$ (Proposition~\ref{pr:hardedge}).
The two scalings are different, so the ratio limit does not select a scaling.

\subsection{No law from the ratio limit}\label{su:noendlaw}
For positive data with shift $n=0$ the functional $\Lambda(f)=\sum_iw_if(x_i)$ is positive on nonzero real polynomials, so $\Delta_r>0$ and $\Delta_r[X]>0$.
By Lemma~\ref{le:hankel} the normalized pair of type $[r-1/r]$ is coprime, and its reciprocal poles are the zeros of $p$.
They are real, by the next lemma.

\begin{lemma}\label{le:rayleigh}
Let $x_1>x_2>\cdots>0$ with $x_i\to0$, let $w_i>0$ with $\sum_iw_i<\infty$, and let $n=0$.
Then the zeros of $p$ are real, and the least zero $y_{\min}$ of $p$ satisfies
\[
y_{\min}=\min_{P}\frac{\sum_iw_ix_i|P(x_i)|^2}{\sum_iw_i|P(x_i)|^2}\le x_r,
\]
the minimum over nonzero real polynomials $P$ of degree less than $r$.
\end{lemma}

\begin{proof}
Let $\Pi_r$ be the space of real polynomials of degree less than $r$, with the inner product $\langle f,g\rangle=\Lambda(fg)$.
By the proof of Lemma~\ref{le:hankel}(a), the map sending $\phi\in\Pi_r$ to the unique $\tilde\phi\in\Pi_r$ with $\langle f,\tilde\phi\rangle=\langle f,X\phi\rangle$ for all $f\in\Pi_r$ has characteristic polynomial $p$.
This map is the orthogonal projection of multiplication by $X$, so it is self-adjoint.
Hence its eigenvalues, the zeros of $p$, are real, and the least one is the minimum of $\langle X\phi,\phi\rangle/\langle\phi,\phi\rangle$ over $\phi\ne0$.
This is the displayed quotient.
For $P=\prod_{i<r}(X-x_i)$ the terms with $i<r$ vanish, and the quotient is a weighted mean of the numbers $x_i$ with $i\ge r$, hence at most $x_r$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:noendlaw}]
We define the nodes in stages $l=3,4,\dots$, and all consecutive ratios chosen at stage $l$ lie in $[1-1/l,1)$.
Put $x_1=1$, and suppose that at the start of stage $l$ the nodes $x_1>\dots>x_r$ are defined, where $r$ is the current length.

\emph{First part of stage $l$.}
For a real polynomial $P$ of degree less than $r$, Lagrange interpolation at the distinct points $x_1,\dots,x_r$ and the Cauchy--Schwarz inequality give
\[
\max_{0\le t\le x_r}|P(t)|^2\le C_r\sum_{i\le r}w_i|P(x_i)|^2,\qquad C_r=\max_{0\le t\le x_r}\sum_{i\le r}\frac{\ell_i(t)^2}{w_i},
\]
where $\ell_i$ are the Lagrange basis polynomials.
Let $J>r$ be the least integer with $C_r\sum_{i>J}w_i<1/l$.
Define $x_{r+1},\dots,x_J$ by the constant ratio $(1-1/l)^{1/(J-r)}$, so that $x_J=(1-1/l)x_r$.
Whatever the later nodes are, they lie in $(0,x_r)$.
So for every $P$ of degree less than $r$,
\[
\sum_iw_ix_i|P(x_i)|^2\ge x_J\sum_{i\le J}w_i|P(x_i)|^2,\qquad
\sum_iw_i|P(x_i)|^2\le\Bigl(1+\frac1l\Bigr)\sum_{i\le J}w_i|P(x_i)|^2 .
\]
By Lemma~\ref{le:rayleigh}, $y_{\min}(r)/x_r\ge(1-1/l)/(1+1/l)$ at this degree $r$.

\emph{Second part of stage $l$.}
Put $x_*=x_J$ and $\vartheta=1-1/l$, and let $K\ge1$ be the least integer with $\vartheta^K<1/l$.
The nodes $x_{J+1}>\dots>x_{J+K+1}$ will be inserted in $(\vartheta x_*,x_*)$, and then we put $x_{J+K+1+k}=x_*\vartheta^k$ for $1\le k\le K$.
Let $r'=J+K+1$ and
\[
P(X)=\prod_{i\le J}\Bigl(1-\frac X{x_i}\Bigr)\prod_{k=1}^{K-1}\Bigl(1-\frac X{x_*\vartheta^k}\Bigr),
\]
of degree $J+K-1<r'$.
It vanishes at the nodes $x_1,\dots,x_J$ and at the first $K-1$ nodes of the descent, and $P(x_*\vartheta^K)\ne0$.
The node $x_*\vartheta^K$ has the index $J+2K+1$ whatever the inserted nodes are, so $\pi_0=w_{J+2K+1}P(x_*\vartheta^K)^2>0$ is fixed.
Since $P(x_*)=0$, continuity allows us to take the inserted nodes so close to $x_*$ that their contribution $S_{\rm ins}=\sum_{J<i\le r'}w_iP(x_i)^2$ is less than $\pi_0/l$.
For definiteness take $x_{J+k}=x_*(1-k2^{-h})$, $1\le k\le K+1$, with the least integer $h$ for which $(K+1)2^{-h}<1/l$ and $S_{\rm ins}<\pi_0/l$.
Let $S_{\rm rest}$ be the sum of $w_iP(x_i)^2$ over $i\ge J+2K+1$, including all later nodes.
Then $S_{\rm rest}\ge\pi_0$, and all these nodes are at most $x_*\vartheta^K<x_*/l$.
So
\[
\frac{\sum_iw_ix_iP(x_i)^2}{\sum_iw_iP(x_i)^2}\le\frac{x_*S_{\rm ins}+(x_*/l)S_{\rm rest}}{S_{\rm rest}}\le\frac{2x_*}l .
\]
The node $x_{r'}$ is the last inserted node, and it exceeds $\vartheta x_*$.
By Lemma~\ref{le:rayleigh}, $y_{\min}(r')/x_{r'}\le2/(l\vartheta)=2/(l-1)$, whatever the later nodes are.
Stage $l+1$ starts with the current length $J+2K+1$.

\emph{The properties.}
Within the second part the consecutive ratios among $x_*$ and the inserted nodes are $1-2^{-h}/(1-(k-1)2^{-h})$ for $1\le k\le K+1$.
Since $(K+1)2^{-h}<1/l\le1/3$ and $K+1\ge2$, they lie in $(1-\tfrac32 2^{-h},1)\subset(1-1/l,1)$.
All inserted nodes exceed $x_*(1-(K+1)2^{-h})>\vartheta x_*$, so the next ratio $x_*\vartheta/x_{r'}$ lies in $(\vartheta,1)$, and the remaining ratios equal $\vartheta$.
So all ratios chosen at stage $l$ lie in $[1-1/l,1)$, and $x_{i+1}/x_i\to1$.
The sequence is strictly decreasing, and each stage multiplies the last node by at most $\vartheta^K<1/l$, so $x_i\to0$.
The weights are summable.
The first parts give degrees $r$ with $y_{\min}(r)/x_r\ge(l-1)/(l+1)$, and $y_{\min}(r)\le x_r$ always by Lemma~\ref{le:rayleigh}.
The second parts give degrees $r'$ with $y_{\min}(r')/x_{r'}\le2/(l-1)$.
\end{proof}

\subsection{The Airy law on the exact grid}\label{su:airy}
For the exact grid with real parameters the reversed denominators satisfy an explicit three-term recurrence, and the smallest zeros can be studied through the associated Jacobi matrix.
In this part $0<q<1$ and $0<c<1$ are real, and $P_i(t)=p_i^\circ(t)/p_i^\circ(0)$, where $p_i^\circ$ is the reversed denominator of degree $i$ of the exact grid at the shift in question.
So $P_i(t)=\mathcal P_i^\circ(t/q^{i-1})$, and the zeros of $P_r$ are the reciprocal poles of degree $r$.
Put
\[
\mathsf a_i=\frac{q^i(1-cq^i)^2}{(1-cq^{2i})(1-cq^{2i+1})}\quad(i\ge0),\qquad
\mathsf c_0=0,\qquad\mathsf c_i=\frac{cq^{i-1}(1-q^i)^2}{(1-cq^{2i-1})(1-cq^{2i})}\quad(i\ge1),
\]
so that $\mathsf a_i,\mathsf c_{i+1}>0$.

\begin{lemma}\label{le:threeterm}
For $i\ge0$, with $P_{-1}=0$,
\[
tP_i(t)=\mathsf a_i\bigl(P_i(t)-P_{i+1}(t)\bigr)+\mathsf c_i\bigl(P_i(t)-P_{i-1}(t)\bigr).
\]
The zeros of $P_r$ are real and simple, and they are the eigenvalues of the real symmetric tridiagonal $r\times r$ matrix with diagonal entries $\mathsf a_i+\mathsf c_i$ and off-diagonal entries $-\mathsf t_i$ in the positions $(i,i+1)$ and $(i+1,i)$, $0\le i<r-1$, where $\mathsf t_i=\sqrt{\mathsf a_i\mathsf c_{i+1}}$ for $i\ge0$.
\end{lemma}

\begin{proof}
The functional $\Lambda^\circ$ is given by the positive measure $\sum_{i\ge1}c^{i-1}\delta_{q^{i-1}}$, so the polynomials $P_i$ are orthogonal for a positive measure and satisfy a three-term recurrence $tP_i=\alpha_iP_{i+1}+\beta_iP_i+\gamma_iP_{i-1}$.
Evaluation at $t=0$ gives $\beta_i=-\alpha_i-\gamma_i$, which is the displayed form with $\mathsf a_i=-\alpha_i$ and $\mathsf c_i=-\gamma_i$.
We compute these coefficients from~\eqref{eq:model}.
The leading coefficient of $P_i$ is $A_{i,i}(c)q^{-i(i-1)}=(-1)^iq^{-i(i-1)/2}(cq^i;q)_i/(c;q)_i$.
Comparing the coefficients of $t^{i+1}$ gives $\mathsf a_i$ as minus the ratio of the leading coefficients of $P_i$ and $P_{i+1}$, which is the stated value.
The coefficient of $t$ in $P_i$ is $\varsigma_i=A_{i,1}(c)q^{1-i}=-q^{1-i}(1-q^i)(1-cq^i)/((1-q)(1-c))$.
Comparing the coefficients of $t$ gives $1=\mathsf a_i(\varsigma_i-\varsigma_{i+1})+\mathsf c_i(\varsigma_i-\varsigma_{i-1})$ for $i\ge1$, and solving for $\mathsf c_i$ gives the stated value after simplification.
For $i=0$ the recurrence reads $t=\mathsf a_0(1-P_1(t))$, which holds since $P_1(t)=1+\varsigma_1t$ and $\mathsf a_0\varsigma_1=-1$.

Let $\mathbf J_k$ be the tridiagonal $k\times k$ matrix with diagonal entries $\mathsf a_i+\mathsf c_i$, superdiagonal entries $-\mathsf a_i$ and subdiagonal entries $-\mathsf c_{i+1}$, $0\le i<k$, and put $D_k(t)=\det(t-\mathbf J_k)$ and $R_k=(-1)^k\mathsf a_0\cdots\mathsf a_{k-1}P_k$.
Expansion along the last row gives $D_{k+1}=(t-\mathsf a_k-\mathsf c_k)D_k-\mathsf a_{k-1}\mathsf c_kD_{k-1}$.
Multiplying the recurrence by $(-1)^k\mathsf a_0\cdots\mathsf a_{k-1}$ shows that $R_k$ satisfies the same relation.
Since $D_0=R_0=1$ and $D_1=t-\mathsf a_0=R_1$, we get $D_r=R_r$, so the zeros of $P_r$ are the eigenvalues of $\mathbf J_r$.
Conjugation by a positive diagonal matrix turns $\mathbf J$ into the symmetric matrix of the statement.
A real symmetric tridiagonal matrix with nonzero off-diagonal entries has real simple eigenvalues.
\end{proof}

The quadratic form of the symmetric matrix of Lemma~\ref{le:threeterm} on $v=(v_0,\dots,v_{r-1})$ is, with $v_r=0$ and $\mathsf t_{-1}=0$,
\begin{equation}\label{eq:jacobiform}
\sum_{i=0}^{r-1}\mathsf t_i|v_i-v_{i+1}|^2+\sum_{i=0}^{r-1}\mathsf w_i|v_i|^2,\qquad\mathsf w_i=\mathsf a_i+\mathsf c_i-\mathsf t_i-\mathsf t_{i-1}.
\end{equation}
Indeed the diagonal coefficient of $|v_i|^2$ is $\mathsf t_i+\mathsf t_{i-1}+\mathsf w_i=\mathsf a_i+\mathsf c_i$, the term $i=r-1$ of the first sum contributes $\mathsf t_{r-1}|v_{r-1}|^2$ to it, and the off-diagonal coefficients are $-\mathsf t_i$ for $i<r-1$.

The limiting coefficients are functions of $x=q^i$.
For $0\le x\le1$ put
\[
\mathsf a(x)=\frac{x(1-cx)^2}{(1-cx^2)^2},\qquad\mathsf c(x)=\frac{cx(1-x)^2}{(1-cx^2)^2},\qquad\mathsf t(x)=\sqrt{\mathsf a(x)\mathsf c(x)},
\]
\[
\mathsf v(x)=\bigl(\sqrt{\mathsf a(x)}-\sqrt{\mathsf c(x)}\bigr)^2=\frac{x(1-\sqrt c)^2}{(1-\sqrt c\,x)^2},
\]
where the last identity follows from $(1-cx)-\sqrt c(1-x)=(1-\sqrt c)(1+\sqrt cx)$ and $1-cx^2=(1-\sqrt cx)(1+\sqrt cx)$.
Let $0<\alpha_1<\alpha_2<\cdots$ be the numbers with $\operatorname{Ai}(-\alpha_j)=0$, where $\operatorname{Ai}$ is the Airy function~\cite[Chapter~9]{DLMF}.

\begin{proposition}[The Airy law]\label{pr:airy}
Let $\mathcal K\subset(0,1)$ be compact.
Consider the exact grid with $q=e^{-\epsilon}$ and $c=bq^n\in\mathcal K$, where $b$ and $n$ may vary.
Let $\epsilon\to0$ and $r\to\infty$ in any relation.
Put $\tau=q^r$ and
\[
\vartheta=\epsilon\tau\mathsf v'(\tau),\qquad\Theta=\Bigl(\frac{\mathsf t(\tau)}{\vartheta}\Bigr)^{1/3},\qquad\mathsf e=\vartheta\Theta=\frac{\mathsf t(\tau)}{\Theta^2},
\]
and let $y_{(1)}<y_{(2)}<\cdots$ be the zeros of $P_r$.
Then $\Theta\to\infty$, $\mathsf e/\mathsf v(\tau)\to0$, and for each fixed $j\ge1$
\[
y_{(j)}=\mathsf v(\tau)+\mathsf e\,\bigl(\alpha_j+o(1)\bigr),
\]
uniformly in $c\in\mathcal K$.
In particular, for fixed $b\in(0,1)$ and fixed $n$, $y_{(1)}/x_r\to1$ if $r\epsilon\to0$, and $y_{(1)}/x_r\to(1-\sqrt b)^2$ if $r\epsilon\to\infty$.
\end{proposition}

The center of the law keeps $q^r$, and the scale $\mathsf e$ is of order $\tau(1-\tau)^{1/3}\epsilon^{2/3}$.
So the local law at the end of the row is the Dirichlet Airy spectrum, but its position relative to $x_r$ depends on how $r\epsilon$ behaves.

\begin{proof}
All constants below depend only on $\mathcal K$.
On $[0,1]$ we have $\mathsf t(x)=\sqrt cx(1-x)(1-cx)/(1-cx^2)^2$, so $\mathsf t(x)$ is comparable to $x(1-x)$.
Also $\mathsf v'(x)=(1-\sqrt c)^2(1+\sqrt cx)/(1-\sqrt cx)^3$ lies between two positive constants, and $\mathsf v''$ is bounded.

\emph{The coefficients.}
We claim that, uniformly in $i\ge0$,
\begin{equation}\label{eq:coefapprox}
\mathsf t_i=\mathsf t(q^i)+O(\epsilon q^i),\qquad\mathsf w_i=\mathsf v(q^i)+O(\epsilon q^i).
\end{equation}
Indeed $\mathsf a_i=\mathsf a(q^i)(1-cq^{2i})/(1-cq^{2i+1})$, and the last quotient is $1+O(\epsilon q^{2i})$, so $\mathsf a_i=\mathsf a(q^i)+O(\epsilon q^i)$.
In the same way $\mathsf c_i=\mathsf c(q^i)(1+O(\epsilon))=\mathsf c(q^i)+O(\epsilon q^i)$.
Next
\[
\mathsf t_i=\frac{\sqrt c\,q^i(1-cq^i)(1-q^{i+1})}{\sqrt{(1-cq^{2i})(1-cq^{2i+1})^2(1-cq^{2i+2})}} ,
\]
where we took the factor $1-q^{i+1}$ out of the square root.
Replacing $1-q^{i+1}$ by $1-q^i$ changes it by $q^i(1-q)\le\epsilon q^i$, and replacing the denominator by $(1-cq^{2i})^2$ costs a relative error $O(\epsilon q^{2i})$.
This gives the first claim, and also $\mathsf t_{i-1}=\mathsf t(q^{i-1})+O(\epsilon q^i)=\mathsf t(q^i)+O(\epsilon q^i)$ for $i\ge1$, since $\mathsf t'$ is bounded.
Hence $\mathsf w_i=\mathsf a(q^i)+\mathsf c(q^i)-2\mathsf t(q^i)+O(\epsilon q^i)=\mathsf v(q^i)+O(\epsilon q^i)$ for $i\ge1$.
For $i=0$ we have $\mathsf c_0=0$, $\mathsf t_{-1}=0$, $\mathsf t_0=O(\epsilon)$ and $\mathsf c(1)=\mathsf t(1)=0$, so $\mathsf w_0=\mathsf a(1)+O(\epsilon)=\mathsf v(1)+O(\epsilon)$.

\emph{The scales.}
Since $1-\tau=1-e^{-r\epsilon}\le r\epsilon$ and $1-e^{-x}\ge\min(x,1)/2$, the number $(1-\tau)/\epsilon$ tends to infinity and is at most $r$.
Now $\Theta^3=\mathsf t(\tau)/(\epsilon\tau\mathsf v'(\tau))$ is comparable to $(1-\tau)/\epsilon$.
Hence $\Theta\to\infty$, $\Theta/r\to0$ and $\epsilon\Theta/(1-\tau)\to0$, the last because it is comparable to $(\epsilon/(1-\tau))^{2/3}$.
Moreover $\mathsf e/\mathsf v(\tau)$ is comparable to $\epsilon\Theta\to0$.

\emph{The rescaled form.}
Reverse the indices by $k=r-i$, so that $k$ runs from $1$ to $r$ and the boundary value $v_r=0$ sits at $k=0$.
Write $\hat v_k=v_{r-k}$.
Subtracting $\mathsf v(\tau)$ times the squared norm and dividing by $\mathsf e$, the zeros $y$ of $P_r$ correspond to the eigenvalues $\lambda=(y-\mathsf v(\tau))/\mathsf e$ of the form
\[
\mathsf q(\hat v)=\sum_{k=1}^r\frac{\mathsf t_{r-k}}{\mathsf e}|\hat v_k-\hat v_{k-1}|^2+\sum_{k=1}^r\mathsf p_k|\hat v_k|^2,\qquad\mathsf p_k=\frac{\mathsf w_{r-k}-\mathsf v(\tau)}{\mathsf e},\qquad\hat v_0=0,
\]
relative to $\sum_k|\hat v_k|^2$.
Here $\mathsf t_{r-k}/\mathsf e=\Theta^2\,\mathsf t_{r-k}/\mathsf t(\tau)$.
We claim that, for every fixed $B>0$, uniformly for $k\le B\Theta$,
\begin{equation}\label{eq:localcoef}
\frac{\mathsf t_{r-k}}{\mathsf t(\tau)}\to1,\qquad\mathsf p_k=\frac k\Theta+o(1),
\end{equation}
and that there are constants $c_3>0$ and $C_3$ with
\begin{equation}\label{eq:coercive}
\mathsf p_k\ge c_3\frac k\Theta-\frac{C_3}\Theta\qquad(1\le k\le r).
\end{equation}
We have $q^{r-k}=\tau e^{\epsilon k}$, and $\epsilon k\le\epsilon B\Theta$, which is $o(1-\tau)$.
So $q^{r-k}-\tau=\tau(e^{\epsilon k}-1)$ is $o(\tau(1-\tau))$, and $\mathsf t(q^{r-k})/\mathsf t(\tau)\to1$ because $\mathsf t(x)$ is comparable to $x(1-x)$ with bounded derivative relative to it on the relevant range.
The error $O(\epsilon q^{r-k})/\mathsf t(\tau)$ is $O(\epsilon/(1-\tau))\to0$.
This gives the first part of~\eqref{eq:localcoef}.
For the second, Taylor's formula gives
\[
\mathsf v(\tau e^{\epsilon k})-\mathsf v(\tau)=\mathsf v'(\tau)\tau(e^{\epsilon k}-1)+O\bigl(\tau^2(e^{\epsilon k}-1)^2\bigr)=\mathsf v'(\tau)\tau\epsilon k\bigl(1+O(\epsilon k)\bigr)+O\bigl((\tau\epsilon k)^2\bigr).
\]
Dividing by $\mathsf e=\epsilon\tau\mathsf v'(\tau)\Theta$ gives $(k/\Theta)(1+O(\epsilon k))+O(\tau\epsilon\Theta(k/\Theta)^2)$, which is $k/\Theta+o(1)$ for $k\le B\Theta$.
The error $O(\epsilon q^{r-k})$ in~\eqref{eq:coefapprox}, divided by $\mathsf e$, is $O(e^{\epsilon k}/\Theta)=O(1/\Theta)$ there.
For~\eqref{eq:coercive}, let $x=q^{r-k}=\tau e^{\epsilon k}$.
Since $\mathsf v'\ge c_2>0$, we have $\mathsf v(x)-\mathsf v(\tau)\ge c_2(x-\tau)$.
The error in~\eqref{eq:coefapprox} is at most $C\epsilon x=C\epsilon(x-\tau)+C\epsilon\tau$, and $C\epsilon\le c_2/2$ for small $\epsilon$.
So $\mathsf w_{r-k}-\mathsf v(\tau)\ge(c_2/2)(x-\tau)-C\epsilon\tau\ge(c_2/2)\tau\epsilon k-C\epsilon\tau$, using $e^{\epsilon k}-1\ge\epsilon k$.
Dividing by $\mathsf e$, which is comparable to $\epsilon\tau\Theta$, gives~\eqref{eq:coercive}.

\emph{The limiting operator.}
Let $\mathsf H$ be the space of $\psi\in H^1(0,\infty)$ with $\psi(0)=0$ and $\int_0^\infty s|\psi|^2\,ds<\infty$, with the form $\mathsf q_\infty(\psi)=\int_0^\infty(|\psi'|^2+s|\psi|^2)\,ds$.
Smooth functions with compact support in $(0,\infty)$ are dense in $\mathsf H$ for the norm $(\mathsf q_\infty(\psi)+\|\psi\|^2)^{1/2}$, by cutting off at infinity and smoothing, which preserves the zero boundary value.
The embedding of $\mathsf H$ into $L^2(0,\infty)$ is compact, by Rellich's theorem on bounded intervals and the bound $\int_B^\infty|\psi|^2\le B^{-1}\mathsf q_\infty(\psi)$.
So the associated self-adjoint operator has a discrete spectrum $\lambda_1<\lambda_2<\cdots$, given by the min--max principle.
An eigenfunction solves $-u''+su=\lambda u$, so it is a combination of $\operatorname{Ai}(s-\lambda)$ and $\operatorname{Bi}(s-\lambda)$, and square integrability excludes $\operatorname{Bi}$~\cite[Chapter~9]{DLMF}.
The condition $u(0)=0$ gives $\operatorname{Ai}(-\lambda)=0$, so $\lambda_j=\alpha_j$, and each eigenvalue is simple.

\emph{Upper bounds.}
Let $\mu_j$ be the $j$-th smallest eigenvalue of $\mathsf q$.
Let $\psi_1,\dots,\psi_J$ be smooth with compact support in $(0,B)$ and linearly independent, and put $\hat v_k=\Theta^{-1/2}\psi(k/\Theta)$ for $\psi$ in their span.
Since $\Theta\to\infty$ and $B\Theta\le r$ eventually, Riemann sums give $\sum_k|\hat v_k|^2\to\|\psi\|^2$ and, by~\eqref{eq:localcoef},
\[
\sum_k\frac{\mathsf t_{r-k}}{\mathsf e}|\hat v_k-\hat v_{k-1}|^2=\sum_k\frac{\mathsf t_{r-k}}{\mathsf t(\tau)}\cdot\frac1\Theta\Bigl|\frac{\psi(k/\Theta)-\psi((k-1)/\Theta)}{1/\Theta}\Bigr|^2\to\int_0^\infty|\psi'|^2,
\]
\[
\sum_k\mathsf p_k|\hat v_k|^2\to\int_0^\infty s|\psi|^2 ,
\]
uniformly on the unit sphere of the span, by polarization.
The min--max principle gives $\limsup\mu_J\le\max\mathsf q_\infty(\psi)/\|\psi\|^2$ over the span.
By density this maximum can be taken arbitrarily close to $\alpha_J$, so $\limsup\mu_J\le\alpha_J$.

\emph{Lower bounds.}
Fix $J$, pass to a subsequence along which $\mu_J$ tends to its lower limit $\mu_*\le\alpha_J$, and let $\hat v^{(1)},\dots,\hat v^{(J)}$ be orthonormal eigenvectors for $\mu_1,\dots,\mu_J$.
Every unit vector $\hat v$ in their span has $\mathsf q(\hat v)\le\mu_J\le\alpha_J+1$.
The gradient terms are nonnegative, so~\eqref{eq:coercive} gives $\sum_k(k/\Theta)|\hat v_k|^2\le C$, hence $\sum_{k>B\Theta}|\hat v_k|^2\le C/B$.
Let $\psi_{\hat v}$ be the continuous function on $[0,r/\Theta]$ that is linear on each interval $[(k-1)/\Theta,k/\Theta]$, with $\psi_{\hat v}(k/\Theta)=\Theta^{1/2}\hat v_k$ and $\psi_{\hat v}(0)=0$.
By~\eqref{eq:localcoef}, for large indices along the subsequence,
\[
\int_0^B|\psi_{\hat v}'|^2=\Theta^2\sum_{k\le B\Theta}|\hat v_k-\hat v_{k-1}|^2\le2\sum_k\frac{\mathsf t_{r-k}}{\mathsf e}|\hat v_k-\hat v_{k-1}|^2\le C,
\]
up to the last partial interval.
So the functions $\psi_{\hat v}$ are bounded in $H^1(0,B)$ for every $B$, and $\int_0^B|\psi_{\hat v}|^2$ differs from $\sum_{k\le B\Theta}|\hat v_k|^2$ by $O_B(1/\Theta)$.
By Rellich's theorem and a diagonal argument over $B=1,2,\dots$ we may assume that $\psi_{\hat v^{(m)}}$ converges in $L^2(0,B)$ for every $B$ and weakly in $H^1(0,B)$ to a limit $\psi^{(m)}$, for $1\le m\le J$.
The tail bound shows $\psi^{(m)}\in L^2(0,\infty)$ and that the limits are orthonormal, and $\psi^{(m)}(0)=0$.
For a unit coefficient vector $(\beta_m)$ put $\hat v=\sum_m\beta_m\hat v^{(m)}$ and $\psi=\sum_m\beta_m\psi^{(m)}$.
The bound in $H^1(0,B)$ makes the convergence uniform on $[0,B]$.
Weak lower semicontinuity of the derivative norm, this uniform convergence and~\eqref{eq:localcoef} give
\[
\int_0^B\bigl(|\psi'|^2+s|\psi|^2\bigr)\,ds\le\liminf\Bigl(\sum_{k\le B\Theta}\frac{\mathsf t_{r-k}}{\mathsf e}|\hat v_k-\hat v_{k-1}|^2+\sum_{k\le B\Theta}\mathsf p_k|\hat v_k|^2\Bigr)\le\mu_*,
\]
because the omitted terms with $k>B\Theta$ are at least $-C_3/\Theta$ by~\eqref{eq:coercive}.
Letting $B\to\infty$ gives $\mathsf q_\infty(\psi)\le\mu_*$ for every unit $\psi$ in the $J$-dimensional span of $\psi^{(1)},\dots,\psi^{(J)}$.
By the min--max principle $\alpha_J\le\mu_*$.
Together with the upper bound, $\mu_J\to\alpha_J$ along every sequence, which is the law.
All estimates are uniform in $c\in\mathcal K$.

\emph{The two limits.}
We have $x_r=q^{r-1}=\tau/q$.
If $r\epsilon\to0$, then $\tau\to1$, $\mathsf v(\tau)\to1$ and $\mathsf e\to0$.
If $r\epsilon\to\infty$ with $b$ and $n$ fixed, then $\tau\to0$, $c\to b$, $\mathsf v(\tau)/\tau\to(1-\sqrt b)^2$ and $\mathsf e/\tau\to0$.
This gives the two limits of $y_{(1)}/x_r$.
\end{proof}

\subsection{A hard edge}\label{su:hardedge}
When $c=q^\nu$ the parameter $c$ tends to one with $q$, and the law at the end of the row changes.

\begin{proposition}[A hard edge]\label{pr:hardedge}
Let $\nu>0$ be fixed, and consider the exact grid with $0<q<1$ and $c=q^\nu$, for example $b=q^\nu$ and $n=0$.
Let $q\uparrow1$ and $r\to\infty$ in any relation, and put
\[
u=\frac{(1-q)^2}{(1-q^r)(1-cq^r)}\,z .
\]
Then $\mathcal P_r^\circ(u)\to{}_0F_1(;\nu;-z)=\sum_{k\ge0}(-z)^k/(k!\,(\nu)_k)$ locally uniformly in $z\in\C$.
Consequently, on every bounded domain whose boundary avoids the zeros of ${}_0F_1(;\nu;-z)$, the numbers $z=u(1-q^r)(1-cq^r)/(1-q)^2$ for the scaled reciprocal poles $u=y/x_r$ eventually have as many points as ${}_0F_1(;\nu;-z)$ has zeros there, counted with multiplicity.
\end{proposition}

\begin{proof}
Write $\epsilon=-\log q\to0$.
By~\eqref{eq:model} the term of degree $k\le r$ of $\mathcal P_r^\circ(u)$ in the variable $z$ is
\[
\frac{(-z)^kq^{k(k-1)/2}(1-q)^{2k}}{(q;q)_k(q^\nu;q)_k}\cdot\frac{(q^{r-k+1};q)_k}{(1-q^r)^k}\cdot\frac{(q^{\nu+r};q)_k}{(1-q^{\nu+r})^k} .
\]
For fixed $k$ we have $(q;q)_k/(1-q)^k\to k!$, $(q^\nu;q)_k/(1-q)^k\to(\nu)_k$ and $q^{k(k-1)/2}\to1$.
For fixed $m$ and $x=r$ or $x=\nu+r$, the ratio $(1-q^{x-m})/(1-q^x)$ differs from one by $q^{x-m}(1-q^m)/(1-q^x)\le m\epsilon/(1-e^{-x\epsilon})\le2m\max(1/x,\epsilon)$, which tends to zero.
So each term tends to $(-z)^k/(k!(\nu)_k)$.

The ratio of the moduli of the terms $k+1$ and $k$, for $0\le k<r$, is
\[
|z|\,\frac{q^k(1-q)^2}{(1-q^{k+1})(1-q^{\nu+k})}\cdot\frac{1-q^{r-k}}{1-q^r}\cdot\frac{1-q^{\nu+r+k}}{1-q^{\nu+r}} .
\]
By $1-e^{-x}\ge xe^{-x/2}$ the first fraction is at most $q^{-(1+\nu)/2}/((k+1)(k+\nu))\le C_\nu/((k+1)(k+\nu))$ for $q$ near one.
The second fraction is at most one.
The third is at most two, because $x\mapsto1-e^{-x}$ is concave and increasing and $k<r$, so that $(1-e^{-(x+y)})/(1-e^{-x})\le(x+y)/x\le2$ with $x=(\nu+r)\epsilon$ and $y=k\epsilon$.
Multiplying these bounds, the term of degree $k$ has modulus at most $(2C_\nu|z|)^k/(k!\,(\nu)_k)$, which is a summable majorant, uniformly for $|z|\le Z$.
Dominated convergence gives the locally uniform limit.
The zeros of $\mathcal P_r^\circ$ are the scaled reciprocal poles, so Hurwitz's theorem gives the last assertion.
\end{proof}

Proposition~\ref{pr:airy} centers the smallest poles at $\mathsf v(q^r)$ with the Airy scale, whereas Proposition~\ref{pr:hardedge} rescales them by $(1-q)^2/((1-q^r)(1-cq^r))$ near zero.
Both concern grids whose ratio tends to one, so the ratio limit alone does not select either scaling.

\section*{Use of AI}
The author posed the problem, directed the work and is responsible for the
results. The project used Claude Opus 5.5, Claude Sonnet 5.5, Claude Haiku 5.5
and Claude Fable 5.2 from Anthropic in Claude Code. It also used GPT-6.2 Sol and GPT-6.3 Astra from OpenAI in Codex.

\makeatletter
\let\@biblabel\@defaultbiblabelstyle
\makeatother
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}


\begin{thebibliography}{10}

\bibitem{AnnabyMansour}
M.~H. Annaby and Z.~S. Mansour, \emph{On the zeros of the second and third
  {J}ackson {$q$}-{B}essel functions and their associated {$q$}-{H}ankel
  transforms}, Math. Proc. Cambridge Philos. Soc. \textbf{147} (2009), no.~1,
  47--67.

\bibitem{ArmsEdrei}
R.~J. Arms and A.~Edrei, \emph{The {P}ad\'e tables and continued fractions
  generated by totally positive sequences}, Mathematical Essays Dedicated to
  {A. J. Macintyre} (H.~Shankar, ed.), Ohio University Press, Athens, Ohio,
  1970, pp.~1--21.

\bibitem{BKMM}
J.~Baik, T.~Kriecherbauer, K.~T.-R. McLaughlin, and P.~D. Miller, \emph{Uniform
  asymptotics for polynomials orthogonal with respect to a general class of
  discrete weights and universality results for associated ensembles:
  announcement of results}, Int. Math. Res. Not. (2003), no.~15, 821--858.

\bibitem{BGW}
George~A. Baker, Jr., John~L. Gammel, and John~G. Wills, \emph{{An
  investigation of the applicability of the Pad\'e approximant method}}, J.
  Math. Anal. Appl. \textbf{2} (1961), 405--418.

\bibitem{BakerGM}
George~A. Baker, Jr. and Peter Graves-Morris, \emph{{Pad\'e Approximants}}, 2
  ed., Encyclopedia of Mathematics and its Applications, vol.~59, Cambridge
  University Press, 1996.

\bibitem{Bergweiler20}
Walter Bergweiler, \emph{Zeros, growth and {T}aylor coefficients of entire
  solutions of linear {$q$}-difference equations}, Ann. Fenn. Math. \textbf{46}
  (2021), 249--277.

\bibitem{BergweilerHayman}
Walter Bergweiler and W.~K. Hayman, \emph{Zeros of solutions of a functional
  equation}, Comput. Methods Funct. Theory \textbf{3} (2004), no.~1, 55--78.

\bibitem{Borwein88}
Peter~B. Borwein, \emph{Pad\'e approximants for the {$q$}-elementary
  functions}, Constr. Approx. \textbf{4} (1988), 391--402.

\bibitem{Cardoso}
Jos\'e~Luis Cardoso, \emph{On basic {F}ourier--{B}essel expansions}, SIGMA
  Symmetry Integrability Geom. Methods Appl. \textbf{14} (2018), Paper 035, 13
  pp.

\bibitem{Montessus}
R.~de~Montessus~de Ballore, \emph{Sur les fractions continues alg\'ebriques},
  Bull. Soc. Math. France \textbf{30} (1902), 28--36.

\bibitem{DLMF}
\emph{{NIST} digital library of mathematical functions},
  \url{https://dlmf.nist.gov/}, Release 1.2.9 of 2026-12-15, 2026.

\bibitem{DriverLubinsky}
K.~A. Driver and D.~S. Lubinsky, \emph{Convergence of {P}ad\'e approximants for
  a {$q$}-hypergeometric series ({W}ynn's power series {III})}, Aequationes
  Math. \textbf{45} (1993), no.~1, 1--23.

\bibitem{Edrei74}
Albert Edrei, \emph{The {P}ad\'e table of meromorphic functions of small order
  with negative zeros and positive poles}, Rocky Mountain J. Math. \textbf{4}
  (1974), no.~2, 175--180.

\bibitem{Edrei75RMJ}
\bysame, \emph{The complete {P}ad\'e tables of certain series of simple
  fractions}, Rocky Mountain J. Math. \textbf{5} (1975), no.~4, 559--584.

\bibitem{Edrei75PJM}
\bysame, \emph{The {P}ad\'e table of functions having a finite number of
  essential singularities}, Pacific J. Math. \textbf{56} (1975), no.~2,
  429--453.

\bibitem{Gonchar82}
A.~A. Gonchar, \emph{On uniform convergence of diagonal {P}ad\'e approximants},
  Math. USSR-Sb. \textbf{46} (1983), no.~4, 539--559, Russian original: Mat.
  Sb. 118(160) (1982), no. 4, 535--556.

\bibitem{JoshiLatimer}
Nalini Joshi and Tomas Lasic~Latimer, \emph{Asymptotic behaviours of
  {$q$}-orthogonal polynomials from a {$q$}-{R}iemann {H}ilbert problem},
  Constr. Approx. \textbf{58} (2023), no.~1, 151--179.

\bibitem{KoelinkVanAssche}
Erik Koelink and Walter Van~Assche, \emph{Leonhard {E}uler and a {$q$}-analogue
  of the logarithm}, Proc. Amer. Math. Soc. \textbf{137} (2009), no.~5,
  1663--1676.

\bibitem{KoelinkSwarttouw}
H.~T. Koelink and R.~F. Swarttouw, \emph{On the zeros of the {H}ahn--{E}xton
  {$q$}-{B}essel function and associated {$q$}-{L}ommel polynomials}, J. Math.
  Anal. Appl. \textbf{186} (1994), no.~3, 690--710, arXiv:math/9703215.

\bibitem{KoornwinderSwarttouw}
T.~H. Koornwinder and R.~F. Swarttouw, \emph{On {$q$}-analogues of the
  {F}ourier and {H}ankel transforms}, arXiv preprint (corrected version of
  Trans. Amer. Math. Soc. 333 (1992), 445--461), 2012.

\bibitem{LasicLatimer}
Tomas Lasic~Latimer, \emph{Asymptotics for multiple {$q$}-orthogonal
  polynomials from the {R}iemann {H}ilbert problem}, arXiv:2502.00335, 2025.

\bibitem{Circle}
Sean Litsey, \emph{{Convergent subsequences of diagonal Pad\'e approximants in
  the unit disk}}, Hexagon 2612.05210v2, 2026.

\bibitem{Resolvent}
\bysame, \emph{The poles of the resolvent of the {F}eigenbaum linearization},
  Hexagon 2612.04677v4, 2026.

\bibitem{SlowGrids}
\bysame, \emph{{Which defects can Pad\'e poles detect? Airy vacancies on slowly
  receding grids}}, Hexagon 2612.05574v1, 2026.

\bibitem{LubinskyCurious}
D.~S. Lubinsky, \emph{Curious {$q$}-series as counterexamples in {P}ad\'e
  approximation}, Survey manuscript, author's web page at the Georgia Institute
  of Technology.

\bibitem{Lubinsky88}
\bysame, \emph{Pad\'e tables of entire functions of very slow and smooth
  growth. {II}}, Constr. Approx. \textbf{4} (1988), no.~1, 321--339.

\bibitem{Lubinsky96}
\bysame, \emph{On the diagonal {P}ad\'e approximants of meromorphic functions},
  Indag. Math. (N.S.) \textbf{7} (1996), no.~1, 97--110.

\bibitem{Lubinsky03}
\bysame, \emph{{Rogers--Ramanujan and the Baker--Gammel--Wills (Pad\'e)
  conjecture}}, Ann. of Math. (2) \textbf{157} (2003), no.~3, 847--889.

\bibitem{Lubinsky14}
\bysame, \emph{Reflections on the {B}aker--{G}ammel--{W}ills ({P}ad\'e)
  conjecture}, Analytic Number Theory, Approximation Theory, and Special
  Functions, Springer, New York, 2014, pp.~561--571.

\bibitem{Lubinsky18}
\bysame, \emph{The spurious side of diagonal multipoint {P}ad\'e approximants},
  Topics in Classical and Modern Analysis (M.~Abell et~al., eds.), Appl. Numer.
  Harmon. Anal., Birkh\"auser/Springer, Cham, 2019, Conjecture numbers as in
  the author's preprint of 26 February 2018 on his web page, pp.~241--259.

\bibitem{LubinskyPatchwork}
\bysame, \emph{On {B}aker's patchwork conjecture for diagonal {P}ad\'e
  approximants}, Constr. Approx. \textbf{53} (2021), no.~3, 545--567.

\bibitem{LubinskySaff}
D.~S. Lubinsky and E.~B. Saff, \emph{Convergence of {P}ad\'e approximants of
  partial theta functions and the {R}ogers--{S}zeg{\H{o}} polynomials}, Constr.
  Approx. \textbf{3} (1987), no.~1, 331--361.

\bibitem{MMP}
Andrei Mart\'inez-Finkelshtein, Rafael Morales, and Daniel Perales, \emph{Zeros
  of orthogonal little {$q$}-{J}acobi polynomials: interlacing and
  monotonicity}, arXiv:2506.05492, 2025.

\bibitem{Nuttall}
J.~Nuttall, \emph{The convergence of {P}ad\'e approximants of meromorphic
  functions}, J. Math. Anal. Appl. \textbf{31} (1970), 147--153.

\bibitem{Pommerenke}
Ch. Pommerenke, \emph{{Pad\'e} approximants and convergence in capacity}, J.
  Math. Anal. Appl. \textbf{41} (1973), 775--780.

\bibitem{SaffConvergence}
E.~B. Saff, \emph{An introduction to the convergence theory of {P}ad\'e
  approximants}, Aspects of Contemporary Complex Analysis (D.~A. Brannan and
  J.~G. Clunie, eds.), Academic Press, New York, 1980, pp.~493--502.

\bibitem{Stahl97}
Herbert Stahl, \emph{The convergence of {P}ad\'e approximants to functions with
  branch points}, J. Approx. Theory \textbf{91} (1997), no.~2, 139--204.

\bibitem{StampachStovicek}
F.~{\v{S}}tampach and P.~{\v{S}}{\v{t}}ov{\'\i}{\v{c}}ek, \emph{The
  {H}ahn--{E}xton {$q$}-{B}essel function as the characteristic function of a
  {J}acobi matrix}, arXiv:1404.7647, 2014.

\bibitem{VanAssche01}
Walter Van~Assche, \emph{Little {$q$}-{L}egendre polynomials and irrationality
  of certain {L}ambert series}, Ramanujan J. \textbf{5} (2001), 295--310.

\bibitem{VanAsscheVanBaelen}
Walter Van~Assche and Quinten Van~Baelen, \emph{Zero distribution of orthogonal
  polynomials on a {$q$}-lattice}, Constr. Approx. \textbf{54} (2021),
  117--144, arXiv:1910.12518.

\bibitem{Wallin}
Hans Wallin, \emph{The convergence of {P}ad\'e approximants and the size of the
  power series coefficients}, Applicable Anal. \textbf{4} (1974), no.~3,
  235--251.

\bibitem{Wynn67}
P.~Wynn, \emph{A general system of orthogonal polynomials}, Quart. J. Math.
  Oxford Ser. (2) \textbf{18} (1967), no.~1, 81--96.

\end{thebibliography}
\end{document}